\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\renewcommand{\needspace}[1]{\Needspace*{#1}}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\theoremstyle{plain}
\newtheorem*{corollary*}{Corollary}
\usepackage{tikz}
\let\amsleftmark\leftmark
\let\amsrightmark\rightmark
\usepackage{multicol}
\let\leftmark\amsleftmark
\let\rightmark\amsrightmark
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\D}{\mathbb{D}}

\makeatletter
\def\l@part{\@tocline{-1}{0pt plus1pt}{0pt}{}{\bfseries}}
\makeatother
\newcounter{contentspart}
\newcommand{\contentspart}[1]{\stepcounter{contentspart}\pdfbookmark[0]{#1}{contentspart.\arabic{contentspart}}\addtocontents{toc}{\protect\contentsline{part}{\protect\tocpart{}{}{#1}}{}{}}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\VV}{\mathcal{V}}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\inj}{inj}

\hypersetup{bookmarksdepth=2}
\begin{document}

\title[Local connectivity at unbounded denominators]{Local connectivity of the Mandelbrot set at satellite parameters with unbounded denominators}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{\href{mailto:manvirjaswal@icloud.com}{manvirjaswal@icloud.com}}
\urladdr{\url{https://manvirjaswal.github.io}}
\date{December 23, 2026}
\hypersetup{pdftitle={Local connectivity of the Mandelbrot set at satellite parameters with unbounded denominators},pdfauthor={Manvir Jaswal},pdfkeywords={Mandelbrot set, local connectivity, infinitely renormalizable, satellite renormalization, Pommerenke-Levin-Yoccoz inequality, parabolic implosion, multiplier}}

\begin{abstract}
We prove that every satellite nest of small copies of the Mandelbrot set $M$ with unbounded denominators shrinks to a point, at which $M$ is locally connected. Together with the theorems of Yoccoz and of Dudko and Lyubich and with our paper on primitive copies, this proves that $M$ is locally connected; the proof is assembled in another of our papers. For the hyperbolic components of the main molecule of $M$, the period in the Pommerenke--Levin--Yoccoz inequality can be replaced by a universal constant times one plus the length of a loop that separates a small filled Julia set from the other critical values of the return map, in the hyperbolic metric of the plane without this set and these points. At a large denominator that exceeds all earlier ones, this bound, with a bound for the length of the loop near the root of the copy, makes the copy small unless the previous denominator is at least a fixed power of it and the rotation number is close to $0$. In that case the ray of a sibling satellite is a barrier that confines the copy to a small disk about its root.
\end{abstract}

\maketitle
\addtocontents{toc}{\protect\linespread{0.87}\protect\selectfont}
\contents

\section{Introduction}\label{sec:intro}

Douady and Hubbard conjectured that the Mandelbrot set $M$ is locally connected \cite{DH84}. Yoccoz proved this at every parameter that is not infinitely renormalizable \cite{Hub93}. At the other parameters either infinitely many of the renormalizations are primitive, a case treated in our paper on primitive copies~\cite[Corollary~1.2]{JasA}, or from some level on they are all of satellite type. In the second case, if the denominators of the rotation numbers are bounded, then so are the ratios of the periods of successive renormalizations, and $M$ is locally connected there by the theorem of Dudko and Lyubich at the infinitely renormalizable parameters of bounded type \cite[Theorem~B]{DL26}. We prove it when the denominators are unbounded. The proof that $M$ is locally connected is assembled from these results in our paper on local connectivity \cite{JasLC}, whose \S7 recounts the earlier work at infinitely renormalizable parameters.

Let $f_c(z)=z^2+c$ and $e(t)=e^{2\pi it}$. Every small copy $N$ of $M$, and $M$ itself, has a main hyperbolic component $H$. For rational $t\notin\Z$ the component attached to $H$ at the point where the multiplier of the attracting cycle of $H$ is $e(t)$ is the main component of a small copy $N'\subset N$, the \emph{satellite copy} of $N$ at $t$, and the point is the \emph{root} of $N'$ \cite{DH85,Mil00}. \phantomsection\label{gl:nest}A \emph{satellite nest} is a sequence $N_0\supset N_1\supset N_2\supset\cdots$ in which $N_0$ is $M$ or a small copy of $M$, and $N_j$ is the satellite copy of $N_{j-1}$ at a nonzero rational number $t_j\in(-1/2,1/2]$. We call $t_j$ the $j$-th \emph{rotation number} and write $q_j\ge2$ for its denominator. \phantomsection\label{gl:record}A denominator $q_j$ with $j\ge2$ is a \emph{record} if $q_j>q_i$ for all $i<j$.

\begin{theorem}\label{thm:main}
Let $N_0\supset N_1\supset\cdots$ be a satellite nest with unbounded denominators. Then the diameters of the copies $N_j$ tend to $0$, and $M$ is locally connected at the parameter where they intersect.
\end{theorem}

\Cref{thm:main} applies at some parameters at which the Julia set of $f_c$ is not locally connected, so that there the local connectivity of $M$ does not come from that of the Julia set. By an unpublished example of Douady and Hubbard, described by Milnor \cite[\S3, Theorem~6]{MilLC}, the satellite nests with $N_0=M$ and $t_j=1/q_j$, $q_j$ growing fast enough, shrink to such a parameter, and Levin proved that the roots of the copies of every satellite nest with $q_j\to\infty$ and $\limsup_{j\to\infty}|t_j|^{1/q_{j-1}}<1$ tend to such a parameter, at which $M$ is locally connected \cite[Theorem~2]{Le11b}.

By tuning we may assume that $N_0=M$ (\cref{ssec:chart:tuning}). Let $j\ge2$, and let $H$ be the main component of $N_{j-1}$, a satellite component of period $n=q_1\cdots q_{j-1}$. The cycle of period $n$ that is attracting in $H$ continues holomorphically to a neighborhood of $N_j$ \cite[Corollary~9.2]{Mil00}. Its multiplier $\mu$ is holomorphic there and equal to $e(t_j)$ at the root of $N_j$. By our paper on nearly neutral cycles the inverse of the multiplier map of a satellite component extends univalently to a disk of absolute radius about every point of the unit circle \cite[Theorem~1.4(2)]{JasB}; \phantomsection\label{gl:absolute-intro}here and below a constant is \emph{absolute} if it does not depend on the nest, on the components and their periods, or on the parameter. So $N_j$ is small if $\mu$ stays close to $e(t_j)$ on all of it.

The proof of \cref{thm:main} has two steps and looks only at the records, since the bounds of the first step are in terms of the largest of $q_1,\dots,q_j$, which at a record is $q_j$ itself; records have $j\ge2$ because both steps use the satellite component $H$. Each step rests on one idea. The Pommerenke--Levin--Yoccoz inequality says that $|\log\mu-2\pi it_j|\le 2n\log2/q_j$ for a suitable value of the logarithm \cite{Pom86,Lev91,Hub93,Pet93}, and $n$ can be much larger than $q_j$. The first step replaces $n$ by one plus the length of a loop around the small filled Julia set. For $c\in N_j$ other than the root let $\mathcal K$ be the small filled Julia set of $F=f_c^n$ at the critical value $c$, and $\mathcal L$ the infimum of the lengths of the loops that separate $\mathcal K$ from the other critical values $f_c(c),\dots,f_c^{n-1}(c)$ of $F$, in the hyperbolic metric of the plane without $\mathcal K$ and these points. We show that
\begin{equation}\label{eq:idea}
|\mu-e(t_j)|\le\exp\Bigl(\frac{C(1+\mathcal L)}{q_j}\Bigr)-1
\end{equation}
with an absolute constant $C$, so that $N_j$ is small once $\mathcal L$ is at most a small power of $q_j$ wherever $\mu$ is within a fixed power of $1/q_j$ of $e(t_j)$. A~priori bounds are not available. For a renormalization that belongs to a satellite copy with denominator $s$, the modulus of $U'$ minus its filled Julia set is less than $2\pi/\log(4(s+1))$ for every quadratic-like restriction $U'\to U$ of it~\cite[Main Theorem]{BLOT23}. At a record $q_j$ we bound $\mathcal L$ near the root of $N_j$ by a power of the sum $\exp\bigl(\sqrt{\log(10q_j)}\bigr)+1/|t_j|$, and the exponential is less than every power of $q_j$ once $q_j$ is large. When $t_j$ is close to $0$ we use the return map one level earlier: \eqref{eq:idea} also holds with $q_{j-1}(1+\mathcal L^-)$ in place of $1+\mathcal L$, where $\mathcal L^-$ is the length for the parent of $H$, the component to which $H$ is attached. This makes the copy $N_j$ small if $q_{j-1}<q_j^\theta$ or $|t_j|\ge q_j^{-b}$, for small absolute constants $0<\theta<b$ (\cref{thm:disk}).

In the second step, at the large records where $q_{j-1}\ge q_j^\theta$ and $|t_j|\le q_j^{-\theta}$, the ray of a sibling satellite is the barrier. Complex conjugation changes the signs of all rotation numbers, so we may take $t_j>0$. \phantomsection\label{gl:sibling}For $p=q_j$ and $q=\lfloor p^{\theta/2}\rfloor$ we call the satellite copy of $N_{j-1}$ at $1/q$ the \emph{sibling} of $N_j$. In the coordinate $2\pi i/\log\mu$ its root is the point $q$. From a depth of about one period of the sibling down to its landing point, an external ray that lands there stays within $q^{1/4}$ of $q$, and a path along this part of it and along a ray that bounds the wake of $H$ separates $N_j$ from the parameters at which $|\mu-1|$ is large (\cref{thm:multiplier}). This rests on parabolic implosion at the root of $H$ and on the hypothesis that $q_{j-1}$ is large, which makes the return near each point of the cycle of $H$ close to a time map of the flow of one explicit vector field. A barrier that passes an integer in the reciprocal of a log-multiplier coordinate is Kapiamba's idea. He encloses a limb by an arc, constructed by parabolic implosion, that stays within a bounded distance of an integer in this coordinate, and closes it by a real segment \cite[Proposition~4.19 and p.~44]{Kap25}.

\subsection*{The two steps}
For nests that start from $M$ the first step says where the copies are.

\begin{theorem}\label{thm:disk}
There are absolute constants $0<\theta<b<1$, $C$ and $p_0$ with the following property. Let $j\ge2$, let $M=N_0\supset N_1\supset\dots\supset N_j$, where $N_i$ is the satellite copy of $N_{i-1}$ at a rational number $t_i\in(-1/2,1/2]$ with denominator $q_i\ge2$, let $H$ be the main component of $N_{j-1}$, and let $s_H$ be the conformal radius of $H$ at its center. Suppose that $p=q_j$ is larger than $q_1,\dots,q_{j-1}$, and that
\[
q_{j-1}<p^\theta\qquad\text{or}\qquad|t_j|\ge p^{-b} .
\]
If $p\ge p_0$, then $N_j$ lies in the closed disk of radius $Cp^{-9/10}s_H$ about its root.
\end{theorem}

\begin{theorem}[pinning]\label{thm:multiplier}
There is an absolute constant $C$ with the following property. Let $M=N_0\supset N_1\supset N_2\supset\cdots$ be a satellite nest with rotation numbers $t_i$ and denominators $q_i$, and let $\theta\in(0,1)$. There is a number $p_0$, depending only on $\theta$, such that the following holds whenever $j\ge2$, $p=q_j$ is a record and
\begin{equation}\label{eq:hyp}
q_{j-1}\ge p^{\theta},\qquad |t_j|\le p^{-\theta},\qquad p\ge p_0 .
\end{equation}
Put $q=\lfloor p^{\theta/2}\rfloor$, let $H$ be the main component of $N_{j-1}$, and let $\mu$ be the multiplier of the cycle that is attracting in $H$, continued holomorphically to a neighborhood of $N_j$. Then at every point of $N_j$
\[
|\mu-1|<\frac{20\pi}q\qquad\text{and}\qquad 0\le\log|\mu|\le\frac C{q^2} .
\]
In particular the diameter of $N_j$ is at most $Cs_H/q$, where $s_H$ is the conformal radius of $H$ at its center.
\end{theorem}

The multiplier is $e(t_j)$ at the root of $N_j$, and $|e(t_j)-1|\le 2\pi p^{-\theta}$ is much smaller than $20\pi/q$. So the theorem pins $\mu$ near $1$ on the whole copy, at the scale $1/q$ and not only at the root.

With the $\theta$ and $b$ of \cref{thm:disk}, every record satisfies the hypothesis of \cref{thm:disk} or the first two conditions of \eqref{eq:hyp}, since $p^{-b}<p^{-\theta}$, and this gives \cref{thm:main}. Let $N_0=M$. At a large record $p=q_j$ either \cref{thm:disk} puts $N_j$ in a disk of radius $C'p^{-9/10}s_H$, where $C'$ is the constant $C$ of that theorem, or \eqref{eq:hyp} holds and \cref{thm:multiplier} bounds the diameter of $N_j$ by $Cs_H/\lfloor p^{\theta/2}\rfloor$. Since $s_H\le2$ by the Schwarz--Pick lemma and there are infinitely many records, the diameters along the records tend to $0$, and since the copies are nested, all of them do. The tuning maps of the copies are simple tunings in the sense of \cite[Definition~B.1]{JasA}, so $M$ is locally connected at the parameter where they intersect, by Schleicher's results on fibers \cite{Sch99,Sch04} in the form given in that paper \cite[Lemma~B.16]{JasA} (\cref{sec:crossing}).

The two theorems serve different nests. For $t_j=1/(j+1)$ every $q_j$ with $j\ge2$ is a record and $q_{j-1}=q_j-1$, so \eqref{eq:hyp} holds at every large record and the hypothesis of \cref{thm:disk} at none. If instead $|t_j|\ge1/3$ for all $j$ and the denominators are unbounded, the hypothesis of \cref{thm:disk} holds at every large record and \eqref{eq:hyp} at none.

\begin{remark*}
We have not optimized the powers $9/10$ and $\theta/2$ in \cref{thm:disk,thm:multiplier}, nor the power $1/4$ in \cref{st:ch.ray}. Nor do the proofs make the constants of \cref{thm:disk,thm:multiplier} effective: the radius $\varkappa$ of \cref{st:2.2} \cite{JasB} and the constant $c_V$ of \cref{st:vx.parent}, which enter both theorems, are obtained by arguments by contradiction along sequences, and so are the cutoffs in the limits of the second step (\cref{sec:strip}). As $j\ge2$, $H$ is a satellite component, and the main component of $N_j$ has diameter comparable to $s_H/p^2$, with absolute constants, as we show after the proof of \cref{st:2.3}. So $N_j$ has diameter at least of the order of $s_H/p^2$, and under the hypothesis of \cref{thm:disk} at most of the order of $s_Hp^{-9/10}$; the power $9/10$ could at most be raised to $2$. For the polynomials $e(a)z+z^2$, Kapiamba shows that in the coordinate $a$ the limbs in his range with $j\ge2$ levels have diameters of the order of $(q_1\cdots q_j)^{-2}$~\cite[Theorem~1.4]{Kap25}.
\end{remark*}

Our paper on local connectivity also proves that $\partial M$ has zero area~\cite[Theorem~1.2]{JasLC}, and for this it uses disks of definite relative size in hyperbolic components. For the nests that start at $M$ these disks come from \cref{thm:disk,thm:multiplier}, which place the whole copy $N_j$ within $s_H$ of its root at every sufficiently large record. So, by \cref{st:2.3}(a), every point of $N_j$ then lies within a fixed multiple of $s_H$ of a disk of radius $s_H/4$ in $H$.

\subsection*{The loop around the small filled Julia set}
Let $N_0=M$ and $j\ge2$, so that $H$ has period $n=q_1\cdots q_{j-1}$. Let $c$ be a point of $N_j$ other than the root, $f=f_c$ and $F=f^n$. The set $\mathcal K$ contains a point $z$ of the continued cycle of $H$. It is a fixed point of $F$ with multiplier $\mu$, $q_j$ external rays of $f$ land at it, and $F$ permutes these rays with rotation number $t_j$. By the extension of the inverse multiplier map, $\mu$ is an injective function of $c$ on a neighborhood of the root that is large enough for our purpose.

The period enters the Pommerenke--Levin--Yoccoz inequality because in it $z$ is seen from the basin of infinity of $f$, through the $q_j$ external rays that land at $z$. There $F$ acts on the circle of external angles by $\vartheta\mapsto2^n\vartheta$, and $n\log2$ is the logarithm of the derivative of this map. We look at $z$ from outside the small filled Julia set $\mathcal K$ instead. The map $F$ takes a neighborhood of $\mathcal K$, with $\mathcal K$ removed, onto a larger one as a covering of degree two, and in the exterior coordinate of $\mathcal K$ it extends by reflection to a map $A$ of the circle of degree two, the \emph{external map} of Douady and Hubbard. In the original form of the inequality, Pommerenke's and Levin's \cite[Theorems~1 and~3(a)]{Lev91}, a bound for $\log|A'|$ on the circle takes the place of $n\log2$; for a polynomial-like restriction Levin has the dilatation of the straightening in place of $n$ \cite[Theorem~4(a)]{Lev91}. The first step rests on the bound $\log|A'|\le C(1+\mathcal L)$ (\cref{st:cyl.circle}). If $F$ were a quadratic polynomial, then $|A'|$ would be equal to $2$. In general $A$ is distorted by the other critical values of $F$, as far as they are close to $\mathcal K$. The covering of $\C\setminus\mathcal K$ without these values that belongs to the loop is an annulus of modulus $\pi/\mathcal L$, and Harnack's inequality on it gives the bound. This gives $|\log\mu-2\pi it_j|\le C(1+\mathcal L)/q_j$ for a suitable value of the logarithm, which is up to the constant the inequality with $n$ replaced by $1+\mathcal L$, and \eqref{eq:idea} follows.

It remains to bound the loop length $\mathcal L$. We fix a number $p$ that is at least every denominator of the nest up to $N_j$; at a record this is $q_j$ itself. Put $L=\log(10p)$ and $B=e^{\sqrt L}$, so that $B$ is less than every power of $p$ once $p$ is large. Let $H^-$ be the parent of $H$ and $k=q_{j-1}$. At the center of $H$ the critical orbit is a cycle $W$ of $n$ points, each in its own basin, and on each basin a conformal map $b$ onto the unit disk that takes the point of $W$ to $0$ conjugates the return to $b\mapsto b^2$; we call $|b|$ the \emph{internal modulus}. The internal ray of angle $0$ of the basin of the critical value, its \emph{arm}, lands at the dynamic root point of this basin \cite[Lemma~4.7]{Mil00}, a point $\alpha$ of the cycle of $H^-$ that we call its \emph{vertex}; the arms and vertices of the other basins are their images under $f$. A \emph{pair} consists of an internal ray and an external ray that land at the same point, and its path at depth $d$ follows the internal ray from internal modulus $\frac12$ to this point and then the external ray to the point of \emph{depth} $d$, at which the escape potential $G_c$, which we call the \emph{height}, is $2^{-d}$ (\cref{fig:basins}). We lift the paths of the pairs in a basin to the universal covering of $\C\setminus W$ based at its vertex, starting along the arm.

Suppose that at all depths in an interval the paths of all pairs have length at most $K$, up to homotopy, in the hyperbolic metric of $\C\setminus W$; the first such bound, a power of $p$ and of the depth, comes from the parent of $H$, along the external ray of each pair from the center of the parent through the root of $H$ (\cref{st:cc.step}). We take one pair in each basin and pull back the images of their paths under a high iterate of $F$. Unless one of the lifted paths already ends close enough to the base point, the pulled-back paths have neighborhoods near their ends that overlap at most boundedly often and share the area $2\pi(n-1)$ of $\C\setminus W$. So in one of the basins such a neighborhood has bounded area, and by the Cauchy--Schwarz inequality a path of length $K$ in it has its two ends, lifted to the universal covering based at the vertex, at distance at most $C\sqrt K$: one is the end of the lifted path of the pair, the other lies within $\log k+O(\log K+\log L)$ of the base point. The images of one pair under $f$ run through all the basins, so $K$ is replaced by $C(L+\sqrt K)$ at somewhat larger depths; the term $L$ comes from the arm, along which the lifted paths start and which reaches the distance $\log k+O(1)\le L+O(1)$ from the base point at internal modulus $\frac12$. Each repetition lowers the logarithm of the bound by a fixed factor. It gives up depth of the order of $n$ times this logarithm, and these depths decrease geometrically, so the depth lost in reaching the bound $CL$ is small compared with the depth. The number of repetitions grows with $p$ and with the depth. By induction along the nest this bound holds at all large depths at every level, with one constant $C$ for all the components (\cref{sec:changing}).

For the loop a bound $CL$ is not enough. The length of the curve around the critical value grows exponentially with the distance of the ends of the paths from the arm, and with $CL$ in place of $C\sqrt L$ it would be a power of $p$. A last shortening, in the basin of the critical value and with $K=CL$, shows that at large depths the lifted paths of its pairs end at distance at most $\log k+C\sqrt L$ from the base point at $\alpha$ (\cref{sec:count}). As these ends lie in a cone about the end of the lifted arm, they lie within $C\sqrt L$ of the arm. Therefore the boundary of a domain about the critical value, bounded by arcs of external rays and of an equipotential at a large depth, lies within $C\sqrt L$ of the central part of the basin and of at most $B^C$ of its internal rays, and there is a curve around the domain, with the other points of $W$ outside, whose length is at most a power of $e^{\sqrt L}=B$.

Finally we carry the domain and the loop from the center of $H$ to the parameters $\psi_H(\mu)$ with $\mu$ near $\zeta=e(t_j)$, where $\psi_H$ is the inverse of the multiplier map. Outside $H$ the critical point may escape, and then only a finite part of each external ray is at our disposal. But the two external rays at $\alpha$ next to the arm enter a neighborhood of $\alpha$ on which the branch of $F^{-1}$ that fixes $\alpha$ contracts towards $\alpha$, and from there on a finite part of them determines the rest. If $|1-\zeta|\ge\delta\ge1/p$, then the contraction by this branch is at least of the order of $\delta^2/k$, since the logarithm of the modulus of the multiplier of $\alpha$ under $F$ is at least of the order of $(1-\operatorname{Re}\mu)/k$ (\cref{st:vx.parent}) and $1-\operatorname{Re}\zeta=|1-\zeta|^2/2$, and the number of iterates needed is at most a power of $B+1/\delta$. The domain and the loop are carried by a quasiconformal motion composed of steps of dilatation at most $3$, whose number is of the order of the logarithm of this power. So the dilatation of the motion, and with it the loop length $\mathcal L$, is at most a power of $B+1/\delta$ at the points of $N_j$ where $|\mu-\zeta|$ is less than an inverse power of it.

At a record $p=q_j$ we use this for $H$ or for $H^-$. If $|t_j|\ge p^{-b}$, then the loop length $\mathcal L$ is at most a small power of $p$ wherever $\mu$ is within a fixed power of $1/p$ of $\zeta$, and there \eqref{eq:idea} puts $\mu$ much closer to $\zeta$. Since $N_j$ is connected, $\mu$ stays this close to $\zeta$ on all of it. If $|t_j|<p^{-b}$, the hypothesis of \cref{thm:disk} leaves $k=q_{j-1}<p^\theta$. Now the parameters near the root of $N_j$ are also close to the root of $H$, which is the point of internal angle $t_{j-1}$ on the boundary of $H^-$, and $|1-e(t_{j-1})|\ge4/k$. So the loop length $\mathcal L^-$ for $H^-$ is at most a small power of $p$, and $k(1+\mathcal L^-)$ in \eqref{eq:idea} is still less than a small power of $p$. At the remaining records, where $q_{j-1}\ge p^\theta$ and $|t_j|<p^{-b}$, neither bound need be small compared with $p$, since a power of $1/|t_j|$ or of $q_{j-1}$ enters.

\subsection*{The ray of the sibling}
Near the root of $H$ we write $c=\psi_H(\mu)$ and use
\[
T=\frac{2\pi i}{\log\mu}
\]
(\cref{sec:chart}). In this coordinate the copy $N_j$ is attached at $T=1/t_j$, far to the right of the sibling, which is attached at $T=q$. Near the root, $H$ is the half-plane $\operatorname{Im}T<0$, and the line $\operatorname{Im}T=C_0+1$, for an absolute constant $C_0$, lies in the component to which $H$ is attached, outside the closed wake of $H$. Where the parameter lies in neither of these two components, neither cycle is attracting. The two multipliers are tied by $k^2\log(\mu_-/e(t_{j-1}))=-\log\mu+O((\log\mu)^2)$, where $\mu_-$ is the multiplier of the other cycle and $k=q_{j-1}$. So there $0\le\operatorname{Re}\log\mu=O((\operatorname{Im}\log\mu)^2)$, which keeps the parameter in the strip $0\le\operatorname{Im}T\le C_0$ between the two components; this applies on every part of $N_j$ that is connected to the root and on which $|\mu-1|$ stays small. If $|\mu-1|$ reached $20\pi/q$ somewhere on $N_j$, the part of $N_j$ connected to the root on which $|\mu-1|\le20\pi/q$ would reach from $\operatorname{Re}T>2q$ to $|T|<q/2$. It would then join the two vertical sides of the rectangle $q/2\le\operatorname{Re}T\le2q$, $-1\le\operatorname{Im}T\le C_0+1$, without meeting its horizontal sides.

Two external rays land at the root of the sibling, and \phantomsection\label{gl:ray-sibling}the one with the smaller angle is the \emph{ray of the sibling}. \phantomsection\label{gl:depth-param}A parameter $c\notin M$ has \emph{depth} $d$ if $G_c(0)=2^{-d}$; the critical value then has height $G_c(c)=2^{1-d}$, twice that of the critical point. \phantomsection\label{gl:turn}We call $n$ iterates of $f_c$ one \emph{turn}, so that depth $nx$ is $x$ turns. We show that from a depth of $q-4$ turns, about one period of the sibling, down to its landing point the ray of the sibling satisfies $|T-q|<q^{1/4}$. At the depth of $q-4$ turns the angles of this ray and of a ray that bounds the wake of $H$ differ by less than $2^{-3n}$ times the height. This gives a path from the lower side of the rectangle to the upper side that misses $N_j$ (\cref{fig:crossing}). It goes up from $T=q-i$ to $T=q$ inside $H$, then along the ray of the sibling out to the depth of $q-4$ turns, then along a short arc of the equipotential of this depth, on which $T$ changes by $O(2^{-3n})$, to one of the two external rays that bound the wake of $H$, then along this ray to the highest point of the two rays on the vertical line through the end of the arc, and from there straight up to the upper side, outside the wake of $H$, where no point of $N_j$ lies. This highest point lies on the ray that the arc reaches. The part of $N_j$ found above would have to cross this path, and this proves \cref{thm:multiplier}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.55,line cap=round,line join=round]
\fill[black!7] (0,0) rectangle (6,0.5);
\fill[black!7] (0,2.5) rectangle (6,3);
\draw[black!45] (0,0.5) -- (6,0.5);
\draw[black!45] (0,2.5) -- (6,2.5);
\fill[black!22,draw=black!55] (6,0.75) .. controls (4.6,0.8) and (3.6,0.9) .. (3.3,1.05) .. controls (3.1,1.2) and (3.6,1.35) .. (4.3,1.4) .. controls (5,1.45) and (5.5,1.6) .. (6,1.7) -- cycle;
\draw (0,0) rectangle (6,3);
\draw[thin] (0,1.70) .. controls (0.8,1.70) and (1.45,1.58) .. (1.86,1.59) .. controls (2.35,1.60) and (2.5,1.82) .. (2.15,1.86) .. controls (1.80,1.90) and (1.55,2.04) .. (1.86,2.10) .. controls (2.4,2.20) and (4.5,2.05) .. (6,2.10);
\node[above] at (4.3,2.12) {$\scriptstyle\text{ray bounding the wake of }H$};
\draw[thick] (2,0) -- (2,0.5);
\draw[thick] (2,0.5) .. controls (2.12,0.75) and (1.88,0.95) .. (1.90,1.12) .. controls (1.92,1.28) and (1.66,1.28) .. (1.64,1.38);
\draw[thick,dash pattern=on 1.8pt off 1.4pt] (1.64,1.38) .. controls (1.67,1.52) and (1.76,1.585) .. (1.86,1.59);
\draw[thick] (1.86,1.59) .. controls (2.35,1.60) and (2.5,1.82) .. (2.15,1.86) .. controls (1.80,1.90) and (1.55,2.04) .. (1.86,2.10);
\draw[thick] (1.86,2.10) -- (1.86,3);
\draw[black!55,densely dotted] (1.86,1.22) -- (1.86,2.10);
\fill (2,0.5) circle (0.03);
\fill (1.86,1.59) circle (0.025);
\fill (1.86,2.10) circle (0.025);
\node[right] at (2,0.25) {$\scriptstyle\text{(a)}$};
\node[right] at (2.02,0.95) {$\scriptstyle\text{(b)}$};
\node[left] at (1.66,1.50) {$\scriptstyle\text{(c)}$};
\node[right] at (2.40,1.76) {$\scriptstyle\text{(d)}$};
\node[right] at (1.86,2.75) {$\scriptstyle\text{(e)}$};
\node[left] at (1.93,0.72) {$\scriptstyle\text{ray of the sibling}$};
\node[below] at (0,0) {$q/2$};
\node[below] at (2,0) {$q$};
\node[below] at (6,0) {$2q$};
\node at (0.55,0.25) {$H$};
\node at (0.55,2.75) {$H^-$};
\node[right] at (6,0.5) {$\scriptstyle\operatorname{Im}T=0$};
\node[right] at (6,2.5) {$\scriptstyle\operatorname{Im}T=C_0$};
\node at (4.8,1.12) {$N_j$};
\end{tikzpicture}
\caption{The rectangle in the coordinate $T$, schematically. Light: $H$, below $\operatorname{Im}T=0$, and $H^-$, above $\operatorname{Im}T=C_0$ (\cref{st:ch.strip}(b)). One of the two rays that bound the wake of $H$ (thin) crosses the rectangle from the left side to the right side: like every parameter outside $H\cup H^-$ it has $0\le\operatorname{Im}T\le C_0$ (\cref{st:ch.strip}(c)), and it is at a depth of about $\operatorname{Re}T$ turns (\cref{st:ra.displacement}). The path (thick) goes (a) up inside $H$ to $T=q$, (b) along the ray of the sibling, (c) along a short equipotential (dashed) to this ray, (d) along it to its highest point on the vertical line through the end of (c) (dotted), and (e) straight up to the upper side, through $H^-$. It misses $N_j$, which is attached to the right of the rectangle.}\label{fig:crossing}
\end{figure}

It remains to follow the ray of the sibling. It is a set of parameters at which the critical value lies on an external ray of the dynamical plane. Near the root of $H$ the critical orbit comes back to the cycle of $H$ again and again, about once in $q$ turns, and each time it passes the cycle slowly, as near a parabolic point; this is the setting of parabolic implosion \cite{Dou94,Lav89,Shi00}. The hypothesis that $q_{j-1}$ is large makes the points of the cycle of $H$ all alike. As $q_{j-1}\to\infty$ and $\mu\to1$, in the coordinate $x$ at any point of the cycle in which this point is $0$ and a suitable neighbor is $1$, the cycle looks like the integers, and on every disk of fixed radius the return is $x+(\mu-1)(V(x)+o(1))$ with $V(x)=(e^{2\pi ix}-1)/(2\pi i)$. So we can count the turns of a passage by the flow of an explicit vector field. Let $T=q+\tau$. If the orbit enters a passage at the position $\beta$ of an incoming coordinate, then it leaves it at the position $\tau-\beta+o(1)$ of an outgoing coordinate, as for the Lavaurs map with phase $\tau$. At the root these coordinates become the attracting Fatou coordinate $\phi$ and the inverse of the repelling Fatou parametrization $\Psi$ of the parabolic cycle, normalized by $F\circ\Psi(y+1)=\Psi(y)$, the reverse of the usual normalization. Between two passages the orbit goes by the critical point, and there we compare it with this configuration at the root, through $y\mapsto\phi(\Psi(y))$, the lifted horn map evaluated at $-y$. We follow one passage at a time, in place of the iterated return maps that the near-parabolic renormalization of Inou and Shishikura controls \cite{IS06}.

We follow the ray towards its landing point in \phantomsection\label{gl:block}blocks of about $q$ turns, which is one period of the sibling. The $m$-th block starts $\rho_m$ turns before a multiple of $q$, and there we keep $|\tau|$ below a small multiple of $\rho_m$. One number serves both purposes because a passage near a multiple of $q$ can be followed until $\rho/2$ turns before it, for every $\rho$ between $q^{3/20}$ and $q^{1/4}$, as long as $|\tau|$ is at most a small multiple of $\rho$. For a parameter in this block let $\beta_0=0,\beta_1,\dots,\beta_m$ be the incoming positions of the critical orbit at its successive returns. The configuration at the root ties $\beta_i$ to $\tau-\beta_{i-1}$ with a bounded error, and since each return is described by its own passage, these errors only add up, to $O(m)$, which is small compared with $\rho_m$. The last position is known. There the orbit is close to a point of an external ray that lands at a vertex, and this gives $\beta_m=\tau+O(\rho_m)$. If the relation at the root were $\beta_i=-(\tau-\beta_{i-1})$, as it nearly is far down in the outgoing plane, then $\beta_m$ would be $-m\tau$, and $(m+1)\tau=\tau-\beta_m=O(\rho_m)$. The true relation is not linear, but an area estimate shows that over a block $\tau$ still varies by at most $C\rho_m/(m+1)$ (\cref{sec:chains}). So we can take $\rho_{m+1}=\rho_m(1+C/(m+1))$, and over $m$ blocks the bound grows only like a power of $m$.

The blocks end when the ray enters a region near the root of the sibling in which $|T-q|$ is bounded. The time of entry comes from the first step. At the center of a satellite component whose denominators are at most $p$, the two external rays next to the arm of the basin of the critical value need only $O(\log^2(2p))$ turns to enter the neighborhoods of its vertex in which we can follow them. Every other external ray that lands at a vertex is mapped to one of these two by fewer than $n$ iterates of $f$, so it enters at most one turn later, and a holomorphic motion carries the entry from the center to multipliers close to $1$. We use this for $H$, where it locates the rays that bound the wake and gives $\tau=O(\log^2(2p))$ at the start of block~$0$, and for the sibling, whose denominators are also at most $p$. A turn of the sibling is one block, so the ray of the sibling enters the region after $O(\log^2p)$ blocks, and $\rho_m$ grows by less than any power of $q$; it stays below $q^{1/4}$ if $\rho_1$ is a smaller power of $q$.

\subsection*{Earlier results}
Levin bounds the diameter of a limb attached at the rotation number $a/b$ to a component of period $n$ by a constant times $4^n/|a|$ \cite[Theorem~1]{Le09}, and by a constant times $8^n/b$ if the component is a satellite \cite[Theorem~6]{Le11b}. For angles $\pm1/q$ and large denominators Redkin bounds the last copy when its denominator is large compared with a sum over the earlier ones \cite[Proposition~A.1]{Red26a}. For a bounded number of levels, with rotation numbers whose modified continued fractions \cite[\S2.1]{Kap25} have bounded length and that are close to $0$ from the second level on, Kapiamba finds the order of the diameter of the limb at the root of the last copy, with constants that depend on these bounds \cite[Theorem~1.4]{Kap25}. These bounds get worse with the period, with the earlier denominators or with the number of levels; in \cref{thm:disk,thm:multiplier} neither the period nor the number of levels enters. For satellite nests the hypotheses of the theorems of Levin \cite[Theorem~1]{Le11b}, \cite[Theorem~1]{Lev14}, of Cheraghi and Shishikura \cite[Theorem~D]{CS15} and of Redkin \cite[Theorem~A and Corollaries~2.5 and~2.6]{Red26b} force unbounded denominators, and \cref{thm:main} contains their conclusions on shrinking, without the rates of \cite[Theorem~D]{CS15}, and on local connectivity. Our path in \cref{fig:crossing}, unlike Kapiamba's arc, is made of a segment in $H$, parameter rays, an equipotential and a vertical segment, and no estimate of \cite{Kap25} enters.

\subsection*{Plan of the paper}
The proof uses two of our other papers: \cite{JasB}, for the extension of the multiplier chart past the unit circle and for estimates of hyperbolic densities, of cycles and of critical orbits, and \cite{JasA}, for the passage from shrinking to local connectivity. \Cref{sec:chart} sets up the multiplier chart, the coordinate $T$ and the reduction by tuning. \Crefrange{sec:cylinder}{sec:records} prove \cref{thm:disk}: \cref{sec:cylinder} proves \eqref{eq:idea}, \cref{sec:finite,sec:vertices} control the critical orbit and the multiplier of the vertices near the unit circle, \cref{sec:atcenter,sec:critscale,sec:shortening,sec:changing,sec:count} bound the paths of the pairs and build the loop at the center of $H$, \cref{sec:moving,sec:transport} carry it to the parameters near the circle, and \cref{sec:records} treats the records. \Crefrange{sec:strip}{sec:crossing} prove \cref{thm:multiplier,thm:main}: \cref{sec:strip} fixes the setting and finds the angles of the sibling, \cref{sec:edges,sec:flow} describe the cycle of $H$ and the critical orbit near the root of $H$, \cref{sec:rays} the rays that bound the wake, \cref{sec:root} two coordinates at the root, \crefrange{sec:angles}{sec:chains} follow the ray of the sibling block by block, and \cref{sec:crossing} gives the crossing. For a first reading one may go through \cref{sec:chart} up to \cref{st:2.2} and then to \cref{sec:cylinder}, which proves \eqref{eq:idea} and uses, besides \cref{ssec:length:return}, only the wake of $H$ (\cref{ssec:chart:strip}) and the conventions of \cref{ssec:chart:conv}, among them Harnack's inequality~\eqref{eq:chart:harnack}.
\contentspart{Satellite components}
\section{Chains, the multiplier chart and the nest}\label{sec:chart}

Both steps of the proof work in the multiplier chart of a satellite component, beyond the component itself. The chart extends by an absolute amount past the unit circle (\cref{st:2.2}), and near the root its coordinate $T$ confines a copy attached to the component (\cref{st:ch.strip,st:ch.copy}). Tuning reduces \cref{thm:main} to nests that start from $M$ (\cref{st:pr.tuning}).

\subsection{Chains and copies}\label{ssec:length:return}
For $c\in M$ let $f=f_c$ and $z_l=f^l(0)$, so that $z_1=c$ is the critical value. The filled Julia set $K_c$ is connected. The Böttcher coordinate maps $\C\setminus K_c$ conformally onto $\{|w|>1\}$ and conjugates $f$ to $w\mapsto w^2$. The preimages of the radii are the external rays of $f$, and on each of them the escape potential $G_c$, the logarithm of the modulus of the coordinate, decreases to $0$ as the ray approaches $K_c$. We have $G_c\circ f=2G_c$. For every $c$ the escape potential is $G_c(z)=\lim_{m\to\infty}2^{-m}\log\max(1,|f_c^m(z)|)$, and we call it the \phantomsection\label{gl:height}\emph{height} of $z$; a point has \emph{depth} $d$ if its height is $2^{-d}$, so $f_c$ lowers the depth by $1$.

For a hyperbolic component $H$ let $\psi_H\colon\overline\D\to\overline H$ be the homeomorphism that is conformal in $\D$ and inverse to the multiplier of the attracting cycle. The points $c_H=\psi_H(0)$ and $\psi_H(1)$ are the center and the root of $H$, and we put $s_H=|\psi_H'(0)|$. If $t$ is a rational number with denominator $p\ge2$, then the component $H'$ \emph{attached to $H$ at internal angle $t$} has its root at $\psi_H(e(t))$, and its period is $p$ times that of $H$. \phantomsection\label{gl:chain}The components that arise from the main cardioid by finitely many such steps, and the main cardioid itself, are the hyperbolic components of the \emph{main molecule} of $M$. For such a component $H$ the components of these steps form the \emph{chain} of $H$, and \phantomsection\label{gl:denominators}if $q_1,\dots,q_j$ are the denominators of the internal angles in these steps, then we call them the \emph{denominators of the chain}, and $H$ has period $q_1q_2\cdots q_j$. Let $N_H$ be the small copy of $M$ with main component $H$. It is compact and contains the root of $H$, which is also called the root of $N_H$. For the main cardioid $N_H=M$. The copy $N_{H'}$ is the satellite copy of $N_H$ at $t$.

If $H$ is a satellite component, then \phantomsection\label{gl:parent}$H^-$ is the component to which it is attached, its \emph{parent}, $k$ is the denominator of the internal angle of $H$ on $H^-$, and $n_-=n/k$ is the period of $H^-$, where $n$ is the period of $H$.

\subsection{Multiplier charts}\label{ssec:chart:charts}
Levin continued the inverse multiplier past the unit circle on domains that shrink as the period grows \cite[Theorem~4]{Le09}, and for satellite components also at $1$ \cite[Theorem~4]{Le11b}. For satellite components it continues by an absolute amount \cite{JasB}.

\needspace{6\baselineskip}
\begin{theorem}[{\cite[Theorem~1.4(2)]{JasB}}]\label{st:2.2}
There is an absolute number $\varkappa\in(0,1/2)$ such that for every satellite component $H$ the function $\psi_H$ extends holomorphically to the disk $D(0,1+\varkappa)$, and the extension is injective on $D(\xi,\varkappa)$ for every $\xi$ with $|\xi|=1$.
\end{theorem}

The extended function, again denoted by $\psi_H$, is \phantomsection\label{gl:multiplier-chart}the \emph{multiplier chart} of $H$. For the main cardioid we have $\psi(\mu)=\mu/2-\mu^2/4$, which is not injective near $1$.

\begin{lemma}\label{st:2.3}
There is an absolute constant $C\ge1$ with the following properties.
\begin{enumerate}
\item If $H$ is a satellite component, then $s_H/C\le|\psi_H'|\le Cs_H$ and $|\psi_H-\psi_H(0)|\le Cs_H$ on $D(0,1+\varkappa/2)$. For $|\xi|=1$ and $|\mu-\xi|\le\varkappa/2$ we have $|\mu-\xi|\le C|\psi_H(\mu)-\psi_H(\xi)|/s_H$, and $\psi_H(D(\xi,\varkappa/2))$ contains $D(\psi_H(\xi),s_H/C)$. The two bounds $|\psi_H'|\le Cs_H$ and $|\psi_H-\psi_H(0)|\le Cs_H$ on $D(0,1+\varkappa/2)$ also hold for the main cardioid. The component $H$ contains a disk of radius $s_H/4$.
\item Let $H'$ be attached to $H$, a satellite component or the main cardioid, at $\psi_H(\xi)$, where $\xi$ is a primitive $q$-th root of unity and $q\ge2$. Then
\begin{equation}\label{eq:nests:root}
\psi_{H'}'(1)=-\frac{\xi\,\psi_H'(\xi)}{q^2},
\end{equation}
so $s_{H'}\le Cs_H/q^2$, and $\psi_{H'}$ maps $D(0,1+\varkappa/2)$ into $D(\psi_H(\xi),Cs_H/q^2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the distortion theorem in the unit disk, $|\psi_H'|\asymp s_H$ for $|\mu|\le1-\varkappa/8$. If $|\xi|=1$, the disk $D(\xi,3\varkappa/4)$ contains $(1-\varkappa/8)\xi$, and the distortion theorem in $D(\xi,\varkappa)$ gives $|\psi_H'|\asymp s_H$ on $D(\xi,3\varkappa/4)$. These sets cover $D(0,1+\varkappa/2)$. Integration, the growth theorem and Koebe's quarter theorem give the rest. For the main cardioid use the formula.

(b) The formula expresses that the derivative of the multiplier of $H'$ with respect to that of $H$ at the common point is $-q^2/\xi$. This is classical, see \cite[(7) in \S5]{Mil00} and \cite[(20)]{Le11b}; it is proved in this form in \cite[Proposition~10.9(b)]{JasB}. By (a), applied to $H'$ and $H$, we get $s_{H'}\le C|\psi_{H'}'(1)|\le C^2s_H/q^2$. The last claim follows from (a) for $H'$, since $\psi_{H'}(1)=\psi_H(\xi)$.
\end{proof}

If $H$ is a satellite component and $H'$ is attached to it at a primitive $q$-th root of unity $\xi$, then $H'$ has diameter comparable to $s_H/q^2$, with absolute constants. Indeed, with the constant $C$ of the lemma, part~(a) applied to $H$ and to $H'$ and \eqref{eq:nests:root} give $s_{H'}\ge|\psi_{H'}'(1)|/C=|\psi_H'(\xi)|/(Cq^2)\ge s_H/(C^2q^2)$, and $H'$ contains a disk of radius $s_{H'}/4$, while (b) gives the upper bound.

\subsection{The strip}\label{ssec:chart:strip}
Near the root of a satellite component $H$ the multiplier $\mu$ of its attracting cycle is a coordinate on the parameter plane, and we work with $T=2\pi i/\log\mu$. The root of $H$ is at $T=\infty$, the component attached to $H$ at a small internal angle $t>0$ has its root at $T=1/t$, and the one attached at $1/q$ has its root at $T=q$. Near $T=\infty$ the lower half-plane lies in $H$ and the half-plane $\operatorname{Im}T>C_0$ lies in the parent $H^-$ (\cref{st:ch.strip}). On the copy of $M$ attached to $H$ at $t$ the multiplier of the continued cycle of $H$ is defined everywhere, and $\psi_H$ recovers the parameter from it on the part of the copy that is connected to the root while $\mu$ stays close to $1$ (\cref{st:ch.copy}).

In this subsection and the next, $H$ is a satellite component of the main molecule, and $n$ is its period. It is attached to its parent $H^-$, of period $n_-=n/k$, at the point where the multiplier of the cycle that is attracting in $H^-$ is a primitive $k$-th root of unity $\xi$, with $k\ge2$, and $H^-$ is the main cardioid or a satellite component. We use the following content of \cref{st:vx.parent}, whose proof, in \crefrange{sec:cylinder}{sec:vertices} and \crefrange{rt:fin.orbit}{rt:contact}, uses from this section after \cref{st:2.3} only the wake of $H$ and the bounds \eqref{eq:chart:harnack} and \eqref{eq:cy.omit}, which are proved without it. The cycle $\VV$ that is attracting in $H^-$ continues along $\psi_H$ to $D(0,1+c_V)$, where $c_V\in(0,\frac12)$ is an absolute constant; its multiplier $\mu_-(\mu)$ at $\psi_H(\mu)$ defines the holomorphic function
\[
Z(\mu)=k^2\log\frac{\mu_-(\mu)}\xi,\qquad Z(1)=0,
\]
and by \cref{st:vx.parent}(a),(b) \phantomsection\label{gl:C1}there is an absolute constant $C_1\ge\max(2,1/c_V,1/\varkappa)$ with
\begin{equation}\label{eq:chart:Z}
|Z(\mu)-(1-\mu)|\le C_1|1-\mu|^2\quad(|\mu-1|<1/C_1),\qquad|Z(\mu)|\le C_1\quad(|\mu|<1+1/C_1).
\end{equation}
For $\mu$ close to $1$ let $v=\log\mu$ be the logarithm with $\log1=0$, and $T=2\pi i/v$. Then $\mu=e^{2\pi i/T}$ and
\begin{equation}\label{eq:chart:T}
\operatorname{Re}T=\frac{2\pi\operatorname{Im}v}{|v|^2},\qquad\operatorname{Im}T=\frac{2\pi\operatorname{Re}v}{|v|^2}.
\end{equation}

Let \phantomsection\label{gl:r1}$r_1=\frac12\min(\varkappa,1/C_1)$. The wake of $H$ is the open set bounded by the two parameter rays that land at the root of $H$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:ch.strip}
There are absolute constants $R_T$ and $C_0$ with the following properties for every satellite component $H$ of the main molecule. Let $|T|>R_T$, $\mu=e^{2\pi i/T}$, $c=\psi_H(\mu)$ and $v=2\pi i/T$. Then $\mu\in D(1,r_1)$ and the following hold.
\begin{enumerate}
\item The map $T\mapsto c$ is injective on $\{|T|>R_T\}$, and $|Z(\mu)+v|\le C_0|v|^2/(2\pi)$.
\item If $\operatorname{Im}T<0$, then $c\in H$. If $\operatorname{Im}T>C_0$, then $c\in H^-$, and $c$ lies outside the closure of the wake of $H$.
\item If $c\notin H\cup H^-$, then $0\le\operatorname{Im}T\le C_0$, $\operatorname{Im}v\ne0$ and
\[
0\le\operatorname{Re}v\le\frac{C_0}{2\pi}|v|^2,\qquad\operatorname{Re}v\le\frac{C_0}\pi(\operatorname{Im}v)^2 .
\]
\end{enumerate}
\end{lemma}

The root of the component attached to $H$ at an internal angle $t\in(0,1/R_T)$ is the point $\psi_H(e(t))$, at $T=1/t$.

\begin{proof}
Put $C_0=2\pi(4C_1+1)$ and choose $R_T\ge2C_0$ with $4\pi/R_T<r_1$. If $|v|<2\pi/R_T$, then $|e^v-1|\le2|v|<r_1$, and $v\mapsto e^v$ is injective there. Since $\psi_H$ is injective on $D(1,\varkappa)$, the map $T\mapsto c$ is injective. As $|1-e^v+v|\le|v|^2$, \eqref{eq:chart:Z} gives $|Z+v|\le4C_1|v|^2+|v|^2=C_0|v|^2/(2\pi)$.

(b) By \eqref{eq:chart:T}, $\operatorname{Im}T<0$ means $|\mu|<1$, and $\psi_H$ maps $\D$ onto $H$. For the second assertion we first show
\begin{equation}\label{eq:chart:parent}
\psi_{H^-}(\mu_-(\mu))=\psi_H(\mu)\qquad(|\mu-1|<r_1).
\end{equation}
By \cite[Corollary~9.2]{Mil00} the cycle that is attracting in $H^-$ continues holomorphically to the wake of $H^-$, which contains $H$ and its root (to $\C\setminus[\frac14,\infty)$ if $H^-$ is the main cardioid); let $m(c)$ be its multiplier. On $H^-$ we have $\psi_{H^-}(m(c))=c$. By the identity theorem this holds on the component of $\{c:|m(c)|<1+\varkappa\}$ that contains $H^-$, and so near the root of $H$, where $m$ is close to $\xi$. Near $\mu=1$ the number $\mu_-(\mu)$ is the multiplier of the same cycle at $\psi_H(\mu)$, which is the only cycle of period $n_-$ near the parabolic cycle at the root of $H$, since $\xi\ne1$; so \eqref{eq:chart:parent} holds near $\mu=1$. On $D(1,r_1)$ we have $|Z|\le2|1-\mu|<\varkappa$ by \eqref{eq:chart:Z}, so $|\mu_-|<e^{\varkappa/k^2}<1+\varkappa$ and both sides of \eqref{eq:chart:parent} are holomorphic there. The identity theorem gives \eqref{eq:chart:parent}.

Now let $\operatorname{Im}T>C_0$. Then $\operatorname{Re}v>C_0|v|^2/(2\pi)\ge\operatorname{Re}(Z+v)$ by \eqref{eq:chart:T} and (a), so $\operatorname{Re}Z<0$ and $|\mu_-|<1$. By \eqref{eq:chart:parent}, $c=\psi_{H^-}(\mu_-)$ lies in $H^-$. In the wake of $H$ the cycle that is attracting in $H^-$ is repelling \cite[Corollary~9.2]{Mil00}, at the root of $H$ it is parabolic, and the two parameter rays that bound the wake lie outside $M$. So $H^-$ does not meet the closure of the wake of $H$.

(c) By (b) we have $0\le\operatorname{Im}T\le C_0$, which by \eqref{eq:chart:T} is the first inequality. Since ${C_0|v|/(2\pi)\le C_0/R_T\le\frac12}$, it gives
\[
\operatorname{Re}v\le\frac{C_0}{2\pi}\bigl((\operatorname{Re}v)^2+(\operatorname{Im}v)^2\bigr)\le\frac12\operatorname{Re}v+\frac{C_0}{2\pi}(\operatorname{Im}v)^2,
\]
which is the second one. As $v\ne0$, it also shows that $\operatorname{Im}v\ne0$.
\end{proof}

The same computation in the chart of a component attached to $H$ locates the whole component in $T$. For \eqref{eq:66b} below, $O(|\eta-1|^2)$ stands for a quantity bounded by an absolute constant times $|\eta-1|^2$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:ch.child}
There are absolute constants $N_{\min}$ and $C$ with the following property. Let $H$ be a satellite component of the main molecule and $N\ge N_{\min}$, and let $S_N$ be the component attached to $H$ at internal angle $1/N$. For $|\eta|<1+1/C_1$ the point $\psi_{S_N}(\eta)$ has a coordinate $T=T_N(\eta)$ as in \cref{st:ch.strip}, which is a holomorphic function of $\eta$, and
\begin{equation}\label{eq:66b}
T_N(\eta)-N=\frac{\eta-1}{2\pi i}+O(|\eta-1|^2)\quad(|\eta-1|<1/C_1),\qquad|T_N(\eta)-N|\le C .
\end{equation}
In particular the root of $S_N$ is at $T=N$, and its center at $T=N+O(1)$.
\end{lemma}

\begin{proof}
The parent of $S_N$ is $H$, and the cycle that is attracting in $H$ has the multiplier $\xi_N=e(1/N)$ at the root of $S_N$. By \cref{st:vx.parent}(a),(b), applied to $S_N$, this cycle continues along $\psi_{S_N}$ to $D(0,1+1/C_1)$, and its multiplier $\mu(\eta)$ at $\psi_{S_N}(\eta)$ satisfies \eqref{eq:chart:Z} with $Z_N(\eta)=N^2\log(\mu(\eta)/\xi_N)$, $Z_N(1)=0$, in place of $Z(\mu)$. In particular $|\mu(\eta)-\xi_N|\le2C_1/N^2$, and $|\mu(\eta)-1|<r_1$ if $N_{\min}$ is large. The proof of \eqref{eq:chart:parent}, with $H$ and $S_N$ in place of $H^-$ and $H$, gives $\psi_H(\mu(\eta))=\psi_{S_N}(\eta)$ near $\eta=1$. Both sides are holomorphic for $|\eta|<1+1/C_1$, since $|\mu(\eta)-1|<r_1$, so the identity holds throughout that disk. The logarithm of $\mu(\eta)$ with $\log1=0$ is
\[
v=\frac{2\pi i}N+\frac{Z_N(\eta)}{N^2},
\]
since both terms are small, and $|v|<2\pi/R_T$ for large $N_{\min}$. So $\psi_{S_N}(\eta)$ has the coordinate
\[
T_N(\eta)=\frac{2\pi i}v=\frac N{1+Z_N/(2\pi iN)}=N-\frac{Z_N(\eta)}{2\pi i}+O\Bigl(\frac{|Z_N(\eta)|^2}N\Bigr).
\]
With \eqref{eq:chart:Z} for $Z_N$ this is \eqref{eq:66b}.
\end{proof}

\subsection{The copy near its root}\label{ssec:chart:copy}
On the copy attached to $H$ the parameter is $\psi_H(\mu)$ only as long as $\mu$ is continued from the root without leaving the chart, and connectedness is what carries this from the root into the copy. So a bound for the multiplier on the part of a copy that is close to the root confines the whole copy.

\needspace{6\baselineskip}
\begin{lemma}\label{st:ch.bump}
Let $X$ be a compact connected metric space, $g\colon X\to\mathbb R$ continuous, $x_0\in X$ and $g(x_0)<r\le\max_Xg$. Then the component of $\{g\le r\}$ that contains $x_0$ contains a point at which $g=r$.
\end{lemma}

\begin{proof}
This is a form of the boundary bumping theorem. Let $E$ be the component of $\{g\le r\}$ that contains $x_0$, and suppose that $E$ does not meet the compact set $\{g=r\}$. In a compact Hausdorff space a component is the intersection of the open and closed sets that contain it, so by compactness some set $O\ni x_0$ that is open and closed in $\{g\le r\}$ does not meet $\{g=r\}$. Then $O$ is closed in $X$, and open in $X$ since it is open in the open set $\{g<r\}$, and $O\ne X$ since $\max_Xg\ge r$. This contradicts the connectedness of $X$.
\end{proof}

The copy attached to $H$ lies on the far side of its root, in the closed wake of its main component.

\needspace{4\baselineskip}
\begin{lemma}\label{st:ch.wake}
Let $H$ be the main cardioid or a satellite component of the main molecule, let $H'$ be the component attached to $H$ at an internal angle $t$, and let $\hat c=\psi_H(e(t))$ be the root of $H'$. Then $N_{H'}$ lies in the closure of the wake of $H'$, and it meets the closure of $H$ only at $\hat c$. If $H$ is a satellite component, then $N_{H'}$ does not meet $H^-$.
\end{lemma}

\begin{proof}
The copy $N_{H'}$ is the image of $M$ under the tuning map of $H'$, and this image lies in the closure of the wake of $H'$ \cite[\S8, the definition after Lemma~8.1, and Theorem~8.2]{Mil00}, \cite[\S\S10.1 and~10.3]{Hai98}. The two parameter rays that bound the wake lie outside $M$, so every point of $N_{H'}$ other than $\hat c$ lies in the wake of $H'$. In this wake the cycle that is attracting in $H$ is repelling \cite[Corollary~9.2]{Mil00}. In $H$ this cycle is attracting, and on $\partial H$ its multiplier has modulus $1$. So the wake of $H'$ does not meet $\overline H$, and since $\hat c\in\partial H$, we get $N_{H'}\cap\overline H=\{\hat c\}$. Let $H$ be a satellite component. The wake of $H$ contains that of $H'$, and in it the cycle that is attracting in $H^-$ is repelling \cite[Corollary~9.2]{Mil00}. So the points of $N_{H'}$ other than $\hat c$ do not lie in $H^-$. Finally $\hat c\notin H^-$, because $\hat c$ is a boundary point of $H$, and the open set $H^-$ does not meet $H$.
\end{proof}

Let $H$ be a satellite component of the main molecule, let $H'$ be attached to $H$ at an internal angle $t$, let $N_{H'}$ be the satellite copy of $M$ whose main component is $H'$, and let $\hat c=\psi_H(e(t))$ be its root. By \cite[Corollary~9.2]{Mil00} the cycle that is attracting in $H$ continues holomorphically to the wake of $H$, which is a neighborhood of $N_{H'}$, as a cycle $\mathcal O(c)$ that is repelling at the points of the wake outside $\overline H$, and so at every $c\ne\hat c$ of $N_{H'}$ (\cref{st:ch.wake}); we write $\mu(c)$ for its multiplier.

\needspace{5\baselineskip}
\begin{lemma}\label{st:ch.copy}
There are absolute constants $r_0>0$ and $C$ with the following property. Let $H$, $t$ and $N_{H'}$ be as above, let $\zeta\in\C$ and $r>0$ with $|e(t)-\zeta|<r$ and $\overline{D(\zeta,r)}\subset D(0,1+\varkappa/2)$, and let $Q$ be the component of $\{c\in N_{H'}:|\mu(c)-\zeta|\le r\}$ that contains $\hat c$.
\begin{enumerate}
\item For $c\in Q$ we have $c=\psi_H(\mu(c))$. If $\zeta=1$ and $r\le r_0$, then $c$ has the coordinate $T=2\pi i/\log\mu(c)$ of \cref{st:ch.strip}.
\item If $\zeta=1$, $r\le r_0$ and $0<t<\frac12$, then $\operatorname{Re}T>0$ and $0\le\operatorname{Im}T\le C_0$ on $Q$.
\item If $|\mu(c)-\zeta|\ge r$ at some point $c$ of $N_{H'}$, then $|\mu-\zeta|=r$ at some point of $Q$. Otherwise $Q=N_{H'}$, and $N_{H'}$ lies in the closed disk of radius $Cs_H(r+|\zeta-e(t)|)$ about $\hat c$.
\end{enumerate}
\end{lemma}

For $\zeta=1$ the condition on the disk holds whenever $r\le r_0$, since $r_0\le\varkappa/8$.

\begin{proof}
Let $r_0=\frac14\min(r_1,2\pi/R_T)$.

(a) The function $\mu$ is holomorphic on a neighborhood $U$ of $N_{H'}$. The disk $D(\zeta,r+\varkappa/2)$ lies in $D(0,1+\varkappa)$. Let $U_0$ be the component of $\{c\in U:|\mu(c)-\zeta|<r+\varkappa/2\}$ that contains the connected set $Q$. The function $\psi_H\circ\mu$ is holomorphic on $U_0$. At $\hat c$ the cycle $\mathcal O$ has multiplier $e(t)\ne1$, so near $\hat c$ it is the only continuation of the cycle that is attracting in $H$, and $\psi_H(\mu(c))=c$ for $c\in H$ near $\hat c$. These points form a nonempty open subset of $U_0$, and the identity theorem gives $\psi_H\circ\mu=\mathrm{id}$ on $U_0$. Finally, if $\zeta=1$ and $r\le r_0$, then $|\log\mu(c)|\le2r_0<2\pi/R_T$ on $Q$. Also $\mu\ne1$ on $Q$, since $\mathcal O(c)$ is repelling for $c\ne\hat c$ and $\mu(\hat c)=e(t)\ne1$.

(b) By \cref{st:ch.wake} the copy $N_{H'}$ meets neither $H$ nor $H^-$, so \cref{st:ch.strip}(c) applies at every point of $Q$. It gives $0\le\operatorname{Im}T\le C_0$ and $\operatorname{Im}\log\mu\ne0$ on $Q$. The set $Q$ is connected and $\operatorname{Im}\log\mu(\hat c)=2\pi t>0$, so $\operatorname{Im}\log\mu>0$ on $Q$, which is $\operatorname{Re}T>0$ by \eqref{eq:chart:T}.

(c) The first assertion is \cref{st:ch.bump} with $X=N_{H'}$, $g=|\mu-\zeta|$ and $x_0=\hat c$. In the other case $\{c\in N_{H'}:|\mu(c)-\zeta|\le r\}$ is all of $N_{H'}$, which is connected, so $Q=N_{H'}$. By (a) every point $c$ of $N_{H'}$ is $\psi_H(\mu(c))$, where $\mu(c)$ and $e(t)$ lie in $\overline{D(\zeta,r)}$, so that $|\mu(c)-e(t)|\le r+|\zeta-e(t)|$, and $|\psi_H'|\le Cs_H$ on the convex set $D(0,1+\varkappa/2)$ by \cref{st:2.3}(a).
\end{proof}

\subsection{Tuning}\label{ssec:chart:tuning}
If $N_0$ is a small copy of $M$ other than $M$ itself, let $\mathcal T\colon M\to N_0$ be its tuning map, the homeomorphism of Douady and Hubbard, announced in \cite[Chapter~V, \S1]{DH85} and proved in \cite{Hai00}, \cite[\S\S10.2--10.3]{Hai98}.

\needspace{5\baselineskip}
\begin{lemma}\label{st:pr.tuning}
Let $N_0\supset N_1\supset\cdots$ be a satellite nest with $N_0\ne M$, and let $N_0'\supset N_1'\supset\cdots$ be the satellite nest with $N_0'=M$ and the same rotation numbers. Then $N_j=\mathcal T(N_j')$ for all $j$. If the diameters of the $N_j'$ tend to $0$, then so do those of the $N_j$.
\end{lemma}

\begin{proof}
Let $n_0$ be the period of the main component $H_0$ of $N_0$. If $a$ lies in the main cardioid, then $f_{\mathcal T(a)}^{n_0}$ is hybrid equivalent to $f_a$ near a small filled Julia set. Such a conjugacy is holomorphic in the interior of the filled Julia set, so it preserves the multiplier of the attracting cycle. Therefore $\mathcal T$ maps the main cardioid onto $H_0$ and preserves multipliers. By continuity it maps the point of internal angle $t$ on the boundary of the main cardioid to the point of internal angle $t$ on $\partial H_0$ for every $t$, and for rational $t\notin\Z$ the component attached at the first point to the one attached at the second \cite[Remark~6.4, Theorem~8.2 and Appendix~B]{Mil00}. The main component of $N_j'$ corresponds in the same way to that of $N_j$, by induction on $j$, since tuning maps compose \cite[Theorem~8.2]{Mil00}, so $N_j=\mathcal T(N_j')$. The last statement holds because $\mathcal T$ is uniformly continuous on the compact set $M$.
\end{proof}

So it is enough to prove that the copies shrink for nests that start from $M$, to which \cref{thm:disk,thm:multiplier} apply; this is done in \cref{ssec:cr.proofs}.

\subsection{Hyperbolic conventions}\label{ssec:chart:conv}
Hyperbolic metrics have curvature $-1$. We write $\varrho_Y|dz|$ for the line element of the hyperbolic metric of a surface $Y$ and $d_Y$ for the distance, and \phantomsection\label{gl:Y-length}length in this metric is called $Y$-length. Thus $d_\D(0,u)=\log\frac{1+|u|}{1-|u|}$. The Schwarz--Pick theorem says that holomorphic maps do not increase distances. We also use it for a holomorphic function $h$ on $\D$ with $\operatorname{Re}h\ge0$, in the form of Harnack's inequality
\begin{equation}\label{eq:chart:harnack}
|h(u)|\le\frac{1+|u|}{1-|u|}|h(0)|,\qquad\operatorname{Re}h(u)\ge\frac{1-|u|}{1+|u|}\operatorname{Re}h(0).
\end{equation}

In \cref{sec:atcenter,sec:shortening,sec:changing,sec:count} we also use the following facts on universal coverings and cusps. Let $\pi\colon\D\to Y$ be a universal covering and $g$ a deck transformation other than the identity. If $g$ is parabolic and is written as the translation $z\mapsto z+s$ of the upper half-plane $\HH$, then $\sinh\frac12d_\D(u,gu)=|s|/(2\operatorname{Im}z)$ at the point $u$ with coordinate $z$. If $g$ is hyperbolic with translation length $l_g$, then this number is $\sinh(l_g/2)\cosh x$, where $x$ is the distance of $u$ from the axis. In both cases it changes at most by the factor $e^{d_\D(u,u')}$ between two points $u$ and $u'$. The injectivity radius $\inj_Y$ at $\pi(u)$ is half the smallest of the distances $d_\D(u,gu)$, so
\begin{equation}\label{eq:chart:lip}
\log\sinh\inj_Y\quad\text{is Lipschitz with constant $1$ in the metric $d_Y$.}
\end{equation}

For a puncture $w$ of $Y$ let $\pi_w\colon\D\setminus\{0\}\to Y$ be the covering that belongs to the subgroup of $\pi_1(Y)$ generated by a small loop around $w$, \phantomsection\label{gl:cusp-chart}the \emph{cusp chart} at $w$. It extends to $0$ by $\pi_w(0)=w$. At $w$ we also use the upper half-plane model. Let $\pi\colon\D\to Y$ be a universal covering and $\eta\in\partial\D$ the fixed point of a parabolic deck transformation that belongs to a small loop around $w$, and let $\Theta$ be a M\"obius map of $\D$ onto $\HH$ with $\Theta(\eta)=\infty$ in which the stabilizer of $\eta$ consists of the translations by integers. Then $\pi\circ\Theta^{-1}=\pi_w\circ e$ for a suitable choice of $\pi_w$, and \phantomsection\label{gl:cusp-height}the \emph{cusp height} of a point $u\in\D$ at $\eta$ is $\operatorname{Im}\Theta(u)$.

We transport estimates from one parameter to another by means of functions that omit the values $0$ and $1$. If $g\colon\Omega\to\C\setminus\{0,1\}$ is holomorphic on a hyperbolic domain $\Omega$, then
\begin{equation}\label{eq:cy.omit}
C+\bigl|\log|g(x)|\bigr|\le e^{d_\Omega(x,x')}\bigl(C+\bigl|\log|g(x')|\bigr|\bigr)\qquad(x,x'\in\Omega)
\end{equation}
with an absolute constant $C$. This follows by integration from Hempel's bound \cite{Hem79} for the density of $\C\setminus\{0,1\}$ from below, which we use in the form $1/(|z|(C+|\log|z||))$ of \cite[Lemma~2.1(c)]{JasB}.
\contentspart{The first step: the loop around the small filled Julia set}
\section{The return near the critical value and one cylinder}\label{sec:cylinder}

We prove \eqref{eq:idea} for the copies attached to $H$, and its form with $k(1+\mathcal L^-)$ for the parent (\cref{st:cyl.multiplier}), from a bound for the external map $A$ of the return outside the small filled Julia set (\cref{st:cyl.circle}).

Throughout this section $H$ is the main cardioid or a satellite component of the main molecule, of period $n$, and $F=f^n$; if $H$ is a satellite component, $H^-$, $k$ and $n_-$ are as in \cref{ssec:length:return}. Since $N_H$ is a subset of $N_{H^-}$ that does not contain the root of $N_{H^-}$, all that we say about $H$ also applies to $H^-$ at the same parameter; we mark it by a superscript, as in $\mathcal K^-$ and $\mathcal L^-$.

\subsection{The return}\label{ssec:cyl.return}
Suppose that $p$ external rays land at a fixed point of an iterate $g$ of $f$. We say that $g$ permutes them with \emph{rotation number} $t$ if $g(R_i)=R_{i+a}$ for an integer $a$ with $a/p\equiv t$ modulo $1$, where $R_0,\dots,R_{p-1}$ are the rays in counterclockwise order, with the index modulo $p$.

\needspace{5\baselineskip}
\begin{proposition}\label{st:le.tune}
\begin{enumerate}
\item Let $c\in N_H$, and let $c$ be different from the root if $H$ is a satellite component. There are topological disks $U'\Subset U$ that contain $z_1$ such that $F\colon U'\to U$ is proper of degree two and the set $\mathcal K$ of the points whose orbits under $F$ stay in $U'$ is connected. The set $\mathcal K$ does not depend on the choice of the disks. It is compact and full, it contains $z_1$, and it contains none of the points $z_2,\dots,z_n$. Moreover $F(\mathcal K)=\mathcal K$, and $F\colon U'\setminus\mathcal K\to U\setminus\mathcal K$ is a covering of degree two.
\item Let $H'$ be attached to $H$ at an internal angle $t$ with denominator $p\ge2$. The $n$-cycle that is attracting in $H$ continues holomorphically to a neighborhood of $N_{H'}$, the root of $N_{H'}$ included, as a single-valued function $\mathcal O(c)$ of $c$. Its multiplier is $e(t)$ at this root. At all other points $c$ of $N_{H'}$ the cycle $\mathcal O(c)$ is repelling, exactly $p$ external rays land at each of its points, and it has a point $z$ in $\mathcal K$. We have $F(z)=z$, and $F$ permutes the rays at $z$ with rotation number $t$.
\item If moreover $H$ is a satellite component, then for the same $c$ the cycle $\mathcal O(c)$ also has a point $z^-$ in the set $\mathcal K^-$ of the parent. Its period under $f^{n_-}$ is $k$, and $(f^{n_-})^k=F$ permutes the $p$ rays at $z^-$ with rotation number $t$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For the main cardioid we take $U=\{G_c<1\}$ and $U'=f^{-1}(U)$, so $\mathcal K=K_c$. For a satellite component we use tuning \cite[Chapter~V, \S1]{DH85}, \cite[Lemme~10.1.6 and the proof of Proposition~10.1.7]{Hai98} for these disks, which move holomorphically over an open set of parameters that contains $N_H$ without its root, and \cite[\S7.1, Theorems~7.1 and~7.3]{McM94} for uniqueness and the intersections of the sets $f^{i-1}(\mathcal K)$, $1\le i\le n$; we pull the disks back by $f$ to use the convention of the critical point there. \phantomsection\label{gl:phases}These are the \emph{small filled Julia sets} of $f$, and we say that $f^{i-1}(\mathcal K)$, which contains $z_i$, has \emph{phase} $i$, with $i$ taken modulo $n$. The set $\mathcal K$ is full by the maximum principle. Only the last of them, $f^{n-1}(\mathcal K)$, contains $0$, $f^{n-1}$ is injective on $\mathcal K$, and two of them meet at most at a repelling fixed point of $F$. So $z_i\notin\mathcal K$ for $2\le i\le n$. Indeed, otherwise $z_i$ also lies in $f^{i-1}(\mathcal K)$, so $F(z_i)=z_i$, and $f^{i-1}$ takes the same value at $F(z_1)$ and $z_1$, which both lie in $\mathcal K$. Injectivity gives $F(z_1)=z_1$, hence $z_n=0$, and $z_i$ would not be repelling. Every point of $\mathcal K$ has a preimage in $\mathcal K$, so $F(\mathcal K)=\mathcal K$, and the restriction of $F$ off $\mathcal K$ is an unbranched covering of degree two, as $z_1\in\mathcal K$.

(b) By \cite[Corollary~9.2]{Mil00} the cycle continues holomorphically to the wake of $H$, which is simply connected and contains $N_H$ except for its root, and the multiplier at $\psi_H(e(t))$ is $e(t)$. A child copy misses the root of its parent by tuning, since a closed limb of the main cardioid does not contain $\frac14$. Off the root of $N_{H'}$ the cycle is repelling, and exactly $p$ rays land at each of its points and are permuted with rotation number $t$ \cite[1.2, 2.7, 6.4 and 9.2]{Mil00}. The cycle meets $\mathcal K$. Indeed, on the union $X$ of $N_{H'}$ and the image under $\psi_H$ of the closed radius to $e(t)$, the cycle has a point in $U'$ at $c_H$, where it contains the critical value. This property is open in $X$, since it asks that one of the finitely many points of the cycle lie in the open disk $U'$, and these points and $U'$ move continuously. It is closed, since a limit point of the cycle cannot lie on $\partial U'$, as its image would leave $\overline{U'}$.

(c) The same argument with the disks of the parent, which move continuously on $X\subset N_H$, gives a point $z^-$ of the cycle whose whole orbit under $f^{n_-}$ lies in $\mathcal K^-$. Its period under $f$ is $n=kn_-$, so its period under $f^{n_-}$ is $k$.
\end{proof}

\subsection{The length of the loop}\label{ssec:cyl.loop}
In the rest of this section $c$ is as in \cref{st:le.tune}(a), and
\[
Y=\C\setminus(\mathcal K\cup\{z_2,\dots,z_n\}).
\]
Any two Jordan curves in $Y$ that have $\mathcal K$ inside and $z_2,\dots,z_n$ outside are freely homotopic in $Y$, up to orientation, since there is an annulus between each of them and a sufficiently close collar of $\mathcal K$.

\needspace{3\baselineskip}
\begin{definition}\label{st:le.def}
Let $\mathcal L=\mathcal L(c)$ be the infimum of the $Y$-lengths of the loops in $Y$ that are freely homotopic in $Y$ to a simple closed curve with $\mathcal K$ inside and $z_2,\dots,z_n$ outside.
\end{definition}

For the main cardioid $Y=\C\setminus K_c$ contains arbitrarily short such loops near $\infty$, and $\mathcal L=0$. McMullen expresses the geometry of infinitely renormalizable polynomials by lengths of this kind, in the complement of the whole postcritical set \cite[\S9.1]{McM94}.

Let $\hat Y\to Y$ be the covering that belongs to the cyclic subgroup generated by such a curve $\omega_0$. It preserves the infimum: after a change of the base path, a loop of the class represents $\omega_0$ or its inverse in $\pi_1(Y)$, so its based lift is a closed loop of the same $Y$-length once around $\hat Y$; and all loops once around project to the class, up to orientation. By uniformization $\hat Y$ is a punctured disk or the quotient of a strip $0<\operatorname{Re}s<h$ by $s\mapsto s+2\pi i$. A round cylinder of height $h$ and circumference $2\pi$ has core length $2\pi^2/h$, by the metric of the strip, so
\begin{equation}\label{eq:cyl.modulus}
h=\frac{2\pi^2}{\mathcal L},\qquad\text{and $\hat Y$ has the modulus $\frac h{2\pi}=\frac\pi{\mathcal L}$,}
\end{equation}
also with $h=\infty$ if one end is a puncture; then $\mathcal L=0$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:cyl.qc}
Let $\mathcal K_0$ and $\mathcal K'$ be compact connected full sets, $P_0$ and $P'$ finite sets disjoint from them, and $\Xi$ a $Q$-quasiconformal map of $Y_0=\C\setminus(\mathcal K_0\cup P_0)$ onto $Y'=\C\setminus(\mathcal K'\cup P')$ that takes the free homotopy class of a simple closed curve with $\mathcal K_0$ inside and $P_0$ outside to that of a simple closed curve with $\mathcal K'$ inside and $P'$ outside. Let $\mathcal L_0$ and $\mathcal L'$ be the infima of the lengths of the loops in these classes in the hyperbolic metrics of $Y_0$ and $Y'$. Then $\mathcal L'\le Q\mathcal L_0$. For $Y_0=Y$ and $\omega_0$ this is $\mathcal L'\le Q\mathcal L$.
\end{lemma}

\begin{proof}
This is Wolpert's lemma \cite{Wol79} for one curve. The map lifts to the cyclic coverings, and \eqref{eq:cyl.modulus} applies to both.
\end{proof}

\subsection{The circle map}\label{ssec:cyl.circle}
Let $\varphi\colon\{|w|>1\}\to\C\setminus\mathcal K$ be the conformal map with $\varphi(\infty)=\infty$. In the coordinate $w$ the map $F$ induces an analytic covering $A$ of degree two of the circle, the \emph{external map} of $F$ in the construction of Douady and Hubbard \cite[Chapter~I, \S2]{DH85}. The covering of the two annuli obtained by deleting $\mathcal K$ extends across their round inner ends by reflection. After doubling across the circle the source is relatively compact in the target, so $A$ expands the hyperbolic metric of the target uniformly, by the strict Schwarz lemma and compactness. It has exactly one fixed point on the circle, since its real lift minus the identity gains $1$ per period and crosses the integers only upwards. Derivatives of maps of the circle are taken with respect to the angle.

\begin{figure}[t]
\centering
\begin{tikzpicture}[line cap=round,line join=round,>=stealth,font=\small]
\begin{scope}
\fill[black!25] plot[smooth cycle,tension=0.75] coordinates {(-0.55,0.05) (-0.35,0.42) (0.05,0.36) (0.30,0.62) (0.62,0.50) (0.55,0.18) (0.78,-0.12) (0.52,-0.45) (0.18,-0.30) (-0.12,-0.55) (-0.45,-0.40)};
\draw[line width=1pt] plot[smooth cycle,tension=0.8] coordinates {(-0.95,0.10) (-0.62,0.78) (0.28,0.95) (0.98,0.72) (1.15,0.0) (0.80,-0.78) (-0.10,-0.92) (-0.80,-0.70)};
\fill (0.30,0.08) circle (1.3pt);
\node[anchor=west,inner sep=2pt] at (0.30,0.08) {$z_1$};
\node at (-0.22,-0.06) {$\mathcal K$};
\foreach \p in {(1.55,0.85),(1.75,-0.25),(1.05,-1.30),(-0.70,-1.30),(-1.55,-0.20),(-1.15,1.15),(0.35,1.45)} \fill \p circle (1.3pt);
\node[anchor=west,inner sep=2pt] at (1.55,0.85) {$z_2$};
\node[anchor=west,inner sep=2pt] at (1.75,-0.25) {$z_3$};
\node[anchor=south,inner sep=2pt] at (0.35,1.45) {$z_n$};
\node[anchor=north east,inner sep=1pt] at (-0.82,-0.72) {$\omega_0$};
\end{scope}
\begin{scope}[shift={(4.0,-1.35)}]
\fill[black!25] (-0.12,0) rectangle (0,2.7);
\draw[line width=0.4pt] (0,0) -- (3.0,0);
\draw[line width=0.4pt] (0,2.7) -- (3.0,2.7);
\draw[line width=0.8pt] (0,0) -- (0,2.7);
\draw[line width=0.4pt] (3.0,0) -- (3.0,2.7);
\draw[->,line width=0.4pt] (1.15,0) -- (1.30,0);
\draw[->,line width=0.4pt] (1.15,2.7) -- (1.30,2.7);
\draw[line width=1pt,densely dashed] (1.5,0) -- (1.5,2.7);
\draw[line width=0.5pt] (0.55,0) -- (0.55,2.7);
\node[anchor=north,inner sep=2pt] at (0,0) {$0$};
\node[anchor=north,inner sep=2pt] at (0.55,0) {$x_0$};
\node[anchor=north,inner sep=2pt] at (1.5,0) {$\frac h2$};
\node[anchor=north,inner sep=2pt] at (3.0,0) {$h$};
\node[anchor=south,inner sep=2pt] at (2.25,2.7) {$\Sigma$};
\node[anchor=west,inner sep=2pt] at (3.0,1.35) {$2\pi i$};
\draw[line width=0.3pt] (3.32,0.12) -- (3.32,1.05);
\draw[line width=0.3pt] (3.32,1.65) -- (3.32,2.58);
\draw[line width=0.3pt] (3.24,0) -- (3.40,0);
\draw[line width=0.3pt] (3.24,2.7) -- (3.40,2.7);
\end{scope}
\draw[->,line width=0.5pt] (3.75,0.55) .. controls (3.2,0.85) and (2.6,0.85) .. (2.15,0.6);
\node[anchor=south,inner sep=2pt] at (2.95,0.82) {$\chi$};
\begin{scope}[shift={(10.6,0)}]
\fill[black!25] (0,0) circle (0.95);
\draw[line width=0.6pt] (0,0) circle (0.95);
\draw[line width=1.8pt] (105:0.95) arc (105:135:0.95);
\draw[line width=1.8pt,black!55] (-40:0.95) arc (-40:20:0.95);
\draw[->,line width=0.5pt] (120:0.78) .. controls (150:0.15) and (-100:0.35) .. (-10:0.78);
\node[inner sep=1pt] at (-0.05,0.35) {$A$};
\node[anchor=south east,inner sep=1.5pt] at (120:1.0) {$I$};
\node[anchor=west,inner sep=1.5pt] at (-10:1.0) {$A(I)$};
\node[anchor=north,inner sep=2pt] at (0,-0.95) {$|w|=1$};
\end{scope}
\draw[->,line width=0.5pt] (7.65,0.55) .. controls (8.1,0.85) and (8.6,0.85) .. (9.1,0.6);
\node[anchor=south,inner sep=2pt] at (8.38,0.82) {$\varphi^{-1}\circ\chi$};
\end{tikzpicture}
\caption{Schematic. Left: the loop $\omega_0$, in the class of \cref{st:le.def}, with the set $\mathcal K$, which contains $z_1$, inside and the other critical values $z_2,\dots,z_n$ of $F$ outside; $\mathcal L$ is the infimum of the $Y$-lengths in this class. Middle: the strip $\Sigma$, $0<\operatorname{Re}s<h=2\pi^2/\mathcal L$, whose quotient by $s\mapsto s+2\pi i$ is the covering $\hat Y$ of $Y$ that belongs to $\omega_0$; its end $\operatorname{Re}s=0$ belongs to $\mathcal K$, and its core $\operatorname{Re}s=h/2$ (dashed) has length $\mathcal L$. The real parts $u$ and $u_1$ of $\log(\varphi^{-1}\circ\chi)$ and $\log(\varphi^{-1}\circ\chi_1)$ have the means $x$ and $x/2$ on the line $\operatorname{Re}s=x$, and Harnack's inequality is applied on the line $\operatorname{Re}s=x_0$, $x_0=\min(1,h/2)$. Right: the coordinate $w$ of $\varphi\colon\{|w|>1\}\to\C\setminus\mathcal K$, and the external map $A$ of $F$, of degree two, with an arc $I$ and its image $A(I)$. On $\operatorname{Re}s=0$ we have $A(\varphi^{-1}\circ\chi_1)=\varphi^{-1}\circ\chi$.}\label{fig:cylinder}
\end{figure}

\needspace{4\baselineskip}
\begin{lemma}\label{st:cyl.circle}
There is an absolute constant $C$ such that $\log|A'|\le C(1+\mathcal L)$ on the unit circle.
\end{lemma}

\begin{proof}
\emph{What is compared.} On the circle $|A'|$ is a ratio of speeds: if a point $w$ moves along the circle, $A(w)$ moves $|A'(w)|$ times as fast. We realize both speeds as normal derivatives, at the edge of a strip, of two positive harmonic functions whose means along the strip are known exactly, and we compare each function with its mean by Harnack's inequality. The strip has width $2\pi^2/\mathcal L$, and the comparison costs a factor $e^{C(1+\mathcal L)}$, which is the bound of the lemma.

Let $\Sigma$ be the strip $0<\operatorname{Re}s<h$ with $h=2\pi^2/\mathcal L$, the half-plane $\operatorname{Re}s>0$ if $\mathcal L=0$, and let $\chi\colon \Sigma\to Y$ be a universal covering with $\chi(s+2\pi i)=\chi(s)$ that induces the covering $\hat Y=\Sigma/2\pi i\Z\to Y$ of \cref{ssec:cyl.loop} (\cref{fig:cylinder}). One end of $\hat Y$ belongs to $\mathcal K$. Indeed, a collar $\mathcal C=\varphi(\{1<|w|<1+\epsilon\})$ of $\mathcal K$ that contains none of $z_2,\dots,z_n$ has its core in the class of $\omega_0$, so it lifts injectively to $\hat Y$, once around. As points of $\mathcal C$ approach $\mathcal K$, their lifts leave every compact subset of $\hat Y$, so the lift of $\mathcal C$ is a neighborhood of an end of $\hat Y$, which we put at $\operatorname{Re}s=0$. This end is not a puncture, since the modulus of $\mathcal C$ is finite. So near $\operatorname{Re}s=0$ the map $\chi$ covers a collar of $\mathcal K$, and $\varphi^{-1}\circ\chi$ extends continuously to $\operatorname{Re}s=0$ with values on the unit circle.

The map $F\colon F^{-1}(Y)\to Y$ is a covering, since its critical values $z_1,\dots,z_n$ do not lie in $Y$. So $\chi$ lifts to a map $\chi_1\colon \Sigma\to F^{-1}(Y)$ with $F\circ\chi_1=\chi$, and as $F\colon U'\setminus\mathcal K\to U\setminus\mathcal K$ is a covering of degree two (\cref{st:le.tune}(a)), we may choose $\chi_1$ with values in $U'\setminus\mathcal K$ near $\operatorname{Re}s=0$. Then $\chi_1(s)$ tends to $\mathcal K$ as $\operatorname{Re}s\to0$, and $\chi_1(s+4\pi i)=\chi_1(s)$, since a loop once around $U'\setminus\mathcal K$ goes twice around $U\setminus\mathcal K$. Neither $\chi$ nor $\chi_1$ takes a value in $\mathcal K$, the second because $F(\mathcal K)=\mathcal K$.

On the line $\operatorname{Re}s=0$ the values of $\varphi^{-1}\circ\chi$ and $\varphi^{-1}\circ\chi_1$ lie on the unit circle, and $A(\varphi^{-1}\circ\chi_1)=\varphi^{-1}\circ\chi$, by $F\circ\chi_1=\chi$ and continuity. The functions
\[
g=\log(\varphi^{-1}\circ\chi),\qquad g_1=\log(\varphi^{-1}\circ\chi_1)
\]
are holomorphic on $\Sigma$, their real parts $u$ and $u_1$ are positive and vanish continuously at $\operatorname{Re}s=0$, and
\[
g(s+2\pi i)=g(s)+2\pi i,\qquad g_1(s+4\pi i)=g_1(s)+2\pi i,
\]
since $\varphi^{-1}\circ\chi$ and $\varphi^{-1}\circ\chi_1$ go once around the circle on these periods. By the Cauchy--Riemann equations the mean of $u$ over the vertical segment of length $2\pi$ at $\operatorname{Re}s=x$ has the derivative $\frac1{2\pi}\int_0^{2\pi}\partial_y\operatorname{Im}g(x+iy)\,dy=1$ in $x$, and it vanishes at $x=0$, so it equals $x$. In the same way the mean of $u_1$ over a vertical segment of length $4\pi$ is $x/2$.

Let $x_0=\min(1,h/2)$. The hyperbolic density of $\Sigma$ is $(\pi/h)/\sin(\pi x/h)$, which at $x_0$ is at most $\frac\pi2\max(1,\mathcal L/\pi^2)$, so two points of the line $\operatorname{Re}s=x_0$ at most $4\pi$ apart have distance at most $C(1+\mathcal L)$ in $\Sigma$. A positive harmonic function changes at most by the factor $e^{d_\Sigma}$ between two points, by \eqref{eq:chart:harnack}. So on this line $u$ lies between $e^{-C(1+\mathcal L)}x_0$ and $e^{C(1+\mathcal L)}x_0$, and $u_1$ between the same multiples of $x_0/2$. On the periodic strip $0<\operatorname{Re}s<x_0$ the maximum principle, applied to $u$ minus a multiple of $x=\operatorname{Re}s$, gives
\[
e^{-C(1+\mathcal L)}x\le u(s)\le e^{C(1+\mathcal L)}x,
\]
and the same with $x/2$ for $u_1$. As $u$ and $u_1$ extend across $\operatorname{Re}s=0$ by reflection, dividing by $x$ gives on this line
\[
e^{-C(1+\mathcal L)}\le\partial_xu\le e^{C(1+\mathcal L)},\qquad e^{-C(1+\mathcal L)}\le2\,\partial_xu_1\le e^{C(1+\mathcal L)} .
\]

Differentiating $A(\varphi^{-1}\circ\chi_1)=\varphi^{-1}\circ\chi$ in $y$ at $s=iy$, we get that $|A'|$ at the point $\varphi^{-1}(\chi_1(iy))$ is the quotient of the tangential derivatives $\partial_y\operatorname{Im}g$ and $\partial_y\operatorname{Im}g_1$, which are $\partial_xu$ and $\partial_xu_1$ by the Cauchy--Riemann equations. So it lies between $2e^{-2C(1+\mathcal L)}$ and $2e^{2C(1+\mathcal L)}$. As $y$ runs over an interval of length $4\pi$, the point $\varphi^{-1}(\chi_1(iy))$ runs once around the circle. Thus $\log|A'|\le\log2+2C(1+\mathcal L)$ on the whole circle.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{st:cyl.directions}
Let $z\in\mathcal K$ be a periodic point of $F$ at which an external ray $R$ lands, and suppose that $R$ is fixed by an iterate $F^{l}$.
\begin{enumerate}
\item The curve $\varphi^{-1}(R)$ converges to a point of the unit circle, the \emph{direction} of $R$, which corresponds under $\varphi$ to the access to $z$ in $\C\setminus\mathcal K$ along $R$. It is a fixed point of $A^{l}$.
\item Let $z$ have period $m$ under $F$, and suppose that $p$ external rays land at $z$ and that $F^m$ permutes them with a rotation number $a/p$ with $a$ prime to $p$. Then the $p$ rays have $p$ different directions, and $A^m$ permutes the directions as $F^m$ permutes the rays.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The ray $R$ lies in $\C\setminus\mathcal K$ and lands at $z\in\mathcal K$, so $\varphi^{-1}(R)$ lands at a point of the unit circle \cite[Theorem~15.5]{Mil90}. Near $z$ the ray and its images under $F,\dots,F^{l-1}$ lie in $U'\setminus\mathcal K$, as $\mathcal K\subset U'$, and there $\varphi^{-1}\circ F^l=A^l\circ\varphi^{-1}$. As $F^l(R)=R$ and $A^l$ is continuous on the circle, the limit is fixed by $A^l$.

(b) Otherwise some proper intermediate power of $F^m$ fixes a direction and permutes nontrivially the rays with this direction. This is impossible, by their linear order on the exterior side of the circle.
\end{proof}

\subsection{The cylinder}\label{ssec:cyl.cylinder}
The following lemma is the inequality of Pommerenke and Levin~\cite[Theorem~3(a), (2.3)]{Lev91} for conformal maps, in a linear model. We prove it because both of its uses need to know which logarithm it bounds, the increment $\nu$ along the cylinder, which in~\cite{Lev91} is fixed only in the proof (by (3.6) there): \cref{st:cyl.bound} identifies $\nu$ by the rotation number of the rays, and \cref{st:vx.parent} follows it continuously in the parameter.

\needspace{4\baselineskip}
\begin{lemma}\label{st:cyl.area}
Let $\beta>1$, let $\lambda\in\C$ with $|\lambda|>1$, let $r\ge1$ be an integer, and let $E\colon\HH\to\C\setminus\{0\}$ be holomorphic with $E(\beta w)=\lambda^rE(w)$, such that $E(w)/E(w')\in\lambda^{\Z}$ only if $w/w'\in\beta^{\Z}$. Let $g$ be a branch of $\log E(e^s)$ on the strip $0<\operatorname{Im}s<\pi$. Then $g(s+\log\beta)-g(s)$ is a constant $\nu$, a value of $\log(\lambda^r)$, and
\[
|\nu|^2\le2\log|\lambda|\log\beta .
\]
\end{lemma}

\begin{proof}
The difference is continuous with values in a discrete set, so it is constant. By the hypothesis $g$ embeds the cylinder $\{0\le\operatorname{Re}s<\log\beta,\ 0<\operatorname{Im}s<\pi\}$, of modulus $\pi/\log\beta$, in the torus $\C/(2\pi i\Z+\Z\log\lambda)$, of area $2\pi\log|\lambda|$. On each horizontal circle of circumference $\log\beta$ the flat length is at least $|\nu|$, so the integral of $|g'|^2$ over it is at least $|\nu|^2/\log\beta$, by the Cauchy--Schwarz inequality. We integrate across the strip of width $\pi$ and use the injectivity.
\end{proof}

In the logarithm of a linearizing coordinate of a repelling cycle the rays at a point of the cycle become curves, and the core of the cylinder runs along one of them (\cref{fig:length}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.95,>=stealth]
\begin{scope}
\fill[gray!35] (0,0) .. controls (0.5,0.9) and (1.9,1.1) .. (2.0,0.1) .. controls (2.0,-0.9) and (0.6,-0.7) .. (0,0);
\fill[gray!35] (0,0) .. controls (-0.9,0.3) and (-1.5,1.1) .. (-0.8,1.4) .. controls (-0.1,1.6) and (0.1,0.7) .. (0,0);
\fill[gray!35] (0,0) .. controls (0.0,-0.7) and (-0.3,-1.5) .. (-0.9,-1.3) .. controls (-1.5,-1.0) and (-0.8,-0.2) .. (0,0);
\draw (0,0) .. controls (0.5,0.9) and (1.9,1.1) .. (2.0,0.1) .. controls (2.0,-0.9) and (0.6,-0.7) .. (0,0);
\draw (0,0) .. controls (-0.9,0.3) and (-1.5,1.1) .. (-0.8,1.4) .. controls (-0.1,1.6) and (0.1,0.7) .. (0,0);
\draw (0,0) .. controls (0.0,-0.7) and (-0.3,-1.5) .. (-0.9,-1.3) .. controls (-1.5,-1.0) and (-0.8,-0.2) .. (0,0);
\draw[thick] (0,0) .. controls (0.2,0.8) and (0.25,1.4) .. (0.7,2.35);
\draw[thick] (0,0) .. controls (-0.9,0.05) and (-1.5,0.25) .. (-2.6,-0.1);
\draw[thick] (0,0) .. controls (0.1,-0.8) and (0.1,-1.4) .. (0.6,-2.35);
\draw[dashed] plot[smooth cycle,tension=0.8] coordinates {(2.4,0.1) (1.6,1.15) (0.1,1.55) (-1.2,1.75) (-1.7,0.7) (-1.65,-0.8) (-1.1,-1.65) (0.1,-1.35) (1.6,-0.95)};
\fill (0,0) circle (1.5pt);
\fill (1.45,0.2) circle (1.2pt);
\foreach \p in {(2.9,0.9),(1.75,1.75),(-0.5,2.2),(-2.3,0.9),(-2.1,-1.5),(-0.4,-2.1),(1.7,-1.7),(3.0,-0.6)} \fill \p circle (1.2pt);
\node[right] at (0.12,-0.03) {$z$};
\node[right] at (1.45,0.2) {$z_1$};
\node at (-0.75,0.95) {$\mathcal K$};
\node[right] at (2.9,0.9) {$z_2$};
\node[right] at (3.0,-0.6) {$z_n$};
\node[right] at (0.68,2.3) {$R_0$};
\node[above] at (-2.5,-0.08) {$R_1$};
\node[right] at (0.58,-2.3) {$R_2$};
\end{scope}
\begin{scope}[shift={(5.2,-1.7)}]
\draw[->,gray] (0,-0.3)--(0,4.1);
\draw[->,gray] (-0.2,0)--(6.0,0);
\foreach \i in {0,1,2,3} \draw[thick] plot[domain=0.1:5.7,samples=90,smooth] (\x,{0.35+0.8*\i+\x/6+0.06*sin(400*\x)});
\foreach \i/\n in {0/0,1/1,2/2,3/3} \node[right] at (5.7,{0.35+0.8*\i+0.95+0.06*sin(400*5.7)}) {$\tilde R_\n$};
\coordinate (P0) at (1.0,{0.35+1/6+0.06*sin(400)});
\coordinate (P1) at (1.9,{0.35+1/6+0.95+0.06*sin(400)});
\coordinate (P2) at (2.8,{0.35+1/6+1.9+0.06*sin(400)});
\coordinate (P3) at (3.7,{0.35+1/6+2.85+0.06*sin(400)});
\coordinate (Q3) at (3.7,{0.35+1/6+0.45+0.06*sin(400)});
\foreach \p in {P0,P1,P2,P3,Q3} \fill (\p) circle (1.5pt);
\draw[->,shorten >=2pt,shorten <=2pt] (P0)--(P1);
\draw[->,shorten >=2pt,shorten <=2pt] (P1)--(P2);
\draw[->,shorten >=2pt,shorten <=2pt] (P2)--(P3);
\draw[->,dashed,shorten >=2pt,shorten <=2pt] (P3)--(Q3);
\node[right] at (1.42,0.99) {$\log\lambda$};
\node[right] at (3.72,2.2) {$-2\pi ia$};
\node[below] at (1.0,0.45) {$x$};
\node[below] at (3.95,0.95) {$x+\nu$};
\end{scope}
\end{tikzpicture}
\caption{Schematic. Left: the set $\mathcal K$ with a fixed point $z$ of $F$ at which $p=3$ rays land, and the other critical values of $F$. The number $\mathcal L$ is the length of the shortest loop in the class of the dashed curve. Right: the rays at $z$ become the curves $\tilde R_j$ in the logarithm of a linearizing coordinate, with $a=1$. Translation by $\log\lambda$ takes $\tilde R_j$ to $\tilde R_{j+a}$, and translation by $\nu=p\log\lambda-2\pi ia$ preserves each curve.}\label{fig:length}
\end{figure}

\needspace{5\baselineskip}
\begin{proposition}\label{st:cyl.bound}
There is an absolute constant $C$ with the following property. Let $z\in\mathcal K$ have period $m$ under $F$, let $p\ge1$ external rays land at $z$, and suppose that $F^m$ permutes them with rotation number $a/p$, $a$ prime to $p$, and that $z$ is a repelling fixed point of $F^m$ with multiplier $\lambda$. Let $\beta=(A^{mp})'(y)$, where $y$ is the direction of one of the rays. Then $\beta>1$, and for a value $\nu$ of $p\log\lambda-2\pi ia$
\begin{equation}\label{eq:cyl.two}
|\nu|^2\le2\log|\lambda|\log\beta,\qquad|\lambda-e(a/p)|\le\exp\Bigl(\frac{Cm(1+\mathcal L)}p\Bigr)-1 .
\end{equation}
\end{proposition}

\begin{proof}
The point $y$ is fixed by $A^{mp}$, by \cref{st:cyl.directions}, and $\beta>1$, as $A$ expands. We linearize $A^{mp}$ at $y$ by a coordinate that takes the exterior of the circle to a half-plane, with the action $w\mapsto\beta w$. Composing its inverse with $\varphi$ gives a bounded univalent map $\Phi$ on a small half-disk, with $\Phi(\beta w)=F^{mp}(\Phi(w))$. Then $\Phi(\beta^{-j}w)$ tends to $z$ locally uniformly on the half-plane, by normality and the convergence on a fundamental arc of the ray. Let $\Lambda$ be a linearizing coordinate of $F^m$ at $z$. The maps $w\mapsto\lambda^{pj}\Lambda(\Phi(\beta^{-j}w))$ stabilize locally and give a map $E$ to $\C\setminus\{0\}$ with $E(\beta w)=\lambda^pE(w)$. It embeds the half-plane modulo $\beta$ into $(\C\setminus\{0\})/\lambda^{\Z}$. Indeed, if two values differ by the factor $\lambda^i$, we may take $i\ge0$, by exchanging them, and shrink both arguments arbitrarily far. In the dynamical plane one point is then the image of the other under $F^{mi}$, and taking limits in the exterior coordinate gives $A^{mi}(y)=y$. So $p$ divides $i$, by \cref{st:cyl.directions}(b), and the arguments differ by the factor $\beta^{i/p}$, by injectivity. So \cref{st:cyl.area} applies with $r=p$.

The period $\nu$ of the core in logarithms is $p\log\lambda-2\pi ia$. To see the integer, we extend the germs of the linearized rays by multiplication by $\lambda^p$ to disjoint simple curves from $0$ to $\infty$. All their lifts under the exponential are ordered upwards, and the translation by $2\pi i$ advances them by $p$ places. The translation by a value of $\log\lambda$ advances them by some $a$ places, which gives the permutation of the rays. So the translation by $\nu$ preserves a chosen lift, and it is exactly the increment along the fundamental arc, as the exponential is injective there. This gives the first inequality, which is Pommerenke's and Levin's inequality \cite[Theorem~3(a), (2.3)]{Lev91} for $F^{mp}$ at $z$, with $p$ domains, $K_i=1$ and $\rho_i=\beta$, at the value $\nu$ of $\log\lambda^p$. Moreover $\log\beta\le Cmp(1+\mathcal L)$, by \cref{st:cyl.circle}, and $p\log|\lambda|\le|\nu|$, so $\log|\lambda|\le Cm(1+\mathcal L)/p$ and $|\nu|\le Cm(1+\mathcal L)$, which for $m=1$ is the logarithmic form of \eqref{eq:idea}. As $\lambda=e(a/p)e^{\nu/p}$, this gives the second inequality.
\end{proof}

\needspace{6\baselineskip}
\subsection{Two uses}\label{ssec:cyl.uses}

\needspace{5\baselineskip}
\begin{proposition}\label{st:cyl.multiplier}
There is an absolute constant $C$ with the following property. Let $H'$ be attached to $H$ at an internal angle $t$ with denominator $p\ge2$, let $c\in N_{H'}$, and let $\mu$ be the multiplier at $c$ of the cycle $\mathcal O(c)$ of \cref{st:le.tune}(b). Then
\[
|\mu-e(t)|\le\exp\Bigl(\frac{C(1+\mathcal L)}p\Bigr)-1,
\]
and if $H$ is a satellite component with parent $H^-$ and last denominator $k$, also
\[
|\mu-e(t)|\le\exp\Bigl(\frac{Ck(1+\mathcal L^-)}p\Bigr)-1 .
\]
\end{proposition}

\begin{proof}
At the root of $N_{H'}$ we have $\mu=e(t)$. At the other points of $N_{H'}$, \cref{st:le.tune}(b),(c) give the hypotheses of \cref{st:cyl.bound} for $z\in\mathcal K$ with $m=1$, and for $z^-\in\mathcal K^-$ with $m=k$, applied to $H^-$.
\end{proof}
\section{A finite orbit bound}\label{sec:finite}

Outside $H$ the critical point may escape, and then the external rays are defined only above its height. To carry points of the critical orbit and of external rays across the unit circle we show that along the multiplier chart of $H$, for $j\ge2$ and $0<|\mu|<1+\varepsilon_F/j^2$, the critical orbit neither repeats nor escapes during $j$ turns (\cref{st:fin.orbit}). The reason is that for $|c|\le3$, if the critical orbit repeats or escapes within $s$ periods of a cycle with multiplier $m\ne0$, then $\log|m|\ge a/s^2$, with an absolute $a>0$ \cite[Corollary~10.7]{JasB}. We prove \cref{st:fin.orbit,st:fin.near} in \cref{rt:fin.orbit,rt:fin.near}.

At the points of height greater than $G_c(0)$ the Böttcher coordinate of $f_c$ is defined: it exists near $\infty$, and it continues along the external rays towards lower heights without branching as long as the height stays above that of the critical point, since $f_c$ maps the points of height greater than $G_c(0)$ onto those of height greater than $2G_c(0)$ as a covering of degree two; equivalently, it is obtained by repeated lifting under $z\mapsto z^2$, normalized on the outward ray. So the point with given B\"ottcher coordinates, a given height above $G_c(0)$ and a given external angle, is a holomorphic function of the parameter $c$ wherever its height exceeds $G_c(0)$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:fin.orbit}
There is an absolute constant $\varepsilon_F>0$ with the following properties. Let $H$ be a satellite component of the main molecule or the main cardioid, $n$ its period, $j\ge2$ an integer, and $|\mu|<1+\varepsilon_F/j^2$. At the parameter $c=\psi_H(\mu)$
\begin{enumerate}
\item the height of the critical point satisfies $G_c(0)<2^{-jn}$;
\item if $\mu\ne0$, then the points $z_0,z_1,\dots,z_{jn}$ are distinct;
\item if $\mu\ne1$, then the cycle that is attracting in $H$ continues to a cycle $W$ of exact period $n$ with multiplier $\mu$. This holds for every $\mu\in D(0,1+\varkappa)\setminus\{1\}$, and there $W$ depends holomorphically on $\mu$, as a set.
\end{enumerate}
Moreover $|c|\le3$. If $H$ is a satellite component and $\mu=1$, then $c$ is the root of $H$, where $W$ has become a parabolic cycle of period $n_-$ with multiplier $\xi$.
\end{lemma}

For a satellite component, near $\mu=1$ the critical orbit neither repeats nor escapes during $N$ turns whenever $N|\mu-1|$ is at most an absolute constant.

\needspace{5\baselineskip}
\begin{corollary}\label{st:fin.near}
Let $c_*=\min(\varepsilon_A/2,1/(4C_A),\varepsilon_F/8)$, where $\varepsilon_A$ and $C_A$ are the constants of \cite[Lemma~10.6]{JasB}. Let $H$ be a satellite component of the main molecule, $n$ its period, and $N\ge1$ an integer. Let $\mu\in\D\setminus\{0\}$, or $|\mu-1|\le c_*/N$, and $c=\psi_H(\mu)$.
\begin{enumerate}
\item The points $z_0,\dots,z_{Nn}$ are distinct, and $G_c(0)<2^{-Nn}$.
\item If $\mu\ne1$, then none of the points $z_l$ with $0\le l\le(N-1)n$ lies on the cycle $W$ of \cref{st:fin.orbit}\textup{(c)}.
\end{enumerate}
\end{corollary}
\section{Vertices and their multiplier}\label{sec:vertices}

In the first step external rays are followed near the points of the cycle that is attracting in the parent of $H$, where they land, and near these points the inverse of the return contracts; here we measure how strongly. Let $\mu_-$ be the multiplier of this cycle, as a function of the multiplier $\mu$ of $H$ on a disk of radius larger than $1$. Then $k^2\log(\mu_-/\xi)$ is bounded, equals $1-\mu$ up to second order at $1$, and has real part at least $c_V(1-\operatorname{Re}\mu)$ for $|\mu|\le1$ (\cref{st:vx.parent}); the last bound gives the contraction.

In this section and the following ones $H$ is a satellite component of the main molecule, of period $n=kn_-$, attached at $\psi_{H^-}(\xi)$, $\xi=e(\nu/k)$, $k\ge2$, $\nu$ prime to $k$, to its parent $H^-$ of period $n_-$, which is a satellite component or the main cardioid. For $\mu\in\D$ we write $c=\psi_H(\mu)$, $f=f_c$, $F=f^n$, $z_l=f^l(0)$, and $W=\{w_0,\dots,w_{n-1}\}$ for the attracting cycle, with indices modulo $n$ and $w_{i+1}=f(w_i)$. Let $D_i$ be the immediate basin of $w_i$, with $0\in D_0$.

\needspace{8\baselineskip}
\subsection{Basins and vertices}\label{ssec:vx.basins}

\begin{lemma}\label{st:vx.basins}
\begin{enumerate}
\item There are unique conformal maps $b_i\colon D_i\to\D$ with $b_i(w_i)=0$ and a unique Blaschke product
\[
B(b)=\gamma\,b\,\frac{b-a}{1-\bar ab},\qquad|\gamma|=1,\quad\gamma a=-\mu,\quad B(1)=1,
\]
such that $b_{i+1}\circ f=b_i$ on $D_i$ for $1\le i\le n-1$ and $b_1\circ f=B\circ b_0$ on $D_0$. Hence $b_i\circ F=B\circ b_i$ for all $i$. At $c_H$ we have $B(b)=b^2$. The critical point of $B$ in $\D$ has modulus $x=|\mu|/(1+\sqrt{1-|\mu|^2})$, and the critical value has modulus $x^2$. The point $1$ is a repelling fixed point of $B$ on the circle, with multiplier
\begin{equation}\label{eq:vx.beta}
\beta=1+\frac{|1-\mu|^2}{1-|\mu|^2} .
\end{equation}
\item Each $b_i$ extends to a homeomorphism from $\overline{D_i}$ onto $\overline\D$, and the point with $b_i=1$ is the only fixed point of $F$ on $\partial D_i$. The inverse Böttcher map $\{|z|>1\}\to\C\setminus K_c$ extends continuously to $\{|z|\ge1\}$. The maps $b_i^{-1}$ and the extended inverse Böttcher map are continuous as functions of both variables, the parameter $\mu\in\D$ and the point of the closed disk or of $\{|z|\ge1\}$.
\item Every cycle of $f_c$ other than $W$ is repelling and moves holomorphically with $c\in H$. If a point of it lies on $\partial D_i$ for one $c\in H$, then it does so for all $c\in H$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The map $f$ is univalent from $D_i$ onto $D_{i+1}$ for $i\ne0$ and of degree two from $D_0$ onto $D_1$. So if $b_1$ is chosen, the relations for $1\le i\le n-1$ define $b_2,\dots,b_n=b_0$, and $b_1\circ f\circ b_0^{-1}$ is a proper map of degree two of $\D$ that fixes $0$, a Blaschke product of the stated form with $B'(0)=-\gamma a=\mu$. Its angular derivative $1+(1-|a|^2)/|b-a|^2$ on the circle is greater than $1$, so it has exactly one fixed point on the circle, and the rotation of $b_1$ is fixed by putting it at $1$. With $|a|=|\mu|$, the relation $B(1)=1$ gives $1-\mu=(1-|a|^2)/(1-a)$, and \eqref{eq:vx.beta} follows. For $a=|\mu|>0$ real, $B'(b)=0$ means $|\mu|b^2-2b+|\mu|=0$, so the critical point is $x$; with $|\mu|=2x/(1+x^2)$ we get $|B(x)|=x(|\mu|-x)/(1-|\mu|x)=x^2$. At the center $\mu=0$ and $B(b)=b^2$.

(b) The closed basins are Jordan disks and the inverse Böttcher map extends continuously \cite[Lemma~4.6]{Mil00}, \cite[17.4--17.5]{Mil90}. The point $b_i=1$ is the only fixed point of $F$ on $\partial D_i$, by (a). For the continuity we move the exterior of $K_c$ with fixed Böttcher coordinates and the cycle $W$ holomorphically over $H$, and extend the motion to the sphere \cite{Slo91}. The extension conjugates $f$ on the Julia set, by continuity, and it carries each basin $D_i$ to the basin with the same index. In the disk coordinates $b_i$ it is a quasiconformal homeomorphism of $\overline\D$ that fixes $0$ and $1$, and it tends to the identity uniformly as the dilatation tends to $1$, by compactness.

(c) In $H$ the critical point is attracted by $W$, so every other cycle is repelling, and it moves holomorphically by the implicit function theorem. The motion in (b) carries it, as it carries the Julia set, and it carries $\partial D_i$ to $\partial D_i$.
\end{proof}

The computation of moduli in the proof of (a) applies to every attracting cycle of a quadratic polynomial $f_c$, of any period $m\ge1$ and with multiplier $u\ne0$, and in the proof of \cref{st:vx.parent} we use it for the cycles of period $n_-$. One point $w$ of the cycle has an immediate basin that contains $0$, and the return $f_c^m$ of this basin has degree two. A conformal map of the basin onto $\D$ that takes $w$ to $0$ conjugates the return to a Blaschke product with the zeros $0$ and a point of modulus $|u|$. Its critical point and its critical value in $\D$ have the moduli
\begin{equation}\label{eq:vx.moduli}
x=\frac{|u|}{1+\sqrt{1-|u|^2}}\le|u|\qquad\text{and}\qquad x^2 .
\end{equation}

The cycle of period $n_-$ that is attracting in $H^-$, continued to $H$, \phantomsection\label{gl:vertices}is the set $\VV$ of \emph{vertices}. At $c\in H$ the vertex on $\partial D_1$ (\cref{st:vx.order}(a)) is the dynamic root point of $D_1$ \cite[Lemma~4.7]{Mil00}, and the vertices on the other $\partial D_i$ are its forward images. At $c\in H$ \phantomsection\label{gl:arm}the internal ray of angle $0$ of $D_i$, the set $\{b_i\in[0,1)\}$, is the \emph{arm} of $D_i$ (\cref{fig:basins}).

\begin{figure}[t]
\centering

\caption{The basins at the center $c_H\approx-0.1226+0.7449i$ of the satellite component attached to the main cardioid at internal angle $\frac13$, so that $n=k=3$, $n_-=1$ and $\nu=1$, drawn from a computation. Gray: Fatou components, the immediate basins $D_0,D_1,D_2$ darker, with $w_0=0$ and $w_1=c_H$. Thick: the arms, which land at the vertex $\alpha$, the fixed point of $f$ at which the external rays of angles $\frac17,\frac27,\frac47$ land; arms and rays alternate, and $f$ takes each arm to the next arm and each ray to the next ray, counterclockwise. $R^\pm$ are the rays next to the arm of $D_1$. Thin: the internal rays of angles $\frac13$ and $\frac23$. In $D_1$ the circle $|b_1|=\frac12$ (dashed), and the internal ray of angle $\frac13$, which lands at a point of period $6$ together with the external ray of angle $\frac{10}{63}$ (dotted); so $(1,\frac13,\frac{10}{63})$ is a pair (\cref{st:sp.pair}).}\label{fig:basins}
\end{figure}

\needspace{4\baselineskip}
\begin{lemma}\label{st:vx.order}
\begin{enumerate}
\item For $c\in H$ the arm of $D_i$ lands at a vertex, and this is the only vertex on $\partial D_i$. At each vertex there land the arms of exactly $k$ basins, $D_i,D_{i+n_-},\dots,D_{i+(k-1)n_-}$ for some $i$, and exactly $k$ external rays. The arms and the rays alternate in the cyclic order around the vertex.
\item At $c_H$ the map $f^{n_-}$ takes every arm at a vertex $\alpha$ homeomorphically onto an arm at $\alpha$, namely the one that is $\nu$ places further in the positive cyclic order of the $k$ arms. The same is true of the $k$ external rays.
\item For $c\in H$ two different closed basins $\overline{D_i}$ and $\overline{D_j}$ have at most one common point, and such a point is a vertex.
\item At $c_H$ the internal ray of $D_i$ of an angle $t\ne0$ of exact period $l$ under doubling lands at a point of exact period $ln$ under $f$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{st:le.tune}(b), applied to $H^-$ and the component $H$ attached to it, the cycle $\VV$ is repelling at every $c\in H$, exactly $k$ external rays land at each of its points, and $f^{n_-}$ permutes them with rotation number $\nu/k$. The fixed point $b_i^{-1}(1)$ of $F$ on $\partial D_i$ is a point of $\VV$. By \cref{st:vx.basins}(c) it is enough to see this for real $\mu$ close to $1$. As $\mu$ increases to $1$, this point tends to the parabolic cycle at the root of $H$, and for parameters close to the root the only fixed points of $F$ near this cycle are points of $\VV$ and of $W$; it is not a point of $W$, as it lies in the Julia set (\cref{rt:contact}). A vertex on $\partial D_i$ is fixed by $F$, so it is the point $b_i=1$, where the arm lands. Since $f$ maps basins and vertices to basins and vertices, each basin has one vertex, and the $k=n/n_-$ basins $D_i,D_{i+n_-},\dots$ have the same vertex. This proves (a) except the order.

At $c_H$ the map $f^{n_-}$ fixes each vertex $\alpha$ and permutes the $k$ arms at $\alpha$ transitively, since it maps $D_i$ onto $D_{i+n_-}$ and the arm onto the arm, homeomorphically because $b\mapsto b^2$ maps $[0,1]$ onto itself. It permutes the $k$ rays transitively with rotation number $\nu/k$. As a local homeomorphism that preserves orientation, it acts on the cyclic order of the $2k$ arcs by a rotation with two orbits of $k$ elements each. So arms and rays alternate, and the arms are shifted by $\nu$ places, like the rays. This is (b), and the order in (a) at $c_H$; for $c\in H$ it follows by the motion of \cref{st:vx.basins}(b).

(c) Suppose that $\overline{D_i}$ and $\overline{D_j}$, $i\ne j$, have two common points. Two arcs through $D_i$ and $D_j$ that join them form a Jordan curve. Its inner domain lies in $K_c$, since $K_c$ is full, and it contains one of the two arcs of $\partial D_i$ between the two points, which lie in the Julia set. This is impossible. So a common point $y$ is unique; as $F(y)$ is also a common point, $F(y)=y$, and $y$ is a vertex by (a).

(d) Let $y$ be the landing point, so $F^l(y)=y$. If $f^s(y)=y$ with $0<s<ln$, then $s$ is a multiple of $n$, since otherwise $y$ would be a common point of $\overline{D_i}$ and $\overline{D_{i+s}}$, hence a vertex by (c), which is the landing point of the arm only. And $s=l'n$ with $l'<l$ is impossible, since $F$ acts on $\partial D_i$ as doubling of the angle and $t$ has exact period $l$.
\end{proof}

\subsection{The multiplier of the vertices}\label{ssec:vx.parent}

Let $\mu_-$ be the multiplier of $\VV$ under $f^{n_-}$, a function of $\mu$, and $Z=k^2\log(\mu_-/\xi)$, with $Z(1)=0$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:vx.parent}
There are absolute constants $c_V\in(0,\frac12)$ and $C$ such that the following holds for every satellite component $H$ of the main molecule.
\begin{enumerate}
\item The vertices continue holomorphically along $\psi_H$ to $D(0,1+c_V)$. Their multiplier $\mu_-$ does not take the values $0$ and $1$ there, and $Z$ is a holomorphic function on $D(0,1+c_V)$ with
\begin{equation}\label{eq:vx.four}
|Z|\le C,\qquad Z'(1)=-1,\qquad\operatorname{Re}Z\ge c_V(1-\operatorname{Re}\mu)\quad(|\mu|\le1) .
\end{equation}
\item $|Z(\mu)-(1-\mu)|\le C|1-\mu|^2$ for $|\mu-1|<c_V$.
\item At $c_H$ the multiplier $\mu_-$ satisfies
\[
|\mu_-^{-1}-\bar\xi|\le\frac C{k^2},\qquad\frac1{Ck}\le1-|\mu_-|^{-k}\le\frac Ck .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Near $\mu=1$ the function $Z$ comes from the univalence of the chart of the parent, and for large $k$ this gives (b) and all of (a) except the lower bound for $\operatorname{Re}Z$. For bounded $k$ the chart of $H^-$ need not reach all of $\psi_H(D(0,1+c_V))$, and we follow the vertices themselves across the unit circle, as a simple fixed point of $f^{n_-}$. The danger is that their multiplier comes close to $1$, where the continuation of a simple fixed point stops. The lower bound for $\operatorname{Re}Z$ comes last.

We start near $1$ and with large $k$. The chart $\psi_{H^-}$ is univalent on $D(\xi,2\varkappa/k)$, by \cref{st:2.2}, and for the main cardioid by its formula $\psi(v)=v/2-v^2/4$. Let $s_-=|\psi_{H^-}'(\xi)|$. By Koebe's theorem the image of this disk contains the disk of radius $\varkappa s_-/(2k)$ about $\psi_{H^-}(\xi)$. By \cref{st:2.3}(a) and~\eqref{eq:nests:root}, $|\psi_H(\mu)-\psi_H(1)|\le Cs_-|\mu-1|/k^2$ for $|\mu|\le1+\varkappa/2$. Near the root of $H$ the multiplier $m$ of $\VV$ is close to $\xi\ne1$, so $\VV$ continues holomorphically there, and $\psi_{H^-}(m(c))=c$, which holds on $H^-$, holds near this root by the identity theorem. Inverting, $\mu_-=\psi_{H^-}^{-1}\circ\psi_H$ near $1$ gives $Z=1-\mu+O(|1-\mu|^2)$ on a disk about $1$ of absolute radius, which is (b), and for all large $k$ the continuation to $|\mu|\le1+\varkappa/2$ with $|\mu_--\xi|\le C/k^2<|1-\xi|$, hence $|Z|\le C$. In $\D$ we have $\operatorname{Re}Z=k^2\log|\mu_-|>0$, since $\VV$ repels, and $\operatorname{Re}Z(0)\ge1/C$ by Harnack's inequality from a point near $1$.

For $k$ below the cutoff of the previous step we know $Z$ only near $1$, and inside $\D$ the multiplier $\mu_-$ might come close to $1$ near the unit circle. The area bound of \cref{st:cyl.area} bounds $|Z|$ by the logarithm of the multiplier $\beta$ of $B$ at $1$, and $\log\beta$ grows only logarithmically as $\mu$ approaches the circle. Let $\alpha$ be the vertex of $D_i$, let $\Phi$ be the inverse of a linearizing coordinate of $B$ at $1$ that takes the inside of the circle to the upper half-plane, with $\Phi(\beta w)=B(\Phi(w))$, and let $\phi_\alpha$ be a linearizing coordinate of $f^{n_-}$ at $\alpha$. The germ $E=\phi_\alpha\circ b_i^{-1}\circ\Phi$ at $0$, continued to $\HH$ by $E(\beta w)=\mu_-^kE(w)$, satisfies the hypothesis of \cref{st:cyl.area} with $\lambda=\mu_-$ and $r=k$, since the images of $D_i$ under $f^{jn_-}$, $0<j<k$, are disjoint from $D_i$ and the linearizing coordinates are injective near their fixed points (\cref{rt:linear}). So $\mu_-^k$ has a logarithm $\vartheta$ with $|\vartheta|^2\le2\log|\mu_-|\log\beta$. As $e^{Z/k}=\mu_-^k\xi^{-k}=\mu_-^k$, the difference $\vartheta-Z/k$ lies in $2\pi i\Z$. It depends continuously on $\mu\in\D$, by local linearization and \cref{st:vx.basins}(b), so it is constant. On the real radius $\vartheta\to0$ as $\mu\to1$, since $\beta\to1$ and $|\mu_-|\to1$, and $Z\to0$. So $\vartheta=Z/k$, and
\[
|Z|^2\le2\log\beta\operatorname{Re}Z .
\]
With $l=1+\log(1/(1-|\mu|))$ this bounds $|Z|$ by $Cl$. It also gives $|\mu_--1|\ge1/(Cl)$, since $Z$ lies in the disk of radius $\log\beta$ tangent to the imaginary axis at $0$, and the values of $Z$ with $\mu_-=1$ are imaginary of modulus at least $2\pi k$.

To pass the circle, still for $k$ below the cutoff, we shall bound the speed at which the multipliers of period $n_-$ move, by comparing a metric pulled back from a disk with the hyperbolic metric. For this they must stay away from $0$, and we show that near the unit circle every cycle of exact period $n_-$ has a multiplier $u$ with $|u|\ge\varepsilon_V$, for an absolute $\varepsilon_V\in(0,\frac12]$. We use the function $g=1-z_{n+n_-}/z_n$, which omits $0$ and $1$ on disks of absolute radius about the points of the unit circle, by \cref{st:fin.orbit}, and show that it is bounded below there; a cycle of period $n_-$ with a small multiplier would hold $z_n$ and $z_{n+n_-}$ close together compared with $|z_n|$, and make it small. At points at a fixed small distance inside the circle, $z_n$ and $z_{n+n_-}$ lie in different basins, and $|z_n|$ is at most a constant times the conformal radius of $D_0$ at $z_n$, by the formula for the critical modulus in \cref{st:vx.basins}(a) and Koebe's theorem. So $|g|\ge1/C$ there, and also on smaller disks about the same points. Indeed, let $\mu$ be a point of such a disk with $|g(\mu)|<1$, join it by a segment to a point of this disk at the fixed distance inside the circle, and let $x'$ be the last point of the segment where $|g|\ge1$ if there is one, and its starting point otherwise. Then $|\log|g(x')||\le\log C$, and \eqref{eq:cy.omit} with $x=\mu$ bounds $|\log|g(\mu)||$, as the hyperbolic distance of $\mu$ and $x'$ in the larger disk is bounded. But if $0<|u|\le\frac12$, then by \eqref{eq:vx.moduli}, in the disk coordinate of the basin of this cycle that contains $0$, the critical point has modulus $x\le|u|$ and $z_n$, $z_{n+n_-}$ have moduli at most $x^2$. So $|z_n-z_{n+n_-}|$ is at most $Cx^2$ times the conformal radius at the center of the basin, while $|z_n|$ is at least $(x-x^2)/C$ times it, and $|g|\le Cx$. The case $u=0$ would give $z_{n_-}=0$, which is excluded.

Next, where two cycles of period $n_-$ collide, their multipliers have a branch point at $u=1$, and the number of these cycles grows with $n_-$, so we cannot follow them one by one or use compactness. We show that $|u-1|^2|u'|\le C$ where $\varepsilon_V\le|u|\le2$, on disks of absolute radius about the points of the unit circle, by Ahlfors' lemma for the maximum over all these cycles of a pulled-back metric: the factor $|u-1|^2$ removes the branch points, and the maximum makes the bound independent of their number. Put $v=\varepsilon_V^2/u$, which maps into $\D$ where $|u|\ge\varepsilon_V$, and consider for each cycle
\[
\sigma=\frac{2|v'|}{1-|v|^2}\,\Bigl|\frac{v-\varepsilon_V^2}{1-\varepsilon_V^2v}\Bigr|^2 ,
\]
the pullback of the density of $\D$ by $v$, multiplied by a factor that vanishes exactly where $u=1$. Write $\Gamma(\mu,z)=f^{n_-}_{\psi_H(\mu)}(z)-z$. On a branch $z(\mu)$ of simple roots of $\Gamma$ we have $\Gamma_z=u-1$, and differentiating $\Gamma(\mu,z(\mu))=0$ gives
\[
(u-1)^2u'=(u-1)\bigl[(u-1)\Gamma_{z\mu}-\Gamma_{zz}\Gamma_\mu\bigr].
\]
The roots of $\Gamma$ are locally bounded, so this tends to $0$ at a multiple root of $\Gamma$, also where a cycle of exact period $n_-$ merges into a cycle of smaller period. Since $|u|\ge\varepsilon_V$, the remaining factors of $\sigma$ are bounded, and $\sigma$ tends to $0$ there. We extend the contribution of each cycle by $0$ at multiple roots, and then take the maximum $\hat\sigma(\mu)$ over the cycles of exact period $n_-$ at $\psi_H(\mu)$, with $\hat\sigma=0$ if there are none. The function $\hat\sigma$ is upper semicontinuous: a limit of points of exact period $n_-$ is either a simple root of exact period $n_-$, near which $\sigma$ is continuous, or a multiple root, where $\sigma$ tends to $0$. Let $\rho$ be the hyperbolic density of a smaller concentric disk. Then $\hat\sigma/\rho$ tends to $0$ at its boundary and attains its maximum at an interior point. If the maximum is positive, a cycle that attains it is a simple root there, and $\log(\sigma/\rho)$ has a local maximum on its branch. The Laplacian of $\log\sigma$ equals that of the logarithm of the unmodified density, which is the square of this density and so at least $\sigma^2$, since the added logarithm is harmonic. As $\Delta\log\rho=\rho^2$, we get $\sigma\le\rho$ at the maximum, so $\hat\sigma\le\rho$ throughout. On the disk of half the radius $\rho$ is bounded, and since $|v'|=\varepsilon_V^2|u'|/|u|^2$ and $|v-\varepsilon_V^2|=\varepsilon_V^2|1-u|/|u|$, this gives the bound for $\varepsilon_V\le|u|\le2$.

Now we continue the vertices across the circle, and the last two bounds show that $\mu_-$ cannot reach $1$ along a short segment. Let $|\zeta|=1$ and let $\epsilon>0$ be small and absolute. At $(1-\epsilon)\zeta$ we have $|\mu_--1|\ge1/(C(1+\log(1/\epsilon)))$, by the area bound. On the stretch where $|\mu_--1|\le\frac14$ the function $(\mu_--1)^3$ has bounded derivative, by the derivative bound, so along a radial segment from $(1-\epsilon)\zeta$ of length at most $2\epsilon$ the multiplier $\mu_-$ does not reach $1$ if $\epsilon$ is small. Continuation of the simple fixed points of $f^{n_-}$ along these segments gives a branch on $D((1-\epsilon)\zeta,2\epsilon)$. There $\operatorname{Re}Z\ge k^2\log\varepsilon_V$, which is bounded below as $k$ is below the cutoff, so the bound for $|Z|$ at the center and Harnack's inequality \eqref{eq:chart:harnack} in a half-plane give $|Z|\le C$ on $D((1-\epsilon)\zeta,3\epsilon/2)$. These disks glue, since the overlaps contain the midpoints of their centers, in $\D$. This gives (a) except the last inequality, with $c_V\le\epsilon/2$.

It remains to bound $\operatorname{Re}Z$ from below. We know $\operatorname{Re}Z>0$ in $\D$, and also on the circle except at $1$, since the vertices repel in the wake of $H$ \cite[Theorem~1.2]{Mil00}; but this is not uniform in $H$, and a limit of the functions $Z$ over a sequence of components might have real part vanishing at points of the circle other than $1$. The satellites of $H$ exclude this: just outside a root of unity $\omega\ne1$ the parameter lies in the component attached to $H$ at $\psi_H(\omega)$, where $\operatorname{Re}Z>0$, whereas Hopf's lemma would make $\operatorname{Re}Z$ negative there if it vanished at $\omega$. Dirichlet's approximation theorem provides such roots near every point of the circle, and compactness makes the bound uniform. Suppose that the bound fails for a sequence of components: for each $m$ there are a component $H_m$ and a point $\mu_m\in\overline\D$ with $\operatorname{Re}Z(\mu_m)<\frac1m(1-\operatorname{Re}\mu_m)$. The functions $Z$ are bounded on $D(0,1+c_V)$, and every limit on a slightly smaller disk has $P=\operatorname{Re}Z$ positive in $\D$, $Z(1)=0$ and $Z'(1)=-1$. For every primitive root of unity $\omega$ of order $r\ge2$, the component attached to $H$ at $\psi_H(\omega)$ contains, at its own multiplier $1-x$, the parameter $\psi_H(\mu)$ with $\mu=\omega(1+(x+O(x^2))/r^2)$, for small absolute $x>0$, by the calculation near $1$ above. There $\operatorname{Re}Z>0$, since another cycle attracts. In the limit $P\ge0$ at a point with the same error bound, for each $\omega$ and $x$. If $P$ vanishes at a point $\zeta\ne1$ of the unit circle, its tangential derivative vanishes and its outward derivative is negative, by Hopf's lemma. For rational $\zeta$ we take $\omega=\zeta$ and small $x$, a contradiction. Otherwise we choose $\omega$ with $|\omega-\zeta|=O(r^{-2})$ for infinitely many $r$, by Dirichlet's approximation theorem, and Taylor's formula gives the same contradiction for fixed small $x$ and large $r$. At $1$ the coefficient of $s^2$ in $P(e^{is})$ is positive, since otherwise $\omega=e(1/r)$ gives $O(r^{-3})-(x+O(x^2)+O(x/r))/r^2<0$. By compactness and uniform Taylor remainders, $P\ge c(1-\operatorname{Re}\zeta)$ on the circle for some $c>0$. We return to the sequence. Along the subsequence the functions $Z$ and their derivatives up to order three converge uniformly on $\overline\D$, by Cauchy's estimate on $D(0,1+c_V)$, and $\operatorname{Re}Z(e^{is})=\frac12\bigl(1-\operatorname{Re}Z''(1)\bigr)s^2+O(s^3)$ with a uniform remainder, as $Z(1)=0$ and $Z'(1)=-1$. So for all late members $\operatorname{Re}Z\ge\frac c2(1-\operatorname{Re}\zeta)$ on the circle, near $1$ by these expansions and elsewhere by uniform convergence. As $1-\operatorname{Re}\mu$ is harmonic, harmonic comparison gives $\operatorname{Re}Z\ge\frac c2(1-\operatorname{Re}\mu)$ on $\overline\D$ for these members, which contradicts the choice of $\mu_m$ once $m>2/c$. This gives the last inequality of \eqref{eq:vx.four} with an absolute $c_V$.

(c) At $c_H$ we have $|Z(0)|\le C$ and $\operatorname{Re}Z(0)\ge c_V$, by (a), and $\mu_-=\xi e^{Z(0)/k^2}$. So $|\mu_-^{-1}-\bar\xi|=|e^{-Z(0)/k^2}-1|\le C/k^2$, and $1-|\mu_-|^{-k}=1-e^{-\operatorname{Re}Z(0)/k}$ lies between $c_V/(2k)$ and $C/k$.
\end{proof}
\section{The center and a disk calculation}\label{sec:atcenter}

At the center of $H$ we look at the arms of the $k$ basins at a vertex from the universal covering of the plane without $W$ based at this vertex. We show that the lifted arms end on the unit circle at points spaced at distances of the order of $1/k$, and that each reaches the hyperbolic distance $\log k+O(1)$ from the origin at internal modulus $\frac12$ (\cref{st:ac.ends,st:ac.arms}); in \cref{sec:shortening,sec:changing,sec:count} external rays are measured against these lifted arms. Neither $k$ nor $n$ is bounded and the constants are absolute, while the inverse lift $I$ of order $n$, which takes each lifted arm onto itself, moves the points of deficit at least $1/k$ by only $O(1/k)$ (\cref{st:ac.five}). The inverse lift $I_-$ of order $n_-$ is close to the rotation by $\bar\xi$, so the ends cannot crowd together, and their gaps are at most $C/k$. The orbit under $I_-$ of a point near the circle is then spread around it, and this gives $I$ a definite hyperbolic gain towards the origin at deficits of the order of $1/k$ (\cref{st:ac.gain}). The lower bounds come from area. The parts of the arms between consecutive dyadic internal moduli have squared hyperbolic lengths with sum at most $Cn$, since the basins are disjoint and the plane without $W$ has area $2\pi(n-1)$. So this sum is bounded in some basin, and there the Cauchy--Schwarz inequality and the gain bound the distance of the arm by $\log k+C$. The cusp heights of the origin at the ends of all $n$ arms agree within the factor $2$ (\cref{st:ac.steps}), and this carries the bound to every arm.

\subsection{Based disks and inverse lifts}\label{ssec:ac.setup}
In this section $c=c_H$ is the center of a satellite component $H$ of the main molecule, with the notation of \cref{sec:vertices}. Then $W=\{z_0,\dots,z_{n-1}\}$, $w_i=z_i$, and $B(b)=b^2$. Let $X=\C\setminus W$ and $X_j=f^{-j}(X)\subset X$; the maps $f^j\colon X_j\to X$ are coverings. For a vertex $\alpha$ \phantomsection\label{gl:based-disk}the \emph{based disk} at $\alpha$ is a universal covering $\pi_\alpha\colon\D\to X$ with $\pi_\alpha(0)=\alpha$; we write $\pi$ when the vertex is fixed. If $f^j(\alpha')=\alpha$, \phantomsection\label{gl:inverse-lift}the \emph{inverse lift} $I_j\colon\D\to\D$ is the holomorphic map with
\[
f^j\circ\pi_{\alpha'}\circ I_j=\pi_\alpha,\qquad I_j(0)=0 ,
\]
from the based disk at $\alpha$ to that at $\alpha'$; it is an inverse lift of order $j$ in the sense of \cite[\S10.4]{JasB}, after the two coverings over $X$ are identified. We write
\[
I_-=I_{n_-},\qquad I=I_n=I_-^k ,
\]
which map the based disk at $\alpha$ to itself. Near $0$ the map $\pi_\alpha\circ I_-\circ\pi_\alpha^{-1}$ is the branch of $f^{-n_-}$ that fixes $\alpha$, so $I_-'(0)=\mu_-^{-1}$, and by \cref{st:vx.parent}(c)
\begin{equation}\label{eq:ac.mult}
|\mu_-^{-1}-\bar\xi|\le\frac C{k^2},\qquad\frac1{Ck}\le1-|\mu_-|^{-k}\le\frac Ck .
\end{equation}
For $a>0$ let $\D_a=\{u\in\D:|u|<1-a/k\}$; \phantomsection\label{gl:deficit}for $u\in\D$ the number $1-|u|$ is the \emph{deficit} of $u$.

\subsection{Spacing and cusps}\label{ssec:ac.spacing}
Let $\lambda_i=\rad(D_i,w_i)$ be the conformal radius of $D_i$ at $w_i$, and $\sigma_i=\dist(w_i,W\setminus\{w_i\})$ the spacing of $w_i$ in $W$. Near $0$ we write $F(z)=Az^2+\dots$, so $\lambda_0=1/|A|$. We use the cusp charts $\pi_w$, $w\in W\cup\{\infty\}$, of $X$ and the cusp heights of points of a universal covering of $X$ (\cref{ssec:chart:conv}).

\needspace{5\baselineskip}
\begin{lemma}\label{st:ac.spacing}
There are absolute constants $u_0\in(0,1)$, $y_\star$ and $C$ with the following properties at every center $c_H$ of a satellite component of the main molecule.
\begin{enumerate}
\item We have $|A|\sigma_0<128$, and $\sigma_i/C\le \lambda_i\le4\sigma_i$ for all $i$. The set $\{|b_i|<\frac12\}$ in $D_i$ contains $D(w_i,\sigma_i/C)$.
\item The maps $\pi_w$, $w\in W\cup\{\infty\}$, are univalent on $D(0,u_0)$, and the images of this disk are disjoint. The image is contained in $\{|b_i|<\frac12\}$ if $w=w_i$, and in $\{G_c>1\}$ if $w=\infty$.
\item In every universal covering of $X$ the sets of points with cusp height greater than $y_\star$ at the various ends are disjoint. A point of $X$ that has height at most $1$ and does not lie in one of the sets $\{|b_i|<\frac12\}$ has cusp height at most $y_\star$ at every end.
\item At every point of $X$ with $|b_i|=\frac12$ the injectivity radius of $X$ is at least $1/C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose that $\sigma_0\ge128\lambda_0$. For $1\le i<n$ the branch $g_i$ of $f^{-(n-i)}$ that takes $0$ to $w_i$ exists on $D(0,\sigma_0)$, since the critical values of $f^{n-i}$ are the points $w_1,\dots,w_{n-i}$, and it omits $0$ there. So $|g_i'(0)|\sigma_0\le4|w_i|$ by Koebe's theorem, and on $|z|\le4\lambda_0$ its image stays within $|w_i|/2$ of $w_i$. But the component of $F^{-1}(D(0,4\lambda_0))$ that contains $0$ lies in $D(0,4\lambda_0)$, since $z^2+c\in g_1(D(0,4\lambda_0))$ implies $|z|\le2\lambda_0/(1-1/32)$, by $|g_1'(0)|=\lambda_0$. This component contains $D_0$, as we see by pulling back small internal disks under the squaring map. Then $D_i=g_i(D_0)$ has closure disjoint from $\overline{D_0}$ for all $i\ne0$, which contradicts \cref{st:vx.order}(a), as $\overline{D_0}$ meets the closure of another basin at its vertex. So $\sigma_0<128\lambda_0$, that is $|A|\sigma_0<128$.

The cusp radius $R_{w_i}=|\pi_{w_i}'(0)|$ satisfies $\sigma_i\le R_{w_i}\le C\sigma_i$, by \cite[Lemma~2.1(a)]{JasB}. The inclusion of $D_i\setminus\{w_i\}$ into $X$ lifts to a univalent map $\iota_i$ of $\D$ with $\iota_i(0)=0$ and $\pi_{w_i}\circ\iota_i=b_i^{-1}$, so $\lambda_i\le R_{w_i}$. Let $e_i$ be the local degree of $f$ at $w_i$. Then $\lambda_{i+1}/\lambda_i^{e_i}$ is the modulus of the leading coefficient of $f$ at $w_i$, and $R_{w_{i+1}}/R_{w_i}^{e_i}$ is at most this modulus. For the latter, equality holds with $R_{w_i}$ replaced by the cusp radius at $w_i$ for $X_1$, by the power covering of cusp disks, and that radius is at most $R_{w_i}$ by inclusion. Thus $1\le R_{w_i}/\lambda_i\le(R_{w_0}/\lambda_0)^2\le C$, which gives $\lambda_i\asymp\sigma_i$. Also $\lambda_i\le4\sigma_i$ by Koebe's quarter theorem for $b_i^{-1}$, since $D_i$ contains no other point of $W$. Koebe's theorem gives the last claim.

(b), (c) Sufficiently high horoballs, the sets of points with cusp height greater than an absolute constant at an end, project disjointly modulo the translations, and into the internal moduli below $\frac12$, by \cite[Lemma~2.1]{JasB} and Koebe's theorem for $\iota_i$. For the end at $\infty$ we use $1/z$ and the reciprocal of the B\"ottcher coordinate, since $|w_1|=|c|\ge\frac14$, as the main cardioid contains $D(0,\frac14)$ and $H$ is a satellite component, $|w_i|\le2$ for all $i$, and the logarithmic capacity of $K_c$ is $1$; there we take the horoball inside $\{G_c>1\}$.

(d) On $|b_i|=\frac12$ the cusp height at $w_i$ lies between absolute positive bounds, by Koebe's theorem and the Schwarz lemma for $\iota_i$. From there one goes a bounded distance vertically to twice the height $y_\star$, where the translations move points by at least the translation length at that height, and all other deck transformations by at least $2\log2$, by the disjointness in (c). So the injectivity radius is bounded below, by \eqref{eq:chart:lip}.
\end{proof}

\subsection{Boundary control}\label{ssec:ac.ends}
The arm of $D_i$ at its vertex $\alpha$ lifts to the based disk at $\alpha$ from $0$. By \cref{st:vx.order}(a) the $k$ arms at $\alpha$ meet only at $\alpha$, and each ends at the puncture $w_i$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:ac.order}
Let $\pi\colon\D\to X$ be the based disk at a vertex $\alpha$. The arms at $\alpha$ lift to arcs $\Upsilon_0,\dots,\Upsilon_{k-1}$ that start at $0$, are disjoint otherwise, and end at distinct points $\eta_0,\dots,\eta_{k-1}$ of the unit circle; the end of the lift of the arm of $D_i$ is an end over $w_i$. If the arcs are numbered in the positive cyclic order of the arms, with indices modulo $k$, then $\eta_0,\dots,\eta_{k-1}$ are in positive cyclic order on the circle, $I_-(\Upsilon_j)=\Upsilon_{j-\nu}$ and $I(\Upsilon_j)=\Upsilon_j$. In general $I_m$ takes the lifted arm of $D_i$ onto the lifted arm of $D_{i-m}$ in the based disk at the vertex that $f^m$ maps to $\alpha$.
\end{lemma}

\begin{proof}
The lifts are disjoint except at $0$, since the arms are, and they end at fixed points of parabolic deck transformations over the punctures $w_i$; the ends are distinct, since they lie over different punctures. The cyclic order is preserved by the lift. The image of the lifted arm of $D_i$ under $I_m$ starts at $0$ and projects by $f^m\circ\pi$ onto the arm of $D_i$, so it is the lift of the arm of $D_{i-m}$, by the uniqueness of lifts and \cref{st:vx.order}(b).
\end{proof}

In the half-plane model at an end over $w_i$, an inverse lift of order $m\le n$ to an end over $w_{i-m}$ has the form $z\mapsto z/e+O(1)$ at $\infty$, where $e\in\{1,2\}$ is the local degree of $f^m$ at $w_{i-m}$, by the power expansion of $f^m$ at $w_{i-m}$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:ac.steps}
Let $1\le m\le n$, let $\eta$ be the end of the lifted arm of $D_i$ in the based disk at a vertex $\alpha$, and let $\eta'$ be the end of the lifted arm of $D_{i-m}$ in the based disk at the vertex that $f^m$ maps to $\alpha$. Let $y$ and $y'$ be the cusp heights of the two origins at $\eta$ and $\eta'$. There is a number $\beta\in[1,2]$, with $\beta=2$ for $m=n$, such that $I_m(s\eta)\to\eta'$ and $(1-|I_m(s\eta)|)/(1-s)\to\beta$ as $s\uparrow1$, and
\begin{equation}\label{eq:ac.julia}
\frac{|\eta'-I_m(u)|^2}{1-|I_m(u)|^2}\le\beta\,\frac{|\eta-u|^2}{1-|u|^2}\qquad(u\in\D).
\end{equation}
Moreover $\frac12y\le y'\le2y$. So the cusp heights of the origins at the ends of all $n$ arms, taken at all vertices, differ at most by the factor $2$.
\end{lemma}

\begin{proof}
After horizontal translations the disk coordinates are $\eta(z-iy)/(z+iy)$ and $\eta'(z-iy')/(z+iy')$. Along the vertical the distances to the ends are asymptotic to $2y/\operatorname{Im}z$ and $2ey'/\operatorname{Im}z$, so the angular derivative of $I_m$ at $\eta$ is $\beta=ey'/y$, and \eqref{eq:ac.julia} is Julia's inequality. By the Schwarz lemma $\beta\ge1$. The inverse lifts of orders $m$ and $n-m$ compose to $I$, whose angular derivative at $\eta$ is $2$, as $e=2$ and the end and the origin are the same. So $\beta\le2$, and $y'/y=\beta/e\in[\frac12,2]$.
\end{proof}

At each vertex the ends and the cusp heights $y_j$ of $0$ at them satisfy
\begin{equation}\label{eq:ac.height}
|\eta_j-\eta_{j+1}|\le\frac Ck,\qquad y_j\le\frac Ck,\qquad \operatorname{length}(\widehat{\eta_j\eta_{j+1}})\le\frac Ck .
\end{equation}
Indeed, the chords $|\eta_j-\eta_{j+1}|$ are comparable within the factor $2$, by the boundary version of the Schwarz--Pick inequality for the powers of $I_-$, obtained by radial limits in the two-point inequality, and \cref{st:ac.steps}. So they are at most $4\pi/k$, and the arcs between consecutive ends are $O(1/k)$ unless one of them is the long arc of its chord. In that case, for large $k$, all ends lie within $O(1/k)$ of one point $v$. Choose $j<k$ with $\bar\xi^j$ within $\pi/k$ of $-1$. Then $I_-^j(v/2)=-v/2+O(1/k)$, by the Schwarz--Pick inequality for $I_-^j(u)/u$ and \eqref{eq:ac.mult}, which contradicts \eqref{eq:ac.julia} at $u=v/2$. The disjoint horoballs of \cref{st:ac.spacing}(c) at the ends $\eta_j$ have Euclidean radii $y_j/(y_\star+y_j)$, so $|\eta_j-\eta_l|\ge\sqrt{y_jy_l}/C$, which with \cref{st:ac.steps} gives the bound for $y_j$.

\needspace{4\baselineskip}
\begin{lemma}\label{st:ac.five}
There is an absolute constant $C_2$ such that at the center of every satellite component of the main molecule, in the based disk at every vertex,
\begin{equation}\label{eq:ac.five}
|I(u)-u|\le\frac{C_2}k\qquad(u\in\D_1).
\end{equation}
\end{lemma}

\begin{proof}
Let $|u|=1-1/k$, and let $\eta$ be an end within $C/k$ of $u$, by \eqref{eq:ac.height}. Since $I(\eta)=\eta$ with angular derivative $2$, \eqref{eq:ac.julia} gives $|\eta-I(u)|^2\le(C/k)(1-|I(u)|^2)\le(C/k)\,2|\eta-I(u)|$. So $|I(u)-u|\le C/k$ on the circle, and on $\D_1$ by the maximum principle.
\end{proof}

\needspace{5\baselineskip}
\begin{lemma}\label{st:ac.embed}
There are absolute constants $a_1\ge6$ and $k_1$ such that the following holds at the center of every satellite component of the main molecule with $k\ge k_1$, for every $a\ge a_1$. In the based disk at every vertex the map $I$ moves every point at distance at most $1$ from $\D_a$ by at most $\frac1{200}$, every deck transformation other than the identity moves every point of $\D_a$ by at least $\frac1{10}$, and $\pi$ is injective on $\D_a$. The images $\pi(\D_a)$ at different vertices are disjoint.
\end{lemma}

\begin{proof}
By \eqref{eq:ac.five} the hyperbolic displacement of $I$ is at most $C/a$ at the points within distance $1$ of $\D_a$, which is at most $\frac1{200}$ if $a_1$ is large. The vertices form a cycle with multiplier $\mu_-$, and $|1-\mu_-^{-k}|\le C/k$ by \eqref{eq:ac.mult}, which is less than $\varepsilon_A$ if $k\ge k_1$. So by \cite[Lemma~10.6(c)]{JasB} every deck transformation other than the identity moves $0$ by more than $\frac12$. Now \cite[Lemma~10.5(b)]{JasB}, with $\Sigma=\D_a$, the union of the radii from $0$, gives the claims; the numbers $\frac1{200}$ and $\frac1{10}$ are those of its hypothesis and its conclusion.
\end{proof}

\subsection{A disk calculation}\label{ssec:ac.calc}
Off the center the inverse lifts are known only on a disk $\D_{A_0}$, and there only through a bound for $I-\mathrm{id}$. The next lemma, which \cref{sec:moving} uses there, shows that they still turn the based disk almost rigidly, by the powers of $\bar\xi$, away from the circle.

\needspace{6\baselineskip}
\begin{lemma}\label{st:ac.calc}
For every $C_\xi\ge1$ there are constants $c_2\in(0,1)$ and $C_3$, depending only on $C_\xi$, with the following property. Let $k\ge2$, $A_0\ge1$, $\varepsilon=A_0/k\le\frac1{32}$, and $L\ge\log(10k)$ with $\varepsilon L\le c_2$. Let $I_{(0)}=\mathrm{id},I_{(1)},\dots,I_{(k)}$ be holomorphic maps of $\D_{A_0}$ into $\D$ with $I_{(j)}(0)=0$, such that $I_{(j)}\circ I_{(j')}=I_{(j+j')}$ as germs at $0$ for $j+j'\le k$, and put $I=I_{(k)}$. Suppose that
\[
|I(u)-u|\le\varepsilon\quad(u\in\D_{A_0}),\qquad|I_{(1)}'(0)-\bar\xi|\le\frac{C_\xi}{k^2} .
\]
Then for all $u\in\D$ with $d=1-|u|\ge C_3\varepsilon L$
\begin{equation}\label{eq:ac.six}
|I_{(j)}(u)-\bar\xi^ju|\le C_3\varepsilon L\quad(0\le j\le k),\qquad|I(u)-I_{(1)}'(0)^ku|\le C_3\varepsilon^2L\,\frac{|u|^2}d .
\end{equation}
\end{lemma}

\begin{proof}
Let $d\ge8\varepsilon$. The Schwarz lemma on $\D_{A_0}$ for $I_{(j)}$, and for the complementary map $I_{(k-j)}$, whose composition with $I_{(j)}$ is $I$ by continuation, and for $(I-\mathrm{id})/\varepsilon$, give
\begin{equation}\label{eq:ac.moduli}
(1-C\varepsilon)|u|\le|I_{(j)}(u)|\le(1+2\varepsilon)|u| .
\end{equation}
Since $|I_{(1)}'(0)^j|$ is within $C/k$ of $1$ for $j\le k$, the logarithm of $I_{(j)}(u)/(I_{(1)}'(0)^ju)$ that vanishes at $0$ has real part $O(\varepsilon)$ for $j\le k$. Its derivative is $O(\varepsilon/d)$ for $d\ge16\varepsilon$, by the gradient estimate for harmonic functions, and radial integration gives $|I_{(j)}(u)-\bar\xi^ju|\le C\varepsilon L$, as $\log(1/d)\le L$ and $|I_{(1)}'(0)^j-\bar\xi^j|\le C/k$.

Let $J=I-\mathrm{id}$, and let $d\ge C\varepsilon L$. The maps $I$ and $I_{(j)}$ commute, as all compositions agree near $0$ and hence on the smaller disk, by the Schwarz lemma and the identity theorem. So
\[
J\bigl(I_{(j)}(u)\bigr)=I_{(j)}\bigl(u+J(u)\bigr)-I_{(j)}(u)=\bar\xi^jJ(u)+O(\varepsilon^2L/d),
\]
by Cauchy's estimate for $I_{(j)}-\bar\xi^j\mathrm{id}$. Since $J'=O(\varepsilon/d)$, we may replace the argument on the left by $\bar\xi^ju$. We multiply by $\xi^j$ and average over $0\le j<k$. The average differs from the mean of $e^{-i\tau}J(e^{i\tau}u)$ over the circle by $O(\varepsilon/(kd))$, by the derivative bound, and that mean is $J'(0)u=(I_{(1)}'(0)^k-1)u$. This gives the second bound in \eqref{eq:ac.six} without the factor $|u|^2$, and the factor follows inside $|u|\le\frac12$ since $I(u)-I_{(1)}'(0)^ku$ has a double zero at $0$.
\end{proof}

\subsection{Radial gain and the arms}\label{ssec:ac.gain}

\needspace{5\baselineskip}
\begin{lemma}\label{st:ac.gain}
\begin{enumerate}
\item For every $a\ge1$ there is a number $\varpi_a>0$, depending only on $a$, such that at the center of every satellite component of the main molecule with $k\ge2a$
\[
d_\D(0,I(u))\le d_\D(0,u)-\varpi_a\qquad\text{for all }u\in\D\text{ with }|u|\ge1-\frac ak .
\]
\item There is an absolute constant $c_3>0$ such that at every such center $|I(u)|\le(1-c_3/k)|u|$ for $u\in\D_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $|u|=1-a/k$, and first let $u=(1-a/k)\eta$ for an end $\eta$. The points $u_j=I_-^j(u)$, $0\le j<k$, have deficit at least $a/k$, by the Schwarz lemma, and lie within $4a/k$ of the corresponding ends, by \eqref{eq:ac.julia}. By \eqref{eq:ac.height} they form a $Ca/k$-net of the circle. For large $k$ the function
\[
h(u)=\frac{1-I_-(u)/(\bar\xi u)}{1+I_-(u)/(\bar\xi u)}
\]
has positive real part, $|h(0)|\le C/k^2$ and $\operatorname{Re}h(0)\ge1/(Ck^2)$, by \eqref{eq:ac.mult}, and $|h(u_j)|\le C/(ak)$, by \eqref{eq:chart:harnack}. At every point of the circle some Poisson kernel with pole $u_j$ is at least $k/(Ca)$. Integrating the sum of these kernels against the positive measure that represents $\operatorname{Re}h$, of mass $\operatorname{Re}h(0)$, we get $\sum_{j<k}\operatorname{Re}h(u_j)\ge1/(Cak)$. Since $1-|I_-(u_j)/u_j|^2=4\operatorname{Re}h(u_j)/|1+h(u_j)|^2$ and $I(u)/u$ is the product of the ratios $I_-(u_j)/u_j$, the inequality $1-\tau\le e^{-\tau}$ gives $1-|I(u)/u|\ge1/(Cak)$. Every point of the circle $|u|=1-a/k$ is at bounded hyperbolic distance from such a point $u$, so the Schwarz--Pick inequality for $I(u)/u$ gives the bound there with another constant. For bounded $k$ we use $1-|I(u)/u|\ge(1-|\mu_-|^{-k})(1-|u|)/2$ instead. The disk distance formula gives the gain in (a) on the circle, and the Schwarz--Pick inequality extends it outwards. For $a=1$ the maximum principle gives (b).
\end{proof}

\needspace{5\baselineskip}
\begin{lemma}\label{st:ac.ends}
There is an absolute constant $C$ such that the following holds at the center of every satellite component of the main molecule, for every $k\ge2$. Let $\eta_0,\dots,\eta_{k-1}$ be the ends of the lifted arms in the based disk at a vertex, in their cyclic order, as in \textup{\cref{st:ac.order}}. Then
\begin{enumerate}
\item each of the $k$ arcs into which these points divide the unit circle has length between $1/(Ck)$ and $C/k$, and in particular $|\eta_i-\eta_j|\ge1/(Ck)$ for $i\ne j$;
\item the cusp height $y$ of the origin $0$ at each end $\eta_j$ satisfies $1/(Ck)\le y\le C/k$.
\end{enumerate}
\end{lemma}

\begin{proof}
The upper bounds are \eqref{eq:ac.height}. The lower bounds come from an area count in one basin. Let $x_i$ be the point of the lifted arm $\Upsilon$ of $D_i$ (\cref{fig:disk}, p.~\pageref{fig:disk}) over the point of the arm with $b_i=\frac12$, and $Q_i=d_\D(0,x_i)$. For $j\ge0$ let $\ell_{ij}$ be the hyperbolic length of the part of $\Upsilon$ between the internal moduli $2^{-2^{-j}}$ and $2^{-2^{-j-1}}$. Then
\begin{equation}\label{eq:ac.squares}
\sum_{i,j}\ell_{ij}^2\le Cn .
\end{equation}
Indeed, in the coordinate $z$ of the upper half-plane given by $b_i^{-1}(e(z))$ these parts are vertical segments of hyperbolic length $\log2$, and at a point of each the derivative of the map to $X$, from the hyperbolic metric of the half-plane to that of $X$, is at least $\ell_{ij}/\log2$. The ball of radius $1$ about this point has image area at least $\ell_{ij}^2/C$, by lifting to the disk, centering both coordinates and the mean value inequality for the squared derivative. These balls have bounded overlap, by their dyadic heights, and lie in $|\operatorname{Re}z|<\frac12$. The basins are disjoint and the area of $X$ is $2\pi(n-1)$.

If $Q_i>\log(2k-1)$, then at most $1+C(Q_i-\log(2k-1))$ steps of $I$ lead into $\overline{\D_1}$, by \cref{st:ac.gain}(a), since $I$ takes each part to the next. By the Cauchy--Schwarz inequality, $(Q_i-\log(2k-1))^2\le(1+C(Q_i-\log(2k-1)))\sum_j\ell_{ij}^2$. We choose $i$ with $\sum_j\ell_{ij}^2\le C$, by \eqref{eq:ac.squares}. Then $Q_i\le\log k+C$, so the cusp height of $0$ at the end of $\Upsilon$ is at least $1/(Ck)$, since at $x_i$, where $|b_i|=\frac12$, the cusp height lies between absolute positive bounds, by Koebe's theorem and the Schwarz lemma for $\iota_i$. By \cref{st:ac.steps} all heights, and hence by the horoball bound all gaps, are at least $1/(Ck)$.
\end{proof}

\needspace{5\baselineskip}
\begin{lemma}\label{st:ac.arms}
There is an absolute constant $C$ with the following properties at the center of every satellite component of the main molecule, for every $k\ge2$. Let $\Upsilon$ be the lift of the arm of $D_i$ to the based disk at its vertex, let $\eta_j$ be its end, and let $x_i$ be the point of $\Upsilon$ over the point of the arm with $b_i=\frac12$.
\begin{enumerate}
\item The deficit $1-|x_i|$ and the distance $|x_i-\eta_j|$ lie between $1/(Ck)$ and $C/k$, and $|d_\D(0,x_i)-\log k|\le C$.
\item For all points $u$ of $\Upsilon$, from $0$ to its end, $|u-\eta_j|\le C(1-|u|)$.
\item The part of $\Upsilon$ from $0$ to $x_i$ has length at most $C\log(10k)$.
\item At the points of the arm of $D_i$ with $\frac12\le b_i\le1$, and at all points with $|b_i|=\frac12$, the injectivity radius of $X$ is at least $1/C$. The circle $|b_i|=\frac12$ has $X$-length at most $2\pi/\log2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (b) In the half-plane model at $\eta_j$ we put the origin at $iy$. At internal modulus $e^{-2\pi s}$ the point $z(s)$ of the arm satisfies $\operatorname{Im}z(s)\ge s$ and $z(s)=is+\tau_0+O(e^{-2\pi s})$ for $s\ge\log2/(2\pi)$, with a constant $\tau_0$, by the Schwarz lemma and the distortion of $\iota_i$, using the analytic logarithm of $\iota_i(b)/(b\iota_i'(0))$; $\tau_0$ includes a possible translation. In this coordinate the inverse lift $I$ that fixes the end is $z\mapsto z/2+h_1(e(z/2))$, by local inversion at the cusp and continuation of the difference, which has period $2$. The function $h_1$ is holomorphic at $0$ and has nonnegative imaginary part, by \eqref{eq:ac.julia}. At $e(iy/2)$ its value is $iy/2$, so $|h_1(0)|\le\frac y2(1+e^{-\pi y})/(1-e^{-\pi y})\le C$. Since $I$ maps $z(s)$ to $z(s/2)$, we get $\tau_0=2h_1(0)$. With \cref{st:ac.ends}(b), the Cayley formula $u=\eta_j(z-iy)/(z+iy)$ now gives (a), and (b) for the points of $\Upsilon$ beyond $x_i$.

The parts of the arm between the point with $b_i=\frac12$ and the vertex, between the moduli $2^{-2^{-j}}$ and $2^{-2^{-j-1}}$, have $X$-length at most $\log2$ each, by comparison with the punctured basin, and $I$ maps each of their lifts onto the next. For large $k$, after a bounded number of them we are in the embedded disk $\D_{a_1}$, by \cref{st:ac.gain}(a); up to there the bound (b) persists, by bounded distance. Afterwards each step of $I$ moves points by at most $C/k$ and adds at least $1/(Ck)$ to the deficit while $|u|\ge\frac12$, by \cref{st:ac.five,st:ac.gain}(b), which proves (b). For bounded $k$, $d_\D(0,x_i)$ is bounded, and so are the distances along the following parts, by the Schwarz lemma.

(d) These arguments and \cref{st:ac.spacing}(d) show that the injectivity radius is at least $1/C$ along the arm from modulus $\frac12$ to the vertex; for the inner part we use $\D_{a_1}$ and \cref{st:ac.embed}. The circle $|b_i|=\frac12$ has length $2\pi/\log2$ in the metric of the punctured disk $D_i\setminus\{w_i\}\subset X$.

(c) For large $k$ we start at a part of $\Upsilon$ that lies in $\D_a$ for a large fixed $a$, reached after a bounded number of parts. Its hyperbolic length is at most $\log2$, by comparison with the punctured basin, and along it the deficit is $O(1/k)$, by (a) and the bounded distance from $x_i$; as the Euclidean line element is at most the deficit times the hyperbolic one, the Euclidean length of this part is $O(1/k)$. Until $I^j$ enters $|u|<\frac12$ we have $|J(u)|\asymp1/k$ for $J=I-\mathrm{id}$, by \eqref{eq:ac.five} and \cref{st:ac.gain}. Taylor's formula gives
\[
\frac{J(I(u))}{J(u)}=I'(u)+O\bigl((kd)^{-2}\bigr),\qquad d=1-|u|,
\]
since $J''=O(1/(kd^2))$ on the step; the quotient is bounded below also on the step that crosses $|u|=\frac12$, since $|I(u)|\ge\frac13$. At step $j$ from this part $kd\ge a+j/C$, so the relative errors are summable, and for $u_j=I^j(u)$ up to and including the crossing
\[
|(I^j)'(u)|\le\frac{|J(u_j)|}{|J(u)|}\exp\Bigl(C\sum_{i<j}(a+i/C)^{-2}\Bigr)\le C .
\]
Converting these line elements back to hyperbolic length costs a factor $Ck/(a+j/C)$, for at most $Ck$ steps. Once inside $|u|\le\frac12$ the hyperbolic derivative of $I$ is at most $1-1/(Ck)$. By the Schwarz--Pick inequality for $g=I(u)/u$, at $r=|u|\le\frac12$ the hyperbolic derivative of $ug$ is at most $((1-r^2)|g|+r(1-|g|^2))/(1-r^2|g|^2)$, whose deficit from $1$ is $(1-r)(1-|g|)/(1+r|g|)\ge1/(Ck)$, by \cref{st:ac.gain}(b). So each line element of the starting part contributes to the rest at most
\[
\sum_{0\le j\le Ck}\frac{Ck}{a+j/C}+Ck\le Ck\log(10k)
\]
times its Euclidean size: the sum covers the steps up to and including the crossing of $|u|=\frac12$, and the term $Ck$ the steps inside $|u|\le\frac12$, by the geometric series. As the starting part has Euclidean length $O(1/k)$, integration gives (c). For bounded $k$ we use the same derivative inequality on a fixed compact disk that contains all the parts.
\end{proof}
\section{Moving the inverse disks}\label{sec:moving}

To carry the loop from the center of $H$ to the parameters near a point $\zeta\ne1$ of the unit circle we need, for large $k$, neighborhoods of the vertices on which the branch of $F^{-1}$ that fixes a vertex is defined and contracts, and which a quasiconformal motion over a step of the parameter (\cref{ssec:mv.steps}) moves by a controlled amount. The images of the disks $\D_a$ of the based disks are such neighborhoods (\cref{st:mv.disks}). Each step multiplies the bound for the inverse lifts by $CL$ (\cref{st:mv.step}), and few steps are needed: the parameters used stay at distance at least $1/(4p)$ from $1$, and as the parameter set is a punctured disk near $1$, their hyperbolic distance from $0$ in it is $O(1+\log L)$.

In this section and up to \cref{sec:records}, $p\ge2$ is an integer that is at least every denominator of the chain of $H$; in particular $k\le p$. In \cref{sec:records}, $p=q_j$. We put
\[
L=\log(10p),\qquad B=\exp\bigl(\sqrt L\bigr),
\]
with natural logarithms. All estimates are measured against $p$. The loss of a power of $L$ at each of $O(1+\log L)$ steps gives the factor $\exp(C(1+\log L)^2)$, at most a power of $B$, and the loop of \cref{sec:count}, built from paths that end within $C\sqrt L$ of the lifted arm, has length a power of $B$; so the bounds at the center and for the inverse lifts are powers of $B$. Near the circle the number $\delta\le|1-\zeta|$ of \cref{ssec:mv.param} enters, and the bounds there are powers of $B+1/\delta$. The disks $\D_a$ used here are empty unless $k$ is at least such a power; for smaller $k$, \cref{sec:transport} uses round disks about the vertex instead.

\subsection{Parameters}\label{ssec:mv.param}
Fix $\zeta$ with $|\zeta|=1$ and $\delta$ with $1/p\le\delta\le1$ and $|1-\zeta|\ge\delta$, and put $B_\delta=B+1/\delta$. \phantomsection\label{gl:c9}Let $c_4=\min(c_V/2,\varepsilon_F/4)$, with the constants of \cref{st:vx.parent,st:fin.orbit}, and
\[
\mathcal P=\{\mu:0<|\mu|<1+c_4,\ \mu\ne1\} .
\]
On $\mathcal P$ the cycle $W$ of \cref{st:fin.orbit}(c), the vertices $\VV$ and the points $z_1,\dots,z_n$ are defined, depend holomorphically on $\mu$ and are pairwise disjoint, by \cref{st:fin.orbit} with $j=2$, \cref{st:vx.parent}(a) and the fact that $W$ and $\VV$ have the different periods $n$ and $n_-$. Along paths in $\mathcal P$ we continue the labels of \cref{sec:vertices}, and we write $X=X(\mu)=\C\setminus W(\mu)$. For $\mu\in\mathcal P\cup\{0\}$ the based disk at a vertex $\alpha$ is a universal covering $\pi_\alpha\colon\D\to X(\mu)$ with $\pi_\alpha(0)=\alpha(\mu)$.

There is \phantomsection\label{gl:c8}an absolute constant $c_5\in(0,c_4/2]$ such that on
\[
\Pi=\Pi(\zeta,\delta)=\{\mu\in\D:|1-\mu|\ge\delta/4\}\cup D(\zeta,c_5\delta^2)
\]
we have
\begin{equation}\label{eq:mv.contract}
1-|\mu_-(\mu)|^{-k}\ge\frac{c_5\delta^2}k\qquad(\mu\in\Pi).
\end{equation}
Indeed $|\mu_-|^{-k}=\exp(-\operatorname{Re}Z/k)$, and for $|\mu|\le1$ we have
\[
2(1-\operatorname{Re}\mu)=1-|\mu|^2+|1-\mu|^2\ge|1-\mu|^2,
\]
so \eqref{eq:vx.four} gives $\operatorname{Re}Z\ge\frac12c_V|1-\mu|^2$. On the part of $D(\zeta,c_5\delta^2)$ outside $\D$ we use the bound for $Z'$ that follows from \eqref{eq:vx.four} by Cauchy's estimate, starting at $\zeta$, where $\operatorname{Re}Z\ge\frac12c_V\delta^2$; this is why the radius is of order $\delta^2$.

\subsection{Steps and marked motions}\label{ssec:mv.steps}
Let \phantomsection\label{gl:r-star}$r_*\in(0,\frac12]$ be an absolute constant, fixed in the proof of \cref{st:mv.step}. \phantomsection\label{gl:step}A \emph{step} is a holomorphic map $\varphi\colon\D\to\mathcal P$ with a point $s_1$, $|s_1|\le\frac12$; it goes from $\varphi(0)$ to $\varphi(s_1)$. \phantomsection\label{gl:half-disk}We call the images of $|s|<\frac12$ and of $|s|<\frac14$ under a step its \emph{half disk} and its \emph{quarter disk}. \phantomsection\label{gl:initial-step}We also admit the \emph{initial step} $\varphi(s)=r_*s$ from $0$ to $r_*s_1$, although $0\notin\mathcal P$. The labels continue over each step. \phantomsection\label{gl:marked-motion}A \emph{marked motion} over a step is a holomorphic motion $\mathcal M_s$, $s\in\D$, of the sphere with $\mathcal M_0=\mathrm{id}$ and $\mathcal M_s(\infty)=\infty$ that carries each point of $W$ and of $\VV$ at $\varphi(0)$ to the point with the same label at $\varphi(s)$. The motion of $W\cup\VV\cup\{\infty\}$ extends to the sphere \cite{Slo91}, with dilatation at most $(1+|s|)/(1-|s|)$ \cite[Theorem~1]{BR86}; for an initial step we restrict the extension over $\mu\in\D$ to $\mu=r_*s$. So $\mathcal M_{s_1}$ is $3$-quasiconformal. \phantomsection\label{gl:lift-motion}Its \emph{lift} at a vertex $\alpha$ is the homeomorphism $h$ of $\D$ with $h(0)=0$ and $\pi_{\alpha(s_1)}\circ h=\mathcal M_{s_1}\circ\pi_\alpha$, from the based disk at $\alpha$ to that at $\alpha(s_1)$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:mv.lifts}
There is an absolute constant $C$ with the following properties.
\begin{enumerate}
\item Every $3$-quasiconformal homeomorphism $h$ of $\D$ satisfies
\[
d_\D\bigl(h(u),h(v)\bigr)\le C\bigl(1+d_\D(u,v)\bigr).
\]
\item If $h$ and $h'$ are the lifts at the same vertex of two marked motions over the same step, then $d_\D(h(u),h'(u))\le C$ for all $u\in\D$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Normalized by disk automorphisms, these maps form a compact family, so they move the hyperbolic ball of radius $1$ about a point into the ball of radius $C$ about its image; we subdivide geodesics into pieces of length at most $1$.

(b) The relative map $\mathcal M'^{-1}_{s_1}\circ\mathcal M_{s_1}$ of the two motions, $\mathcal M$ with the lift $h$ and $\mathcal M'$ with the lift $h'$, is isotopic to the identity through maps that fix $W\cup\VV\cup\{\infty\}$, so its lift $\hat r$ at $\alpha$ commutes with the deck transformations, by continuity. Hence $\hat r$ fixes every parabolic fixed point on the circle, and these are dense. Indeed we choose disjoint cusp disks at the finitely many punctures. A geodesic radius either stays from some point on in a lift of one of them, a horoball, and lands at its end, or returns arbitrarily late to the complement of these horoballs, which is compact downstairs. In the second case deck transformations $g_m$ move $0$ to within bounded distance of points $u_m$ of the radius that tend to its end; after a subsequence the $g_m$ converge to the end outside one exceptional point of the circle, by the formula for disk automorphisms, and we apply this to a parabolic fixed point other than the exceptional one. The normalized $9$-quasiconformal homeomorphisms of $\overline\D$ that are the identity on the circle form a compact family, also after conjugation by disk automorphisms. So $d_\D(\hat r(u),u)\le C$, and (a) gives the claim, since $h=h'\circ\hat r$.
\end{proof}

\subsection{Bounds for the inverse lifts}\label{ssec:mv.scales}
Let $\mu\in\mathcal P\cup\{0\}$ and $A_0\ge1$. \phantomsection\label{gl:scale}We say that the \emph{bound $A_0$ holds at $\mu$} if at every vertex $\alpha$ the map $\pi_\alpha$ is injective on $\D_{A_0}$, the images $\pi_\alpha(\D_{A_0})$ at different vertices are disjoint and contain none of the points $z_1,\dots,z_n$, and $|I(u)-u|\le A_0/k$ on $\D_{A_0}$. Here the inverse lifts are defined as follows. The set $O_\alpha=\pi_\alpha(\D_{A_0})$ contains no critical value of $f^j$ for $j\le n$, so for every vertex $\alpha'$ with $f^j(\alpha')=\alpha$ the branch of $f^{-j}$ on $O_\alpha$ that takes $\alpha$ to $\alpha'$ exists; its image avoids $W$, since $f^j(W)=W$, and it lifts to the \emph{inverse lift} $I_j\colon\D_{A_0}\to\D$ with $I_j(0)=0$. We put $I_-=I_{n_-}$ and $I=I_n$; they compose as germs at $0$. By \cref{st:ac.embed,st:ac.five}, \phantomsection\label{gl:Ac}the bound $A_c=\max(a_1,C_2)$ holds at $\mu=0$ if $k\ge k_1$. A bound $A_0\ge k$ is void, as $\D_{A_0}$ is then empty, so the factor $CL$ that each step costs (\cref{st:mv.step}(b)) is never paid along a long path: at each parameter of $\Pi$ a bound is obtained afresh from $0$ (\cref{st:mv.disks}(c)).

\needspace{5\baselineskip}
\begin{lemma}\label{st:mv.step}
There are absolute constants $Q_0$, $C$ and $C'$ with the following properties. Let the bound $A_0$ hold at the starting point $\mu_0$ of a step, where $A_0\ge A_c$ and $k\ge C'LA_0$, and let $b=Q_0LA_0/k$.
\begin{enumerate}
\item There is a number $r$ with $e^{-r}/C\le b\le Ce^{-r}$ such that for every marked motion over the step the lift $h$ at every vertex maps the circle $\{|u|=1-b\}$ into $\{r-C\le d_\D(0,\cdot)\le r+C\}$.
\item The bound $CLA_0$ holds at the end $\mu_1=\varphi(s_1)$ of the step.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $O_0$ be the union of the sets $\pi_\alpha(\D_{A_0})$ at $\mu_0$, and $\varepsilon=A_0/k$.

\emph{The moved disks avoid the critical values.} If the step is not initial, we let $\mathcal M$ be the extension of the motion of $W\cup\VV\cup\{z_1,\dots,z_n\}\cup\{\infty\}$; then $\mathcal M_s(O_0)$ contains none of the points $z_1,\dots,z_n$ at $\varphi(s)$. For an initial step these points coincide with $W$ at $0$, and we use the motion $\tilde{\mathcal M}_\mu$ of $W\cup\VV\cup\{\infty\}$ over $\mu\in\D$, writing $\mathcal M_s=\tilde{\mathcal M}_{r_*s}$. Let $\sigma_i(\mu)$ be the distance from $w_i$ to the other points of $W$ at $\mu$, so that $\sigma_i(0)=\sigma_i$. At $\mu$ the point $z_i$ has internal modulus at most $|\mu|$ in $D_i$, so $|z_i-w_i|\le16|\mu|\sigma_i(\mu)$, by Koebe's theorem and $\lambda_i\le4\sigma_i$, which holds at every parameter of $H$ by the quarter theorem. We normalize $\tilde{\mathcal M}_\mu$ by $w_i$, by the point $w_{i'}$ of $W$ nearest to $w_i$ at $\mu=0$, and by $\infty$. Since $|w_{i'}-w_i|\ge\sigma_i(\mu)$ at $\mu$, the point $z_i$ has distance at most $16|\mu|$ from $w_i$ in the normalized coordinate at $\mu$, even if the nearest neighbor of $w_i$ changes along the way. So the compactness of normalized quasiconformal maps shows that $x_i=\tilde{\mathcal M}_\mu^{-1}(z_i)$ satisfies $0<|x_i-w_i|\le\varepsilon_2\sigma_i$ at $\mu=0$, with $\varepsilon_2=e^{-70}$, if $0<|\mu|<r_*$ and $r_*$ is small. The circle about $w_i$ through $x_i$ winds once around $w_i$ and has $X$-length at most $2\pi/\log(1/\varepsilon_2)<\frac1{10}$. So $x_i\notin O_0$, by \cref{st:ac.embed}, and $z_i\notin\tilde{\mathcal M}_\mu(O_0)$; at $\mu=0$ this holds because $z_i=w_i\notin O_0$.

\emph{The lifted motions.} For $j\le n$ the set $\mathcal M_s(O_0)$ contains no critical value of $f^j$ at $\varphi(s)$, so every point of $f^{-j}(O_0)$ continues uniquely, and this is a holomorphic motion. We add $W$ and $\infty$, which it does not meet, since $f^j(W)=W$; the continued vertices are among its points. Let $G^{(j)}$ be the extension, $g_j$ its lift at the vertex $\alpha'$ with $f^j(\alpha')=\alpha$, $h$ the lift of $\mathcal M$ at $\alpha$, and $\tilde I_j$ the inverse lifts at $\mu_1$, which are defined on $h(\D_{A_0})$. Lifting from $0$ we get
\begin{equation}\label{eq:mv.lift}
\tilde I_j\bigl(h(u)\bigr)=g_j\bigl(I_j(u)\bigr)\qquad(u\in\D_{A_0}).
\end{equation}

\emph{The circles.} We control all the moved circles from a point of their union nearest to the origin, by the Schwarz lemma inside that radius, and reach the other vertices by the inverse lifts. Let $b=Q_0L\varepsilon$ with a large absolute $Q_0$, so that \eqref{eq:ac.six} applies at the deficit $b$ and its error $O(\varepsilon L)$ is small against $b$. The images of one point of the circle $\{|u|=1-b\}$ under the inverse lifts $I_j$, $0\le j<n$, come within distance $1$ of every point of these circles at all vertices. Indeed an inverse lift of order less than $n_-$ reaches a given vertex and changes the modulus by $O(\varepsilon)$, as in the proof of \eqref{eq:ac.moduli}, and then the $k$ powers of $I_-$ rotate to within $O(\varepsilon L)$ by \eqref{eq:ac.six}, whose hypotheses hold by \cref{st:vx.parent}; the mesh is $O(1/k)$. Let $r$ be the least distance from $0$ of the images of these circles under the lifts $h$, attained at $h(u)$. It is large if $k/(LA_0)$ is large, by \cref{st:mv.lifts}(a). All the inverse lifts $\tilde I_j$ are defined on the ball of radius $r$ about $0$. Let $v$ be the point one unit closer to $0$ on the radius through $h(u)$. The Schwarz lemma on this ball gives $d_\D(0,\tilde I_j(v))\le r+C$, since the deficit of $\tanh((r-1)/2)/\tanh(r/2)$ is comparable to $e^{-r}$. The point $h^{-1}(v)$ is within bounded distance of $u$, well inside $\D_{A_0}$, so its image under $I_j$ is within bounded distance of $I_j(u)$, by the Schwarz--Pick inequality on $\D_{A_0}$. By the net, \eqref{eq:mv.lift} and \cref{st:mv.lifts}(b) for $g_j$ and $h$, all image circles lie between the distances $r$ and $r+C$ from $0$. Here \cref{st:mv.lifts}(b) is applied at the vertex $\alpha'$ with $f^j(\alpha')=\alpha$. The motion $G^{(j)}$ is a marked motion over the step, since it carries $W$ and the continued vertices to the points with the same labels, so $g_j$ and the lift $h'$ of $\mathcal M$ at $\alpha'$ are lifts at the same vertex, and $d_\D\bigl(h'(I_j(u)),\tilde I_j(h(u))\bigr)=d_\D\bigl(h'(I_j(u)),g_j(I_j(u))\bigr)\le C$. A point of the circle at $\alpha'$ within distance $1$ of $I_j(u)$ is taken by $h'$ to within $C$ of $h'(I_j(u))$, by \cref{st:mv.lifts}(a). The annulus between the circle $\{|u|=1-b\}$ and the unit circle has modulus comparable to $b$, before and after the motion, so $e^{-r}\asymp b$ by comparison with concentric annuli. This is (a), for every marked motion by \cref{st:mv.lifts}(b).

(b) By \eqref{eq:mv.lift} for $j=n$, $\tilde I$ moves the points of the image circles by a bounded distance, so $|\tilde I-\mathrm{id}|\le Cb$ on them and inside them, by the maximum principle. The region inside contains $\D_{A_1}$ with $A_1=CLA_0$, and the sets $\mathcal M_{s_1}(\pi_\alpha(\D_{A_0}))$ are embedded, disjoint and avoid $z_1,\dots,z_n$.
\end{proof}

\subsection{The disks near the circle}\label{ssec:mv.disks}

\needspace{5\baselineskip}
\begin{lemma}\label{st:mv.disks}
There is an absolute constant $C_E\ge1$ such that the following holds for every satellite component $H$ of the main molecule with $k\ge B_\delta^{C_E}$, and every $\zeta$ and $\delta$ as in \cref{ssec:mv.param}.
\begin{enumerate}
\item Let $\mu\in\Pi$ and $a\ge B_\delta^{C_E}$. At every vertex the map $\pi_\alpha$ is injective on $\D_a$, the images $\pi_\alpha(\D_a)$ at different vertices are disjoint and contain none of the points $z_1,\dots,z_n$, and
\begin{equation}\label{eq:mv.gain}
|I(u)|\le\Bigl(1-\frac{c_5\delta^2}{2k}\Bigr)|u|\qquad(u\in\D_a).
\end{equation}
\item For every step from a point of $\Pi$, every marked motion over it, every vertex and every $a\ge1$, the lift $h$ satisfies
\begin{equation}\label{eq:mv.seven}
h\bigl(\D_{(B_\delta a)^{C_E}}\bigr)\subset\D_a,\qquad h^{-1}\bigl(\D_{(B_\delta a)^{C_E}}\bigr)\subset\D_a .
\end{equation}
\item At every point of $\Pi$ some bound $A_0\le B^{C_E}$ holds.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The number of steps.} One initial step and $O(1+\log L)$ further steps reach every $\mu\in\Pi$ from $0$. After the initial step, to a point of modulus $r_*/2$, we use universal coverings of $\mathcal P$ for steps of $\varrho_{\mathcal P}$-length at most $\log3$, which go to points $\varphi(s_1)$ with $|s_1|\le\frac12$. Outside a fixed neighborhood of $1$ and away from $0$ the distances are bounded on a compact set. Near $1$ we integrate the metric of the punctured disk $D(1,c_4/2)\setminus\{1\}$, which is $|d\mu|/(\rho\log(c_4/(2\rho)))$ with $\rho=|\mu-1|$, down to $\rho\ge\delta/4$, which gives the length $O(1+\log\log(4/\delta))=O(1+\log L)$, as $1/\delta\le p$. Points of modulus less than $r_*/2$ are reached by the initial step alone.

\emph{The bounds.} By \cref{st:mv.step}(b), starting from $A_c$, all the bounds $A_0$ that occur are at most $A_c(CL)^{C(1+\log L)}\le\exp(C(1+\log L)^2)\le B^{C}$, if $k\ge B^C$. This is (c).

(a) Let $A_0\le B^C$ be a bound that holds at $\mu$, and $a\ge A_0$. Then $\D_a\subset\D_{A_0}$, which gives the first claims. By \eqref{eq:ac.six} and \eqref{eq:mv.contract},
\[
|I(u)|\le|\mu_-|^{-k}|u|+C\varepsilon^2L\frac{|u|^2}d\le|u|\Bigl(1-\frac{c_5\delta^2}k+\frac{CA_0^2L}{k\cdot kd}\Bigr)
\]
for $d=1-|u|\ge C\varepsilon L$, $\varepsilon=A_0/k$. On $\D_a$ we have $kd\ge a$, so \eqref{eq:mv.gain} holds if $a\ge CA_0^2L/\delta^2$, which is at most $B_\delta^{C_E}$ if $C_E$ is large.

(b) If $(B_\delta a)^{C_E}\ge k$, the disks on the left of \eqref{eq:mv.seven} are empty. Otherwise let $A_0\le B^C$ be a bound that holds at the start of the step, and $b$ and $r$ as in \cref{st:mv.step}(a). Then $\log(1/b)=r+O(1)$ and $kb\le B^C$. The points of $\partial\D_a$ are within $C(1+\log(B_\delta a))$ of the circle $\{|u|=1-b\}$ and of its image under $h$, along radii. By \cref{st:mv.lifts}(a), applied to $h$ and $h^{-1}$, the images of $\partial\D_a$ under $h$ and $h^{-1}$ lie at distance at least $\log k-C(1+\log(B_\delta a))$ from $0$, which is more than $\log(2k/a')$ for $a'=(B_\delta a)^{C_E}$ if $C_E$ is large, and the distance of $\partial\D_{a'}$ from $0$ is at most $\log(2k/a')$. So these images do not meet $\overline{\D_{a'}}$, and the inclusions follow by connectedness, since $h(\D_{a'})$ and $h^{-1}(\D_{a'})$ contain $0$.
\end{proof}
\section{The delay along a chain}\label{sec:critscale}

The shortening in \cref{sec:shortening} compares, at the center of $H$, the hyperbolic metric of the plane without $W$ with that of a domain bounded by an equipotential, and for this the conformal radius of that domain at each point $w_i$ must be close to that of the basin $D_i$. It is, by \eqref{eq:cs.radius}, once the equipotential lies a few turns beyond the delay $\tau_H$ defined below. The delay is $O(\log L)$ along the whole chain, although the period of $H$ is unbounded, since the delay of $H$ is at most that of its parent divided by $k$, plus $C(1+\log\tau_{H^-}+\log L)$ (\cref{st:cs.delay} and its proof).

At a center $c_H$ we put $\Omega_s=\{z:G_c(z)<2^{-s}\}$ for $s>0$, a Jordan domain, and $\lambda_i=\rad(D_i,w_i)$ as in \cref{ssec:ac.spacing}. Let $\upsilon(s)=\log(\rad(\Omega_s,0)/\lambda_0)\ge0$. The map $F$ takes $\Omega_{s+n}$ onto $\Omega_s$ with a double zero at $0$, so the Schwarz lemma and $F(z)=Az^2+\dots$, $|A|=1/\lambda_0$, give $\upsilon(s+n)\le\upsilon(s)/2$. For the other phases the Schwarz lemma for $f^{n-i}\colon\Omega_s\to\Omega_{s-n+i}$, whose derivative at $w_i$ has modulus $\lambda_0/\lambda_i$, gives $\log(\rad(\Omega_s,w_i)/\lambda_i)\le\upsilon(s-n+i)$. \phantomsection\label{gl:delay}The \emph{delay} of $H$ is the least integer $\tau_H\ge4$ with $\upsilon(\tau_Hn)\le\log2$, that is, with $\rad(\Omega_{\tau_Hn},0)\le2\lambda_0$.

\needspace{4\baselineskip}
\begin{lemma}\label{st:cs.delay}
There is an absolute constant $C_T$ with $\tau_H\le C_T\log L$ for every component $H$ in the chain, the main cardioid included.
\end{lemma}

\needspace{4\baselineskip}
\begin{lemma}\label{st:cs.radius}
There is an absolute constant $C$ such that at the center of every component in the chain
\begin{equation}\label{eq:cs.radius}
0\le\log\frac{\rad(\Omega_s,w_i)}{\lambda_i}\le L^C2^{-s/n}\qquad(s/n\ge C\log L).
\end{equation}
\end{lemma}

\begin{proof}[Proof of \cref{st:cs.radius}]
By halving, $\upsilon(s)\le2^{\tau_H+1}2^{-s/n}\log2$ for $s\ge\tau_Hn$, and $2^{\tau_H}\le L^{C}$ by \cref{st:cs.delay}.
\end{proof}

\subsection{The first return along the chart}\label{ssec:cs.ratio}
On the chart of $H$ let $V_H(\mu)=z_n/\mu$, at the parameter $\psi_H(\mu)$; the proof of \cref{st:cs.delay} measures a point of fixed depth against it, and \eqref{eq:cs.ratio} carries this measure across the common root of $H^-$ and $H$. It extends to $\mu=0$ with the value $1/(2A)$: near the center the attracting point $w_0$ of $F$ satisfies $z_n=w_0+O(w_0^2)$ and $\mu=2(A+o(1))w_0$. For the main cardioid $A=1$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:cs.ratio}
There are absolute constants $\varepsilon_D\in(0,\varepsilon_F/8]$ and $C$ such that for every satellite component $H$ of the main molecule the function $V_H/z_{n_-}$ is holomorphic without zeros on $D(0,1+2\varepsilon_D)$, and
\begin{equation}\label{eq:cs.ratio}
k^{-C}\le\Bigl|\frac{V_H(\mu)}{z_{n_-}}\Bigr|\le C\qquad(|\mu|<1+\varepsilon_D),
\end{equation}
where $z_{n_-}$ is taken at the parameter $\psi_H(\mu)$.
\end{lemma}

\begin{proof}
By \cref{st:fin.orbit} the function $z_n/z_{n_-}$ omits $1$ and vanishes only at $\mu=0$, where its zero is simple. The branch of $\log(1-z_n/z_{n_-})$ that vanishes at $0$ omits $\pm2\pi i$, so it is bounded on a slightly smaller disk by the Schwarz--Pick inequality, and division by $\mu$ gives the upper bound.

For the lower bound at the center we take the parameter at which the multiplier $\mu_-$ of the vertices is $(1-\epsilon'/k^2)\xi$, for a fixed small $\epsilon'>0$ with $2\epsilon'<\min(r_1,\varepsilon_D)$. By \cref{st:vx.parent}(b) and Rouché's theorem the equation $Z(\mu)=k^2\log(1-\epsilon'/k^2)$ has exactly one solution $\mu$ in $D(1,2\epsilon')$, and $\psi_H(\mu)=\psi_{H^-}((1-\epsilon'/k^2)\xi)$ by \eqref{eq:chart:parent}, so this is the parameter; it lies well inside the disk $D(0,1+2\varepsilon_D)$ used below. In the critical basin of this cycle the critical modulus $x$ satisfies $1-x\ge1/(Ck)$, and all positive returns of $0$ to this basin have modulus at most $x^2$. Their pseudohyperbolic distances from the critical point lie between $(x-x^2)/(1-x^3)\ge1/C$ and $(x+x^2)/(1+x^3)\le1-1/(Ck^2)$, and the other phases lie outside the basin. So with the conformal radius $\rho_0$ of this basin at $0$ we have $|z_{n_-}|\le Ck^4\rho_0$ and $|z_i|\ge\rho_0/C$ for $1\le i<n$. We transport the ratios $z_i/z_{n_-}$, $i\ne n_-$, which omit $0$ and $1$ on the extended disk, to the center by \eqref{eq:cy.omit}, after the last crossing of $|z_i/z_{n_-}|=1$ if necessary. This gives $\sigma_0\ge k^{-C}|z_{n_-}|$ at the center, and hence the lower bound there by \cref{st:ac.spacing}(a), as $|V_H(0)|=\lambda_0/2$. For a constant $M$ larger than the upper bound the harmonic function $\log|Mz_{n_-}/V_H|$ is positive, and at the center it is at most $C\log k$ (recall $k\ge2$). By Harnack's inequality it is at most $C\log k$ on a smaller disk, which gives \eqref{eq:cs.ratio}.
\end{proof}

\subsection{The delay}\label{ssec:cs.delay}
\begin{proof}[Proof of \cref{st:cs.delay}]
Let $H$ be a satellite component with parent $H^-$, and $\tau_-=\tau_{H^-}$. At the center of $H^-$ we choose an exterior point $y$ at depth $\tau_-n_-$, that is $G(y)=2^{-\tau_-n_-}$, with $|y|\le2\lambda_0(H^-)$, which exists since the distance from $0$ to $\partial\Omega_{\tau_-n_-}$ is at most its conformal radius. We move $y$ with fixed B\"ottcher coordinates over both charts, up to the radius $1+\varepsilon_F/(\tau_-+2)^2$. By \cref{st:fin.orbit} with $j=\tau_-+2$ the point $y$ lies above $0$ and above the first return, $z_{n_-}$ or $z_n$. So on either chart $g(\mu)=y/V(\mu)$ omits $0$ and the value $\mu$.

The quantities $1+|\log|g||$ at the center and at a point of the unit circle are comparable within the factor $C\tau_-^C$. Indeed the branch of $\log(1-\mu/g)$ that vanishes at $0$ omits $\pm2\pi i$, which bounds $\mu/g$ on $|\mu|\le\frac34$ and $1/g$ by division. Then we use Harnack's inequality for $\log|Cg|$ up to the radius $\frac12$, and \eqref{eq:cy.omit} for $g/\mu$ on the punctured disk, along a radius of hyperbolic length $O(1+\log\tau_-)$.

At the center of $H^-$ we have $1/C\le|g(0)|\le4$. This bound transfers to the common root $\psi_{H^-}(\xi)=\psi_H(1)$, changes there in logarithm by $O(\log(2k))$ by \eqref{eq:cs.ratio}, and transfers to the center of $H$. By Koebe's theorem $\upsilon(\tau_-n_-)\le C\tau_-^C\log(2k)$, and halving gives
\[
\tau_H\le\frac{\tau_-}k+C(1+\log\tau_-+\log L)\le\frac{3\tau_-}4+C\log L .
\]
Starting from $\tau_H=4$ for the main cardioid, where $\upsilon(s)=2^{-s}$, induction along the chain proves the lemma.
\end{proof}
\section{Shortening paths at a center}\label{sec:shortening}

The loop is built at the center of $H$ around a domain bounded by arcs of external rays and of an equipotential, and to bound its length we must know how these rays wind among the points of $W$ before they land. We measure this by the length of a path that joins a ray to the internal ray with the same landing point (\cref{st:sp.pair}). If these lengths are at most $K\ge2$ at the depths of an interval, then they are at most $C(L+\sqrt K)$ on the part of the interval that begins $O(\log K+\log L)$ turns later (\cref{st:sp.replace}); for $K$ of the order of $L$, as in \cref{sec:changing,sec:count}, these turns and their cost in the bound \eqref{eq:sp.short} below are small against $\sqrt K$. The bound comes from area, as in \cref{sec:atcenter}: lifted to the based disk at a vertex, neighborhoods of the paths in the $n$ basins have projections of bounded multiplicity, and a path of length at most $K$ that ends at distance $\log k+\Lambda$ from $0$ needs an area of the order of $\Lambda^2/K$ (\cref{st:sp.short}).

\subsection{Pairs}\label{ssec:sp.setting}
In this section $c=c_H$, with the notation of \cref{sec:atcenter}, and heights and depths are as in \cref{ssec:length:return}.

\needspace{4\baselineskip}
\begin{definition}\label{st:sp.pair}
A \emph{pair} $(i,\varphi,\vartheta)$ consists of an internal angle $\varphi\ne0$ of $D_i$ that is periodic under doubling and an external angle $\vartheta$, such that the internal ray of angle $\varphi$ in $D_i$ and the external ray of angle $\vartheta$ land at the same point.

The \emph{path} of the pair at depth $d\ge0$ follows the internal ray from internal modulus $\frac12$ to the common landing point and then the external ray to the point of depth $d$.

A path in $X$ is \emph{admissible} if all its points have height at most $1$, and internal modulus at least $\frac12$ whenever they lie in one of the basins $D_0,\dots,D_{n-1}$. The \emph{length $l(d)$ of the pair at depth $d$} is the infimum of the $X$-lengths of the admissible paths that are homotopic in $X$, with fixed endpoints, to the path of the pair at depth $d$. The homotopy need not pass through admissible paths.
\end{definition}

Unlike $\mathcal L$ (\cref{st:le.def}) and McMullen's lengths \cite[\S9.1]{McM94}, which are lengths of closed curves, the length of a pair is that of a path with fixed ends.

The landing point of the internal ray is a repelling periodic point, by \cref{st:vx.basins}(c) and \cref{st:vx.order}(d), and the external rays that land there are periodic \cite[18.2]{Mil90}, \cite[2.3]{Mil00}. If $\varphi\ne0$ is periodic, then $(i,\varphi,\vartheta)$ is a pair for each of these angles $\vartheta$. \phantomsection\label{gl:image-pair}The \emph{image} of a pair under $F^\tau$ is $(i,2^\tau\varphi,2^{n\tau}\vartheta)$, and its image under $f$ is $(i+1,\varphi',2\vartheta)$, with $\varphi'=2\varphi$ if $i=0$ and $\varphi'=\varphi$ otherwise; for $d\ge1$ the map $f$ takes the path of a pair at depth $d$ onto the path of its image at depth $d-1$, from internal modulus $\frac14$ or $\frac12$.

\needspace{4\baselineskip}
\begin{definition}\label{st:sp.join}
Let $(i,\varphi,\vartheta)$ be a pair, $\alpha$ the vertex of $D_i$, and $\hat\varphi\in(-\frac12,\frac12)$ the representative of $\varphi$. The \emph{join} of the pair is the path that follows the arm of $D_i$ from $\alpha$ to internal modulus $\frac12$ and then winds around $w_i$ by $\hat\varphi$ on the circle $|b_i|=\frac12$, from angle $0$ to angle $\varphi$. The \emph{lifted path} of the pair at depth $d$ is the lift to the based disk at $\alpha$, starting at $0$, of the join followed by the path of the pair at depth $d$.
\end{definition}

For a basin $D_i$ with vertex $\alpha$ let $\eta(D_i)$ be the end of its lifted arm in the based disk at $\alpha$, one of the ends $\eta_j$ of \cref{st:ac.order}; \cref{fig:disk}, p.~\pageref{fig:disk}, shows these objects for $D_1$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:sp.cone}
Let $\alpha$ be a vertex, and let $D_i$ be a basin with vertex $\alpha$.
\begin{enumerate}
\item Let $u$ be a point of the lifted path of a pair in $D_i$, at any depth $d\ge0$. Then
\begin{equation}\label{eq:sp.cone}
|u-\eta(D_i)|\le C\Bigl(\frac1k+1-|u|\Bigr).
\end{equation}
\item Let an external ray that lands at $\alpha$ be adjacent to the arm of $D_i$ in the cyclic order around $\alpha$, and let $u$ be a point of the lift of this ray that starts at $0$. Then \eqref{eq:sp.cone} holds.
\item Choose one pair in each of the $k$ basins with vertex $\alpha$, and a point on the lifted path of each. An arc of length $1/k$ of the unit circle contains the directions $u/|u|$ of at most $C$ of the chosen points $u$ with $1-|u|\le1/k$. The same holds if one point is chosen on the lift, starting at $0$, of each of the $k$ external rays that land at $\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
After it leaves the arm, the lifted path meets no lifted arm, since its projection meets no arm, so it stays in one of the two sectors of $\D$ adjacent to the lifted arm of $D_i$; the same holds for the lifted ray in (b). Let $u$ be a point there. The radius from $u$ outwards meets a bounding arm, or the arc of the circle between their ends, and \cref{st:ac.arms}(b) or \cref{st:ac.ends}(a) gives (a) and (b). In (c) the chosen points with deficit at most $1/k$ lie within $C/k$ of the ends of their own arms, which are $1/(Ck)$ apart.
\end{proof}

\subsection{Shortening}\label{ssec:sp.short}

\needspace{5\baselineskip}
\begin{lemma}\label{st:sp.jordan}
Let $\gamma$ be a closed curve in the plane made of finitely many smooth arcs, whose self-intersections are finitely many transverse double points, none at an end of an arc. Splitting $\gamma$ at its double points, one at a time, gives finitely many Jordan curves $\gamma_1,\dots,\gamma_m$ made of arcs of $\gamma$, whose lengths add up to that of $\gamma$, in any conformal metric. Let $E\subset\C$ be disjoint from $\gamma$.
\begin{enumerate}
\item If no $\gamma_j$ has a point of $E$ inside, then $\gamma$ is null-homotopic in $\C\setminus E$.
\item The winding number of $\gamma$ about each point of $E$ is the sum of those of the $\gamma_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
At a double point $x$ the curve $\gamma$, as a loop based at $x$, is the product of the two loops into which $x$ splits it, and each of them has fewer double points. By induction $\gamma$ is homotopic in $\C\setminus E$ to a product of conjugates of the curves $\gamma_j$ by paths along $\gamma$. This gives (b), and also (a), since a Jordan curve with no point of $E$ inside is null-homotopic in its closed inside, a closed disk in $\C\setminus E$ by Schoenflies' theorem.
\end{proof}

A closed curve with winding number zero about every point of $E$ need not be null-homotopic in $\C\setminus E$ once $E$ has two points (a commutator of loops about two of them is not).

\needspace{5\baselineskip}
\begin{lemma}\label{st:sp.area}
There is an absolute constant $C$ such that for every open connected set $U\subset\D$ of finite hyperbolic area and all $u,u'\in U$
\begin{equation}\label{eq:sp.area}
d_\D(u,u')^2\le C\area(U)\,d_U(u,u') .
\end{equation}
\end{lemma}

\begin{proof}
We use coordinates $(x,y)$ along the geodesic through $u$ and $u'$, with $y$ the signed distance from it, so the metric is $dy^2+\cosh^2y\,dx^2$. Let $U_x$ be the set of $y$ with $(x,y)\in U$, and $m(x)=\int_{U_x}\cosh y\,dy$ the slice density; its integral over $x$ is $\area(U)$. At each point of $U$ the density of $U$ is at least $1/(Cm(x))$ times that of $\D$. For $m(x)\ge1$ this holds by inclusion. Otherwise the interval of the perpendicular geodesic through the point that lies in $U$ has length at most $m(x)$, and its two ends are missing from $U$. A disk isometry moves them to $0$ and a point $h\le m(x)$, and the density of $\C\setminus\{0,h\}$ on $(0,h)$ is at least $1/(Ch)$, by \cite[Lemma~2.1]{JasB} and scaling. Now let a path in $U$ join $u$ to $u'$. Its $U$-length is at least $\frac1C\int|dx|/m(x)$, as the length element of $\D$ is at least $|dx|$, and its coordinate $x$ runs over the interval between those of $u$ and $u'$, of length $d_\D(u,u')$. The Cauchy--Schwarz inequality on this interval gives
\[
d_\D(u,u')^2\le\int\frac{dx}{m(x)}\int m(x)\,dx\le C\,d_{U}(u,u')\area(U).
\]
\end{proof}

\needspace{5\baselineskip}
\begin{lemma}\label{st:sp.short}
There are absolute constants $C_4$ and $C_5\ge2$ with the following property. Let $K\ge2$, let $\tau\ge C_5(\log(2K)+\log L)$ be an integer, and $a=\tau n$. For every $i$, $0\le i<n$, let a pair $P_i$ in $D_i$ and a depth $d_i\ge a$ be given, such that the image of $P_i$ under $F^\tau$ has length at most $K$ at depth $d_i-a$. Then the end $u_i$ of the lifted path of $P_i$ at depth $d_i$ satisfies
\begin{equation}\label{eq:sp.short}
d_{\D}(0,u_i)\le\log k+C_4\bigl(1+\tau+\sqrt K\bigr)
\end{equation}
for at least one $i$.
\end{lemma}

\begin{proof}
We argue by contradiction. The short path given for the image of $P_i$ is pulled back by $F^\tau$ to a path $\tilde\omega_i$ whose lift ends at $u_i$, and its unit neighborhood is lifted to the based disk. The parts up to \emph{Agreement} show that these neighborhoods lie far from $W$, so that they lift, and that two lifts at a common point agree, so that their projections have bounded multiplicity; if every $u_i$ were far from $0$, \cref{st:sp.area} would give each lifted neighborhood a large area, against the total area $2\pi(n-1)$ of $X$.

\emph{The pulled-back paths.} Let $P_i=(i,\varphi,\vartheta)$. Its image under $F^\tau$ is the pair $(i,2^\tau\varphi,2^{n\tau}\vartheta)$, of length at most $K$ at depth $d_i-a$. So there is an admissible path $\omega_i$ of $X$-length at most $2K$ that is homotopic in $X$, with fixed endpoints, to the path of the image pair at depth $d_i-a$. This path starts at the point of $D_i$ with internal angle $2^\tau\varphi$ and modulus $\frac12$. We pull $\omega_i$ back by the covering $F^\tau\colon X_a\to X$, starting at the point of $D_i$ with internal angle $\varphi$ and modulus $\rho_\tau=2^{-2^{-\tau}}$, which $F^\tau$ maps to this point, as $b_i\circ F=b_i^2$. Let $\tilde\omega_i$ be the resulting path. Its $X_a$-length is at most $2K$, since the covering preserves lengths.

The join, the internal radius from $\frac12$ to $\rho_\tau$ and $\tilde\omega_i$, in this order, lift to the based disk at the vertex of $D_i$ as a path from $0$ to $u_i$. Indeed, the path of the image pair at depth $d_i-a$ lifts by $F^\tau$, from the start of $\tilde\omega_i$, to the internal radius of angle $\varphi$ from $\rho_\tau$ to the landing point followed by the external ray of angle $\vartheta$ to depth $d_i$. The fixed-end homotopy between $\omega_i$ and the path of the image pair lifts to a fixed-end homotopy between $\tilde\omega_i$ and this lift. So the path formed by the three is homotopic in $X$, with fixed endpoints, to the join followed by the path of $P_i$ at depth $d_i$, whose lift from $0$ ends at $u_i$.

The path $\tilde\omega_i$ is admissible, since $F^\tau$ maps it onto the admissible path $\omega_i$. Indeed, under $f$ a point of an immediate basin stays in the cycle of basins with nonincreasing internal modulus, and positive heights increase. So each point of $\tilde\omega_i$ has height at most that of its image under $F^\tau$, and, if it lies in a basin, internal modulus at least that of its image, which lies in the same basin.

\emph{Room for the lifts.} Let $\mathcal N_i$ be the open unit neighborhood of $\tilde\omega_i$ in $X_a$. We bound heights and internal moduli near the paths $\tilde\omega_i$ and $F(\tilde\omega_i)$ in $X_{a-n}$. These paths have $X_{a-n}$-length at most $2K$: the first since the inclusion $X_a\subset X_{a-n}$ contracts, the second since $F\colon X_a\to X_{a-n}$ is a covering. The map $f^{a-n}$ takes them to admissible paths: it takes $F(\tilde\omega_i)$ to $\omega_i$, and $f^{a-n}(\tilde\omega_i)$ is admissible since $F$ maps it to $\omega_i$, by the argument above.

The points within $X$-distance $2$ of an admissible path have height at most $C$, and internal moduli at least $e^{-C}$ in the basins. Indeed, by \cref{st:ac.spacing}(c) admissibility bounds all cusp heights of the points of the path, and a distance $2$ changes cusp heights at most by the factor $e^2$. A bounded cusp height at a point of $W$ bounds the internal modulus from below, since the modulus of the cusp coordinate is at most that of the internal coordinate, by the Schwarz lemma; likewise a bounded cusp height at $\infty$ bounds the height.

The covering $f^{a-n}\colon X_{a-n}\to X$ takes the neighborhoods of radius $2$ of $\tilde\omega_i$ and $F(\tilde\omega_i)$ in $X_{a-n}$ into the neighborhoods of radius $2$ of their images in $X$. Since $G_c\circ f=2G_c$, $b_j\circ F=b_j^2$ and $a-n=(\tau-1)n$, a point of these neighborhoods has height at most $C2^{-(\tau-1)n}$, and internal modulus at least $e^{-C2^{1-\tau}}$ if it lies in a basin. So these neighborhoods lie in $\Omega_s$ with $s=3\tau n/4$, and their internal moduli in the basins are at least $1-2^{-\tau/2}$, as $\tau$ is large. On the unit neighborhoods of $\tilde\omega_i$ and $F(\tilde\omega_i)$ in $X_{a-n}$ the density of $\Omega_s$ is at most $C$ times that of $X_{a-n}$. Indeed, the ball of radius $1$ in $X_{a-n}$ about a point of these neighborhoods lies in the neighborhood of radius $2$, hence in $\Omega_s$, and we apply the Schwarz lemma to the map from the hyperbolic disk of radius $1$ onto this ball given by a universal covering.

\emph{Distance from $W$.} Let $g_i\colon\Omega_s\to\D$ be the conformal map with $g_i(w_i)=0$ such that $g_i\circ b_i^{-1}$ has positive derivative at $0$. This derivative is $\lambda_i/\rad(\Omega_s,w_i)$, so by \eqref{eq:cs.radius} it differs from $1$ by at most $L^C2^{-3\tau/4}$; here $s/n=3\tau/4\ge C\log L$, as $C_5$ is large. Let $\epsilon=2^{-\tau/4}$ or $\epsilon=2^{-\tau/40}$. The function $1-g_i(b_i^{-1}(b))/b$ has nonnegative real part on $\D$, by the Schwarz lemma, and its value at $0$ is at most $L^C2^{-3\tau/4}$. So Harnack's inequality gives $|g_i(b_i^{-1}(b))-b|\le\epsilon$ on $|b|\le1-2\epsilon$, if $C_5$ is large. Since $g_i$ is univalent, it maps the internal disk $|b_i|<1-2\epsilon$ onto the inside of the image of its boundary circle, and this image lies in $|g_i|\ge1-3\epsilon$. So outside this internal disk $|g_i|\ge1-3\epsilon$, and the distance from $w_i$ in the metric of $\Omega_s$, which is $d_\D(0,g_i)$, is at least $\log(1/(3\epsilon))$.

In particular the unit neighborhoods above have distance at least $\tau/10$ from every point of $W$. Indeed, let $\epsilon=2^{-\tau/4}$. In each basin $D_j$ these neighborhoods have internal moduli at least $1-2^{-\tau/2}>1-2\epsilon$, so they lie outside the internal disk $|b_j|<1-2\epsilon$, and $\log(1/(3\epsilon))\ge\tau/10$.

In hyperbolic polar coordinates about a point $w_i$ of $W$ the angle is the argument of $g_i$. At distance at least $r\ge1$ from $w_i$ the length element is at least $\sinh r$ times the change of the angle. So along a path at distance at least $r$ from $w_i$ the angle varies by at most $Ce^{-r}$ times its length.

\emph{Short loops.} A closed path in $\Omega_s$ of $\Omega_s$-length less than $e^r$ at distance at least $r\ge1$ from $W$ is null-homotopic in $X$. Indeed, we approximate it by a geodesic polygon in general position that is homotopic to it in $X$, has length less than $e^r$, and has distance at least $r'$ from $W$, where $r'<r$ is so close to $r$ that $2\pi\sinh r'\ge e^r$. By \cref{st:sp.jordan}(a) with $E=W$ it suffices that none of its Jordan curves $\gamma_j$ has a point of $W$ inside. Each $\gamma_j$ has length less than $e^r$, and it is a Jordan curve in the disk $\Omega_s$, so its inside lies in $\Omega_s$. If the inside contained a point of $W$, at distance at least $r'$, the angle of $\gamma_j$ about this point would change by $2\pi$, and its length would be at least $2\pi\sinh r'\ge e^r$, which is impossible.

\emph{The local inverses.} Let $\alpha_i$ be the vertex of $D_i$. We lift $\mathcal N_i$ to the based disk at $\alpha_i$. For a point of $\mathcal N_i$ we choose a point of $\tilde\omega_i$ and a path of $X_a$-length less than $1$ from it to the given point. We lift from $0$ the join, the internal radius to $\rho_\tau$, the part of $\tilde\omega_i$ up to the chosen point, and this path. The end of the lift does not depend on the choices. Indeed, two choices differ by a loop in $\mathcal N_i$ of $X_a$-length at most $2K+2$, hence of $\Omega_s$-length at most $C(K+1)$, by the comparison of densities, and at distance at least $\tau/10$ from $W$. As $\tau\ge C_5\log(2K)$ with $C_5$ large, $C(K+1)<e^{\tau/10}$, so this loop is null-homotopic in $X$, by \emph{Short loops}, and the two lifts have the same end. This defines a lift $\Theta_i$ of the inclusion of $\mathcal N_i$ into $X$, a local inverse of $\pi$. It is injective, since $\pi\circ\Theta_i$ is the identity, and it preserves the metric of $X$, since $\pi$ is a local isometry.

\emph{Agreement.} Suppose that $\mathcal N_i$ and $\mathcal N_{i'}$, $i\ne i'$, meet. We show that $\alpha_i=\alpha_{i'}$ and that $\Theta_i$ and $\Theta_{i'}$ agree at every common point. Let $x$ and $x'$ be the starting points of $\tilde\omega_i$ and $\tilde\omega_{i'}$. Let $\kappa$ be the path from $x$ to $x'$ that follows $\tilde\omega_i$, a path of $X_a$-length less than $1$ to a common point of $\mathcal N_i$ and $\mathcal N_{i'}$, a path of $X_a$-length less than $1$ to a point of $\tilde\omega_{i'}$, and $\tilde\omega_{i'}$ back to $x'$. So $\kappa$ lies in $\mathcal N_i\cup\mathcal N_{i'}$ and has $X_a$-length at most $4K+2$. As $F\colon X_a\to X_{a-n}$ is a covering, $F(\kappa)$ has the same length in $X_{a-n}$ and lies in the unit neighborhoods of $F(\tilde\omega_i)$ and $F(\tilde\omega_{i'})$ in $X_{a-n}$. So $\kappa$ and $F(\kappa)$ lie in the unit neighborhoods above, as inclusion contracts, at distance at least $\tau/10$ from $W$, and have $\Omega_s$-length at most $C(K+1)$.

We show that $\kappa$, completed by paths from the vertices, is homotopic in $X$ to its image under $F$, so that its lift from $0$ ends at a fixed point of $I$, which is $0$; for this we need paths of $\Omega_s$-length $O(\tau)$ from $x$ to $F(x)$ and from $x'$ to $F(x')$, which exist because the internal angles of $x$ and $x'$ are close to $0$.

The internal angle $\varphi$ of $x$ is within $e^{-\tau/20}$ of $0$ modulo $1$. Indeed, we follow the argument of $g_i$ from $x$ to $F(x)$ along four paths: $\kappa$, the internal radius of $D_{i'}$ from $x'$ to $w_{i'}$, the internal radius from $w_{i'}$ to $F(x')$, and $F(\kappa)$ backwards. The two radii lie in $D_{i'}$, hence outside $D_i$ and at distance at least $\tau/10$ from $w_i$. They have $\Omega_s$-length $O(\tau)$, by comparison with the metric of $D_{i'}$, as $1-\rho_\tau\ge2^{-\tau-1}$. By the polar coordinates about $w_i$, the argument of $g_i$ changes by $O((K+1)e^{-\tau/10})$ along $\kappa$ and $F(\kappa)$, and by $O(\tau e^{-\tau/10})$ along the radii. So the arguments of $g_i$ at $x$ and $F(x)$ differ by $O((K+\tau)e^{-\tau/10})$ modulo $2\pi$. On the other hand, they agree with the internal arguments $2\pi\varphi$ and $4\pi\varphi$ of $x$ and $F(x)$ up to $O(2^{-\tau/4}+\tau e^{-\tau/10})$. Indeed, on the internal rays of angles $\varphi$ and $2\varphi$ at the modulus $1-2\cdot2^{-\tau/4}$ the estimate for $g_i\circ b_i^{-1}$ with $\epsilon=2^{-\tau/4}$ gives the error $O(2^{-\tau/4})$. From there to $x$ and $F(x)$ we integrate along the radii, which have $\Omega_s$-length $O(\tau)$ and lie outside the internal disk $|b_i|<1-2\epsilon$, at distance at least $\tau/10$ from $w_i$. So $2\pi\varphi$ lies within $O(2^{-\tau/4}+(K+\tau)e^{-\tau/10})$ of a multiple of $2\pi$, and this is at most $2\pi e^{-\tau/20}$, as $\tau\ge C_5\log(2K)$ with $C_5$ large. This gives the claim, and likewise, with $g_{i'}$, for $x'$.

We join $x$ to $F(x)$ by a link: the internal radius from $x$ to the modulus $1-2^{-\tau/40}$, the arc of this circle that winds by $\hat\varphi$, and the internal radius from there to $F(x)$. Likewise we join $x'$ to $F(x')$. These links have $\Omega_s$-length $O(\tau)$: the radii as above, and the arcs since $|\hat\varphi|\le e^{-\tau/20}$, by the bound for the angle, while the whole circle has length $O(2^{\tau/40})$ in the metric of the basin, which dominates that of $\Omega_s$. The link of $x$ stays at distance at least $\tau/80$ from $w_i$, by the estimate for $g_i\circ b_i^{-1}$ with $\epsilon=2^{-\tau/40}$, as $\log(1/(3\epsilon))\ge\tau/80$, and at distance at least $\tau/10$ from the other points of $W$, since it lies in $D_i$; likewise for the link of $x'$. The path $\kappa$, the link of $x'$, $F(\kappa)$ backwards and the link of $x$ backwards form a closed path of $\Omega_s$-length $O(K+\tau)$ at distance at least $\tau/80$ from $W$. After increasing $C_5$, this length is less than $e^{\tau/80}$ and $\tau/80\ge1$, so the closed path is null-homotopic in $X$, by \emph{Short loops}. So $\kappa$ is homotopic in $X$, with fixed endpoints, to the link of $x$ followed by $F(\kappa)$ and the link of $x'$ backwards.

Let $\chi$ be the path from $\alpha_i$ to $x$ along the join and the internal radius, and $\chi'$ the corresponding path from $\alpha_{i'}$ to $x'$. The path $\chi$ followed by the link of $x$, and the path $F(\chi)$, both run from $\alpha_i$ to $F(x)$ in the closed punctured basin $\overline{D_i}\setminus\{w_i\}$, and along both the internal angle changes by exactly $2\hat\varphi$. So they are homotopic there with fixed endpoints, and likewise for $\chi'$. With the homotopy for $\kappa$, this shows that $\chi\kappa\chi'^{-1}$ is homotopic in $X$, with fixed endpoints, to its image under $F$. Let $v$ be the end of the lift of $\chi\kappa\chi'^{-1}$ from $0$ to the based disk at $\alpha_i$. The lift of its image under $F$ also ends at $v$, by this homotopy. Applying $I$ to the lift of the image gives the lift of $\chi\kappa\chi'^{-1}$, by uniqueness of lifts for the coverings $F\colon X_n\to X$ and $\pi$. So $I(v)=v$, and $v=0$, the only fixed point of $I$. So $\alpha_{i'}=\pi(v)=\alpha_i$, and the lifts of $\chi\kappa$ and $\chi'$ from $0$ end at the same point. Hence $\Theta_i$ and $\Theta_{i'}$ agree at the common point.

\emph{Counting area.} The path $\Theta_i(\tilde\omega_i)$ ends at $u_i$, and its start has distance at most $\log k+C(1+\tau)$ from $0$. Indeed, its start is the end of the lift of the join and of the internal radius from $\frac12$ to $\rho_\tau$. By \cref{st:ac.arms}(a),(d), the lift of the arm from $\alpha_i$ to modulus $\frac12$ ends at distance at most $\log k+C$ from $0$, and the circle $|b_i|=\frac12$ has $X$-length at most $2\pi/\log2$. The internal radius has length $\tau\log2$ in the metric of the punctured disk $D_i\setminus\{w_i\}$, which dominates that of $X$.

Suppose that all ends $u_i$ have distance at least $\log k+C(1+\tau)+\Lambda$ from $0$, with $\Lambda\ge2$ and a larger constant $C$. Then the start of $\Theta_i(\tilde\omega_i)$ has distance at least $\Lambda$ from $u_i$. For each $i$ we take the terminal subarc of $\Theta_i(\tilde\omega_i)$ from its last point at distance $\Lambda-1$ from $u_i$ to $u_i$; such a point exists, since the path starts at distance at least $\Lambda$ from $u_i$. The subarc lies in $\Theta_i(\mathcal N_i)$ and in the closed ball of radius $\Lambda-1$ about $u_i$. So it lies in one component $U_i$ of $\Theta_i(\mathcal N_i)\cap D_\D(u_i,\Lambda)$, where $D_\D(u_i,\Lambda)$ is the hyperbolic disk of radius $\Lambda$ about $u_i$, and its ends have distance $\Lambda-1$.

The length of the subarc in the metric of $U_i$ is at most $CK$. Indeed, about each point of the subarc, the image under $\Theta_i$ of the unit ball of $X_a$ about its projection lies in $U_i$. The ball lies in $\mathcal N_i$, by the definition of $\mathcal N_i$. Its image lies in the ball of radius $1$ about the point, since inclusion contracts and $\Theta_i$ preserves the metric of $X$, and hence in $D_\D(u_i,\Lambda)$; being connected, it lies in $U_i$. So the Schwarz lemma for these lifted unit disks bounds the density of $U_i$ along the subarc by $C$ times that of $X_a$, and $\tilde\omega_i$ has $X_a$-length at most $2K$. By \cref{st:sp.area}, applied to $U_i$ and the ends of the subarc, $(\Lambda-1)^2\le CK\area(U_i)$.

The projections of the sets $U_i$ to $X$ have bounded multiplicity. Indeed, let a point of $X$ lie in the projections of several of them. It lies in the corresponding sets $\mathcal N_i$, and the points of the sets $U_i$ over it are its images under the maps $\Theta_i$. By the agreement above, the vertices of these indices coincide and these images agree. So the disks $D_\D(u_i,\Lambda)$ of these indices have a common point. Each of them is seen from $0$ under a half-angle whose sine is $\sinh\Lambda/\sinh d_\D(0,u_i)\le e^{-10}/k$. So the directions $u_i/|u_i|$ of these indices lie in an arc of length $1/k$, and $1-|u_i|\le1/k$. By \cref{st:sp.cone}(c), at the common vertex, there are at most $C$ of these indices.

Each set $U_i$ has the area of its projection, as $\pi$ is injective on $\Theta_i(\mathcal N_i)$ and preserves the metric. So by the bounded multiplicity the sum of these areas is at most $C$ times the area $2\pi(n-1)$ of $X$. Summing the bounds for $(\Lambda-1)^2$ over the $n$ indices $i$ gives $n(\Lambda-1)^2\le CKn$. So the assumption fails for $\Lambda=2+C\sqrt K$ with a large $C$, and \eqref{eq:sp.short} holds for some $i$.
\end{proof}

\subsection{From one phase to every phase}\label{ssec:sp.phases}

\needspace{6\baselineskip}
\begin{proposition}\label{st:sp.replace}
There is an absolute constant $C_6$ with the following property. Let $K\ge2$, $\tau=\lceil C_5(\log(2K)+\log L)\rceil$. Let $0\le x'<x''$, and suppose that every pair has length at most $K$ at every depth $d$ with $nx'\le d\le nx''$.
\begin{enumerate}
\item For every pair at a depth $d$ with $n(x'+\tau+1)\le d\le nx''$ the end $u$ of its lifted path satisfies
\begin{equation}\label{eq:sp.anyphase}
d_{\D}(0,u)\le\log k+C_4\bigl(1+\tau+\sqrt K\bigr)+C_6\log(2k) .
\end{equation}
For a pair in $D_1$ the last term can be omitted; \cref{sec:count} uses this.
\item Every pair has length at most
\begin{equation}\label{eq:sp.replace}
C_6\bigl(L+\sqrt K\bigr)
\end{equation}
at every depth $d$ with $n(x'+2\tau+1)\le d\le nx''$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) We apply \cref{st:sp.short} to the $n$ forward images of the pair under $f^j$, $0\le j<n$, at the depths $d-j$; one of them lies in each basin. For the selected image, of order $j$, the inverse lift $I_j$ does not increase the distance from $0$, and it takes the end of the lifted path of the image back to the end of the lifted path of the original pair, up to the join. Before the iteration crosses phase $0$ the image of the join is the join of the image. After the crossing they differ by a loop from the vertex down the arm to modulus $\frac14$, around by $2\hat\varphi$, radially to modulus $\frac12$, back by the new winding, and up the arm. This loop has length at most $C\log(2k)$, by \cref{st:ac.arms}(c),(d) and the comparison with the punctured disk, and changing the lift by the corresponding deck transformation changes the distance from $0$ at most by this amount. For a pair in $D_1$ there is no crossing.

(b) Joining the start of the lifted path, after the join, to its end gives a geodesic in the class of the path without the join, of length at most $C(L+\tau+\sqrt K)$. Indeed, the start has distance at most $\log k+C$ from $0$, by \cref{st:ac.arms}(a),(d), since the join follows the arm to internal modulus $\frac12$ and then at most half of the circle $|b_i|=\frac12$; the end has distance at most $\log k+C_4(1+\tau+\sqrt K)+C_6\log(2k)$, by (a); and $\log(2k)\le L$, as $k\le p$. Its cusp heights are at most $C(1+K)$: the admissible representative has length at most $2K$ at bounded cusp height by \cref{st:ac.spacing}(c), so the horizontal displacement in each cusp plane is at most $CK$, and the semicircle or vertical with the same ends has height at most $C(1+K)$. So on the geodesic $G_c\le CK$, and internal moduli are at least $e^{-CK}$ in the basins. We apply this to the image of the pair under $F^\tau$ at depth $d-\tau n$ and pull back by $F^\tau$; the pullback is admissible, as $\tau\ge C_5\log(2K)$. Starting it at $\rho_\tau$ on the internal angle adds a radius of length at most $\tau\log2$. This gives \eqref{eq:sp.replace}, as $\tau\le C(L+\sqrt K)$.
\end{proof}
\section{Changing centers}\label{sec:changing}

The shortening of \cref{st:sp.replace} starts from a bound on an interval of depths, and here we prove one: every pair at the center of $H$ has length at most $D_\star L$, with an absolute constant $D_\star$, at all depths of at least $L^2$ turns (\cref{st:cc.common}). The proof is an induction along the chain. \Cref{st:cc.step} passes a bound from the parent to $H$ by following the external ray of a pair from the center of $H^-$ through the root of $H$ to the center of $H$. Most of the work is at the root, where the return changes from $f^{n_-}$ to $f^n$ and the cycle that attracts the critical point becomes parabolic. In a coordinate $v$ of the Fatou component of $0$ the map $f^n$ tends there to $v\mapsto v-1/v$ from both sides (\cref{st:cc.model}); on the side of $H^-$ it is the $k$-th iterate of the return. An explicit path in that component carries the homotopy class of the path of the pair through the root (\cref{st:cc.class}). Elsewhere the parameter moves, for a pair at depth $d$, by $O(\log(k+d/n_-))$ half-disk steps, and each step takes a class of length $\ell$ to one of length at most $C(1+\ell)$ (\cref{st:cc.move,st:cc.inner}); the factor $e^{C_7K}$ in \eqref{eq:cc.step} comes from the passage to quasihyperbolic lengths at the center of $H^-$ (\cref{ssec:cc.proof}).

\subsection{The statement}\label{ssec:cc.statement}
Lengths of pairs are taken at the center of the component in question.

\needspace{8\baselineskip}
\begin{lemma}\label{st:cc.step}
There is an absolute constant $C_7\ge2$ with the following property. Let $H$ be a satellite component of the main molecule, of period $n$, attached to its parent $H^-$, of period $n_-$, at $\psi_{H^-}(\xi)$, where $\xi$ is a primitive $k$-th root of unity; $H^-$ is a satellite component or the main cardioid, with $n_-=1$. Let $(i,\varphi,\vartheta)$ with $0\le i<n$ be a pair of $H$, and let $d\ge n$ be a real number. Put $j=0$ if $i=0$ and $j=n-i$ otherwise. Then $f^j$ takes this pair to the pair $(0,\varphi,2^j\vartheta)$ of $H$ in the basin of $0$, and depth $d$ to depth $d'=d-j>d-n$.
\begin{enumerate}
\item If $H^-$ is a satellite component, then at $c_{H^-}$ the external ray of angle $2^j\vartheta$ lands at a point of the boundary of the immediate basin of $0$. Let $\varphi'$ be the internal angle of this point. Then $(0,\varphi',2^j\vartheta)$ is a pair of $H^-$.
\item If $H^-$ is a satellite component and the pair $(0,\varphi',2^j\vartheta)$ of $H^-$ has length at most $K\ge0$ at depth $d'$, then the pair $(i,\varphi,\vartheta)$ of $H$ has length at most
\begin{equation}\label{eq:cc.step}
C_7\Bigl(2+k+\frac d{n_-}\Bigr)^{C_7}e^{C_7K}\quad\text{at depth }d.
\end{equation}
\item If $H^-$ is the main cardioid, then the pair $(i,\varphi,\vartheta)$ of $H$ has length at most $C_7(2+k+d)^{C_7}$ at depth $d$.
\end{enumerate}
\end{lemma}

\begin{remark*}
The factors $e^{C_7K}$ and $(2+k+d/n_-)^{C_7}$ in \eqref{eq:cc.step} do not accumulate over the levels: in the induction of \cref{st:cc.common} below the depth is fixed first, and the paths are shortened again before moving to the next center. One turn of $H$ lasts $k\ge2$ turns of $H^-$, so the estimate for $H^-$ is already available at $1+L^2/k$ turns; of the remaining turns up to $L^2$, \cref{st:sp.replace}(b) needs only $O(L)$ to bring the bound back to $D_\star L$.
\end{remark*}

We prove \cref{st:cc.step} in three parts: the reduction that follows, part (a) at the end of the proof of \cref{st:cc.landing}, and parts (b) and (c) in \cref{ssec:cc.proof}. The $j$ applications of $f$ that take $D_i$ to $D_0$ have degree one, so the internal angle does not change. A bound for the image at depth $d'$ pulls back unchanged to the pair at depth $d$, since homotopies lift, admissibility pulls back and $X_j\subset X$. So we may assume $i=0$ and $d=d'$, with $d>0$ in place of $d\ge n$, and write $\vartheta$ for the external angle.

\subsection{Following the class}\label{ssec:cc.route}
For $s\in[-1,1]$ let $r=(1-s^2)/(1+s^2)$, and let $c(s)=\psi_{H^-}(r\xi)$ for $s\le0$ and $c(s)=\psi_H(r)$ for $s\ge0$; so $c(-1)$ and $c(1)$ are the centers and $c(0)$ is the root of $H$. Let $x_s$ be the landing point of the external ray of angle $\vartheta$ at $c(s)$, and $y_s$ its point of depth $d$. At $c_H$ the internal angle $\varphi$ has some exact period $l\ge2$ under doubling, so $x_1$ has exact period $ln$, by \cref{st:vx.order}(d), and the period of $\vartheta$ is a multiple of $ln$.

The landing point stays repelling, also at the root. Indeed at $c(0)$ the parabolic cycle has $k$ petals at each point, which cycle in groups of $k$, and every cycle of petals attracts a critical orbit \cite[7.2, 7.6 and 7.10]{Mil90}; so the rays that land on the parabolic cycle are fixed by $f^n$, since in each gap between consecutive petals $f^n$ preserves the linear order of the finitely many rays there. All other cycles repel \cite[6.1 and its proof]{Mil00}, and periodic rays land \cite[18.1--18.3]{Mil90}. As the period of $\vartheta$ exceeds $n$, its ray does not land on the parabolic cycle. So the ray, with its landing point and parametrized by potentials, depends continuously on $s$, and the landing point continues analytically \cite[Lemma~2.2]{Sch00}; simple continuation preserves its exact period $ln$.

Let $\mathcal D_s$ be the Fatou component that contains $0$; so $\mathcal D_{-1}$ and $\mathcal D_1$ are the basins $D_0$ of $H^-$ and of $H$. If $H^-$ is the main cardioid and $s<0$, then $\partial\mathcal D_s$ is the whole Julia set, a Jordan curve. Indeed the exterior of the filled Julia set moves holomorphically over the cardioid with fixed B\"ottcher coordinates, starting from the exterior of the unit circle at $c=0$, and this motion extends to the sphere \cite{Slo91}. For $0<|s|<1$ we choose its disk coordinate $b$ so that the return is
\[
b\mapsto\xi_sQ_r(b),\qquad Q_r(b)=b\,\frac{r-b}{1-rb},\qquad\xi_s=\xi\ (s<0),\quad\xi_s=1\ (s>0),
\]
the return being $f^{n_-}$ for $s<0$ and $f^n$ for $s>0$. Then $b(0)=(1-|s|)/(1+|s|)$, the critical point of $Q_r$. In this coordinate the critical point lies on the positive real radius and the fixed point of $Q_r$ on the circle is $-1$, whereas $b_0$ puts the vertex at $1$. We put
\[
v=\frac{i(1-b)}{|s|(1+b)},\qquad\chi=\frac{v-i}{v+i},
\]
the second a disk coordinate in which the path of \cref{ssec:cc.class} is drawn, and let $\Phi_s\colon\HH\to\mathcal D_s$ be the inverse of $v$; so $\Phi_s(i)=0$. In the coordinate $v$ the map $Q_r$ becomes $(v-1/v)/(1+s^2)$. Let $g_s$ be the map $f^n$ in the coordinate $v$, and $g(v)=v-1/v$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:cc.model}
\begin{enumerate}
\item We have $g_s\to g$ as $s\to0$, locally uniformly on $\C\setminus\{0\}$.
\item There is a conformal map $\Phi_0\colon\HH\to\mathcal D_0$ with $\Phi_0(i)=0$ and $f^n\circ\Phi_0=\Phi_0\circ g$ at $c(0)$. We have $\Phi_s\to\Phi_0$ as $s\to0$, locally uniformly on $\HH$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $s>0$ this is the formula above. For $s<0$ the return $f^n$ is $(\xi Q_r)^k$, and near the points $\xi^j$, $1\le j<k$, we have $Q_r(b)/b=1+O_k(s^2)$, so after the $k-1$ further rotations the error in $v$ is $O_k(|s|)$.

(b) At $c(0)$ the parabolic basin has period $n$ and its return has degree two. Indeed the $k$ petals at a point belong to different Fatou components, since on a component the convergence to the parabolic point under $f^n$ is locally uniform and the attracting petal that is eventually reached is locally constant. The cycle of these components contains the one with the critical point, so $f$ has degree two on exactly one of them. The components are simply connected, as $K_c$ is full. In a half-plane coordinate with Denjoy--Wolff point $\infty$ and critical point $i$, the return is $a(v-1/v)+\beta_*$ with $a>0$ and real $\beta_*$, since a degree-two self-map of the half-plane with this Denjoy--Wolff point has one finite simple pole, whose position and residue are fixed by the critical point. The hyperbolic distances between consecutive iterates of $i$ tend to $0$, by comparison with the translation in a petal \cite[7.7]{Mil90}. The ratio of successive imaginary parts is $a(1+1/|v|^2)$, so $a=1$. If $\beta_*\ne0$, the real increments tend to $\beta_*$, the escape is linear, and the product of the ratios converges, so the distances do not tend to $0$. So $\beta_*=0$, and the inverse $\Phi_0$ of this coordinate conjugates $g$ to the return. The maps $\Phi_s$ are bounded, so they have limits; each limit sends $i$ to $0$ and $2i=g(i)$ to $z_n\ne0$, by (a), so it is univalent, and it maps into $\mathcal D_0$, since its image is open and has bounded orbits. Its composition with $\Phi_0^{-1}$ fixes $i$ and $2i$, so it is $\Phi_0$.
\end{proof}

The paths of the next lemma are accesses to $x_s$ from inside $\mathcal D_s$ that vary continuously through the root; they give the paths $\hat\Gamma_s$ of \cref{st:cc.class}(b), along which the class of the pair is carried from $H^-$ to $H$.

\needspace{6\baselineskip}
\begin{lemma}\label{st:cc.landing}
We have $x_s\in\partial\mathcal D_s$ for every $s\in[-1,1]$. There is a real number $v_*\ne0$ such that in every neighborhood of $v_*$ there are, for all $s$ with sufficiently small $|s|$, paths $\gamma_s\colon[0,1]\to\HH\cup\mathbb R$ with the following properties.
\begin{enumerate}
\item The path $\gamma_s$ depends continuously on $s$. It ends at a point $v_s\in\mathbb R$, its other points lie in $\HH$, and $v_0=v_*$. For $s\ne0$ we have $v(x_s)=v_s$.
\item The path $\Phi_s\circ\gamma_s$, with $x_s$ as its end, lies in $\mathcal D_s\cup\{x_s\}$ and depends continuously on $s$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The points $v_s$, and $v(x_s)=v_s$ for $s>0$.} For $s>0$ the point $x_s$ stays on $\partial\mathcal D_s$, by \cref{st:vx.basins}(c). Its coordinate $v(x_s)$ is real, of period $l$ under $g_s$, and is not $0$ or $\infty$. This orbit stays bounded and away from $0$ as $s\downarrow0$. Indeed, some point of it has modulus at most $1$, since the orbit is periodic and $|g_s(v)|<|v|$ for real $v$ with $|v|>1$. Going backwards along the orbit from this point, $v^2\le(1+s^2)^2g_s(v)^2+2$ bounds each point by the next one, and then $1/|v|\le2|g_s(v)|+|v|$ keeps the points away from $0$. Let $v_*$ be a limit along a subsequence. By \cref{st:cc.model}(a) its orbit under $g$ is real and periodic, and $g'(v)=1+1/v^2>1$ on it; so, again by \cref{st:cc.model}(a), the inverse branch of $g_s^l$ near $v_*$ contracts uniformly on a small disk about $v_*$, for both signs of $s$. Since $g_s$ commutes with complex conjugation, so does this branch, and its fixed point $v_s$ is real. It is the only fixed point of $g_s^l$ in the disk, so it is $v(x_s)$ for $s>0$ in the subsequence. As both points depend continuously on $s$, the set of small $s>0$ at which they agree is open and closed, and therefore $v(x_s)=v_s$ for all small $s>0$.

\emph{The paths $\gamma_s$.} In a real-symmetric linearizing coordinate of the limiting inverse branch at $v_*$, with positive derivative, we choose the point $i\eta$, with $\eta>0$ small and independent of $s$, join it by a segment to its image under the inverse branch at $s$, and concatenate the successive images of this segment under this branch. At $s=0$ this is a simple arc, radial in the linearizing coordinate. The arcs tend to $v_s$ uniformly, as the branches contract uniformly. They stay in $\HH$ until their end. Indeed, the branch is injective and commutes with complex conjugation, so it maps no point of $\HH$ to a real point, and as its derivative at the real points is positive, it maps the points of its disk in $\HH$ into $\HH$. These are the paths $\gamma_s$. They depend continuously on $s$, and $v_0=v_*$. This proves (a), except $v(x_s)=v_s$ for $s<0$.

\emph{The landing point at $s=0$ repels.} At $s=0$ the successive segments have bounded hyperbolic length in $\HH$, by Koebe's theorem for the iterated inverse on disks of radius $\operatorname{Im}v$ along the first segment. Their images under $\Phi_0$ have bounded hyperbolic length in $\mathcal D_0$ and approach its boundary, so their Euclidean diameters tend to $0$. In what follows we call these images the segments. Consecutive segments share an endpoint, and $f^{ln}$ maps each of them onto the one before, by \cref{st:cc.model}(b); so a point of a late segment is close to its image under $f^{ln}$. Hence the cluster set of the path at its end consists of fixed points of $f^{ln}$. It is connected, and these fixed points are finitely many, so it is one point. This point is not fixed by $f^n$. Otherwise the path $\Phi_0\circ\gamma_0$ and its image under $f^n$, which is $\Phi_0\circ g\circ\gamma_0$ by \cref{st:cc.model}(b), would be accesses to the same point at the real points $v_*$ and $g(v_*)$; these differ, as $g$ has no finite fixed point. Short tails of the two accesses are disjoint and simple, and joined inside $\HH$ they form a crosscut, whose image, closed by the common landing point, is a Jordan curve. Its inner domain lies in $\mathcal D_0$, as $K_c$ is full and the curve touches only this component. So one side of the crosscut maps into this domain, and the boundary values of $\Phi_0$ on an open interval of $\mathbb R$ would be constant, which contradicts the reflection principle. So the landing point is a periodic point off the parabolic cycle, whose points are fixed by $f^n$, and it repels, since at $c(0)$ all other cycles repel (\cref{ssec:cc.route}).

\emph{Part \textup{(b)}, and $s<0$.} Two consecutive late segments lie in a disk on which the branch of $f^{-ln}$ that fixes the landing point contracts, and for all small $|s|$ so do the corresponding segments of $\Phi_s\circ\gamma_s$, since $\Phi_s\to\Phi_0$ uniformly on the first finitely many segments, by \cref{st:cc.model}(b). The later segments are their images under the continued branch, since $f^{ln}$ maps each segment onto the one before, starting where that one ends, and lifts with a given starting point are unique. This gives paths $\Phi_s\circ\gamma_s$ that depend continuously on $s$ up to their landing points. For $s>0$ the landing point is $x_s$, as $\gamma_s$ ends at $v_s=v(x_s)$. Hence it is $x_0$ at $s=0$, by continuity, and for $s<0$ it is $x_s$, as the landing point and $x_s$ both continue the repelling point $x_0$ analytically (\cref{ssec:cc.route}). So $x_s\in\partial\mathcal D_s$ and $v(x_s)=v_s$ for small $s<0$, which completes (a), and (b) holds. Then $x_s\in\partial\mathcal D_s$ for all $s<0$, by \cref{st:vx.basins}(c) if $H^-$ is a satellite component and trivially if it is the main cardioid.

\emph{Proof of \cref{st:cc.step}(a).} For $s=-1$ and $H^-$ satellite, $f^{n_-}$ doubles internal angles on $\partial\mathcal D_{-1}$ by \cref{st:vx.basins}(a),(b), so $\varphi'$ is periodic under doubling since $n_-$ divides $ln$.
Moreover $\varphi'\ne0$, since the point of angle $0$ is fixed by $f^{n_-}$ and $x_{-1}$ has exact period $ln>n_-$.
\end{proof}

\subsection{An explicit path}\label{ssec:cc.class}
Let $\mathcal E=\{z_0,\dots,z_{n-1}\}$, $s_0=1/(100k^2)$ and $s_1=1/\sqrt3$. The choice of $s_0$ keeps the points of $\mathcal E$ other than $0$ in $\mathcal D_s$ within $\frac1{50}$ of $\chi=1$ for $-s_0\le s<0$, and at $s_1$ the multiplier $r$ is $\frac12$ and $b(0)=2-\sqrt3<\frac13$, as \cref{st:cc.inner} needs. For $-s_0\le s<0$ and for $0<s\le s_1$ let $\Gamma_s$ be the path from $z_n$ to $y_s$ that, in the coordinate $\chi$ of $\mathcal D_s$, goes from $\chi(z_n)$ straight to $\frac13$, along the upper half of the circle $|\chi|=\frac13$ to $-\frac13$, radially to $-1$, then along the arc of the circle from $-1$ to $\chi(x_s)$ that does not contain \phantomsection\label{gl:cut}the \emph{excluded point}, the point $b=\bar\xi$ if $s<0$ and $b=-1$ if $s>0$, and finally along the external ray to $y_s$ (\cref{fig:chi}). The excluded point fixes the arc, and with it the class of $\Gamma_s$; it tends to $\chi=1$ as $s\to0$, as do, for $s<0$, the points of $\mathcal E$ other than $0$ in $\mathcal D_s$ (\cref{st:cc.class}(a)). The excluded point for $s>0$ is fixed by the return. For $s<0$ the return maps it to $(r-\bar\xi)/(1-r\bar\xi)$, which is the fixed point $(1-r\xi)/(r-\xi)$ of the return on the circle and differs from the excluded point, as $r<1$ and $\xi\ne1$. The landing point has period $ln>n_-$, so it is not this preimage; for $s>0$ its period exceeds $n$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[line cap=round,line join=round,font=\small,scale=1.6]
\begin{scope}
\draw[line width=0.4pt] (0,0) circle (1);
\draw[line width=0.3pt,densely dotted] (0,0) circle ({1/3});
\draw[line width=0.8pt] (0.345,0.012) -- ({1/3},0) arc (0:180:{1/3}) -- (-1,0) arc (180:300:1) -- ({1.38*cos(300)},{1.38*sin(300)});
\fill (0,0) circle (0.03) node[below=1pt] {$0$};
\fill (0.345,0.012) circle (0.022);
\foreach \a in {-5,-1.5,2,5.5} \fill ({0.955*cos(\a)},{0.955*sin(\a)}) circle (0.018);
\draw[line width=0.4pt,fill=white] ({cos(15)},{sin(15)}) circle (0.03);
\node[right] at ({cos(15)},{sin(15)+0.05}) {$b=\bar\xi$};
\fill ({cos(300)},{sin(300)}) circle (0.022) node[left=2pt] {$\chi(x_s)$};
\node[right] at ({1.38*cos(300)},{1.38*sin(300)}) {$y_s$};
\node at (0,1.25) {$-s_0\le s<0$};
\end{scope}
\begin{scope}[xshift=3.3cm]
\draw[line width=0.4pt] (0,0) circle (1);
\draw[line width=0.3pt,densely dotted] (0,0) circle ({1/3});
\draw[line width=0.8pt] (0.27,0) -- ({1/3},0) arc (0:180:{1/3}) -- (-1,0) arc (180:300:1) -- ({1.38*cos(300)},{1.38*sin(300)});
\fill (0,0) circle (0.03) node[below=1pt] {$0$};
\fill (0.27,0) circle (0.022);
\draw[line width=0.4pt,fill=white] (1,0) circle (0.03);
\node[right] at (1,0.05) {$b=-1$};
\fill ({cos(300)},{sin(300)}) circle (0.022) node[left=2pt] {$\chi(x_s)$};
\node[right] at ({1.38*cos(300)},{1.38*sin(300)}) {$y_s$};
\node at (0,1.25) {$0<s\le s_1$};
\end{scope}
\end{tikzpicture}
\caption{The path $\Gamma_s$ (thick) in the coordinate $\chi$ of $\mathcal D_s$, schematic. It starts at $\chi(z_n)$, the dot near the point $\frac13$ of the circle $|\chi|=\frac13$ (dotted), and leaves the disk at $\chi(x_s)$ along the external ray to $y_s$. The other dots are the points of $\mathcal E$ in $\mathcal D_s$: $0$ at the center and, for $s<0$, the others near $\chi=1$. Open circle: the excluded point, labelled by its value of $b$, $b=\bar\xi$ if $s<0$ and $b=-1$ if $s>0$; the path takes the arc of the circle $|\chi|=1$ that does not contain it.}\label{fig:chi}
\end{figure}

\needspace{6\baselineskip}
\begin{lemma}\label{st:cc.class}
\begin{enumerate}
\item Let $-s_0\le s<0$. Then $|\chi(z_n)-\frac13|\le\frac1{50}$. The points of $\mathcal E$ in $\mathcal D_s$ are $z_{jn_-}$, $0\le j<k$. For $0<j<k$ they satisfy $|\chi(z_{jn_-})-1|\le2k|s|\le\frac1{50}$, and the excluded point satisfies the same inequality. If $0<s\le s_1$, then $\frac15\le\chi(z_n)\le\frac13$, and $0$ is the only point of $\mathcal E$ in $\mathcal D_s$.
\item The path $\Gamma_s$ does not meet $\mathcal E$, and it depends continuously on $s$ on each of the intervals $[-s_0,0)$ and $(0,s_1]$. There are a number $s_2\in(0,s_0]$ and paths $\hat\Gamma_s$ in $\C\setminus\mathcal E$ from $z_n$ to $y_s$, for $|s|\le s_2$, that depend continuously on $s$, also at $s=0$, such that $\hat\Gamma_s$ is homotopic to $\Gamma_s$ in $\C\setminus\mathcal E$ with fixed endpoints if $s\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $s>0$, $\chi(z_n)=(1-s^2)/(3+s^2)$. For $s<0$, with $\beta_1=((1-|s|)/(1+|s|))^2$,
\[
|\xi^{-j}b(z_{jn_-})-\beta_1|\le2k(j-1)s^2\qquad(1\le j\le k).
\]
The first value is exact, and as long as $j<k$ the estimate gives distance at most $1/k$ to $\xi^j$, hence $|1-rb|\ge2/k$ and $|Q_r(b)-b|\le2ks^2$, which proves it by induction. So these points and the excluded point have $|1-\chi|\le2k|s|$, since $|1-b|\ge3/k$. Also $v(\beta_1)=2i/(1+s^2)$, and the error in $v$ after the $k$ rotations is at most $2k^2|s|$, by differentiation near $b=1$, so $|\chi(z_n)-\frac13|\le\frac1{50}$.

(b) The estimates in (a) show that $\Gamma_s$ avoids $\mathcal E$. As $s\to0$ the part on the circle avoids a fixed neighborhood of $\chi=1$, since $v_*$ is finite and the excluded points tend to $\chi=1$. We replace the part from $-\frac13$ to the landing point by a connecting path to the start of the paths of \cref{st:cc.landing} and these paths, in a fixed sector $\frac14\le|\chi|\le1$, $\epsilon\le\arg\chi\le2\pi-\epsilon$, which is possible if the disk of contraction and $\epsilon$ are small. This does not change the class, as the sector is simply connected, and it gives continuity at $s=0$, by the convergence of $\Phi_s$. At $s=0$ the other points of $\mathcal E$ lie in the other Fatou components of the cycle of $\mathcal D_0$.
\end{proof}

\subsection{Lengths under a motion}\label{ssec:cc.length}
For a finite set $E$ \phantomsection\label{gl:E-length}we use the quasihyperbolic length element $|dz|/\dist(z,E)$ of $\C\setminus E$, and write $E$-length; if $E$ has at least two points, it dominates half the hyperbolic length element of $\C\setminus E$.

\needspace{6\baselineskip}
\begin{lemma}\label{st:cc.move}
\begin{enumerate}
\item Let $h$ be a homeomorphism of the plane with dilatation at most $3$, let $E$ be nonempty, and let $\gamma$ be a rectifiable path in $\C\setminus E$. Then $h(\gamma)$ is homotopic in $\C\setminus h(E)$, with fixed endpoints, to a path of $h(E)$-length at most $C(1+\ell_E(\gamma))$.
\item Let the points of a nonempty finite set $E(\mu)$ and two points $x(\mu)$ and $y(\mu)$ be holomorphic functions on a disk $D(\mu_0,R)$, which have different values at each $\mu$. Let $|\mu_1-\mu_0|\le R/2$, and let $\Gamma_\mu$, for $\mu$ on the segment from $\mu_0$ to $\mu_1$, be paths from $x(\mu)$ to $y(\mu)$ in $\C\setminus E(\mu)$ that depend continuously on $\mu$. If one of the paths $\Gamma_{\mu_0}$ and $\Gamma_{\mu_1}$ is homotopic, in the plane without the points of $E(\mu)$ and with fixed endpoints, to a path of $E(\mu)$-length at most $\ell$, then the other one is homotopic to a path of $E(\mu)$-length at most $C(1+\ell)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We subdivide $\gamma$ into pieces of small constant $E$-length and replace the image of each piece by a segment in a disk that contains no point of $h(E)$. Such disks exist: after normalizing a starting point and its nearest point of $E$ to $0$ and $1$, in both planes, uniform quasisymmetry makes the image of a sufficiently small disk have radius less than half the distance to the nearest point of $h(E)$; for the lower bound we normalize at the preimage of that point.

(b) The motion of $E$, $x$, $y$ and $\infty$ over the disk extends to the sphere \cite{Slo91} with dilatation at most $3$ at $\mu_1$ \cite[Theorem~1]{BR86}. Pulling the continuous family of paths back by the extended motion gives a homotopy with fixed endpoints, and (a) applies.
\end{proof}

Let $\mathcal H$ be $H^-$ or $H$. At $c\in\mathcal H$ the external ray of angle $\vartheta$ lands on the boundary of the immediate basin of $0$, by \cref{st:cc.landing} and \cref{st:vx.basins}(c), and over the main cardioid this boundary is the whole Julia set. Let $\beta_c$ be the path that follows the internal radius of this basin from modulus $\frac12$ to the landing point and then the external ray to depth $d$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:cc.inner}
Let $|\mu_1|<1$ and $|\mu_2-\mu_1|\le\frac12(1-|\mu_1|)$, and put $c'=\psi_{\mathcal H}(\mu_1)$ and $c''=\psi_{\mathcal H}(\mu_2)$. Let $E(\mu)$ be a finite set whose points are holomorphic functions on $D(\mu_1,1-|\mu_1|)$, with different values at each $\mu$, and lie in the interior of the filled Julia set at $\psi_{\mathcal H}(\mu)$. Suppose that exactly one of them lies in the immediate basin of $0$, and that its internal modulus is at most $\frac13$ at $c'$ and at $c''$. If one of the paths $\beta_{c'}$ and $\beta_{c''}$ is homotopic, in the plane without the points of $E(\mu)$ and with fixed endpoints, to a path of $E(\mu)$-length at most $\ell$, then the other one is homotopic to a path of $E(\mu)$-length at most $C(1+\ell)$.
\end{lemma}

\begin{proof}
\emph{The motion.} We move the points of $E$ and the exterior of the filled Julia set, with fixed B\"ottcher coordinates, over $D(\mu_1,1-|\mu_1|)$, and let $h$ be the extension of this motion to the sphere at $\mu_2$, of dilatation at most $3$, as in the proof of \cref{st:cc.move}(b). We write out the case in which $\beta_{c'}$ is homotopic to a path of $E$-length at most $\ell$; in the other case $h^{-1}$ takes the place of $h$. By \cref{st:cc.move}(a), $h(\beta_{c'})$ is homotopic, in the plane without the points of $E$ and with fixed endpoints, to a path of $E$-length at most $C(1+\ell)$. As $h$ preserves B\"ottcher coordinates, $h(\beta_{c'})$ and $\beta_{c''}$ have the same part on the external ray.

\emph{A compact family.} In the internal coordinates $h$ induces homeomorphisms of the closed disk that form a compact family, since they carry a point of the disk of radius $\frac13$, the point of $E$, into that disk.

\emph{The correction.} Let the old and the new radius be the internal radii of $\beta_{c'}$ and of $\beta_{c''}$. The new radius followed by the reversed image under $h$ of the old one is a path in the closed basin through the common landing point, the correction, and $\beta_{c''}$ is homotopic with fixed endpoints to the correction followed by $h(\beta_{c'})$. The endpoints of the correction lie in a fixed compact part of the open disk, at a distance bounded below from the point of $E$: the point of modulus $\frac12$ of the new radius because the point of $E$ has modulus at most $\frac13$, and the image of that of the old radius by the compactness. The total change of argument of the correction about the point of $E$ is bounded. Indeed, the new radius is a segment that misses this point, so along it the argument changes by less than $\pi$. The old radius stays at distance at least $\frac16$ from the point of $E$, as it starts at modulus $\frac12$; by the compactness its image keeps a distance bounded below from the point of $E$, and a subdivision of the old radius into boundedly many arcs, the same for all maps of the family, makes the argument change by less than $\pi$ along each image arc.

\emph{The bound.} In the closed basin without its point of $E$, the correction is homotopic with fixed endpoints to two radial segments and boundedly many turns at a small fixed radius about this point. These have $E$-length $O(1)$, since on a coordinate disk of radius $\rho$ in the basin that contains no point of $E$ the length element at its center is at most $4|db|/\rho$, by Koebe's theorem. The homotopies may pass through the boundary of the basin, which contains no point of $E$. So $\beta_{c''}$ is homotopic, in the plane without the points of $E$ and with fixed endpoints, to a path of $E$-length at most $C(1+\ell)$.
\end{proof}

\needspace{6\baselineskip}
\subsection{Proof of the bounds}\label{ssec:cc.proof}
\begin{proof}[Proof of \cref{st:cc.step}(b),(c)]
\emph{At the center of $H^-$.} We pass from the $X$-length of admissible paths to the $W_-$-length, where $W_-$ is the cycle of $H^-$. An admissible path of $X$-length less than $K+1$ in the class of the pair starts on the circle $|b_0|=\frac12$, where the injectivity radius is bounded below by \cref{st:ac.spacing}(d) for $H^-$. After $X$-length $\ell$ the injectivity radius is at least $e^{-\ell}/C$, by \eqref{eq:chart:lip}. So Koebe's theorem on the embedded disk gives $1/\dist(z,W_-)\le Ce^\ell\varrho_X(z)$, and the $W_-$-length is at most $Ce^{K}$; this is the source of the factor $e^{C_7K}$ in \eqref{eq:cc.step}. If $H^-$ is the main cardioid, the first segment is radial from $|z|=\frac12$ to a point with $|z|\le e$, and $W_-=\{0\}$.

\emph{From the center of $H^-$ to $s=-s_0$.} We move inside $H^-$, carrying its attracting cycle, by $O(\log(2k))$ half-disk steps that halve the distance to the circle, so the length grows at most by the factor $k^C$, by \cref{st:cc.inner}.

\emph{At $s=-s_0$.} We change to the $\mathcal E$-length. All points of $\mathcal E$ have internal modulus at most $1-s_0$. We retract each punctured basin radially outwards to the modulus $\rho_1=1-s_0/2$ where necessary. This takes the old homotopy to one that avoids $\mathcal E$, and it increases lengths by at most the factor $Cs_0^{-C}$. Indeed, in a basin chart $\Psi=b_i^{-1}$ the old length element inside $\rho_1$ is at least $s_0^3|db|/(C|b|)$, by distortion against $\Psi(0)$, and the new one along the circle is at most $8|db|/s_0$ there, before the radial projection, of norm at most $1/|b|$. Let $z$ lie outside these disks, and let $\Psi(x)$ be the point of $\mathcal E$ nearest to $z$, in the chart $\Psi$ of its basin. Then $|x|\le1-s_0$, and $\Psi$ maps the disk of radius $s_0/2$ about $x$ into one of the disks. So $|z-\Psi(x)|\ge s_0|\Psi'(x)|/8$, by Koebe's theorem, while $|\Psi(x)-\Psi(0)|\le Cs_0^{-C}|\Psi'(x)|$ by distortion, and $\Psi(0)\in W_-$. Hence $\dist(z,W_-)\le Cs_0^{-C}\dist(z,\mathcal E)$.

The retracted path starts on the internal radius at $\rho_1$. We put in front of it the part of $\Gamma_{-s_0}$ from $z_n$ to the circle $|b|=\rho_1$ on the positive real radius, where $\chi$ is negative, followed by an arc of that circle parallel to the chosen arc of the boundary, up to the internal radius of the landing point. This gives the class of $\Gamma_{-s_0}$, by a deformation in the collar, which contains no point of $\mathcal E$. It costs $O(1/s_0)$: the first pieces stay at pseudohyperbolic distance bounded below from the points of $\mathcal E$, by \cref{st:cc.class}(a), and $1-|b|\ge s_0/C$ up to the stopping point, by the bounded distance from $b(0)$ on the central pieces and the stopping rule on the radius; their Euclidean lengths in $b$ are bounded, and we use Koebe's theorem.

\emph{Through the root.} Let $N_*=k+\lceil d/n_-\rceil+3$. On both charts, for $0<|\mu|<1+\varepsilon_F/N_*^2$, the points $z_0,\dots,z_n$ and $y_s$ move holomorphically without collisions, by \cref{st:fin.orbit} and the margin of heights, $N_*n_->n+d$. We transport the class of $\Gamma_s$ from $-s_0$ through the common parameter to $s_1$ by half-disk steps that double or halve the distance to the circle down to the scale $\varepsilon_F/(4N_*^2)$, with a disk about the root, the point $\xi$ of the chart of $H^-$ and $1$ of that of $H$, for the last part. There are $O(\log N_*)$ steps, so the length is at most $CN_*^Ce^{CK}$, by \cref{st:cc.move}(b). For this we use the paths $\hat\Gamma_s$ for $|s|\le s_2$ and $\Gamma_s$ elsewhere, and join the two choices at $s=\pm s_2$ by the homotopies with fixed endpoints of \cref{st:cc.class}(b). \Cref{st:cc.move}(b) holds for such a family: in its proof we pull back by the extended motion on each step and concatenate with these homotopies. So the class is carried through the root. The number of steps does not depend on the number $s_2$ of \cref{st:cc.class}(b), which depends on the period of $\vartheta$.

\emph{To the center of $H$.} At $s_1$ the only point of $\mathcal E$ in the critical basin has $b=2-\sqrt3<\frac13$. The part of $\Gamma_{s_1}$ from $z_n$ to the landing point and the internal radius from modulus $\frac12$ differ by a bounded correction as in the proof of \cref{st:cc.inner}, since each has bounded change of argument in $\chi$ and both starting points stay in a compact part of the punctured disk. One half-disk step based at $0$ with the points of $\mathcal E$, which stay distinct also at the center, takes us from the multiplier $\frac12$ to the center, by \cref{st:cc.inner}. Finally we retract away from internal moduli less than $\frac12$ and heights greater than $1$, which fixes the path of the pair and increases the length by a bounded factor, by the same radial comparison at fixed radii. Near $\infty$ we use the B\"ottcher coordinate $\Xi$: on $|\Xi|\ge e$ distortion gives $|dz|/|z|\ge|d\Xi|/(C|\Xi|)$, $0$ is a point of $\mathcal E$, and on $|\Xi|=e$ we use coordinate disks of unit size without points of $\mathcal E$. This proves (b), and (c) with $K=0$.
\end{proof}

\subsection{A common bound}\label{ssec:cc.common}

\needspace{4\baselineskip}
\begin{proposition}\label{st:cc.common}
There are absolute constants $D_\star$ and $p_\star$ with the following property. Let $p\ge p_\star$, and let $H$ be a satellite component of the main molecule such that the denominators of its chain are all at most $p$. Then at $c_H$ every pair has length at most $D_\star L$ at every real depth $d\ge nL^2$.
\end{proposition}

\begin{proof}
We fix $D_\star$ so large that for $K>D_\star L$ the bound \eqref{eq:sp.replace} is at most $\max(D_\star L,K^{3/4})$; we take $D_\star$ twice $C_6$ and enlarge it for the square root. We argue by induction along the chain, and fix a number $x\ge L^2$ of turns, that is, the depth $nx$. If the parent is a satellite component, then at every depth $nx'$ with $1+L^2/k\le x'\le x$ the hypothesis of \cref{st:cc.step}(b) holds with $K=D_\star L$ by induction, since the depth in turns of the parent is at least $L^2$; if the parent is the main cardioid we use \cref{st:cc.step}(c). This gives the bound $(10p(2+x))^{E_1}$ on this interval, with $E_1$ depending only on $D_\star$. We iterate \cref{st:sp.replace}(b) with the maximum above until $D_\star L$ is reached. Before the last application the logarithms of the bounds decrease geometrically, by the factor $\frac34$, and each application discards $2\tau+1=O(\log K)$ turns, as $K>D_\star L$. The total discard is at most $C(L+\log(2+x))$, and $x$ survives, since $1+L^2/2+C(L+\log(2+x))<x$ for all $x\ge L^2$ if $p$ is large.
\end{proof}
\section{The characteristic rays and a loop around the critical value}\label{sec:count}

With the bound $D_\star L$ for all pairs we build the loop at the center of $H$: a curve of hyperbolic length at most $B^C$ that surrounds a domain $P_l$ about the critical value, bounded by arcs of external rays and of an equipotential, and leaves the other points of $W$ outside (\cref{st:ct.loop}). \Cref{sec:transport} carries it to the parameters near the unit circle, where it bounds $\mathcal L$. The construction rests on \cref{st:ct.phaseone}: in the basin $D_1$ of the critical value, at depths $d\ge2nL^2$, the paths of all pairs end within $C\sqrt L$ of the part of the lifted arm from $0$ to $x_1$, in the based disk at its vertex. We work in $D_1$ because only there \cref{st:sp.replace}(a) holds without the term $C_6\log(2k)$, which may be of the order of $L$. The loop is short because it is the outer boundary of a neighborhood of radius $O(\sqrt L)$ of a preimage $\Sigma_t$ under $F^t$, with $t=O(\sqrt L)$, of a circle and a part of the arm in $D_1$; so its length is counted over a net of $\Sigma_t$ of at most $B^C$ points, and not over the $2^l$ points where $\partial P_l$ meets $\partial D_1$.

In this section $p\ge p_\star$, with the constant of \cref{st:cc.common}, and $H$ is a satellite component of the main molecule whose denominators are all at most $p$. We work at $c=c_H$, with $X=\C\setminus W$, the vertex $\alpha$ of $D_1$ and the based disk at $\alpha$. We assume that $p_\star$ is so large that $L$ is large.

\subsection{Pairs in the basin of the critical value}\label{ssec:ct.pairs}

\needspace{4\baselineskip}
\begin{lemma}\label{st:ct.phaseone}
There is an absolute constant $C$ with the following property. Let $(1,\varphi,\vartheta)$ be a pair and $d\ge2nL^2$, and let $u$ be the end of its lifted path at depth $d$. Then
\begin{equation}\label{eq:ct.fourteen}
d_\D(0,u)\le\log k+C\sqrt L ,
\end{equation}
and $u$ has distance at most $C\sqrt L$ from the part of the lifted arm of $D_1$ from $0$ to the point $x_1$ of \cref{st:ac.arms}.
\end{lemma}

\begin{proof}
By \cref{st:cc.common} we may apply \cref{st:sp.replace}(a) with $K=D_\star L$ and the depths from $nL^2$ to $d$; then $\tau\le C\log L$, and for a pair in $D_1$ the bound \eqref{eq:sp.anyphase} has no last term. This is \eqref{eq:ct.fourteen}, as $1+\tau+\sqrt K\le C\sqrt L$ for large $L$. So $u$ lies within $C\sqrt L$ of the part of the lifted arm from $0$ to $x_1$, as follows. If $1-|u|<1/k$ we move radially inwards to the deficit $1/k$, which costs at most $C\sqrt L$; let $u'$ be the resulting point. With $u'=u$ if no move is needed, we have $1-|u'|=\max(1-|u|,1/k)$ and $|u-u'|\le1/k$.
Thus \eqref{eq:sp.cone} at $u$ and the triangle inequality give $|u'-\eta(D_1)|\le C(1-|u'|)$ after increasing $C$. We compare $u'$ with the point of the lifted arm of the same modulus, which satisfies the same bound by \cref{st:ac.arms}(b), or with $x_1$ if this modulus is not reached before $x_1$; in the latter case the two deficits are comparable, since that of $x_1$ is of order $1/k$ by \cref{st:ac.arms}(a). In both cases the distance is bounded, by the formula for the metric of $\D$.
\end{proof}

\Cref{fig:disk} shows these objects in the universal covering.

\begin{figure}[t]
\centering

\caption{The based disk at the vertex $\alpha$ of $D_1$, schematic, with $k=8$, and the region near $\eta(D_1)$ enlarged. The lifted arms end at $\eta_0,\dots,\eta_{k-1}$, consecutive ends at distance of order $1/k$. The lifted arm $\Upsilon$ of $D_1$ (thick) ends at $\eta(D_1)$ and passes through $x_1$, over the point of internal modulus $\frac12$, at deficit of order $1/k$ and hyperbolic distance $\log k+O(1)$ from $0$. Dashed: the lift through $x_1$ of the circle $|b_1|=\frac12$. Shaded: the points within hyperbolic distance $r$ of the part of $\Upsilon$ from $0$ to $x_1$, drawn for a small $r$; for $r=C\sqrt L$ this set contains every point of deficit greater than $2e^{-C\sqrt L}$, so that it restricts the ends only near the circle. Dots: ends $u$ of lifted paths of pairs $(1,\varphi,\vartheta)$ at depths $d\ge2nL^2$; they lie in this set for $r=C\sqrt L$, by \cref{st:ct.phaseone}. One lifted path is drawn: the join, along $\Upsilon$ to $x_1$ and along the dashed curve, then the internal and the external ray to its end $u$ (dotted).}\label{fig:disk}
\end{figure}

\subsection{Dyadic angles and their neighboring rays}\label{ssec:ct.sides}
Let $\varphi$ be a dyadic internal angle of $D_1$, $2^m\varphi\equiv0$, and let $x(\varphi)$ be the landing point of its internal ray. The map $F^m$ takes $x(\varphi)$ to $\alpha$ and is conformal near it, and the arm of $D_1$ has two neighbors at $\alpha$, both external rays, by \cref{st:vx.order}(a). So the internal ray of angle $\varphi$ has two neighbors $R^\pm_\varphi$ among the external rays at $x(\varphi)$, $R^+_\varphi$ on the side of the internal angles slightly larger than $\varphi$. We write $R^\pm=R^\pm_0$; these are the rays at $\alpha$ next to the arm of $D_1$, the characteristic rays, whose angles bound the characteristic arc of the portrait of the vertices \cite[Lemma~2.6]{Mil00}. As $b_1$ preserves orientation, $R^+$ is the neighbor of the arm clockwise about $\alpha$, so the characteristic arc runs counterclockwise from the angle $\vartheta^+$ of $R^+$ to the angle $\vartheta^-$ of $R^-$; for the component $H$ of \cref{sec:strip} these are the rays $R_c(\vartheta_0)$ and $R_c(\vartheta_1)$ of \cref{st:st.incidence}(a). The boundaries of the domains $P_l$ of \cref{ssec:ct.piece} consist of arcs of the rays $R^\pm_\varphi$ with $\varphi=j/2^l$ and of an equipotential (\cref{st:ct.pieces}); so we need these rays for dyadic angles.

For a representative $\hat\varphi\in[-\frac12,\frac12]$ of $\varphi$, a sign and $d\in[0,\infty]$, \phantomsection\label{gl:side-path}the \emph{lifted ray path} is the lift to the based disk at $\alpha$, from $0$, of the join with $\hat\varphi$ (\cref{st:sp.join}, with this representative), the internal ray of angle $\varphi$ from modulus $\frac12$ to $x(\varphi)$, and the ray $R^\pm_\varphi$ to the point of depth $d$, or only to $x(\varphi)$ if $d=\infty$. Let $u^\pm(d)$ be its end. For $\varphi=\frac12$ both representatives $\pm\frac12$ occur, as limits, in the proof of \cref{st:ct.sides}(a). For $\varphi=0$ and $\hat\varphi=0$ the join cancels the radius, and $u^\pm(d)$ is the end of the lift of the arc of $R^\pm$ from $\alpha$ to depth $d$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:ct.sides}
There is an absolute constant $C$ with the following properties.
\begin{enumerate}
\item Let $\varphi$ be dyadic. For each of the two signs there is a representative $\hat\varphi$ such that, for all $d\in[2nL^2,\infty]$, the point $u^\pm(d)$ formed with $\hat\varphi$ satisfies \eqref{eq:ct.fourteen} and has distance at most $C\sqrt L$ from the part of the lifted arm from $0$ to $x_1$. For $\varphi=0$ the representative is $\hat\varphi=0$ for both signs.
\item For $\varphi=0$ and $d\ge0$ we have $u^\pm(d+n)=I(u^\pm(d))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We take one-sided limits. Let $\varphi_m\ne0$ be periodic internal angles that tend to $\varphi$ from the side of $R^+_\varphi$, let $\vartheta_m$ be the angle of any external ray that lands at $x(\varphi_m)$, and let $\hat\varphi$ be a limit of the representatives $\hat\varphi_m$ and $\vartheta_\infty$ a limit of the angles $\vartheta_m$, along a subsequence. The ray of angle $\vartheta_\infty$ lands at $x(\varphi)$, by continuity \cite[17.4--17.5]{Mil90} and \cref{st:vx.basins}(b). It is $R^+_\varphi$. Indeed we bound the angles $\varphi_m$ by a fixed periodic angle $\varphi_{m_0}$ on that side. Its internal and external rays, together with the internal ray of angle $\varphi$ and $R^+_\varphi$, form a Jordan curve through $\infty$ and $w_1$. The internal rays of the angles $\varphi_m$ between $\varphi$ and $\varphi_{m_0}$, and their external rays, lie on the side between them, which contains no other external ray at $x(\varphi)$, by the choice of $R^+_\varphi$. This proves the convergence of the angles. At fixed depth the paths converge uniformly, parametrized by the internal modulus and the height, so their lifts converge, and \cref{st:ct.phaseone} passes to the limit. Letting $d\to\infty$ gives the same bounds at the landing point.

(b) The map $F$ fixes each ray at $\alpha$, by \cref{st:vx.order}(b), and maps the arc of $R^\pm$ to depth $d+n$ onto the arc to depth $d$. Since $F\circ\pi\circ I=\pi$ and $I(0)=0$, the image under $I$ of the lift of the second arc is the lift of the first, by uniqueness of lifts.
\end{proof}

\Cref{sec:transport} follows the rays $R^\pm$ from a turn at which their lifts lie in a disk $\D_a$, on which $\pi$ is injective if $a\ge a_1$ (\cref{st:ac.embed}), or, for small $k$, near $0$; the next proposition bounds this turn.

\needspace{6\baselineskip}
\begin{proposition}\label{st:ct.entry}
There is an absolute constant $C_8$ such that the following holds for the points $u^\pm(d)$ of the lifts of $R^\pm$.
\begin{enumerate}
\item If $d\ge n(2L^2+C_8\sqrt L)$, then $|u^\pm(d)|<1-1/k$.
\item If $1\le a<k/2$ and $d\ge n(2L^2+C_8\sqrt L+C_8a)$, then $u^\pm(d)\in\D_a$.
\item If $0<x\le\frac14$ and $d\ge n(2L^2+C_8\sqrt L+C_8k\log(2/x))$, then $|u^\pm(d)|\le x$.
\end{enumerate}
\end{proposition}

\begin{proof}
We start separately at each $d_0\in[2nL^2,2nL^2+n)$, so that real depths are covered, and use \cref{st:ct.sides}(b). After $C\sqrt L$ turns the point has modulus less than $1-1/k$, by \eqref{eq:ct.fourteen} and the radial gain $\varpi_1$ of \cref{st:ac.gain}(a), and it stays there, by \cref{st:ac.gain}(b). After $Ca$ further turns it lies in $\D_a$, by the same contraction, as $\log(1-a/k)\ge-2a/k$ for $a<k/2$, and after $Ck\log(2/x)$ further turns its modulus is at most $x$.
\end{proof}

\subsection{The capped piece}\label{ssec:ct.piece}
The \phantomsection\label{gl:sectors}\emph{sectors} at a vertex are the open domains bounded by two consecutive external rays at it, together with the vertex; the \emph{width} of a sector is the length of the arc of the angles of its external rays. Let $\mathcal S_1$ be the sector at $\alpha$ that contains the arm of $D_1$, bounded by $R^\pm$, let $P_0=\mathcal S_1\cap\{G_c<1\}$, and call the arc $\mathcal S_1\cap\{G_c=1\}$ of the equipotential the \emph{cap}.

\needspace{3\baselineskip}
\begin{lemma}\label{st:ct.piece}
Let $H$ be a satellite component as in \cref{sec:vertices}, without the assumptions of this section on $p$, and let $c=c_H$. Then $\mathcal S_1$ is the critical value sector of the vertices \cite[Theorem~1.1]{Mil00}, the domain $P_0$ is a Jordan domain, it contains $D_1$, and $w_1$ is the only point of $W$ in $\overline{P_0}$.
\end{lemma}

\begin{proof}
By \cite[Theorem~1.1]{Mil00}, applied to the vertices, at each of which $k\ge2$ rays land (\cref{st:vx.order}(a)), exactly one sector at a vertex contains the critical value $w_1$ and has no other vertex in its closure. It contains $D_1$, which is connected, contains $w_1$ and meets no ray and no vertex; so the vertex $\alpha$ of $D_1$ lies in its closure, the sector is based at $\alpha$, and it is $\mathcal S_1$. A point $w_i\in\mathcal S_1$ has its basin in $\mathcal S_1$ for the same reason, so its vertex is $\alpha$ and its arm lies in $\mathcal S_1$; as arms and rays alternate at $\alpha$, $w_1$ is the only one. The basin $D_1$ lies below the cap. The cap cuts the Jordan sector between the two rays into the exterior Böttcher rectangle and $P_0$, so $P_0$ is Jordan. Its boundary consists of the cap, the ray segments and $\alpha$, all disjoint from $W$.
\end{proof}

\begin{figure}[t]
\centering

\caption{The pieces $P_0$ and $P_1$ at the center $c_H\approx-0.1226+0.7449i$ of \cref{fig:basins}, drawn from a computation, with $n=3$, $R^+=R(\frac17)$ and $R^-=R(\frac27)$, in the windows $[-1.02,2.02]\times[-0.02,3.02]$ (left) and $[-0.53,0.43]\times[0.40,1.14]$ (right). Gray: Fatou components, $D_1$ darker. Left: the capped piece $P_0$, bounded by $R^\pm$ up to the potential $1$ and the arc of this equipotential between them. Right: the rectangle enlarged. The boundary $\Gamma_1$ of $P_1$ (thick) consists of the points $\alpha=x(0)$ and $x(\frac12)$ of $\partial D_1$, the arcs of the rays $R(\frac17)$, $R(\frac9{56})$, $R(\frac{15}{56})$ and $R(\frac27)$ up to the potential $\frac18$, and two arcs of this equipotential, of angular width $\frac1{56}$, one joining $R(\frac17)$ to $R(\frac9{56})$ and one joining $R(\frac{15}{56})$ to $R(\frac27)$. Thin: the internal rays of $D_1$ of angles $0$ and $\frac12$.}\label{fig:pieces}
\end{figure}

For $l\ge1$ let $P_l$ be the component of $F^{-l}(P_0)$ that contains $w_1$, and $\Gamma_l=\partial P_l$ (\cref{fig:pieces}).

\needspace{3\baselineskip}
\begin{lemma}\label{st:ct.pieces}
The set $P_l$ is a Jordan domain, $F^l\colon P_l\to P_0$ is proper of degree $2^l$ and $w_1$ is the only point of $W$ in $\overline{P_l}$. We have $D_1\subset P_l$. The curve $\Gamma_l$ consists of the $2^l$ points $x(j/2^l)$, $0\le j<2^l$, of $\partial D_1$, of the arcs of the rays $R^\pm_{j/2^l}$ from these points up to the height $2^{-ln}$, and of $2^l$ arcs of the equipotential of height $2^{-ln}$, each of angular width less than $2^{-ln}$.
\end{lemma}

\begin{proof}
Since $F^l$ fixes $W$ pointwise and sends $\overline{P_l}$ into $\overline{P_0}$, only $w_1$ of $W$ belongs to $\overline{P_l}$. We enlarge $P_0$ slightly to a Jordan domain $P_0'$ whose closure contains no other point of $W$. The component of $F^{-l}(P_0')$ that contains $w_1$, with the preimages of $w_1$ removed, is a connected finite covering of the punctured disk $P_0'\setminus\{w_1\}$, hence a punctured disk, of degree the local degree $2^l$ of $F^l$ at $w_1$. So $P_l$ is a Jordan domain, by the model $z\mapsto z^{2^l}$, and $D_1\subset P_l$, by invariance. The points of $\Gamma_l$ over $\alpha$ are exactly the $2^l$ points of $\partial D_1$ with internal angles $j/2^l$, since these lie in $\overline{P_l}$ and are mapped to $\alpha$. The sides of $\Gamma_l$ at each of them are the two adjacent external rays up to the height $2^{-ln}$, by local conformality. Each of the arcs between them maps injectively onto the cap of $P_0$, so its angular width is the width of $\mathcal S_1$ times $2^{-ln}$, strictly less than $2^{-ln}$.
\end{proof}

\subsection{A loop around the piece}\label{ssec:ct.loop}
Let \phantomsection\label{gl:eps-Delta}$\varepsilon_\Delta>0$ be an absolute constant such that $\overline D(w_i,\varepsilon_\Delta\sigma_i)\subset\{|b_i|<\frac12\}$ for all $i$, by \cref{st:ac.spacing}(a), and put
\[
\Delta_i=\overline D(w_i,\varepsilon_\Delta\sigma_i),\qquad O_l=\C\setminus\Bigl(\overline{P_l}\cup\bigcup_{i\ne1}\Delta_i\Bigr).
\]

\needspace{4\baselineskip}
\begin{proposition}\label{st:ct.loop}
There is an absolute constant $C$ with the following property, if $p_\star$ is large enough. For $l=\lceil4L^2\rceil$ there is a piecewise smooth Jordan curve in $O_l$ with $\overline{P_l}$ inside and all $\Delta_i$, $i\ne1$, outside, whose length in the hyperbolic metric of $O_l$ is at most $B^C$.
\end{proposition}

\begin{proof}
Let $t=\lceil C_9\sqrt L\rceil$, with \phantomsection\label{gl:C18}$C_9$ fixed large below. The map $F^t\colon X_{tn}\to X$ is a covering. Let $\Sigma_t\subset\overline{D_1}$ be the union of the circle $|b_1|=\rho_t=2^{-2^{-t}}$ and of \phantomsection\label{gl:spokes}the $2^t$ \emph{spokes}, the parts of the internal rays of the angles $j/2^t$ from this circle to $\partial D_1$, and let $\hat\Sigma_t$ be $\Sigma_t$ together with the disk $|b_1|\le\rho_t$. Let $\Sigma_0$ be the circle $|b_1|=\frac12$ together with the part of the arm with $\frac12\le b_1\le1$. Since $b_1\circ F^t=b_1^{2^t}$, the map $F^t$ takes the circle $|b_1|=\rho_t$ onto the circle $|b_1|=\frac12$ and each spoke onto this part of the arm, so it maps $\Sigma_t$ onto $\Sigma_0$. We shall thicken the circle and the spokes to a neighborhood that covers $\Gamma_l$, and then use winding numbers to show that the outer boundary of this neighborhood leaves the disks $\Delta_i$, $i\ne1$, outside.

\emph{The curve $\Gamma_l$ near $\Sigma_t$.} We first show
\begin{equation}\label{eq:ct.fifteen}
d_{X_{tn}}(z,\Sigma_t)\le\rho_*=C_{10}\sqrt L\qquad(z\in\Gamma_l),
\end{equation}
with \phantomsection\label{gl:C19}$C_{10}$ independent of $C_9$ once $p$ is large. The curve $\Gamma_l$ consists of sides, the arcs of the rays $R^\pm_{j/2^l}$ up to the height $2^{-ln}$, and caps, the arcs of the equipotential between them.

Let $z$ lie on a side of $\Gamma_l$, an arc of a ray $R^\pm_{j/2^l}$. The map $F^t$ takes this arc into the ray $R^\pm_{j/2^{l-t}}$, as it is conformal near $x(j/2^l)$ and takes the internal ray of angle $j/2^l$ to that of angle $j/2^{l-t}$, and it multiplies heights by $2^{tn}$. So $F^t(z)$ lies on a side of $\Gamma_{l-t}$ at depth at least $(l-t)n\ge2nL^2$, or at its landing point. Let $\varphi=j/2^{l-t}$. By \cref{st:ct.sides}(a), for the sign of this side there is a representative $\hat\varphi$ such that, in the based disk, the end of the lifted ray path of $F^t(z)$, formed with $\hat\varphi$, is within $C\sqrt L$ of a point of the lifted arm between $0$ and $x_1$; we call the projection of this point the selected point. We project the connecting geodesic segment to $X$ and lift it back by $F^t\colon X_{tn}\to X$, starting at $z$. The lift has $X_{tn}$-length at most $C\sqrt L$, since $\pi$ and $F^t$ preserve lengths.

The end of the lift lies on a spoke. Indeed, since $\D$ is simply connected, the segment is homotopic, with fixed endpoints, to the lifted ray path backwards followed by the lifted arm from $0$ to the point. So before lifting, the projected segment is homotopic in $X$, with fixed endpoints, to the path back along the ray to $x(\varphi)$, down the internal ray of angle $\varphi$ to modulus $\frac12$, back around by the winding $\hat\varphi$ and out along the arm to the selected point. We lift this path by $F^t$ from $z$. The part on the ray lifts to the side of $\Gamma_l$ back to $\partial D_1$, and the internal ray lifts to the internal ray of angle $j/2^l$ down to the modulus $\rho_t$. The winding lifts to an arc of the circle $|b_1|=\rho_t$ that winds by $-\hat\varphi/2^t$ from the angle $j/2^l$, and so ends at a multiple of $2^{-t}$, as $\hat\varphi\equiv j/2^{l-t}$. The part on the arm lifts to a part of the spoke at this angle. Since the homotopy lifts with fixed endpoints, the lift of the segment ends at the same point.

A point on a cap adds at most $2\pi$. Indeed, the image of the cap under $F^t$ is an arc of the equipotential of height $2^{-(l-t)n}$, of angular width at most $2^{tn}2^{-ln}$, that is, at most its height. In logarithmic Böttcher coordinates the exterior of $K_c$ is covered by the right half-plane, whose hyperbolic metric dominates that of $X$. There the image of the cap is a vertical segment of length at most $2\pi$ times its distance from the imaginary axis, so its $X$-length is at most $2\pi$. So the cap joins the point to an end of a side by a path of $X_{tn}$-length at most $2\pi$. The constant $C$ in the bound for the sides is absolute, and $l-t\ge2L^2$ once $p$ is large; so $C_{10}$ does not depend on $C_9$.

\emph{Winding numbers.} Next, every path of $X_{tn}$-length at most $2\rho_*+10$ between points of $\Sigma_t$, closed inside $\hat\Sigma_t$, has winding number zero about every $w_i$, $i\ne1$. Along the closing path we use a branch of the argument about $w_i$ on the closed basin $\overline{D_1}$, which contains $\hat\Sigma_t$ and not $w_i$; so the winding number does not depend on the closing path.

First, a path in $X$ of length $s$ from $\Sigma_0$ changes the argument about any point of $W$ by at most $Ce^s$. Indeed, the injectivity radius of $X$ is at least $1/C$ on $\Sigma_0$, by \cref{st:ac.arms}(d), so at length $s$ along the path it is at least $e^{-s}/C$, by \eqref{eq:chart:lip}. Koebe's theorem on the embedded disk then bounds the change of the argument per unit of $X$-length there by $Ce^s$, as in the proof of \cref{st:cc.step}, and we integrate. Along the arm itself the bound is $C\log(2k)$, by \cref{st:ac.arms}(c),(d): the arm has $X$-length at most $C\log(10k)$ and injectivity radius at least $1/C$.

Suppose that some such path has nonzero winding number about some $w_i$, $i\ne1$. We close it by the path $Q$ in $\hat\Sigma_t$ that runs along the internal ray of one end to $w_1$ and back out along the internal ray of the other end, or along the segment between the ends if they lie on one internal ray of $D_1$; on the spokes these rays run in $\Sigma_t$, and inside the circle in the disk $|b_1|\le\rho_t$. We replace the path by a geodesic polygon in $X_{tn}$ with the same ends, homotopic to it in $X_{tn}$ with fixed ends, of $X_{tn}$-length at most $2\rho_*+11$, in general position with respect to itself and to $Q$. The polygon followed by $Q$ has the same nonzero winding number about $w_i$, as $w_i\notin X_{tn}$, so by \cref{st:sp.jordan}(b) one of its Jordan curves, $J$, surrounds $w_i$.

The image of $J$ under $F^t$ winds at least $2^t$ times about $w_i$, by the argument principle, since $F^t(w_i)=w_i$ and $F^t$ has local degree $2^t$ at $w_i$. We bound this winding from above. The arcs of $J$ on the polygon map into the image of the polygon, a path of $X$-length at most $2\rho_*+11$ that starts on $F^t(\Sigma_t)=\Sigma_0$, as $F^t\colon X_{tn}\to X$ is a covering; so the argument about $w_i$ varies along them by at most $Ce^{2\rho_*+11}$ in all. The arcs of $J$ on $Q$ map into at most two arms up to modulus $\frac12$ and two inner radii, from modulus $\frac12$ to $w_1$. On the arms the variation is at most $C\log(2k)$. On the inner radii it is bounded by Koebe's theorem for the inverse of $b_1$, which omits $w_i$: at modulus $r$ the argument changes at most at the rate $4/(1-r^2)$, and we integrate up to $\frac12$. So $2^t\le C(e^{2\rho_*+11}+\log(2k))$. This is impossible if $C_9$ is large, as $t\ge C_9\sqrt L$, $\rho_*=C_{10}\sqrt L$ with $C_{10}$ independent of $C_9$, and $\log(2k)\le L$.

\emph{The disks $\Delta_i$.} Also, for $i\ne1$, the set $\Delta_i\cap X_{tn}$ has distance greater than $\rho_*+6$ from $\Sigma_t$. Indeed, $F^t$ maps it to internal modulus at most $2^{-2^t}$ in $D_i$, as $\Delta_i\subset\{|b_i|<\frac12\}$ and $b_i\circ F^t=b_i^{2^t}$. There the cusp height at $w_i$ is at least $2^t\log2/(2\pi)$, by the Schwarz lemma, as the modulus of the cusp coordinate is at most that of the internal coordinate. All cusp heights on $\Sigma_0$ are bounded by \cref{st:ac.spacing}(c), since its points have height $0$ and internal modulus at least $\frac12$. A path in $X_{tn}$ from $\Delta_i$ to $\Sigma_t$ maps to a path in $X$ of the same length from the image of $\Delta_i\cap X_{tn}$ to $\Sigma_0$, and along it the logarithm of the cusp height changes at most by the length. So the path has length at least $t\log2-C$, which exceeds $\rho_*+6$ if $C_9$ is large.

\emph{The curve.} Now we construct the curve. The set $\Sigma_0$ has $X$-length at most $C\log(2k)$, by \cref{st:ac.arms}(c),(d). The map $F^t$ takes $\Sigma_t$ onto $\Sigma_0$ with at most $2^t$ preimages at each point, so $\Sigma_t$ has $X_{tn}$-length at most $C2^t\log(2k)$. We take a $\frac1{10}$-net of $\Sigma_t$ of at most $C2^t\log(2k)$ points, and let $V$ be the union of the open $X_{tn}$-balls about these points, with radii between $\rho_*+2$ and $\rho_*+3$. It is connected, as each of these balls meets the connected set $\Sigma_t$, which lies in $V$. It contains $\Gamma_l$, by \eqref{eq:ct.fifteen}. Its boundary lies in finitely many projected hyperbolic circles. Each of them has length at most $Ce^{\rho_*}$, so their total length is at most $C2^t\log(2k)e^{\rho_*}\le B^C$, as $2^t$, $\log(2k)$ and $e^{\rho_*}$ are at most powers of $B=e^{\sqrt L}$.

We choose the radii generically, so that all intersections, also self-intersections, are transverse and no three arcs pass through a point. The balls have compact closures. So the outer boundary of $V$ is a piecewise smooth Jordan curve; locally at a crossing only one exterior corner remains. The curve encloses $V$, hence $\Gamma_l=\partial P_l$, and so $\overline{P_l}$.

The disks $\Delta_i$, $i\ne1$, lie outside the curve. Indeed, we divide the curve into arcs of length less than $1$, and we join their ends to points of the net by paths of length at most $\rho_*+3$, along radii of the balls on whose boundary circles they lie. Each arc, with the joining paths at its two ends, is a path of $X_{tn}$-length at most $2\rho_*+7$ between points of $\Sigma_t$. So it has winding number zero about $w_i$, closed inside $\hat\Sigma_t$, by the bound for winding numbers above. The winding number of the curve about $w_i$ is the sum of these winding numbers, as the joining paths cancel and the closing paths form a closed path in $\hat\Sigma_t$. So it is zero, and $w_i$ lies outside the curve. Every open unit $X_{tn}$-ball about a point of the curve misses $\Gamma_l$ and these disks, by the distances to the net. Its points have distance greater than $\rho_*+1$ from every point of the net, since the curve lies outside the balls of radius at least $\rho_*+2$ about them, while $\Gamma_l$ lies within $\rho_*+\frac1{10}$ of the net. They have distance less than $\rho_*+4$ from $\Sigma_t$, while $\Delta_i\cap X_{tn}$ has distance greater than $\rho_*+6$. In particular the curve misses the disks $\Delta_i$, and so they lie outside it. Each such ball is connected and contains a point of the curve, which lies outside $\overline{P_l}$; as it misses $\Gamma_l$, it lies outside $\overline{P_l}$, hence in $O_l$. By the Schwarz lemma on lifted unit disks the density increases by at most the factor $\coth\frac12$ in passing from $X_{tn}$ to $O_l$, so the curve has $O_l$-length at most $B^C$.
\end{proof}
\section{Transport to the parameters near the circle}\label{sec:transport}

We show that near a point $\zeta\ne1$ of the unit circle in the multiplier chart, within a power of $1/B_\delta$, the loop length $\mathcal L$ is at most a power of $B_\delta$ (\cref{st:tp.main}); \cref{sec:records} puts this bound into \eqref{eq:idea}. We carry the loop of \cref{st:ct.loop} from the center of $H$ along a radius by quasiconformal motions. The loop goes around the domain $P_l$ of \cref{sec:count}, whose boundary consists mostly of external rays, and outside $M$ only the parts of these rays above the height of the critical point are defined. The characteristic rays $R^\pm$, however, enter a neighborhood of their landing point $\alpha$ on which the branch $g$ of $F^{-1}$ that fixes $\alpha$ contracts towards $\alpha$, and from there on two fundamental arcs of each ray determine the rest. The work is to find such a neighborhood that contains none of the points of the critical orbit that are moved, at every parameter of the radius, and to reach it after a number of turns bounded by a power of $B_\delta$ (\cref{st:tp.turn}), with the disks of \cref{sec:moving} if $k$ is large and with round disks about $\alpha$ if $k$ is small; here we use that $g$ contracts towards $\alpha$ by a factor at most $1-c_5\delta^2/(2k)$. The motion is then composed of $O(\log B_\delta)$ steps of dilatation at most $3$, and this gives the bound. In this section $p$, $H$, $\zeta$ and $\delta$ are as in \cref{st:tp.main}, and $\mathcal P$ and $\Pi$ are as in \cref{ssec:mv.param}.

\needspace{5\baselineskip}
\begin{proposition}\label{st:tp.main}
There is an absolute constant $C_\star\ge1$ such that the following holds if $p_\star$ is large enough. Let $p\ge p_\star$, let $H$ be a satellite component of the main molecule whose denominators are all at most $p$, and let $|\zeta|=1$ and $1/p\le\delta\le1$ with $|1-\zeta|\ge\delta$, and $B_\delta=B+1/\delta$. Let $|\mu-\zeta|<B_\delta^{-C_\star}$, and let $c=\psi_H(\mu)$ be a point of $N_H$ other than its root. Then
\begin{equation}\label{eq:tp.main}
\mathcal L(c)\le B_\delta^{C_\star} .
\end{equation}
\end{proposition}

\needspace{7\baselineskip}
\subsection{Disks free of the critical orbit}\label{ssec:tp.exclusion}
The domains about the vertex in which we follow the rays in \cref{ssec:tp.capture} must contain none of the points of the critical orbit that are moved. For large $k$ we take the images of disks $\D_a$, and the next lemma gives this at the end of the radius.

\begin{lemma}\label{st:tp.exclusion}
There is an absolute constant $C_{11}$ with the following property. Let $k\ge B_\delta^{C_{11}}$, let $\mu=r\zeta$ with $0\le r<1$, and let
\begin{equation}\label{eq:tp.exclusion}
B_\delta^{C_{11}}\Bigl(1+\log\frac2{1-r}\Bigr)^2\le a<k .
\end{equation}
Then at every vertex $\alpha$ the set $\pi_\alpha(\D_a)$ contains no point $z_j$, $j\ge0$, at the parameter $\psi_H(\mu)$.
\end{lemma}

\begin{proof}
We have $|1-r\zeta|^2=(1-r)^2+r|1-\zeta|^2$, so $|1-\mu|\ge\delta/4$ and $\mu\in\Pi$. Let $A_0\le B^{C_E}$ be a bound that holds at $\mu$, by \cref{st:mv.disks}(c), and let $a\ge CA_0$, $a<k$. The disk $\D_{a/2}$ has margin at least $\log(a/(2A_0))$ in $\D_{A_0}$. No point of $\pi(\D_{a/2})$ has internal modulus at most $\frac12$, since through such a point there is a nontrivial loop of length at most $2\pi/\log2$ in the punctured basin.

At a point $x\in D_i\cap\pi(\D_{a/2})$ we have
\begin{equation}\label{eq:tp.density}
\varrho_X(x)\le Ca^{-1/2}\varrho_{D_i}(x) .
\end{equation}
Indeed, let $\mathcal Z$ be the $D_i$-ball of a small fixed radius about $x$. It avoids the internal moduli less than $\frac14$, and it has $X$-radius less than $\frac14\log2$, by comparison with the punctured basin away from $w_i$; this is less than the margin between $\partial\D_{a/2}$ and $\partial\D_{a/4}$. So it lifts to a set $\tilde{\mathcal Z}\subset\D_{a/4}$. Its images under the inverse lifts $I_{jn_-}$, $0\le j<k$, lie in $\D_{a/8}$, by the Schwarz lemma on $\D_{A_0}$, which gives $|I_{jn_-}(u)|\le(1-a/(4k))/(1-A_0/k)\le1-a/(8k)$ for $|u|<1-a/(4k)$, as $a\ge8A_0$. So the complementary inverse lift $I_{(k-j)n_-}$ can be applied to them, and $I_{(k-j)n_-}\circ I_{jn_-}=I$, an identity of germs at $0$ (\cref{ssec:mv.scales}), holds on $\D_{a/4}$. These images project to disjoint sets. Indeed, if $y$ lay in the projections for $j<j'$, then $f^{jn_-}(y)$ and $f^{j'n_-}(y)$ would both lie in $D_i$, and $f^{(j'-j)n_-}$ would take a point of $D_i$ back to $D_i$ in strictly between $0$ and $n$ iterates. Their areas are comparable from below with that of $\tilde{\mathcal Z}$, since $I$ has hyperbolic derivative bounded below on $\D_{a/4}$, by its displacement bound $A_0/k$ and Cauchy's estimate on $\D_{A_0}$, and the complementary inverse lift $I_{(k-j)n_-}$ has bounded hyperbolic derivative on $\D_{a/8}$, by the Schwarz--Pick lemma. All the projections here are injective, by the embedded disk and the inverse branch property. The area of $\D_{a/8}$ is at most $Ck/a$, so that of $\tilde{\mathcal Z}$ is at most $C/a$. Let $\iota$ be the lift of the inclusion of $\mathcal Z$ into $X$ onto $\tilde{\mathcal Z}$. In disk coordinates of $D_i$ and of $\D$ centered at $x$ and at its lift, $\mathcal Z$ is a disk of fixed Euclidean radius, and the integral of $|\iota'|^2$ over it is the Euclidean area of $\tilde{\mathcal Z}$, at most its hyperbolic area $O(1/a)$. The mean value inequality for $\iota'$ gives \eqref{eq:tp.density}.

Every point $z_j$ has internal modulus at most $|\mu|/(1+\sqrt{1-|\mu|^2})$, by \cref{st:vx.basins}(a). If one lay in $\pi(\D_a)$, its internal radius up to modulus $\frac12$, of $D_i$-length at most $C\log(2/(1-r))$, would cross the band from $\partial\D_a$ to $\partial\D_{a/2}$, which needs $X$-length at least $\log2$ there. This contradicts \eqref{eq:tp.density} under \eqref{eq:tp.exclusion}, if $C_{11}$ is large.
\end{proof}

\subsection{Following two fundamental arcs}\label{ssec:tp.capture}
Let $l=\lceil4L^2\rceil$, and let $N\ge l+10$ be an integer with $N\ge1/(c_5\delta)$, which we fix after \cref{st:tp.turn} as a power of $B_\delta$. Let
\[
\epsilon=\frac{\varepsilon_F}{16N^2},\qquad\mu_*=\Bigl(1-\frac\epsilon{16}\Bigr)\zeta .
\]
Then $D(\zeta,\epsilon)\subset\Pi\cap\mathcal P$, and \cref{st:fin.orbit} with $j=4N$ applies there: $z_0,\dots,z_{4Nn}$ are distinct and $G_c(0)<2^{-4Nn}$. \phantomsection\label{gl:marks}We call the points $z_1,\dots,z_{(l+1)n}$ of the critical orbit the \emph{marks}; in particular they avoid $W$ and $\VV$, since otherwise the orbit would repeat after $n$ more iterates, and their heights are less than $2^{-(N+2)n}$.

We follow the radius from $0$ to $\mu_*$ (\cref{fig:steps}): first by the initial step from $0$ to $\rho_3\zeta$, with a small absolute $\rho_3\le r_*/4$, small enough that $h^{-1}(z_i)\in\Delta_i$ in \cref{ssec:tp.motion}, and then by steps $\varphi_i(s)=\mu_i+\frac12\rho_3(1-|\mu_i|)s$ to $\mu_{i+1}=\mu_i+\frac18\rho_3(1-|\mu_i|)\zeta$, or to $\mu_*$ if this is closer. These steps lie in $\D\cap\Pi$. Indeed, $|\mu_i|+\frac12\rho_3(1-|\mu_i|)<1$, and $|1-\mu_i|\ge\delta/2$ by the identity for $|1-r\zeta|^2$ in the proof of \cref{st:tp.exclusion}, as $|1-\mu_i|^2\ge\max\bigl((1-|\mu_i|)^2,|\mu_i|\delta^2\bigr)\ge\delta^2/4$; since $1-|\mu_i|\le|1-\mu_i|$ and $\rho_3\le1$, every point $\mu$ of the step satisfies
\[
|1-\mu|\ge|1-\mu_i|-\tfrac12\rho_3(1-|\mu_i|)\ge\tfrac12|1-\mu_i|\ge\tfrac\delta4 .
\]
There are $O(1+\log N)$ of them. We finish with the step $\varphi_*(s)=\mu_*+\frac12\epsilon s$, used for $|s|\le\frac12$; its quarter disk contains $D(\zeta,\epsilon/16)$. In the interior disks the whole exterior of $K_c$ and its landing points move with the parameter. On the last disk only the parts of the rays above the height of the critical point are defined.

\begin{figure}[t]
\centering
\begin{tikzpicture}[line cap=round,line join=round,>=stealth,font=\small]
\fill[black!10] (0,0) circle (2.300);
\fill[black!10] (1.478,1.762) circle (0.460);
\begin{scope}\clip (0,0) circle (2.300);
\fill[white] (2.300,0.000) circle (0.460);
\draw[line width=0.4pt,densely dashed] (2.300,0.000) circle (0.460);
\end{scope}
\draw[line width=0.4pt] (0,0) circle (2.300);
\draw[line width=0.4pt] (1.478,1.762) circle (0.460);
\draw[line width=0.3pt] (0,0) -- (1.464,1.744);
\draw[->,line width=0.6pt,shorten >=1.5pt] (0,0) -- (0.444,0.529);
\draw[line width=0.3pt] (0.444,0.529) circle (0.483);
\draw[line width=0.3pt] (0.599,0.714) circle (0.411);
\draw[line width=0.3pt] (0.731,0.871) circle (0.349);
\draw[line width=0.3pt] (0.843,1.004) circle (0.297);
\draw[line width=0.3pt] (0.938,1.118) circle (0.252);
\draw[line width=0.3pt] (1.019,1.215) circle (0.214);
\draw[line width=0.3pt] (1.088,1.297) circle (0.182);
\draw[line width=0.3pt] (1.147,1.367) circle (0.155);
\draw[line width=0.3pt] (1.196,1.426) circle (0.132);
\draw[line width=0.3pt] (1.239,1.476) circle (0.112);
\draw[line width=0.3pt] (1.275,1.519) circle (0.095);
\draw[line width=0.3pt] (1.305,1.556) circle (0.081);
\draw[line width=0.3pt] (1.331,1.586) circle (0.069);
\draw[line width=0.3pt] (1.353,1.613) circle (0.058);
\draw[line width=0.3pt] (1.372,1.635) circle (0.050);
\draw[line width=0.3pt] (1.388,1.654) circle (0.042);
\draw[line width=0.3pt] (1.402,1.670) circle (0.036);
\draw[line width=0.3pt] (1.413,1.684) circle (0.030);
\draw[line width=0.3pt] (1.423,1.696) circle (0.026);
\draw[line width=0.3pt] (1.431,1.706) circle (0.022);
\draw[line width=0.3pt] (1.438,1.714) circle (0.019);
\draw[line width=0.3pt] (1.444,1.721) circle (0.016);
\draw[line width=0.3pt] (1.449,1.727) circle (0.014);
\draw[line width=0.3pt] (1.454,1.733) circle (0.011);
\draw[line width=0.3pt] (1.457,1.737) circle (0.010);
\draw[line width=0.3pt] (1.461,1.741) circle (0.008);
\draw[line width=0.3pt] (1.463,1.744) circle (0.007);
\draw[line width=0.7pt] (1.464,1.744) circle (0.092);
\fill (0.000,0.000) circle (1.1pt);
\fill (2.300,0.000) circle (1.1pt);
\fill (1.478,1.762) circle (1.1pt);
\fill (0.444,0.529) circle (1.1pt);
\node[anchor=north,inner sep=2pt] at (0,0) {$0$};
\node[anchor=west,inner sep=2pt] at (2.300,0.000) {$1$};
\node[anchor=south west,inner sep=1pt] at (1.700,2.026) {$\zeta$};
\node at (-1.035,-1.035) {$\Pi$};
\draw[line width=0.3pt] (1.340,1.624) rectangle (1.616,1.900);
\begin{scope}
\clip (4.440,-1.560) rectangle (8.760,2.760);
\fill[black!10] (4.440,-1.560) rectangle (8.760,2.760);
\draw[line width=0.4pt] (14.637,-8.978) -- (14.605,-8.923) -- (14.573,-8.869) -- (14.542,-8.814) -- (14.510,-8.760) -- (14.478,-8.706) -- (14.446,-8.651) -- (14.414,-8.597) -- (14.382,-8.543) -- (14.349,-8.489) -- (14.317,-8.435) -- (14.284,-8.381) -- (14.252,-8.327) -- (14.219,-8.273) -- (14.186,-8.219) -- (14.153,-8.166) -- (14.120,-8.112) -- (14.087,-8.058) -- (14.054,-8.005) -- (14.021,-7.951) -- (13.988,-7.898) -- (13.954,-7.844) -- (13.921,-7.791) -- (13.887,-7.738) -- (13.853,-7.685) -- (13.820,-7.631) -- (13.786,-7.578) -- (13.752,-7.525) -- (13.718,-7.472) -- (13.683,-7.419) -- (13.649,-7.367) -- (13.615,-7.314) -- (13.580,-7.261) -- (13.546,-7.208) -- (13.511,-7.156) -- (13.476,-7.103) -- (13.442,-7.051) -- (13.407,-6.998) -- (13.372,-6.946) -- (13.337,-6.894) -- (13.301,-6.841) -- (13.266,-6.789) -- (13.231,-6.737) -- (13.195,-6.685) -- (13.160,-6.633) -- (13.124,-6.581) -- (13.088,-6.529) -- (13.053,-6.477) -- (13.017,-6.426) -- (12.981,-6.374) -- (12.945,-6.322) -- (12.908,-6.271) -- (12.872,-6.219) -- (12.836,-6.168) -- (12.799,-6.117) -- (12.763,-6.065) -- (12.726,-6.014) -- (12.689,-5.963) -- (12.653,-5.912) -- (12.616,-5.861) -- (12.579,-5.810) -- (12.542,-5.759) -- (12.504,-5.708) -- (12.467,-5.657) -- (12.430,-5.606) -- (12.392,-5.556) -- (12.355,-5.505) -- (12.317,-5.455) -- (12.280,-5.404) -- (12.242,-5.354) -- (12.204,-5.303) -- (12.166,-5.253) -- (12.128,-5.203) -- (12.090,-5.153) -- (12.051,-5.103) -- (12.013,-5.053) -- (11.975,-5.003) -- (11.936,-4.953) -- (11.898,-4.903) -- (11.859,-4.854) -- (11.820,-4.804) -- (11.781,-4.754) -- (11.743,-4.705) -- (11.703,-4.655) -- (11.664,-4.606) -- (11.625,-4.557) -- (11.586,-4.507) -- (11.547,-4.458) -- (11.507,-4.409) -- (11.468,-4.360) -- (11.428,-4.311) -- (11.388,-4.262) -- (11.348,-4.213) -- (11.309,-4.165) -- (11.269,-4.116) -- (11.229,-4.067) -- (11.188,-4.019) -- (11.148,-3.970) -- (11.108,-3.922) -- (11.068,-3.873) -- (11.027,-3.825) -- (10.987,-3.777) -- (10.946,-3.729) -- (10.905,-3.681) -- (10.864,-3.633) -- (10.824,-3.585) -- (10.783,-3.537) -- (10.741,-3.489) -- (10.700,-3.442) -- (10.659,-3.394) -- (10.618,-3.346) -- (10.576,-3.299) -- (10.535,-3.252) -- (10.493,-3.204) -- (10.452,-3.157) -- (10.410,-3.110) -- (10.368,-3.063) -- (10.326,-3.016) -- (10.284,-2.969) -- (10.242,-2.922) -- (10.200,-2.875) -- (10.158,-2.828) -- (10.116,-2.781) -- (10.073,-2.735) -- (10.031,-2.688) -- (9.988,-2.642) -- (9.946,-2.595) -- (9.903,-2.549) -- (9.860,-2.503) -- (9.817,-2.457) -- (9.774,-2.411) -- (9.731,-2.365) -- (9.688,-2.319) -- (9.645,-2.273) -- (9.602,-2.227) -- (9.558,-2.181) -- (9.515,-2.136) -- (9.472,-2.090) -- (9.428,-2.045) -- (9.384,-1.999) -- (9.341,-1.954) -- (9.297,-1.909) -- (9.253,-1.864) -- (9.209,-1.819) -- (9.165,-1.774) -- (9.121,-1.729) -- (9.076,-1.684) -- (9.032,-1.639) -- (8.988,-1.594) -- (8.943,-1.550) -- (8.899,-1.505) -- (8.854,-1.461) -- (8.809,-1.416) -- (8.765,-1.372) -- (8.720,-1.328) -- (8.675,-1.283) -- (8.630,-1.239) -- (8.585,-1.195) -- (8.540,-1.151) -- (8.495,-1.108) -- (8.449,-1.064) -- (8.404,-1.020) -- (8.358,-0.977) -- (8.313,-0.933) -- (8.267,-0.890) -- (8.222,-0.846) -- (8.176,-0.803) -- (8.130,-0.760) -- (8.084,-0.717) -- (8.038,-0.674) -- (7.992,-0.631) -- (7.946,-0.588) -- (7.900,-0.545) -- (7.853,-0.502) -- (7.807,-0.460) -- (7.761,-0.417) -- (7.714,-0.375) -- (7.667,-0.332) -- (7.621,-0.290) -- (7.574,-0.248) -- (7.527,-0.205) -- (7.480,-0.163) -- (7.433,-0.121) -- (7.386,-0.079) -- (7.339,-0.038) -- (7.292,0.004) -- (7.245,0.046) -- (7.198,0.087) -- (7.150,0.129) -- (7.103,0.170) -- (7.055,0.212) -- (7.008,0.253) -- (6.960,0.294) -- (6.912,0.335) -- (6.864,0.376) -- (6.816,0.417) -- (6.768,0.458) -- (6.720,0.499) -- (6.672,0.539) -- (6.624,0.580) -- (6.576,0.620) -- (6.528,0.661) -- (6.479,0.701) -- (6.431,0.741) -- (6.382,0.781) -- (6.334,0.821) -- (6.285,0.861) -- (6.236,0.901) -- (6.187,0.941) -- (6.138,0.981) -- (6.089,1.020) -- (6.040,1.060) -- (5.991,1.099) -- (5.942,1.139) -- (5.893,1.178) -- (5.844,1.217) -- (5.794,1.256) -- (5.745,1.296) -- (5.695,1.334) -- (5.646,1.373) -- (5.596,1.412) -- (5.546,1.451) -- (5.497,1.489) -- (5.447,1.528) -- (5.397,1.566) -- (5.347,1.605) -- (5.297,1.643) -- (5.247,1.681) -- (5.197,1.719) -- (5.146,1.757) -- (5.096,1.795) -- (5.046,1.833) -- (4.995,1.871) -- (4.945,1.908) -- (4.894,1.946) -- (4.844,1.983) -- (4.793,2.021) -- (4.742,2.058) -- (4.691,2.095) -- (4.640,2.132) -- (4.589,2.169) -- (4.538,2.206) -- (4.487,2.243) -- (4.436,2.280) -- (4.385,2.316) -- (4.334,2.353) -- (4.282,2.389) -- (4.231,2.426) -- (4.179,2.462) -- (4.128,2.498) -- (4.076,2.534) -- (4.024,2.570) -- (3.973,2.606) -- (3.921,2.642) -- (3.869,2.678) -- (3.817,2.714) -- (3.765,2.749) -- (3.713,2.785) -- (3.661,2.820) -- (3.609,2.855) -- (3.557,2.891) -- (3.504,2.926) -- (3.452,2.961) -- (3.400,2.996) -- (3.347,3.031) -- (3.295,3.065) -- (3.242,3.100) -- (3.189,3.135) -- (3.137,3.169) -- (3.084,3.203) -- (3.031,3.238) -- (2.978,3.272) -- (2.925,3.306) -- (2.872,3.340) -- (2.819,3.374) -- (2.766,3.408) -- (2.713,3.441) -- (2.659,3.475) -- (2.606,3.509) -- (2.553,3.542) -- (2.499,3.575) -- (2.446,3.609) -- (2.392,3.642) -- (2.339,3.675) -- (2.285,3.708) -- (2.231,3.741) -- (2.178,3.774) -- (2.124,3.806) -- (2.070,3.839) -- (2.016,3.871) -- (1.962,3.904) -- (1.908,3.936) -- (1.854,3.968) -- (1.800,4.001) -- (1.745,4.033) -- (1.691,4.065) -- (1.637,4.096) -- (1.582,4.128) -- (1.528,4.160) -- (1.473,4.191) -- (1.419,4.223) -- (1.364,4.254) -- (1.309,4.286) -- (1.255,4.317) -- (1.200,4.348) -- (1.145,4.379) -- (1.090,4.410) -- (1.035,4.441) -- (0.980,4.471) -- (0.925,4.502) -- (0.870,4.532) -- (0.815,4.563) -- (0.760,4.593) -- (0.704,4.623) -- (0.649,4.653) -- (0.594,4.683) -- (0.538,4.713) -- (0.483,4.743) -- (0.427,4.773) -- (0.372,4.803) -- (0.316,4.832) -- (0.260,4.862) -- (0.205,4.891) -- (0.149,4.920) -- (0.093,4.949) -- (0.037,4.978) -- (-0.019,5.007) -- (-0.075,5.036) -- (-0.131,5.065) -- (-0.187,5.094) -- (-0.243,5.122) -- (-0.299,5.151) -- (-0.355,5.179) -- (-0.412,5.207) -- (-0.468,5.235) -- (-0.524,5.264) -- (-0.581,5.292) -- (-0.637,5.319) -- (-0.694,5.347) -- (-0.751,5.375) -- (-0.807,5.402) -- (-0.864,5.430) -- (-0.921,5.457) -- (-0.977,5.485) -- (-1.034,5.512) -- (-1.091,5.539) -- (-1.148,5.566) -- (-1.205,5.593) -- (-1.262,5.619) -- (-1.319,5.646) -- (-1.376,5.673) -- (-1.433,5.699) -- (-1.490,5.726) -- (-1.548,5.752) -- (-1.605,5.778) -- (-1.662,5.804) -- (-1.720,5.830) -- (-1.777,5.856) -- (-1.835,5.882) -- (-1.892,5.907) -- (-1.950,5.933) -- (-2.007,5.959) -- (-2.065,5.984) -- (-2.123,6.009) -- (-2.180,6.034) -- (-2.238,6.059) -- (-2.296,6.084) -- (-2.354,6.109) -- (-2.412,6.134) -- (-2.470,6.159) -- (-2.528,6.183) -- (-2.586,6.208) -- (-2.644,6.232) -- (-2.702,6.256) -- (-2.760,6.281) -- (-2.818,6.305) -- (-2.877,6.329) -- (-2.935,6.352) -- (-2.993,6.376) -- (-3.052,6.400) -- (-3.110,6.423) -- (-3.168,6.447) -- (-3.227,6.470) -- (-3.286,6.493) -- (-3.344,6.517) -- (-3.403,6.540) -- (-3.461,6.563) -- (-3.520,6.585) -- (-3.579,6.608) -- (-3.638,6.631) -- (-3.696,6.653) -- (-3.755,6.676) -- (-3.814,6.698) -- (-3.873,6.720) -- (-3.932,6.742) -- (-3.991,6.764) -- (-4.050,6.786) -- (-4.109,6.808) -- (-4.168,6.830) -- (-4.228,6.851);
\draw[line width=0.3pt] (3.823,-2.709) -- (6.369,0.324);
\draw[line width=0.3pt] (3.889,-2.630) circle (1.265);
\draw[line width=0.3pt] (4.296,-2.146) circle (1.075);
\draw[line width=0.3pt] (4.642,-1.734) circle (0.914);
\draw[line width=0.3pt] (4.935,-1.384) circle (0.777);
\draw[line width=0.3pt] (5.185,-1.086) circle (0.660);
\draw[line width=0.3pt] (5.397,-0.833) circle (0.561);
\draw[line width=0.3pt] (5.578,-0.618) circle (0.477);
\draw[line width=0.3pt] (5.731,-0.436) circle (0.406);
\draw[line width=0.3pt] (5.861,-0.280) circle (0.345);
\draw[line width=0.3pt] (5.972,-0.148) circle (0.293);
\draw[line width=0.3pt] (6.066,-0.036) circle (0.249);
\draw[line width=0.3pt] (6.146,0.059) circle (0.212);
\draw[line width=0.3pt] (6.214,0.140) circle (0.180);
\draw[line width=0.3pt] (6.272,0.209) circle (0.153);
\draw[line width=0.3pt] (6.321,0.268) circle (0.130);
\draw[line width=0.3pt] (6.363,0.318) circle (0.111);
\fill[black!35] (6.600,0.600) circle (0.360);
\draw[line width=0.5pt,densely dashed] (6.369,0.324) circle (0.720);
\draw[line width=0.7pt] (6.369,0.324) circle (1.440);
\end{scope}
\draw[line width=0.3pt] (4.440,-1.560) rectangle (8.760,2.760);
\fill[white,draw=black,line width=0.4pt] (6.600,0.600) circle (1.3pt);
\fill (6.369,0.324) circle (1.1pt);
\draw[line width=0.3pt] (6.600,0.600) -- ++(1.45,0.55) node[anchor=west,inner sep=1.5pt] {$\zeta$};
\draw[line width=0.3pt] (6.369,0.324) -- ++(-1.4,0) node[anchor=east,inner sep=1.5pt] {$\mu_*$};
\node[anchor=south west,inner sep=1.5pt,rotate=-36.7] at (4.487,2.243) {$|\mu|=1$};
\end{tikzpicture}
\caption{The steps of \cref{ssec:tp.capture} in the multiplier plane, schematic, with fewer and larger steps than in the text. Left: the set $\Pi$ (shaded), which omits the disk $|1-\mu|<\delta/4$ (dashed) and contains the disk $D(\zeta,c_5\delta^2)$; the initial step from $0$ to $\rho_3\zeta$ (arrow), and the half disks of the steps along the radius, whose radii are proportional to $1-|\mu_i|$. Right: the square near $\zeta$ enlarged. The last steps along the radius end at $\mu_*$, and the half disk of the last step (thick) crosses the unit circle; its quarter disk (dashed) contains $D(\zeta,\epsilon/16)$ (dark). The thick and the dashed circle are centered at $\mu_*$ (dot), the dark disk at $\zeta$ (open dot).}\label{fig:steps}
\end{figure}

With the angles $\vartheta^\pm$ of the rays $R^\pm$ (\cref{ssec:ct.sides}), for $0\le d\le(N+2)n$ let $y^\pm(d)$ be the point of depth $d$ and external angle $\vartheta^\pm$; it is defined and holomorphic on $\D\cup D(\zeta,\epsilon)$, as $2^{-d}>G_c(0)$, and it is not a mark.

\needspace{4\baselineskip}
\begin{definition}\label{st:tp.capture}
Let $0\le j\le N$. A domain $\mathcal U$ about the vertex $\alpha$ \emph{holds the rays at turn $j$} if the branch $g$ of $F^{-1}$ that fixes $\alpha$ maps $\mathcal U$ into itself and its iterates contract to $\alpha$, $\mathcal U$ contains the arcs $\{y^\pm(d):jn\le d\le(j+2)n\}$, and
\[
g\bigl(y^\pm(d)\bigr)=y^\pm(d+n)\qquad(jn\le d\le(j+1)n).
\]
\end{definition}

The two arcs of each ray in the definition are two fundamental arcs under $F$; the equation for $g$ takes the first onto the second, and the later arcs are obtained from them by lifting. They exist, with their B\"ottcher coordinates, as long as $j\le N$. At interior parameters a domain that holds the rays at turn $j$ determines their whole lower part, by uniqueness of the lifts of successive arcs from their shared endpoints, and it holds them at every later turn up to $N$. On the last disk, where only the parts of the rays above the height of the critical point are defined, the same rule defines curves that we call the \emph{tails} of the rays; if $K_c$ is connected, they are the lower parts of the true rays (\cref{ssec:tp.motion}). Let
\[
\mathcal Q=B_\delta+1+\log N .
\]

\needspace{5\baselineskip}
\begin{lemma}\label{st:tp.turn}
There is an absolute constant $C_{12}$ with the following property, if $p_\star$ is large enough. Suppose that $\mathcal Q^{C_{12}}\le N$. Then there is an integer $j\le\mathcal Q^{C_{12}}$ such that at every parameter of the half disk of the last step some domain about $\alpha$ that contains none of the marks holds the rays at turn $j$.
\end{lemma}

\begin{proof}
We follow the parameter along the steps from $0$ to $\mu_*$. At each parameter we keep a turn $j$ and a domain about $\alpha$ that holds the rays at turn $j$. Following the rays for $w$ more turns means replacing $j$ by $j+w$, and what we estimate is the total number of turns. Each such number and each exponent of the radii below is bounded by a power of $\mathcal Q$ whose exponent depends only on the absolute constants and not on $N$. We use \cref{st:mv.disks} at each parameter of the radius separately.

\emph{Large $k$.} Let $k\ge\mathcal Q^{E_0}$, with an absolute $E_0$ fixed below. We use the domains $\pi(\D_a)$ of \cref{st:mv.disks}. For an interior step, if $\pi(\D_{a'})$, with $a'=(B_\delta a)^{C_E}$, holds the rays at its start, then $\pi(\D_a)$ holds them at every parameter of its half disk, provided $a\ge B_\delta^{C_E}$ and $a'<k/2$. Indeed, we move $W$, $\VV$ and the arcs of the rays by a holomorphic motion and apply \eqref{eq:mv.seven}. For the equation for $g$ we move a path from the vertex to a point of an arc inside the smaller disk; its image stays in the new domain of $g$ along the step, by the same inclusions. The ends of the lifts are continuous simple preimages, and they agree at the start with the prescribed points one turn later, so they agree throughout. The half disks lie in $\Pi$, so \eqref{eq:mv.gain} holds on them. At the end of the step, which is the start of the next one, $\lceil C\delta^{-2}a'\rceil$ more turns bring the arcs of the rays from $\pi(\D_a)$ into $\pi(\D_{a'})$, since multiplication by $1-c_5\delta^2/(2k)$ that many times takes $\D_a$ into $\D_{a'}$; so $\pi(\D_{a'})$ holds the rays at the turn $j+\lceil C\delta^{-2}a'\rceil$ there. At $c_H$ the rays enter $\pi(\D_{a'})$ after $\lceil2L^2+C_8\sqrt L+C_8a'\rceil$ turns, by \cref{st:ct.entry}(b) and \cref{st:ct.sides}(b), and as $\pi$ is injective on $\D_{a'}$, this domain holds the rays at that turn. We take $a=B_\delta^{C_E}$ on the interior steps.

For the last step let $a$ be the larger of $B_\delta^{C_E}$ and $B_\delta^{C_{11}}(1+\log(32/\epsilon))^2$. This is the lower bound in \eqref{eq:tp.exclusion} at $\mu_*$, where $1-r=\epsilon/16$, and it is bounded by a power of $\mathcal Q$, since $\log(32/\epsilon)=2\log N+O(1)$. Let $a'=(B_\delta a)^{C_E}$ and $a''=(B_\delta a')^{C_E}$. At $\mu_*$ we follow the rays for $\lceil C\delta^{-2}a''\rceil$ more turns, until their arcs lie in $\pi(\D_{a''})$, and the argument for an interior step shows that $\pi(\D_{a'})$ holds the rays at every parameter of the half disk of the last step. This domain misses $z_1,\dots,z_{(l+1)n}$: at $\mu_*$ the set $\pi(\D_a)$ contains no point $z_j$, by \cref{st:tp.exclusion}, and the second inclusion in \eqref{eq:mv.seven}, for a marked motion that also carries $z_1,\dots,z_{(l+1)n}$, carries this to the half disk. All the numbers $a$, $a'$, $a''$ and the numbers of turns used after the first $2L^2$ are bounded by powers of $\mathcal Q$, so there is a fixed $E_0$ such that $k\ge\mathcal Q^{E_0}$ implies all the conditions on $k$ used here, including $k>2a''$ and $k\ge B_\delta^{C_{11}}$.

\emph{Small $k$.} For $k<\mathcal Q^{E_0}$ let $s_\alpha=\min_{1\le i\le n}|z_i-\alpha|$; we use the round disk of radius $xs_\alpha$ about $\alpha$. The branch of $F^{-1}$ that fixes $\alpha$ is univalent on $D(\alpha,s_\alpha)$, so by \eqref{eq:mv.contract} and Koebe's distortion theorem it decreases the distances to $\alpha$ by a factor at most $1-c_5\delta^2/(2k)$ on $D(\alpha,xs_\alpha)$, for $x=c_5\delta^2/(8k)$. This holds at the centers of the steps and on the half disk of the last step, also with any smaller $s_\alpha$. To keep an arc of a ray in this disk through a step it suffices that it lies within $x's_\alpha$ of $\alpha$ at the start, with $x'=c_6x^3$ and a small absolute constant $c_6>0$. Indeed, the ratios $(y^\pm(d)-\alpha)/(z_i-\alpha)$ omit $0$ and $1$, by the heights, every point of the half disk lies within hyperbolic distance $\log3$ of the center of its step, and \eqref{eq:cy.omit} applies to each of them, with the factor $e^{\log3}=3$, which gives the cube in $x'$. The equation for $g$ persists by simple continuation on the round disks. For the initial step the ratios are defined also at $0$, since the vertex is not a mark. To start, a small absolute disk about $0$ in the based disk embeds at the center, by \cref{st:ac.arms}(d), and Koebe's theorem gives $|\pi(u)-\alpha|\le C|u|s_\alpha$ near $0$, since the image misses $z_1,\dots,z_n$. So, by \cref{st:ct.entry}(c), $D(\alpha,x's_\alpha)$ holds the rays after at most $2L^2+C\sqrt L+Ck\log(2/x')$ turns, using the radial path in the disk for the equation for $g$. Each interior step costs at most $Ck\delta^{-2}\log(2/x')$ further turns, to bring the rays from the radius $xs_\alpha$ back to $x's_\alpha$.

At $\mu_*$ every mark has distance at least $\epsilon^Cs_\alpha$ from the vertex. Indeed, its distance in its basin $D_i$ from the first of $z_1,\dots,z_n$ in the same basin is $O(\log(2/\epsilon))$, by the bound for the internal moduli in \cref{st:vx.basins}(a), and the density of $D_i$ at $z$ is at least $1/(2|z-\alpha|)$, by Koebe's theorem. At $\mu_*$ we follow the rays until they lie within $x'\epsilon^Cs_\alpha$ of $\alpha$, and on the last half disk we apply \eqref{eq:cy.omit} to the ratios formed with all the $(l+1)n$ marks, taking for $s_\alpha$ the least distance from $\alpha$ to a mark. So a round disk that contains none of the marks holds the rays.

\emph{The number of turns.} For small $k$, decreasing the radius of the round disk by a factor $e^{-\beta}$ takes at most $1+Ck\delta^{-2}\beta$ turns, with $\beta\le C(\log(2/x)+\log(2/\epsilon))$, $k<\mathcal Q^{E_0}$ and $\delta^{-1}\le B_\delta$; at the center the rays are first held after at most $2L^2+C\sqrt L+Ck\log(2/x')$ turns. For large $k$ each step costs at most $1+C\delta^{-2}a''$ turns, and at the center they are first held after $\lceil2L^2+C_8\sqrt L+C_8a'\rceil$ turns. In both cases there are $C(1+\log N)$ steps, and $L^2\le B$ for large $p$. So the turn at which the rays are held on the half disk of the last step is at most $\mathcal Q^{C_{12}}$, with an absolute $C_{12}$. Up to this turn all the arcs of the rays that we used exist, by the hypothesis $\mathcal Q^{C_{12}}\le N$.
\end{proof}

We now fix \phantomsection\label{gl:C22}$C_{13}=2C_{12}+10$ and $N=\lceil B_\delta^{C_{13}}\rceil$. Then $N\ge l+10$ and $N\ge1/(c_5\delta)$, and $\mathcal Q\le2B_\delta$ for large $p$, so $\mathcal Q^{C_{12}}\le N$ and \cref{st:tp.turn} applies.

\subsection{The marked boundary}\label{ssec:tp.motion}
Here we build a quasiconformal map $h$ from $c_H$ to the parameters $c=\psi_H(\mu)$, $\mu\in D(\mu_*,\epsilon/8)$, with dilatation at most $B_\delta^C$, such that $h^{-1}(z_i)\in\Delta_i$ at the center for every $i$, $z_1$ lies inside $h(\Gamma_l)$, and, if $K_c$ is connected, $h$ takes the caps and the sides of $\Gamma_l$ to arcs of the same equipotentials and external rays.

On the last open half disk we continue the tails by $g$. Each new point depends holomorphically on the parameter, by simple inversion along the arcs, since the domains of \cref{st:tp.turn} that hold the rays avoid $z_1,\dots,z_n$. We lift the next arc from its known starting point, and as the compact preceding arc avoids the critical values, local continuation along a finite subdivision gives holomorphic dependence near each parameter. The tails land at the moving vertex, by contraction. Their heights remain $2^{-d}$, by the functional equation of $G_c$, and points of equal height on the two rays remain different, since forward iteration takes them to different points of the arcs of \cref{st:tp.capture} or of the known part. Together with the cap at height $1$ and the vertex they form a holomorphic motion of $\Gamma_0=\partial P_0$ that avoids all the marks. Indeed, the heights separate the known arcs from the marks. The tails lie in the domains of \cref{st:tp.turn} that hold the rays, which miss the marks by \cref{st:tp.exclusion} at $\mu_*$ and the inverse inclusion in \eqref{eq:mv.seven} for large $k$, and by the choice of the radius as a minimum over the distances to all $(l+1)n$ marks for small $k$. If $K_c$ is connected, these are the true rays, by uniqueness of the lifts from the known arcs.

On each step we lift $\Gamma_0$ under $F^l$ and move its whole preimage by simple continuation, since the first $ln$ critical values are avoided. We add $W$ and, except on the initial step, $z_1,\dots,z_n$, and we keep $\infty$ fixed throughout, as in \cref{ssec:mv.steps}; on the initial step we take the extension over the unit multiplier disk and restrict it, as there. There is no collision, by invariance and the avoidance up to $(l+1)n$; in the interior this avoidance holds because the points $z_j$ lie in the basins. We extend the motion over each step to the sphere \cite{Slo91}. Consecutive steps meet at a parameter $|s|\le\frac14$ of the earlier one, and we compose the extended motions there; at such a parameter, and at every parameter of a half disk, the extended motion has dilatation at most $3$ \cite[Theorem~1]{BR86}. The resulting map $h$ from $c_H$ to $c=\psi_H(\mu)$, $\mu\in D(\mu_*,\epsilon/8)$, has dilatation at most $3^{C(1+\log N)}\le B_\delta^C$. Let $\Delta_i$ be the disks of \cref{ssec:ct.loop}. At the center $h^{-1}(z_i)\in\Delta_i$, where $\Delta_n=\Delta_0$: on the initial step this is the bound $|x_i-w_i|\le\varepsilon_2\sigma_i$ of the proof of \cref{st:mv.step}, with $\varepsilon_\Delta$ in place of $\varepsilon_2$, which holds as $\rho_3$ is small, and the later steps carry $z_i$ as a marked point. In particular $z_1$ lies inside $h(\Gamma_l)$, since $\Delta_1\subset D_1\subset P_l$. If $K_c$ is connected, the caps keep their labels, by continuation of the fixed B\"ottcher coordinates, as $l<N$, and the sides are the corresponding external rays, by lifting from the ends of the caps.

\subsection{Containment}\label{ssec:tp.proof}
\begin{proof}[Proof of \cref{st:tp.main}]
Let $c=\psi_H(\mu)\in N_H$ with $\mu\in D(\zeta,\epsilon/16)$, other than the root. We show that the small filled Julia set $\mathcal K$ lies in the closed bounded side of $h(\Gamma_l)$, without any assumption of local connectivity. The set $\mathcal K$ can meet $h(\Gamma_l)$ only at the finitely many landing points. If $x$ is such a point, then $F^l(x)=\alpha\in\mathcal K$, and $F^l$ is univalent near $x$, since the critical values are avoided. Both rays of $\Gamma_0$ at $\alpha$ have the same direction, and this lets us join them outside $\mathcal K$ near $\alpha$ below. Indeed, their angles $\vartheta^\pm$ are fixed under multiplication by $2^n$, by \cref{st:vx.order}(b) at the center, and the transported rays keep their angles, so they are fixed by $F$. By \cref{st:cyl.directions}(a) their directions are fixed points of the external map $A$ of $F$ (\cref{ssec:cyl.circle}), which has only one fixed point on the circle. They can be joined outside $\mathcal K$ in every neighborhood of $\alpha$. Indeed, about that direction $v$ in the exterior coordinate $w$ of $\mathcal K$ we use the outer arcs of the circles $|w-v|=r$. Both rays meet these arcs for all small $r$. The lengths $\sigma(r)$ of the images of the arcs satisfy $\int_0^{r_0}\sigma(r)^2\,dr/r<\infty$, by the Cauchy--Schwarz inequality and the finite area of the image near the circle, so we may take a sequence of lengths tending to $0$, using intersections on the landing tails. Lifting these connecting arcs to $x$ gives the same at $x$, by invariance. If a point of $\mathcal K$ lay outside, we would replace small neighborhoods of all the meeting points on the curve by these detours, keeping the winding numbers about this point and about $z_1$. These are different, which contradicts the connectedness of $\mathcal K$.

The loop of \cref{st:ct.loop} lies in a domain contained in the plane without $\overline{P_l}$ and the points $h^{-1}(z_i)$, $i\ne1$, and inclusion decreases lengths. The transport of the infimum of the lengths in the class under $h$ costs at most a factor $B_\delta^C$, by \cref{st:cyl.qc} for $\Xi=h$, with $\overline{P_l}$ as the compact set $\mathcal K_0$ and the points $h^{-1}(z_i)$, $i\ne1$, as the finite set. A further inclusion, using the containment, gives $\mathcal L(c)\le B_\delta^C$, as $B^C\le B_\delta^C$. Finally $\epsilon/16\ge B_\delta^{-3C_{13}}$ for large $p$, and we take $C_\star$ larger than $3C_{13}$ and the exponent just obtained.
\end{proof}
\section{The copies at the records}\label{sec:records}

The bounds of \cref{sec:cylinder,sec:transport} now give \cref{thm:disk}, and this ends the first step.

The multiplier at the root of $N_j$ of the cycle that is attracting in $H$ is $\zeta=e(t_j)$. We show that on $N_j$ it stays within $C'p^{-9/10}$ of $\zeta$, by the bound of \cref{st:cyl.multiplier} for $H$ if $t_j$ is not too close to $0$, and by the bound for the parent of $H$ if $q_{j-1}$ is small. In both cases the length $\mathcal L$ that enters is bounded by \cref{st:tp.main}, applied at a point of the unit circle whose distance from $1$ is at least a small power of $1/p$.

\subsection{Constants}\label{ssec:rec.constants}
Let $C_\star\ge1$ be the constant of \cref{st:tp.main}, and \phantomsection\label{gl:theta1}put
\[
b=\frac1{10C_\star},\qquad\theta=\frac b{3C_\star}=\frac1{30C_\star^2},\qquad r=p^{-1/4} .
\]
Then $\theta<b\le\frac1{10}<\frac14$, $C_\star\theta=b/3<b$, $C_\star b=\frac1{10}$ and $(C_\star+1)\theta\le2C_\star\theta\le\frac1{15}$. We have $\log B/\log p\to0$ as $p\to\infty$, so $B\le p^{\theta}$ for large $p$. \phantomsection\label{gl:p0}We take $p_0\ge p_\star$ so large that every inequality below that is stated for large $p$ holds for $p\ge p_0$. These are the constants $\theta$, $b$ and $p_0$ of \cref{thm:disk}.

\subsection{Proof of \texorpdfstring{\cref{thm:disk}}{Theorem 1.2}}\label{ssec:rec.proof}
Let the nest, $j$ and $p\ge p_0$ be as in the theorem. The component $H$ is a satellite component of the main molecule whose chain has the denominators $q_1,\dots,q_{j-1}$, all less than $p$. Let $k=q_{j-1}$, let $H^-$ be the parent of $H$, which is the main component of $N_{j-2}$ and the main cardioid if $j=2$, and let $\xi=e(t_{j-1})$, so that $H$ is attached to $H^-$ at $\psi_{H^-}(\xi)$. Let $H'$ be the main component of $N_j$, which is attached to $H$ at the internal angle $t_j$ with denominator $p$, so that $N_j=N_{H'}$, and let $\hat c=\psi_H(\zeta)$ be its root, $\zeta=e(t_j)$. As in \cref{ssec:chart:copy} let $\mu(c)$ be the multiplier of the cycle $\mathcal O(c)$ of \cref{st:le.tune}(b) at $c\in N_j$, and let $Q$ be the component of
\[
\{c\in N_j:|\mu(c)-\zeta|\le r/2\}
\]
that contains $\hat c$. For large $p$ the closed disk $\overline{D(\zeta,r/2)}$ lies in $D(0,1+\varkappa/2)$, and its center is the multiplier $e(t_j)=\zeta$ at the root, so \cref{st:ch.copy}(a), with $r/2$ in place of $r$, gives $c=\psi_H(\mu(c))$ for $c\in Q$.

\emph{Claim.} $|\mu(c)-\zeta|<r/4$ for every $c\in Q$.

At $c=\hat c$ we have $\mu=\zeta$. Let $c\in Q$, $c\ne\hat c$, and $\mu=\mu(c)$, so that $c=\psi_H(\mu)$ and $|\mu-\zeta|\le r/2$. The point $c$ lies in $N_H$, and it is not the root of $N_H$, which is not in $N_j$. We use that $|1-e(x)|=2|\sin\pi x|\ge4|x|$ for $|x|\le\frac12$.

\emph{The case $|t_j|\ge p^{-b}$.} Let $\delta=p^{-b}$. Then $1/p\le\delta\le1$ and $|1-\zeta|\ge4|t_j|\ge\delta$, so $\zeta$ and $\delta$ are as in \cref{ssec:mv.param} for $H$. For large $p$ we have $B_\delta=B+p^b\le2p^b$, so
\[
B_\delta^{C_\star}\le2^{C_\star}p^{C_\star b}=2^{C_\star}p^{1/10},
\]
and $|\mu-\zeta|\le r/2=p^{-1/4}/2<2^{-C_\star}p^{-1/10}\le B_\delta^{-C_\star}$. By \cref{st:tp.main}, $\mathcal L(c)\le2^{C_\star}p^{1/10}$. The first bound of \cref{st:cyl.multiplier}, for $H'$ attached to $H$ at $t_j$, gives
\[
|\mu-\zeta|\le\exp\Bigl(\frac{C(1+2^{C_\star}p^{1/10})}p\Bigr)-1\le C'p^{-9/10},
\]
which is less than $r/4=p^{-1/4}/4$ for large $p$.

\emph{The case $|t_j|<p^{-b}$.} Then $k<p^\theta$, by the hypothesis of the theorem. We first bound the length $\mathcal L^-(c)$ of \cref{st:le.def} for the parent $H^-$ at $c$. If $H^-$ is the main cardioid, then $\mathcal L^-(c)=0$ (\cref{ssec:cyl.loop}). Let $H^-$ be a satellite component. Since $r\le p^{-b}$, we have
\[
|\mu-1|\le|\mu-\zeta|+|\zeta-1|\le\frac r2+2\pi|t_j|\le8p^{-b} .
\]
For large $p$ we have $8p^{-b}<r_1$, so \eqref{eq:chart:parent}, for $H$ and its parent $H^-$, gives $c=\psi_{H^-}(\mu')$ with $\mu'=\xi e^{Z(\mu)/k^2}$, and $|Z(\mu)|\le2|1-\mu|\le16p^{-b}$ by \eqref{eq:chart:Z}, as $r_1\le1/(2C_1)$. Hence
\[
|\mu'-\xi|\le\frac{2|Z(\mu)|}{k^2}\le\frac{32p^{-b}}{k^2} .
\]
We apply \cref{st:tp.main} to $H^-$, whose chain has the denominators $q_1,\dots,q_{j-2}$, all less than $p$, at the point $\xi$ of the unit circle with $\delta=1/k$. Here $1/p\le\delta\le1$ and $|1-\xi|\ge4|t_{j-1}|\ge4/k\ge\delta$, since $t_{j-1}$ has denominator $k$. For large $p$ we have $B_{1/k}=B+k\le2p^\theta$, so
\[
B_{1/k}^{C_\star}\le2^{C_\star}p^{C_\star\theta}=2^{C_\star}p^{b/3},
\]
and $|\mu'-\xi|\le32p^{-b}<2^{-C_\star}p^{-b/3}\le B_{1/k}^{-C_\star}$ for large $p$. The point $c=\psi_{H^-}(\mu')$ lies in $N_{H^-}$ and is not its root, which is not in $N_H$. So \cref{st:tp.main} gives $\mathcal L^-(c)\le2^{C_\star}p^{C_\star\theta}$, which also holds if $H^-$ is the main cardioid.

The second bound of \cref{st:cyl.multiplier}, for $H'$ attached to the satellite component $H$ with parent $H^-$ and last denominator $k<p^\theta$, gives
\[
|\mu-\zeta|\le\exp\Bigl(\frac{Ck(1+2^{C_\star}p^{C_\star\theta})}p\Bigr)-1\le C'p^{-1+(C_\star+1)\theta}\le C'p^{-14/15},
\]
which is less than $r/4$ for large $p$. This proves the claim.

\emph{The whole copy.} By the claim, $|\mu-\zeta|<r/2$ on $Q$, so $Q$ contains no point at which $|\mu-\zeta|=r/2$. By \cref{st:ch.copy}(c), with $r/2$ in place of $r$, the function $|\mu-\zeta|$ is less than $r/2$ on all of $N_j$, and $Q=N_j$. So the bounds in the proof of the claim hold on all of $N_j$, and as $p^{-14/15}\le p^{-9/10}$ they give $|\mu-\zeta|\le C'p^{-9/10}$ there, with the larger of the two constants $C'$. Now \cref{st:ch.copy}(c) with $2C'p^{-9/10}$ in place of $r$, whose disk lies in $D(0,1+\varkappa/2)$ for large $p$, puts $N_j$ in the closed disk of radius $2CC's_Hp^{-9/10}$ about $\hat c$, where $C$ is the constant of that lemma. This proves \cref{thm:disk}.\qed
\contentspart{The second step: the ray of the sibling}
\section{The setting of the second step and the angles of the sibling}\label{sec:strip}

At the records of \eqref{eq:hyp} the rotation number $t_j$ is close to $0$ and the preceding denominator $k=q_{j-1}$ is large. The passage to the parent of $H$ in \cref{sec:records} cost a factor $k$ in \eqref{eq:idea}, so that bound need not be small here. The second step uses instead that $k$ is large; near the root of $H$ it makes the points of the cycle all alike on the scale of their neighbors (\cref{sec:edges}).

This section fixes the setting of the proof of \cref{thm:multiplier}, with the conventions on limits for the rest of the paper (\cref{ssec:st.setting}), and finds the angles of the sibling. Douady's tuning algorithm gives the angles of the two parameter rays that land at the root of the sibling, and the angles $\gamma_d$, $1\le d\le q$, that the orbit of the critical value takes every $n$ steps along the ray of the smaller one (\cref{st:st.angles}). At the center of $H$ the dynamical rays of the angles $\gamma_d$ land on the boundary of the basin of the critical value, at the internal angles $2^{q-d}/(2^q-1)$ (\cref{st:st.incidence}), and along the ray of the sibling the critical orbit passes near the points of these rays.

\subsection{Setting}\label{ssec:st.setting}
In \cref{ssec:st.setting,ssec:st.T}, \cref{ssec:cn.connector} and \crefrange{sec:angles}{sec:crossing} we fix a satellite nest $M=N_0\supset N_1\supset N_2\supset\cdots$ with rotation numbers $t_i$ and denominators $q_i$, \phantomsection\label{gl:theta2}a number $\theta\in(0,1)$, and an index $j\ge2$ at which $p=q_j$ is a record and \eqref{eq:hyp} holds. The number $\theta$, and $p_0$ below, are those of \cref{thm:multiplier}, not those of \cref{thm:disk}. Let $H$ be the main component of $N_{j-1}$, let $n$ be its period and $s_H$ its conformal radius at the center, and put
\[
N=N_j,\qquad t=t_j,\qquad k=q_{j-1}.
\]
Since $N_0=M$, the component $H$ is a satellite component of the main molecule, attached to its parent $H^-$ with last denominator $k$ (\cref{ssec:length:return}). We write $\mu$ for the multiplier of the cycle that is attracting in $H$, continued holomorphically. For $\mu$ in the domain of the chart $\psi_H$ of \cref{st:2.2} we put $c=\psi_H(\mu)$, $f=f_c$, $F=f^n$ and $z_l=f^l(0)$.

Complex conjugation $c\mapsto\bar c$ maps $M$ onto itself. It carries the nest to the satellite nest with rotation numbers $-t_i$, taken modulo $1$ in $(-\frac12,\frac12]$, with the same denominators and records, and it preserves diameters and conformal radii and changes $\mu$ to $\bar\mu$. So the hypotheses and the conclusions of \cref{thm:multiplier} are invariant, and we may assume that
\[
0<t\le p^{-\theta}.
\]
Put $q=\lfloor p^{\theta/2}\rfloor$, and let $S$ be the component attached to $H$ at the internal angle $1/q$, the main component of the sibling of $N$. Then
\[
k\ge p^\theta\ge q^2,\qquad \frac1t\ge p^\theta\ge q^2 .
\]
Both $H$ and $S$ are satellite components of the main molecule, their last denominators $k$ and $q$ tend to infinity with $p$, and every denominator in their chains is at most $p$, since $p$ is a record and $q<p$. \phantomsection\label{gl:U}We put
\[
U=1+\log^2(2p),
\]
so that $U=o(q^a)$ for every fixed $a>0$; it is of the order of $L^2$ for the number $L=\log(10p)$ of \cref{sec:moving}. Up to a constant factor it bounds the number of turns after which the external rays at the vertices enter a fixed disk at the center of $H$ (\cref{st:ct.entry}(b), \cref{st:ra.center}), and the distance, in the coordinate $T$ of \cref{ssec:st.T}, from the root of $S$ at which the ray of the sibling starts (\cref{st:ra.displacement,st:cn.connector}).

\emph{Limits and constants.} \phantomsection\label{gl:absolute}Constants are absolute, that is, independent of $H$, $k$, $n$, the nest and $\theta$, unless we name what they depend on. In \cref{sec:edges,sec:flow,sec:root}, $H$ is any satellite component of the main molecule, and in \cref{sec:rays} before \cref{ssec:cn.connector} any one whose denominators are all at most $p$; \phantomsection\label{gl:eventually}$o(1)$ and ``eventually'' refer to every sequence of components and variables with $k\to\infty$ and the further limits named in the statement, such as $\mu\to1$. By the usual argument by contradiction, a limit as $k\to\infty$ and $\mu\to1$ then holds in the \phantomsection\label{gl:cutoffs}\emph{form with cutoffs}: for every $\varepsilon>0$ there are $k_\varepsilon$ and $r_\varepsilon>0$ such that the error is less than $\varepsilon$ for $k\ge k_\varepsilon$ and $0<|\mu-1|<r_\varepsilon$. In the other sections of the second step the limit is $p\to\infty$ for fixed $\theta$, uniformly over the nests and the records that satisfy \eqref{eq:hyp}, $H$ and $S$ are the components fixed above, and \phantomsection\label{gl:large-p}``$p$ large'' means $p\ge p_0$ with $p_0$ depending only on $\theta$. Uniformity in further variables is said where it holds.

\subsection{The coordinate \texorpdfstring{$T$}{T}}\label{ssec:st.T}
Near the root of $H$ we use the coordinate of \cref{ssec:chart:strip}. With $v=\log\mu$ and $\log1=0$ it is
\[
T=\frac{2\pi i}v,\qquad \mu=e^{2\pi i/T}.
\]
\Cref{st:ch.strip} locates $H$ and its parent in this coordinate for $|T|>R_T$. For large $p$ we have $t<1/R_T$, and the root of $N$ is the point $T=1/t$, on the positive real axis beyond $q^2$. Since $q\ge N_{\min}$ for large $p$, \cref{st:ch.child} applies to $S$: it lies in the disk $|T-q|\le C$, its root is at $T=q$ and its center at $T=q+O(1)$.

\subsection{The angles of the sibling}\label{ssec:st.angles}
In this subsection and the next, $H$ is any satellite component of the main molecule, of period $n$, and $q\ge2$. The two parameter rays that land at the root of $H$ have angles $0<\vartheta_0<\vartheta_1<1$, and they bound the wake of $H$ \cite[Theorem~1.2]{Mil00}. We identify an integer in $[0,2^n)$ with its binary word of $n$ digits. For words $W_1,\dots,W_m$ we write $0.\overline{W_1\cdots W_m}$ for the angle whose binary expansion repeats $W_1\cdots W_m$, and $W^l$ for $l$ copies of a word $W$.

\needspace{6\baselineskip}
\begin{proposition}\label{st:st.angles}
\begin{enumerate}
\item There are integers $0<A<B<2^n-1$ with
\[
\vartheta_0=\frac A{2^n-1},\qquad\vartheta_1=\frac B{2^n-1},
\]
both angles have exact period $n$ under doubling, and $B-A$ is odd.
\item Let $S$ be the component attached to $H$ at the internal angle $1/q$. The two parameter rays that land at the root of $S$ have the angles
\[
\gamma=0.\overline{A^{q-1}B}\qquad\text{and}\qquad\gamma'=0.\overline{A^{q-2}BA},
\]
and $\vartheta_0<\gamma<\gamma'<\vartheta_1$.
\item For $1\le d\le q$ let $\gamma_d$ be the angle in $(\vartheta_0,\vartheta_1)$ that is congruent to $2^{(q-d)n}\gamma$ modulo $1$. Then $\gamma_q=\gamma$, $\gamma_d=0.\overline{A^{d-1}BA^{q-d}}$, and
\begin{equation}\label{eq:st.gamma}
0<\gamma_d-\vartheta_0=\frac{2^{n(q-d)}(B-A)}{2^{nq}-1}<2^{-n(d-1)},\qquad \gamma_{d+1}=\frac{A+\gamma_d}{2^n}\quad(1\le d<q).
\end{equation}
\item Modulo $1$,
\[
2^{(q-d)n-1}\gamma\equiv2^{n-1}\vartheta_0+\frac{\gamma_d-\vartheta_0}2\quad(1\le d<q),\qquad 2^{qn-1}\gamma\equiv2^{n-1}\vartheta_0+\frac12+\frac{\gamma-\vartheta_0}2 .
\]
\end{enumerate}
\end{proposition}

Thus the angles $\gamma_d$ approach $\vartheta_0$ from above, geometrically in $d$. At a parameter on the ray of angle $\gamma$ the critical value has the external angle $\gamma$, so $z_{(q-d)n}$ has the angle $2^{(q-d)n-1}\gamma$. By (d) this angle lies within $(\gamma_d-\vartheta_0)/2$ of $2^{n-1}\vartheta_0$ for $1\le d<q$, and within $(\gamma-\vartheta_0)/2$ of the opposite angle $2^{n-1}\vartheta_0+\frac12$ for $d=0$; the shift $\frac12$ comes from the parity in (a). The ray of angle $2^{n-1}\vartheta_0$ is the portrait ray $\rho^+$ of \cref{ssec:ra.complex}, which $f$ maps onto the ray of angle $\vartheta_0$ (\cref{st:ra.side}), and as the Böttcher coordinate is odd, the ray of the opposite angle is its image under $z\mapsto-z$. \Cref{st:pa.avoid,st:pa.last} compare the points of the critical orbit with the points of the same depth on these two rays.

\begin{proof}
(a) Let $\alpha$ be the point of the parabolic cycle at the root of $H$ at which the two dynamical rays of angles $\vartheta_0$ and $\vartheta_1$ land, and consider the orbit portrait of this cycle. Its characteristic arc is $(\vartheta_0,\vartheta_1)$ \cite[Theorem~1.2]{Mil00}. The cycle has period $n_-=n/k$, and $k$ rays land at each of its points, so the rays of the portrait have exact period $n$ under doubling \cite[Lemma~2.7 and Remark~6.4]{Mil00}. Hence $\vartheta_0=A/(2^n-1)$ and $\vartheta_1=B/(2^n-1)$ with integers $0<A<B<2^n-1$.

Suppose that $B-A$ is even, so that the words $A$ and $B$ end with the same digit $a$. Then $2^{n-1}\vartheta_0=(a+\vartheta_0)/2$ and $2^{n-1}\vartheta_1=(a+\vartheta_1)/2$ modulo $1$. These are the angles of two rays that land at $f^{n-1}(\alpha)$, and they bound an arc of length $\ell/2$, where $\ell=\vartheta_1-\vartheta_0$. This arc contains a complementary arc of the set of angles of the portrait at $f^{n-1}(\alpha)$, of length at most $\ell/2$. But the characteristic arc is the shortest complementary arc of all the sets of angles of the portrait \cite[Lemma~2.6]{Mil00}. So $B-A$ is odd.

(b) The tuning map of the small copy $N_H$ maps the root of the component attached to the main cardioid at the internal angle $1/q$ to the root of $S$, as in the proof of \cref{st:pr.tuning}. On the binary expansion of an external angle that is not dyadic it replaces the digits $0$ and $1$ by the words $A$ and $B$ of the angles $\vartheta_0<\vartheta_1$ \cite[\S7, Theorem~2]{Dou86}, which have $n$ digits by (a). So it remains to find the angles $\eta_-<\eta_+$ of the two parameter rays that land at the root of the satellite of the main cardioid at $1/q$.

By \cite[\S6, Theorem~1]{Dou86} at the rotation number $1/q$, $\eta_-=\sum 2^{-q'}$ over all pairs of positive integers $p',q'$ with $p'/q'<1/q$, not necessarily coprime (equivalently, $\sum 1/(2^s-1)$ over the fractions $0<r/s<1/q$ in lowest terms), and $\eta_+$ is the same sum over $p'/q'\le1/q$, that is, $\eta_+=\eta_-+1/(2^q-1)$. For $mq<q'\le(m+1)q$ there are $m$ such numerators, so $\eta_-=\sum_{m\ge1}m\,2^{-mq}(1-2^{-q})=1/(2^q-1)$, and
\[
\eta_-=\frac1{2^q-1}=0.\overline{0^{q-1}1},\qquad \eta_+=\frac2{2^q-1}=0.\overline{0^{q-2}10} .
\]
Replacing the digits $0$ and $1$ of these periodic expansions by the words $A$ and $B$ gives $\gamma$ and $\gamma'$. So the parameter rays of the angles $\gamma$ and $\gamma'$ land at the root of $S$, by the same theorem on tuning, and they are the two rays that land there, as $\gamma\ne\gamma'$ \cite[Remark~9.4]{Mil00}.

For words $W_1,\dots,W_m$ in $A$ and $B$ we have
\begin{equation}\label{eq:st.word}
0.\overline{W_1\cdots W_m}-\vartheta_0=\frac{B-A}{2^{nm}-1}\sum_{W_l=B}2^{n(m-l)}\qquad(W_1,\dots,W_m\in\{A,B\}),
\end{equation}
because $0.\overline{W_1\cdots W_m}$ is $\sum_lW_l2^{n(m-l)}$ divided by $2^{nm}-1$, and the sum $\sum_lA\,2^{n(m-l)}$ is equal to $A(2^{nm}-1)/(2^n-1)$. So $\gamma-\vartheta_0=(B-A)/(2^{nq}-1)>0$ and $\gamma'-\vartheta_0=2^n(\gamma-\vartheta_0)$, which is less than $\ell=(B-A)/(2^n-1)$ since $2^n(2^n-1)<2^{nq}-1$. So $\vartheta_0<\gamma<\gamma'<\vartheta_1$.

(c) The binary expansion of $2^{(q-d)n}\gamma$ is that of $\gamma$ without its first $(q-d)n$ digits, and it repeats $A^{d-1}BA^{q-d}$. By \eqref{eq:st.word} this angle lies in $(\vartheta_0,\vartheta_1)$, so it is $\gamma_d$, and $\gamma_d-\vartheta_0=2^{n(q-d)}(B-A)/(2^{nq}-1)$. This gives the recursion. Since $B-A<2^n-1$ and $(2^n-1)2^{n(q-d)}\le(2^{nq}-1)2^{-n(d-1)}$, also $\gamma_d-\vartheta_0<2^{-n(d-1)}$.

(d) Let $a$ and $b$ be the last digits of $A$ and $B$. For $1\le d<q$ the digit that precedes the expansion of $\gamma_d$ in the expansion of $\gamma$ is the last digit of a word $A$, so $2^{(q-d)n-1}\gamma\equiv(a+\gamma_d)/2$, while $2^{n-1}\vartheta_0\equiv(a+\vartheta_0)/2$. In the same way $2^{qn-1}\gamma\equiv(b+\gamma)/2$, since $\gamma$ has period $qn$ under doubling, and $b-a$ is odd by (a).
\end{proof}

\subsection{The rays of the angles \texorpdfstring{$\gamma_d$}{gamma d} at the center of \texorpdfstring{$H$}{H}}\label{ssec:st.incidence}
At $c=c_H$ let $D_1$ be the immediate basin of the critical value $c_H$ and $b_1\colon\overline{D_1}\to\overline\D$ its internal coordinate (\cref{st:vx.basins}), in which $F$ is $b\mapsto b^2$. Internal angles and internal rays of $D_1$ refer to this coordinate, where the center $c_H$ does not count as a point of a ray, and $\alpha_1=b_1^{-1}(1)$ is the vertex of $D_1$, the landing point of its arm. We write $R_c(x)$ for the dynamical external ray of $f_{c_H}$ of angle $x$. All these rays land, and $F$ maps $R_c(x)$ homeomorphically onto $R_c(2^nx)$.

\begin{figure}[t]
\centering

\caption{The rays of the angles $\gamma_d$ at the center $c_H\approx-0.1226+0.7449i$ of \cref{fig:basins}, drawn from a computation as there, with $n=3$, $\vartheta_0=\frac17$, $\vartheta_1=\frac27$, $A=1$, $B=2$ and $q=3$, in the window $[-0.50,0.40]\times[0.42,1.10]$. Gray: Fatou components, $D_1$ darker; thick: the arm of $D_1$. Solid: the rays $R_c(\vartheta_0)$ and $R_c(\vartheta_1)$, which land at the vertex $\alpha_1$ of $D_1$ and bound the critical value sector $\mathcal S_1$ (\cref{st:st.incidence}(a)). Dashed: the rays $R_c(\gamma_d)$, with $\gamma_1=\frac{137}{511}$, $\gamma_2=\frac{81}{511}$ and $\gamma_3=\gamma=\frac{74}{511}$. They land at points of period $9$ of $\partial D_1$ together with the internal rays (thin) of the angles $\frac47$, $\frac27$ and $\frac17$, respectively.}\label{fig:siblings}
\end{figure}

\needspace{6\baselineskip}
\begin{lemma}\label{st:st.incidence}
Let $c=c_H$.
\begin{enumerate}
\item The rays $R_c(\vartheta_0)$ and $R_c(\vartheta_1)$ land at $\alpha_1$. Together with $\alpha_1$ they bound a domain $\mathcal S_1$ that contains $D_1$ and no other point of the critical orbit. A ray $R_c(x)$ lies in $\mathcal S_1$ if and only if $\vartheta_0<x<\vartheta_1$.
\item Let $\Gamma=b_1^{-1}([0,1])$ be the arm of $D_1$ together with $c_H$, and $\Omega=\mathcal S_1\setminus\Gamma$. There are branches $g_0$ and $g_1$ of $F^{-1}$ on $\Omega$ with $g_0(\Omega)\cup g_1(\Omega)\subset\Omega$, such that
\[
g_0\bigl(b_1^{-1}(s\,e(y))\bigr)=b_1^{-1}\bigl(\sqrt s\,e(\tfrac y2)\bigr),\qquad g_1\bigl(b_1^{-1}(s\,e(y))\bigr)=b_1^{-1}\bigl(\sqrt s\,e(\tfrac{1+y}2)\bigr)
\]
for $0<s<1$ and $0<y<1$, and
\[
g_0(R_c(x))=R_c\Bigl(\frac{A+x}{2^n}\Bigr),\qquad g_1(R_c(x))=R_c\Bigl(\frac{B+x}{2^n}\Bigr)\qquad(\vartheta_0<x<\vartheta_1).
\]
\item Let $d_0,\dots,d_{m-1}\in\{0,1\}$ be digits that are not all equal, and let $x$ be the angle whose binary expansion repeats the word obtained from $d_0\cdots d_{m-1}$ by replacing each digit $0$ by $A$ and each digit $1$ by $B$. Then the external ray $R_c(x)$ and the internal ray of angle $0.\overline{d_0\cdots d_{m-1}}$ in $D_1$ land at the same point.
\end{enumerate}
In particular, for $1\le d\le q$ the ray $R_c(\gamma_d)$ lands at the point of $\partial D_1$ with internal angle $2^{q-d}/(2^q-1)$, and for $1\le d<q$ the branch $g_0$ maps $R_c(\gamma_d)$ onto $R_c(\gamma_{d+1})$ and the internal ray of angle $2^{q-d}/(2^q-1)$ onto the internal ray of angle $2^{q-d-1}/(2^q-1)$.
\end{lemma}

The last assertion is (c) for the digits $0^{d-1}10^{q-d}$, whose internal angle $0.\overline{0^{d-1}10^{q-d}}$ is $2^{q-d}/(2^q-1)$ and whose external angle is $\gamma_d$ by \cref{st:st.angles}(c), together with (b) and the recursion in \eqref{eq:st.gamma} (\cref{fig:siblings}). For the digits $0^{m-1}1$, $m\ge2$, (c) lands the rays of the angles $0.\overline{A^{m-1}B}$, which decrease to $\vartheta_0$, at the points of internal angles $1/(2^m-1)$, which decrease to $0$. This agrees with \cref{ssec:ct.sides}, where $R^+=R_c(\vartheta_0)$ and $R^-=R_c(\vartheta_1)$, so that $\vartheta^+=\vartheta_0$ and $\vartheta^-=\vartheta_1$.

\begin{proof}
(a) At $c_H$ the vertices form a repelling cycle with the orbit portrait of the root of $H$ \cite[Theorem~1.2]{Mil00}, and $k\ge2$ rays land at each of them (\cref{st:vx.order}(a)). By \cref{st:ct.piece}, the critical value sector of this cycle \cite[Theorem~1.1]{Mil00} is the sector at the vertex $\alpha_1$ of $D_1$ bounded by the two consecutive rays next to the arm of $D_1$, and it contains $D_1$ and no other point of $W$, the critical orbit. By \cite[Theorem~1.2]{Mil00} the angles $t_-<t_+$ of these two rays are those of the parameter rays that bound the wake of $H$, so $t_-=\vartheta_0$ and $t_+=\vartheta_1$, and the rays in the sector are those with angles in its characteristic arc $(\vartheta_0,\vartheta_1)$ \cite[\S1, after Theorem~1.2]{Mil00}.

(c) This is Douady's description of the external angles of the points of $\partial D_1$ \cite[\S7, Proposition~1]{Dou86}. In his notation $D_1$ is the Fatou component that contains the critical value and $\alpha_1$ its root, $\vartheta_0$ and $\vartheta_1$ are the angles of the two rays at $\alpha_1$ adjacent to $D_1$, by (a), with the words $A$ and $B$ (\cref{st:st.angles}(a)), and internal angles are taken in the coordinate $b_1$, which conjugates $F$ to $b\mapsto b^2$ and takes $\alpha_1$ to $1$.

Part (b) follows from lifting $F^{-1}$ over the slit sector $\Omega$, where (c) fixes the action on the external rays; the details are in \cref{ssec:rt.incidence}.
\end{proof}
\section{The cycle near the root}\label{sec:edges}

Near the root of a satellite component $H$ whose last denominator $k$ is large, the cycle of $H$ looks like the integers in the directed coordinate at each of its points. For a fixed $H$, as $\mu\to1$, the $k$ points of the cycle near a vertex form, to first order in $(\mu-1)^{1/k}$, a regular $k$-gon about it (\cref{st:cy.root}, \cref{fig:edges}, left). In the directed coordinate at one corner, the corner $m$ steps further on tends to $(\zeta_k^m-1)/(\zeta_k-1)$, which is close to $m$ for large $k$, and the vertex to $1/(1-\zeta_k)$, at a distance of about $k/(2\pi)$; and $(F-\mathrm{id})/(\mu-1)$ tends to a polynomial $P_k$, which tends to $V(x)=(e^{2\pi ix}-1)/(2\pi i)$ as $k\to\infty$. As $k\to\infty$ and $\mu\to1$ independently, the neighbors $w_{i+mh}$ sit near $m$, the return $F$ tends to the identity on every disk, the critical orbit leaves every disk for a long time, and $(F-\mathrm{id})/(\mu-1)$ tends to $V$ (\cref{st:ed.phases,st:ed.variation}). One shift $h$ of the indices gives at every point $w_i$ a neighbor $w_{i+h}$ whose distance is comparable to the distance from $w_i$ to the rest of the cycle, with constants that do not depend on $H$ (\cref{st:42}). The proof of the limits starts at an edge of least length, a pair $(w_i,w_{i+h})$ with $|w_{i+h}-w_i|$ least (\cref{ssec:cy.setting,ssec:ed.shortest}), where one circuit of $\mu$ around $1$ compares the edge with the next one, and it passes to the other points of the cycle through the partial returns.

\subsection{Setting}\label{ssec:cy.setting}
In this section and the next, $H$ is a satellite component of the main molecule, of period $n$, with last denominator $k$, attached to its parent $H^-$, of period $n_-=n/k$, at the point where the multiplier of the cycle $\VV$ that is attracting in $H^-$ equals $\xi=e(\nu/k)$, with $k\ge2$ and $\nu$ prime to $k$; the points of $\VV$ are the vertices of \cref{sec:vertices}. The chart $\psi_H$ is defined on $D(0,1+\varkappa)$ (\cref{st:2.2}), and for $\mu$ in this disk we write $c=\psi_H(\mu)$, $f=f_c$, $F=f^n$ and $z_l=f^l(0)$. The results of this subsection and of the next two hold for every $k\ge2$.

\emph{The cycle.} \phantomsection\label{gl:eps-W}Let $\varepsilon_W\in(0,\varkappa)$ be an absolute constant with $\varepsilon_W\le\varepsilon_F/4$, where $\varepsilon_F$ is the constant of \cref{st:fin.orbit}, and $\varepsilon_W<c_V$, where $c_V$ is the constant of \cref{st:vx.parent}. By \cref{st:fin.orbit}(c), for $\mu\in D(0,1+\varepsilon_W)\setminus\{1\}$ the polynomial $f$ has a cycle $W=W(\mu)$ of exact period $n$ with multiplier $\mu$. It depends holomorphically on $\mu$ as a set, and it is the attracting cycle when $|\mu|<1$. For $\mu\in\D$ we label its points $w_0,\dots,w_{n-1}$, with indices modulo $n$, so that $w_0$ lies in the immediate basin $D_0$ of the critical point $0$ and $w_{i+1}=f(w_i)$, and we write $D_i$ for the immediate basin of $w_i$. Since the points of $W$ are distinct, the labels continue along paths in $D(0,1+\varepsilon_W)\setminus\{1\}$ that start in $\D$. They are single-valued on the complement of the segment $[1,1+\varepsilon_W)$, and \cref{st:cy.root}(b) says how they change once around $1$. \phantomsection\label{gl:spacing}The \emph{spacing} at $w_i$ is
\[
\sigma_i=\dist\bigl(w_i,W\setminus\{w_i\}\bigr).
\]
By \cref{st:vx.parent}(a) the vertices continue holomorphically to $D(0,1+c_V)$, which contains $D(0,1+\varepsilon_W)$.

\emph{The shift.} \phantomsection\label{gl:shift}Let $\nu'\in\{1,\dots,k-1\}$ be the number with $\nu\nu'\equiv1\pmod k$, and put
\[
h=\nu'n_-,\qquad \zeta_k=e(1/k)=\xi^{\nu'} .
\]
Then $kh\equiv0\pmod n$, and $rh\not\equiv0\pmod n$ for $0<r<k$. At the center $c_H$ the map $f^{n_-}$ takes $D_i$ onto $D_{i+n_-}$, so by \cref{st:vx.order}(b) the arm of $D_{i+h}$, its internal ray of angle $0$ (\cref{ssec:vx.basins}), follows the arm of $D_i$ in the positive cyclic order of the $k$ arms at their common vertex. We put
\[
\delta_i=w_{i+h}-w_i,\qquad R_i(x)=\frac{F(w_i+\delta_ix)-w_i}{\delta_i},
\]
\phantomsection\label{gl:directed}and call $x$, with $z=w_i+\delta_ix$, the \emph{directed coordinate} at $w_i$. Thus $R_i$ is $F$ in the directed coordinate, and $R_i(0)=0$, $R_i(1)=1$. \phantomsection\label{gl:edge}We call the pair $(w_i,w_{i+h})$ an \emph{edge}, with the directed coordinate at $w_i$ as its \emph{chart}.

\emph{Two omitted values.} We carry bounds from one parameter to another by the inequality \eqref{eq:cy.omit}, in the form of Schottky's theorem. There is a function $S_{\rm Sch}(K,d)$, increasing in both arguments, such that every holomorphic $g\colon\Omega\to\C\setminus\{0,1\}$ on a hyperbolic domain $\Omega$ satisfies
\begin{equation}\label{eq:cy.schottky}
|g(x')|\le K\ \Longrightarrow\ |g(x)|\le S_{\rm Sch}\bigl(K,d_\Omega(x,x')\bigr)\qquad(x,x'\in\Omega).
\end{equation}
Indeed, if $|g(x')|\ge\frac12$, then \eqref{eq:cy.omit} bounds $|\log|g(x)||$; otherwise it applies to $1-g$, which also omits $0$ and $1$ and has $|1-g(x')|\in[\frac12,\frac32]$, and bounds $|g(x)|\le1+|1-g(x)|$.

\subsection{The cycle at the root}\label{ssec:cy.root}
At the root $\psi_H(1)$ the cycle $W$ has become the parabolic cycle $\VV$. The next lemma says how, for one fixed $H$: the points of $W$ near a vertex are holomorphic functions of a $k$-th root $\varsigma$ of $\mu-1$, and $(R_i-\mathrm{id})/(\mu-1)$ has a limit as $\mu\to1$. The proof follows that of Proposition~10.9 of \cite{JasB}, which concerns the cycle born at the root of a satellite; we give it in full, since the label monodromy (b), the normalization in (c) and the limit $P_k$ in (d) are new.

\needspace{6\baselineskip}
\begin{lemma}\label{st:cy.root}
Let $\varsigma_*=\varepsilon_W^{1/k}$ and
\[
P_k(x)=\frac{y^{k+1}-y}{k(\zeta_k-1)},\qquad y=1+(\zeta_k-1)x .
\]
There are holomorphic functions $W_0,\dots,W_{n-1}$ on $D(0,\varsigma_*)$ with the following properties.
\begin{enumerate}
\item For $0<|\varsigma|<\varsigma_*$ and $\mu=1+\varsigma^k$ the points $W_0(\varsigma),\dots,W_{n-1}(\varsigma)$ are the points of $W(\mu)$, and
\[
f(W_i(\varsigma))=W_{i+1}(\varsigma),\qquad W_{i+h}(\varsigma)=W_i(\zeta_k\varsigma).
\]
If $0<\arg \varsigma<2\pi/k$, then $W_i(\varsigma)=w_i(\mu)$.
\item Continuation of the labels once counterclockwise around $\mu=1$ takes $w_i$ to $w_{i+h}$.
\item $W_i(0)$ is a vertex $\alpha_i$ at the root; we write $\alpha_i(\mu)$ for its continuation, so that $\alpha_i(1)=\alpha_i$. Near $\varsigma=0$ we have $W_i(\varsigma)=\alpha_i(1+\varsigma^k)+\varsigma d_i(\varsigma)$, where $d_i$ is holomorphic, $\beta_{\rm par} d_i(0)^k=1/k$ with a number $\beta_{\rm par}\ne0$ that depends only on the vertex, and $d_{i+h}(0)=\zeta_kd_i(0)$. As $\mu\to1$, for this $H$,
\[
\frac{|\delta_i|}{\sigma_i}\to1,\qquad\frac{\alpha_i-w_i}{\delta_i}\to\frac1{1-\zeta_k}.
\]
\item For every $a>0$ there is $\varsigma_a>0$ such that $(R_i(x)-x)/(\mu-1)$, with $\mu=1+\varsigma^k$, is a holomorphic function of $(\varsigma,x)$ for $0<|\varsigma|<\varsigma_a$ and $|x|<a$, and it extends holomorphically to $\varsigma=0$ with the value $P_k(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first recall some facts on the polynomial at the root $r_H=\psi_H(1)$ \cite[Lemma~7.6 and Corollaries~7.5 and~7.10]{Mil90}. The cycle $\VV$ is parabolic. Every cycle of immediate basins of a parabolic cycle contains $0$ in its union, since by \cite[Corollary~7.10]{Mil90} each of these basins contains a critical point of the iterate of $f_{r_H}$ that maps it to itself, and the forward orbit of such a point contains $0$. Therefore $0$ lies in the basin of $\VV$. Every cycle of $f_{r_H}$ other than $\VV$ whose multiplier is a root of unity would be parabolic and attract $0$ as well, so $\VV$ is the only such cycle.

Fix a vertex $\alpha=\alpha(\mu)$, write $F_-(u)=f^{n_-}(\alpha+u)-\alpha$, and let $\mu_-$ be the multiplier of $\VV$. The map $F_-^k$ is tangent to the identity at $\mu=1$. By \cite[Lemma~7.6]{Mil90} the number of its attracting directions is a multiple of $k$, and $F_-$ permutes them, by multiplication with $\xi$ at first order, in cycles of length $k$. The orbits of the corresponding immediate basins under $f$ form cycles of Fatou components, one for each cycle of directions, and by \cite[Corollary~7.10]{Mil90} each of them contains $0$. They are disjoint, so there is exactly one cycle of directions, and the number of directions is $k$. Hence
\[
\Phi(\mu,u)=\frac{F_-^k(u)-u}u=\sum_{m\ge0}a_m(\mu)u^m
\]
is a holomorphic function near $(1,0)$, with $a_0=\mu_-^k-1$, $a_m(1)=0$ for $1\le m<k$, and $a_k(1)=\beta_{\rm par}\ne0$. Let $\mu=1+\varsigma^k$. Since $\xi^k=1$ and $Z(\mu)=k^2\log(\mu_-/\xi)$ has $Z'(1)=-1$ by \eqref{eq:chart:Z}, we have $a_0=e^{Z/k}-1=-\varsigma^k/k+O(\varsigma^{2k})$, and $a_m(1+\varsigma^k)$ is divisible by $\varsigma^k$ for $1\le m<k$. Hence
\[
\Theta(\varsigma,d)=\varsigma^{-k}\Phi(1+\varsigma^k,\varsigma d)
\]
is holomorphic on $\{|\varsigma|<\varsigma_A\}\times\{|d|<A\}$ for every $A$, with some $\varsigma_A>0$, and $\Theta(0,d)=-1/k+\beta_{\rm par} d^k$. This polynomial has $k$ simple zeros, the numbers $d$ with $\beta_{\rm par} d^k=1/k$, and by the implicit function theorem there are holomorphic functions $d_1(\varsigma),\dots,d_k(\varsigma)$ near $0$ with $\Theta(\varsigma,d_j(\varsigma))=0$ and these initial values. The points $u_j(\varsigma)=\varsigma d_j(\varsigma)$ are fixed points of $F_-^k$. For a small $\varepsilon_\alpha>0$ and small $\varsigma\ne0$ they are the only fixed points of $F_-^k$ in $D(0,\varepsilon_\alpha)$ other than $0$, since $\beta_{\rm par}\ne0$ gives $F_-^k$ exactly $k+1$ fixed points there, counted with multiplicity (\cref{rt:contact}). In the variable $d=u/\varsigma$ the map $F_-$ is $d\mapsto\xi d+O(\varsigma)$ on bounded sets, so it permutes the points $u_j$ cyclically.

Now let $\mu\to1$. A limit point $z_*$ of $W(\mu)$ satisfies $f^n(z_*)=z_*$ and $(f^n)'(z_*)=1$, so it lies on a cycle whose multiplier is a root of unity, and $z_*\in\VV$ by the first paragraph. So for $\mu$ near $1$ every point of $W$ is close to a vertex, and since $f(W)=W$ every vertex has points of $W$ near it. The points of $W$ in $D(\alpha,\varepsilon_\alpha)$ are fixed points of $F=f^{n_-k}$ other than $\alpha$, so they are among the points $\alpha+u_j(\varsigma)$, and they form a nonempty set invariant under $F_-$. Hence they are all of them, for every $\varsigma$ with $\varsigma^k=\mu-1$.

For $\varsigma$ in the sector $0<\arg \varsigma<2\pi/k$ the point $w_i(1+\varsigma^k)$ is therefore one of the points $\alpha+\varsigma d_j(\varsigma)$ at its vertex, with the same $j$ throughout the sector, by continuity. We let $W_i(\varsigma)=\alpha(1+\varsigma^k)+\varsigma d_j(\varsigma)$ near $\varsigma=0$, and continue $W_i$ along paths in $0<|\varsigma|<\varsigma_*$; the points of $W(1+\varsigma^k)$ are distinct and holomorphic in $\mu$ as a set, so this is possible, and since $W_i$ is single-valued near $0$ the continuation is single-valued. Then (a) holds in the sector, and the identity $f(W_i)=W_{i+1}$ and the statement that the $W_i(\varsigma)$ are the points of $W$ hold everywhere by the identity theorem. For the identity $W_{i+h}(\varsigma)=W_i(\zeta_k\varsigma)$, recall that $f^h=f^{\nu'n_-}$ maps $W_i$ to $W_{i+h}$, and in the variable $d=u/\varsigma$ it is multiplication by $\xi^{\nu'}=\zeta_k$ at first order. So $d_{i+h}(0)=\zeta_kd_i(0)$, where $d_i$ now denotes the function with $W_i(\varsigma)=\alpha(1+\varsigma^k)+\varsigma d_i(\varsigma)$. Both $W_{i+h}(\varsigma)$ and $W_i(\zeta_k\varsigma)$ are among the $k$ points $\alpha+\varsigma d_j(\varsigma)$, which have distinct leading coefficients, and they have the same leading coefficient $\zeta_kd_i(0)$, so they agree near $0$ and hence on $D(0,\varsigma_*)$. This proves (a). Once counterclockwise around $\mu=1$ the variable $\varsigma$ in the sector goes to $\zeta_k\varsigma$, so (b) follows.

In (c) it remains to prove the limits. The points $\alpha+\varsigma d_j(0)$ form a regular $k$-gon of side $|\varsigma||d_i(0)||\zeta_k-1|$, and the points of $W$ at other vertices stay at a distance bounded below. So $\sigma_i=|\varsigma||d_i(0)||\zeta_k-1|(1+O(\varsigma))$, and $\delta_i=\varsigma(\zeta_k-1)d_i(0)(1+O(\varsigma))$; also $(\alpha_i-w_i)/\delta_i=(O(\varsigma^{k-1})-d_i(\varsigma))/(d_{i+h}(\varsigma)-d_i(\varsigma))\to1/(1-\zeta_k)$.

(d) In the variable $u=z-\alpha$ we have $F(z)-z=u\Phi(\mu,u)$. Write $\delta_i=\varsigma e_i(\varsigma)$ with $e_i(0)=(\zeta_k-1)d_i(0)$. For $z=w_i+\delta_ix$ we get $u=\varsigma(d_i+e_ix)$, so
\[
\frac{R_i(x)-x}{\mu-1}=\frac{u\Phi(\mu,u)}{\varsigma^k\delta_i}=\frac{(d_i+e_ix)\,\Theta(\varsigma,d_i+e_ix)}{e_i} .
\]
The right side is holomorphic in $(\varsigma,x)$ for $|x|<a$ and small $|\varsigma|$. At $\varsigma=0$ we have $d_i+e_ix=d_i(0)y$ and $\Theta(0,d_i(0)y)=(y^k-1)/k$, so the value is $(y^{k+1}-y)/(k(\zeta_k-1))=P_k(x)$.
\end{proof}

\subsection{One neighbor for all points}\label{ssec:cy.neighbour}
The shift $h$ does not depend on the point: at every point $w_i$ of $W$ the point $w_{i+h}$ is a neighbor on the scale $\sigma_i$. At the center this comes from the geometry of the arms in \cref{sec:atcenter}. The point is to keep it up to the root with constants that do not depend on $H$. We carry ratios of differences of points of $W$ from the center to a circle about $1$ by \eqref{eq:cy.schottky}, and inside the circle we use the maximum principle in the variable $\varsigma$ of \cref{st:cy.root}, where the ratios are single-valued and have removable singularities.

\needspace{4\baselineskip}
\begin{lemma}\label{st:cy.center}
There is an absolute constant $C$ such that at the center of every satellite component $H$ of the main molecule, and for every $i$,
\[
|w_{i+h}-w_i|\le C\sigma_i .
\]
\end{lemma}

\begin{proof}
We use the notation of \cref{sec:vertices,sec:atcenter} at $c_H$: $X=\C\setminus W$, $b_i\colon D_i\to\D$ the internal coordinates, $\lambda_i$ the conformal radius of $D_i$ at $w_i$, and the based disk $\pi\colon\D\to X$ at the common vertex $\alpha$ of $D_i$ and $D_{i+h}$. Let $\Upsilon_j$ and $\Upsilon_{j+1}$ be the lifts of the arms of $D_i$ and $D_{i+h}$ (\cref{st:ac.order}); by the choice of $h$ they are consecutive in the positive cyclic order, and so are their ends $\eta_j$, $\eta_{j+1}$. Let $x_0\in\Upsilon_j$ and $x_0'\in\Upsilon_{j+1}$ be the points over the points of the arms with internal modulus $\frac12$. By \cref{st:ac.arms}(a) both have deficits $1-|x_0|$ and $1-|x_0'|$ between $1/(Ck)$ and $C/k$, and they are within $C/k$ of $\eta_j$ and $\eta_{j+1}$; and by \cref{st:ac.ends}(a) we have $|\eta_j-\eta_{j+1}|\le C/k$. On the segment from $x_0$ to $x_0'$ the deficit is at least the smaller of the two deficits, since $|u|$ is convex, so the hyperbolic density of $\D$ is at most $2Ck$ there, while the segment has length at most $3C/k$. Hence $d_\D(x_0,x_0')\le C'$, and the projections $\widehat q_i=\pi(x_0)$, $\widehat q_{i+h}=\pi(x_0')$ satisfy $d_X(\widehat q_i,\widehat q_{i+h})\le C'$.

Let $\widehat p_i$ be the point of the arm of $D_i$ with $b_i(\widehat p_i)=10^{-3}$, and $\widehat p_{i+h}$ the corresponding point of $D_{i+h}$. The radial segment from internal modulus $\frac12$ to $10^{-3}$ has bounded length in $D_i\setminus\{w_i\}$, which is a subset of $X$, so $d_X(\widehat p_i,\widehat p_{i+h})\le C''$. Let $Y=\C\setminus\{w_i,w_{i+h}\}\supset X$ and $\phi(z)=(z-w_i)/\delta_i$, which maps $Y$ onto $\C\setminus\{0,1\}$; then $d_{\C\setminus\{0,1\}}(\phi(\widehat p_i),\phi(\widehat p_{i+h}))\le C''$. By Koebe's growth theorem for $b_{i+h}^{-1}$ we have $|\widehat p_{i+h}-w_{i+h}|\le \lambda_{i+h}\cdot10^{-3}/(1-10^{-3})^2$, and $\lambda_{i+h}\le4\sigma_{i+h}\le4|\delta_i|$ by Koebe's quarter theorem, since $D_{i+h}$ contains no other point of $W$. So $|\phi(\widehat p_{i+h})-1|\le\frac1{100}$. In the same way $|\widehat p_i-w_i|\le\sigma_i/100$, so $|\phi(\widehat p_i)|\le\sigma_i/(100|\delta_i|)$. Now \eqref{eq:cy.omit} for the function $\phi$ on $Y$ bounds $|\log|\phi(\widehat p_i)||$ by a constant, and therefore $|\delta_i|\le C\sigma_i$.
\end{proof}

Let $c_*$ be the constant of \cref{st:fin.near}, and \phantomsection\label{gl:cW}for integers $M\ge0$ let
\[
\varepsilon_M=\frac{c_W}{M+3},\qquad c_W=\tfrac12\min\bigl(c_*,\varepsilon_W\bigr).
\]

\needspace{5\baselineskip}
\begin{proposition}\label{st:42}
There is an absolute constant $C_\delta$ such that, for every satellite component $H$ of the main molecule, every $k\ge2$ and every $i$,
\[
\sigma_i\le|\delta_i|\le C_\delta\sigma_i\qquad\text{if }0<|\mu-1|<\varepsilon_0 .
\]
\end{proposition}

\begin{proof}
The lower bound is the definition of $\sigma_i$. For the upper bound we work on the domain $\mathcal U=(\D\cup D(1,2\varepsilon_0))\setminus\{1\}$. Since $2\varepsilon_0<\varepsilon_W$, the labels continue along paths in it. The functions below are quotients of differences of points of $W$, so they live on the universal covering of $\mathcal U$. The distance there between two lifts is at most the hyperbolic length of the path that joins them in $\mathcal U$, and we apply \eqref{eq:cy.schottky} on the covering. Inside a small disk about $1$ we use the variable $\varsigma$ of \cref{st:cy.root}, in which the functions are single-valued.

Let $l\notin\{i,i+h\}$. The function
\[
\mathfrak q(\mu)=\frac{w_{i+h}(\mu)-w_i(\mu)}{w_l(\mu)-w_i(\mu)}
\]
omits $0$, $1$ and $\infty$ on $\mathcal U$ because the points of $W$ are distinct; continuation along a path replaces $i$, $i+h$ and $l$ by $i'$, $i'+h$ and $l'$ with $l'\notin\{i',i'+h\}$. At $\mu=0$ it is bounded by \cref{st:cy.center}, since $|w_l-w_i|\ge\sigma_i$. Every point of the circle $|\mu-1|=\varepsilon_0$ is joined to $0$ in $\mathcal U$ by the segment from $0$ to $1-\varepsilon_0$ and an arc of the circle, and the hyperbolic length of this path in $\mathcal U$ is bounded by an absolute constant: the segment lies in $\D$, and the circle lies in the annulus $\varepsilon_0/2<|\mu-1|<2\varepsilon_0$, in which it has bounded length. Since the bound at $0$ holds for all labels, \eqref{eq:cy.schottky} bounds $|\mathfrak q|$ on the circle for all labels. In the variable $\varsigma$, with $\mu=1+\varsigma^k$, the function $\mathfrak q=(W_{i+h}-W_i)/(W_l-W_i)$ is holomorphic for $0<|\varsigma|<(2\varepsilon_0)^{1/k}$, and by \cref{st:cy.root}(c) it has a finite limit at $\varsigma=0$: the limit $0$ if $\alpha_l\ne\alpha_i$, and $(d_{i+h}(0)-d_i(0))/(d_l(0)-d_i(0))$ otherwise, where the denominator does not vanish because the $d_j(0)$ at one vertex are distinct. By the maximum principle $|\mathfrak q|$ is bounded on $|\varsigma|\le\varepsilon_0^{1/k}$ by its bound on $|\varsigma|=\varepsilon_0^{1/k}$. Hence $|\delta_i|\le C_\delta|w_l-w_i|$ for all $l\ne i$, with an absolute $C_\delta$.
\end{proof}

\needspace{6\baselineskip}
\subsection{Partial returns and limits}\label{ssec:ed.setting}
For $l\ge0$ \phantomsection\label{gl:partial-return}the \emph{partial return}
\[
\hat f_{i,l}(x)=\frac{f^l(w_i+\delta_ix)-w_{i+l}}{\delta_{i+l}}
\]
is $f^l$ written in the directed coordinates at $w_i$ and $w_{i+l}$. Thus $\hat f_{i,0}=\mathrm{id}$, $\hat f_{i,n}=R_i$, $\hat f_{i,l}(0)=0$ and $\hat f_{i,l}(1)=1$, since $f^l$ maps $w_i$ and $w_{i+h}$ to $w_{i+l}$ and $w_{i+h+l}$, and $\hat f_{i+a,l}\circ\hat f_{i,a}=\hat f_{i,a+l}$.

\emph{Limits.} From here to the end of the section, $o(1)$ and ``eventually'' (\cref{ssec:st.setting}) refer to $k\to\infty$ and $\mu\to1$, $\mu\ne1$, independently of each other, uniformly in the index $i$ unless we say otherwise; the statements concern all indices at once, so they do not depend on how the labels were continued.

\emph{The variable $s$.} By \cref{st:cy.root}(a),(b), a positive circuit of $\mu$ around $1$ takes the label $w_i$ to $w_{i+h}$, and in the variable $\varsigma$ with $\varsigma^k=\mu-1$ the points $W_i(\varsigma)$ of $W$ are holomorphic on $D(0,\varsigma_*)$. Let $s=\log(\mu-1)$. The map $s\mapsto1+e^s$ is a universal covering of the punctured disk $0<|\mu-1|<\varepsilon_W$ by the half-plane $\operatorname{Re}s<\log\varepsilon_W$. So, after a choice at one point, the labels become holomorphic functions $w_i(s)$ on this half-plane, with
\begin{equation}\label{eq:ed.labels}
w_i(s+2\pi i)=w_{i+h}(s),\qquad \delta_i(s+2\pi i)=\delta_{i+h}(s).
\end{equation}
By \cref{st:fin.near}(b) with $N=M+2$, as $2c_W\le c_*$, for every integer $M\ge0$
\begin{equation}\label{eq:ed.nohit}
z_l\notin W\quad(0\le l\le(M+1)n)\qquad\text{if }0<|\mu-1|<2\varepsilon_M=\frac{2c_W}{M+3}.
\end{equation}

\subsection{A shortest edge}\label{ssec:ed.shortest}
At each parameter choose an index $i_0=i_0(\mu)$ with $|\delta_{i_0}|=\min_i|\delta_i|$. \phantomsection\label{gl:shortest}The edge from $w_{i_0}$ to $w_{i_0+h}$ is a shortest edge. A circuit of $\mu$ around $1$ replaces it by the next edge, and minimality bounds the modulus of the limit of their ratio from both sides.

\needspace{5\baselineskip}
\begin{lemma}\label{st:ed.shortest}
As $k\to\infty$ and $\mu\to1$ the following holds at a shortest edge $i_0$.
\begin{enumerate}
\item $\delta_{i_0+h}/\delta_{i_0}\to1$, and $(w_{i_0+mh}-w_{i_0})/\delta_{i_0}\to m$ for every fixed integer $m$.
\item $|z_l-w_{i_0}|/|\delta_{i_0}|\to\infty$, uniformly in $0\le l\le n$.
\item There are numbers $A\to\infty$ such that $f^l$ is univalent on $D(w_{i_0},A|\delta_{i_0}|)$ for $0\le l\le n$, and $\hat f_{i_0,l}\to\mathrm{id}$ locally uniformly on $\C$, with first derivatives, uniformly in $0\le l\le n$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a sequence of components and parameters with $k\to\infty$ and $\mu\to1$. It suffices to prove the assertions along a subsequence of it. Let $s_0$ be a value of $\log(\mu-1)$, and continue the labels as in \eqref{eq:ed.labels} so that at $s_0$ they are the given ones. We write $i$ for $i_0$. The disk $D(s_0,\rho)$ with $\rho=\log(\varepsilon_0/|\mu-1|)-1$ lies in the half-plane $\operatorname{Re}s<\log\varepsilon_0$, and $\rho\to\infty$.

(a) The function $r(s)=\delta_{i+h}(s)/\delta_i(s)$ is holomorphic on the half-plane $\operatorname{Re}s<\log\varepsilon_0$. Since $\sigma_{i+h}\le|w_{i+h}-w_i|=|\delta_i|$, \cref{st:42} gives
\[
|r(s)|\le\frac{C_\delta\sigma_{i+h}}{|\delta_i|}\le C_\delta .
\]
So the functions $r(s_0+\cdot)$ are bounded by $C_\delta$ on $D(0,\rho)$, and after extraction they converge locally uniformly on $\C$ to a bounded entire function, a constant $r_*$ by Liouville's theorem. By the choice of $i$ we have $|r(s_0)|\ge1$, and by \eqref{eq:ed.labels}
\[
r(s_0-2\pi i)=\frac{\delta_{i+h}(s_0-2\pi i)}{\delta_i(s_0-2\pi i)}=\frac{\delta_i(s_0)}{\delta_{i-h}(s_0)},
\]
which has modulus at most $1$, again by the choice of $i$. Hence $|r_*|=1$.

In the same way $\delta_{i+(b+1)h}(s_0)/\delta_{i+bh}(s_0)=r(s_0+2\pi ib)$ for $b\ge0$. So for every integer $a\ge1$
\[
\frac{w_{i+ah}-w_i}{\delta_i}=\sum_{b=0}^{a-1}\frac{\delta_{i+bh}}{\delta_i}=\sum_{b=0}^{a-1}\prod_{t=0}^{b-1}r(s_0+2\pi it)\ \longrightarrow\ 1+r_*+\dots+r_*^{a-1}.
\]
For $0<a<k$ the point $w_{i+ah}$ is not $w_i$, because $h$ has order $k$ modulo $n$, and so $|w_{i+ah}-w_i|\ge\sigma_i\ge|\delta_i|/C_\delta$ by \cref{st:42}. As $k\to\infty$, it follows that $|1+r_*+\dots+r_*^{a-1}|\ge1/C_\delta$ for every $a\ge1$. If $r_*\ne1$, this sum is $(1-r_*^a)/(1-r_*)$, and since $|r_*|=1$ there are integers $a\ge1$ with $|1-r_*^a|<|1-r_*|/C_\delta$, a contradiction. Hence $r_*=1$, and $r(s_0+\cdot)\to1$ locally uniformly. This gives $\delta_{i+h}/\delta_i=r(s_0)\to1$ and the limit $m$ for $m\ge0$. For $m<0$ the ratios $\delta_{i-bh}(s_0)/\delta_{i-(b-1)h}(s_0)=1/r(s_0-2\pi ib)$ tend to $1$ in the same way.

(b) Suppose that along a subsequence there are $l=l(\mu)\in[0,n]$ with $|z_l-w_i|\le K|\delta_i|$ for a constant $K$. The point $z_l$ is a polynomial in $c=\psi_H(\mu)$, so it is a single-valued function $z_l(s)$ of $s$ with $z_l(s+2\pi i)=z_l(s)$. Let
\[
g(s)=\frac{z_l(s)-w_i(s)}{\delta_i(s)} .
\]
By \eqref{eq:ed.nohit} with $M=0$ this function omits the values $0$ and $1$ on the half-plane $\operatorname{Re}s<\log(2\varepsilon_0)$, which contains $D(s_0,\rho)$. By Montel's theorem the functions $g(s_0+\cdot)$ converge, after extraction, locally uniformly in the spherical metric. The limit is constant, since by Hurwitz's theorem a nonconstant limit would be an entire function omitting $0$ and $1$, contrary to Picard's theorem, and the constant $g_*$ is finite because $|g(s_0)|\le K$. But by \eqref{eq:ed.labels}
\[
g(s+2\pi i)=\frac{z_l(s)-w_{i+h}(s)}{\delta_{i+h}(s)}=\frac{g(s)-1}{r(s)} ,
\]
and at $s=s_0$ the left side tends to $g_*$ and the right side to $g_*-1$, by (a). This contradiction proves (b).

(c) By (b) there are $A\to\infty$ such that the disk $\Delta=D(w_i,4A|\delta_i|)$ contains none of the points $z_1,\dots,z_n$. These include the critical values of $f^l$ for $1\le l\le n$. So $f^l$ is a covering from $f^{-l}(\Delta)$ onto the simply connected disk $\Delta$, and every branch of $f^{-l}$ on $\Delta$ is univalent. Let $\check R$ be the branch of $F^{-1}$ on $\Delta$ that fixes $w_i$, written in the directed coordinate at $w_i$. It is univalent on $D(0,4A)$, with $\check R(0)=0$ and $\check R'(0)=1/\mu$. By the growth theorem, applied to $x\mapsto\mu\check R(4Ax)/(4A)$, we have $|\mu\check R(x)-x|\le C|x|^2/A$ for $|x|\le2A$, so $\check R\to\mathrm{id}$ locally uniformly. By Koebe's quarter theorem $\check R(D(0,4A))$ contains $D(0,A/|\mu|)$, and on this disk $R_i$ is the inverse of $\check R$. Hence $R_i$ is univalent on $D(0,A/|\mu|)$, and by Rouch\'e's theorem it tends to the identity locally uniformly.

For $0\le l\le n$ we have $R_i=\hat f_{i+l,n-l}\circ\hat f_{i,l}$, so $\hat f_{i,l}$ is univalent on $D(0,A')$, $A'=A/|\mu|$, which says that $f^l$ is univalent on $D(w_i,A'|\delta_i|)$. The growth theorem for $x\mapsto\hat f_{i,l}(A'x)/(A'\hat f_{i,l}'(0))$ gives
\[
\Bigl|\frac{\hat f_{i,l}(x)}{\hat f_{i,l}'(0)}-x\Bigr|\le\frac{C|x|^2}{A'}\qquad(|x|\le A'/2).
\]
At $x=1$ this gives $\hat f_{i,l}'(0)=1+O(1/A')$, and then $|\hat f_{i,l}(x)-x|\le C(1+|x|^2)/A'$ for $|x|\le A'/2$. The constants do not depend on $l$. The derivatives follow by Cauchy's estimate.
\end{proof}

\subsection{All phases}\label{ssec:ed.phases}
Every index is $i_0+a$ with $0\le a<n$, and the partial return $\hat f_{i_0,a}$ carries the directed coordinate at the shortest edge to the one at $w_{i_0+a}$. Since it is close to the identity, the conclusions of \cref{st:ed.shortest} hold at every point of the cycle, with no accumulation of errors over the $n$ phases.

\needspace{5\baselineskip}
\begin{proposition}\label{st:ed.phases}
As $k\to\infty$ and $\mu\to1$ the following holds, uniformly in $i$.
\begin{enumerate}
\item For every $A>0$, eventually $f^l$ is univalent on $D(w_i,A|\delta_i|)$ for $0\le l\le n$, and
\[
\hat f_{i,l}(x)=x+o(1),\qquad\hat f'_{i,l}(x)=1+o(1)\qquad(|x|\le A),
\]
uniformly in $0\le l\le n$. In particular $R_i\to\mathrm{id}$ locally uniformly.
\item $\delta_{i+h}/\delta_i\to1$, and for every fixed integer $m$
\[
\frac{w_{i+mh}-w_i}{\delta_i}\to m,\qquad\frac{\delta_{i+mh}}{\delta_i}\to1 .
\]
In the directed coordinate at $w_i$ the map $f^h$ tends to $x\mapsto x+1$ locally uniformly.
\item Let $M=M(H,\mu)\ge0$ be integers with $(M+3)|\mu-1|\to0$. Then $|z_l-w_i|/|\delta_i|\to\infty$, uniformly in $0\le l\le(M+1)n$. \textup{(}Here $M$ is any number of turns small compared with $1/|\mu-1|$; \cref{st:fl.coarse} uses \textup{(c)} with $M=l=o(J)$ to keep an early visit $u_{l,i}$ away from the bounded disks about the points of the cycle.\textup{)}
\end{enumerate}
\end{proposition}

\begin{proof}
Let $i_0$ be a shortest edge and $i=i_0+a$ with $0\le a<n$.

(a) For $n<m<2n$ we have $\hat f_{i_0,m}=\hat f_{i_0,m-n}\circ R_{i_0}$. So, by \cref{st:ed.shortest}(c), the maps $\hat f_{i_0,m}$ with $0\le m<2n$ tend to the identity, with their derivatives, uniformly on $D(0,2A+2)$ and uniformly in $m$. In particular $\hat f_{i_0,a}$ is eventually univalent on $D(0,2A+2)$, its image contains $D(0,A+1)$, and its inverse there tends to the identity, by Rouch\'e's theorem. On $D(0,A+1)$ we have
\[
\hat f_{i,l}=\hat f_{i_0,a+l}\circ\hat f_{i_0,a}^{-1},
\]
a composition of two univalent maps close to the identity. This proves the convergence, with the derivative by Cauchy's estimate on $D(0,A+1)$, and the univalence of $f^l$ on $D(w_i,A|\delta_i|)$.

(b) In the directed coordinate at $w_{i_0}$ the points $w_{i_0+h}$ and $w_{i_0+2h}$ have the coordinates $1$ and $1+\delta_{i_0+h}/\delta_{i_0}$, which tends to $2$ by \cref{st:ed.shortest}(a). The map $\hat f_{i_0,a}$ takes them to the coordinates of $w_{i+h}$ and $w_{i+2h}$ at $w_i$, which are $1$ and $1+\delta_{i+h}/\delta_i$. So
\[
\frac{\delta_{i+h}}{\delta_i}=\hat f_{i_0,a}\Bigl(1+\frac{\delta_{i_0+h}}{\delta_{i_0}}\Bigr)-\hat f_{i_0,a}(1)\to1
\]
by (a), uniformly in $a$, that is, in $i$. For $m\ge0$ the ratio $\delta_{i+mh}/\delta_i$ is a product of $m$ such ratios at the indices $i,i+h,\dots,i+(m-1)h$, and $(w_{i+mh}-w_i)/\delta_i=\sum_{b<m}\delta_{i+bh}/\delta_i\to m$. For $m<0$ we use $\delta_{i-h}/\delta_i=(\delta_{(i-h)+h}/\delta_{i-h})^{-1}\to1$ in the same way. Finally, in the directed coordinate at $w_i$ the map $f^h$ is
\[
x\mapsto\frac{f^h(w_i+\delta_ix)-w_i}{\delta_i}=1+\frac{\delta_{i+h}}{\delta_i}\,\hat f_{i,h}(x),
\]
which tends to $1+x$ by (a), as $h<n$.

(c) We repeat the proof of \cref{st:ed.shortest}(b) at the index $i$ and for $0\le l\le(M+1)n$, with the ratio of consecutive edges from (b); the general form cannot come first, since (b) rests on \cref{st:ed.shortest}(c), and so on \cref{st:ed.shortest}(b). Fix a sequence, a value $s_0$ of $\log(\mu-1)$ and the labels as there. By \eqref{eq:ed.nohit}, for $0\le l\le(M+1)n$ the function $g(s)=(z_l(s)-w_i(s))/\delta_i(s)$ omits $0$ and $1$ on the half-plane $\operatorname{Re}s<\log(2\varepsilon_M)$, which contains the disk about $s_0$ of radius
\[
\log\frac{2\varepsilon_M}{|\mu-1|}-1=\log\frac{2c_W}{(M+3)|\mu-1|}-1\ \to\ \infty .
\]
Let $\mathfrak r_i(s)=\delta_{i+h}(s)/\delta_i(s)$. For $\upsilon$ in a compact set the parameters $1+e^{s_0+\upsilon}$ also tend to $1$, and (b), which is uniform over all indices, gives $\mathfrak r_i(s_0+\upsilon)\to1$ uniformly in $\upsilon$. If $|g(s_0)|$ stayed bounded along a subsequence, Montel's, Hurwitz's and Picard's theorems would give a finite constant limit $g_*$ of $g(s_0+\cdot)$, while $g(s_0+2\pi i)=(g(s_0)-1)/\mathfrak r_i(s_0)$ tends to $g_*-1$.
\end{proof}

\subsection{The first variation}\label{ssec:ed.variation}
The return tends to the identity, and its first variation in $\mu$ has a limit. Put
\[
V(x)=\frac{e^{2\pi ix}-1}{2\pi i},\qquad V_i(x)=\frac{R_i(x)-x}{\mu-1} .
\]
At $\mu=1$ the functions $V_i$ have the value $P_k$ of \cref{st:cy.root}(d), the same for all $i$, and $P_k\to V$ as $k\to\infty$. The commutation of the return with the partial returns shows that the $V_i$ are close to each other, and their average is a single-valued function of $\mu$ near $1$.

\needspace{5\baselineskip}
\begin{proposition}\label{st:ed.variation}
\begin{enumerate}
\item For every $A>0$ there are $k_A$, $\eta_A>0$ and $B_A$ such that $|V_i|\le B_A$ and $|V_i'|\le B_A$ on $|x|\le A$ for all $i$, whenever $k\ge k_A$ and $0<|\mu-1|\le\eta_A$. As $k\to\infty$ and $\mu\to1$,
\[
V_i(x)\to V(x)\qquad\text{uniformly on }|x|\le A\text{ and in }i,
\]
together with the derivatives.
\item Let $A>0$ be fixed and not an integer. As $k\to\infty$ and $\mu\to1$, eventually, for every $i$, the points of $W$ in $D(w_i,A|\delta_i|)$ are the points $w_{i+mh}$ with $|m|<A$, and they are the only fixed points of $F$ in this disk. In particular $\sigma_i/|\delta_i|\to1$.
\item Let $A>0$ be fixed. As $k\to\infty$ and $\mu\to1$, eventually, if the disks $D(w_i,A|\delta_i|)$ and $D(w_j,A|\delta_j|)$ meet, then $j\equiv i+mh\pmod n$ with an integer $m$, $|m|\le2A+1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \cref{st:ed.phases}(a), in the form with cutoffs, there are $k_A$ and $\eta_A\in(0,\varepsilon_0)$ such that $|R_i(x)-x|\le1$ for $|x|\le A+2$, all $i$, $k\ge k_A$ and $0<|\mu-1|\le\eta_A$. Fix such an $H$ and a point $x$ with $|x|\le A+2$. As a function of $\varsigma$, with $\mu=1+\varsigma^k$, $V_i(x)$ is holomorphic for $0<|\varsigma|<\varsigma_*$, since $W_i$ and $W_{i+h}$ are holomorphic and distinct there, and it has a removable singularity at $\varsigma=0$ with the value $P_k(x)$ (\cref{st:cy.root}(d)). On the circle $|\varsigma|^k=\eta_A$ it is bounded by $1/\eta_A$. By the maximum principle $|V_i(x)|\le1/\eta_A$ for $|\mu-1|\le\eta_A$, the root included, and Cauchy's estimate bounds $V_i'$ on $|x|\le A+1$.

Let $0\le l<n$ and $g=\hat f_{i,l}$. Since $F$ commutes with $f^l$, we have $g\circ R_i=R_{i+l}\circ g$, and hence
\[
V_{i+l}(g(x))=\frac{g(R_i(x))-g(x)}{\mu-1}=V_i(x)\int_0^1g'\bigl(x+u(R_i(x)-x)\bigr)\,du\qquad(|x|\le A).
\]
By \cref{st:ed.phases}(a), eventually $g$ maps $D(0,A)$ into $D(0,A+1)$, $R_i(x)-x=o(1)$, and $g'=1+o(1)$ on $D(0,A+1)$. With the bounds just proved, $V_{i+l}(g(x))-V_i(x)=o(1)$ and $V_{i+l}(g(x))-V_{i+l}(x)=o(1)$. So $V_{i+l}-V_i=o(1)$ on $|x|\le A$, uniformly in $i$ and $l$.

The average $\bar V=\frac1n\sum_iV_i$ does not depend on the labeling. For fixed $H$ and $x$ it is therefore a single-valued holomorphic function of $\mu$ on $0<|\mu-1|<\eta_A$, bounded by $1/\eta_A$, so it extends holomorphically to $\mu=1$, where its value is $P_k(x)$. By the Schwarz lemma
\[
|\bar V(x)-P_k(x)|\le\frac{2|\mu-1|}{\eta_A^2}\qquad(|\mu-1|<\eta_A).
\]
As $k\to\infty$ we have $k(\zeta_k-1)\to2\pi i$ and $(1+(\zeta_k-1)x)^{k+1}\to e^{2\pi ix}$ uniformly on $|x|\le A$, so $P_k\to V$ there. Hence $V_i=\bar V+o(1)=V+o(1)$. The derivatives follow by Cauchy's estimate.

(b) The zeros of $V$ are the integers, and they are simple. Since $A$ is not an integer, $|V|$ is bounded below on the circle $|x|=A$, and by (a) and Rouch\'e's theorem $V_i$ eventually has exactly one zero near each integer $m$ with $|m|<A$ and no other zero in $D(0,A)$. For $\mu\ne1$ these zeros are the coordinates of the fixed points of $F$ in $D(w_i,A|\delta_i|)$. The points $w_{i+mh}$ with $|m|<A$ are distinct fixed points of $F$, as $k>2A$ eventually, and by \cref{st:ed.phases}(b) their coordinates are $m+o(1)$. So they account for all the zeros. For $A=\frac32$ this shows that $w_{i-h}$ and $w_{i+h}$ are the only points of $W\setminus\{w_i\}$ in $D(w_i,\frac32|\delta_i|)$, at the distances $|\delta_i|(1+o(1))$ from $w_i$, and so $\sigma_i/|\delta_i|\to1$.

(c) Suppose that $|\delta_i|\ge|\delta_j|$. If the two disks meet, then $|w_j-w_i|\le2A|\delta_i|$. Let $A'\in(2A,2A+1)$ be a number that is not an integer. By (b) with $A'$ in place of $A$ we have $w_j=w_{i+mh}$ with $|m|<A'$. If $|\delta_j|>|\delta_i|$, exchange $i$ and $j$.
\end{proof}
\section{The critical orbit over many turns}\label{sec:flow}

The second step follows the critical orbit through passages of about $q$ turns near the root of $H$. Here we follow it over $J$ turns at the multipliers $\mu=e^{a/J}$, $|a|<2\pi$, as $k$ and $J$ tend to infinity. In the directed coordinate the return is close to the time-$(\mu-1)$ map of the flow of the field $V$ of \cref{st:ed.variation}, so the visits of the critical orbit follow a flow line of $aV$. We start it at real multipliers, where the return on the basin of the critical point has an explicit model (\cref{st:fl.real}), and carry it to complex $a$ by normality and by comparison with the flow (\cref{st:fl.visits}). In charts centered at the visits themselves the field depends holomorphically on $a$ through $a=0$, and the maximum principle in $a$ carries the description of the return to the root (\cref{st:fl.charts}). The turns are counted by a meromorphic form whose residue at $w_0$ is $T/(2\pi i)$ up to $O(|v|)$; its errors $O(1/j^2)$ at the turns $j\ge l$ add up to $O(1/l)$, and this fixes the outgoing coordinate of a passage at the turn $l$ up to $O(1/l)$ (\cref{st:fl.passage}).

\subsection{Notation and a comparison lemma}\label{ssec:fl.notation}
For $\mu$ near $1$ let $v=\log\mu$ with $\log1=0$, so that $T=2\pi i/v$, and for an integer $J\ge1$ put $a=Jv$, so that $\mu=e^{a/J}$. \phantomsection\label{gl:scale-J}We call $J$ the \emph{scale}: a statement about $\mu=e^{a/J}$ is used at another scale $J'$ by putting $a=J'v$ in place of $a=Jv$. With the field $V(x)=(e^{2\pi ix}-1)/(2\pi i)$ of \cref{ssec:ed.variation} let
\[
E(x)=1-e^{-2\pi ix},\qquad X(a)=-\frac1{2\pi i}\log\bigl(1-e^{a}\bigr).
\]
Then $E'V=E$, so along a solution of $x'=V(x)$ the function $E(x)$ is multiplied by $e^s$ in time $s$. Moreover $E(X(a))=e^a$ and $X'(a)=V(X(a))$, so $s\mapsto X(sa)$ solves $x'=aV(x)$.

Let $\mathcal A$ be the universal covering of the punctured disk $0<|a|<2\pi$. We identify the interval $(-2\pi,0)$ with one of its lifts. For $0<s\le1$ multiplication by $s$ lifts to a map of $\mathcal A$ into itself that agrees with it on this interval, and for $a\in\mathcal A$ we write $sa$ for the image. The function $X$ is holomorphic on $\mathcal A$, with the real logarithm on $(-2\pi,0)$, since $1-e^a\ne0$ for $0<|a|<2\pi$. At $\mu=e^{a/J}$ with $a\in\mathcal A$ we continue the labels of the cycle $W$ along the path that defines $a$, starting from the labels of \cref{ssec:cy.setting} at the real multipliers $e^{a/J}\in(0,1)$, $a\in(-2\pi,0)$. This is possible once $e^{2\pi/J}<1+\varepsilon_W$. The point $jv$ is then the point $(j/J)a$ of $\mathcal A$ for $0<j\le J$.

For integers $j\ge0$ and $0\le i<n$ we write
\[
u_{j,i}=z_{jn+i},\qquad e_{j,i}=u_{j,i'}-u_{j,i},\qquad u_j=u_{j,0},\qquad e_j=e_{j,0},
\]
where $0\le i'<n$ and $i'\equiv i+h\pmod n$, \phantomsection\label{gl:visit}for the visit of the critical orbit in the turn $j$ and the phase $i$, and for the difference of two visits in the same turn. When $e_{j,i}\ne0$, \phantomsection\label{gl:chart-turn}the \emph{chart at the turn $j$ in the phase $i$} is $z=u_{j,i}+e_{j,i}x$. Unlike the directed coordinate, it is a single-valued function of $\mu$.

We compare iterates of maps close to the identity with flows by Euler's method and Gronwall's bound, in the following form.

\needspace{5\baselineskip}
\begin{lemma}\label{st:fl.compare}
Let $x(s)$, $0\le s\le s_1\le1$, be a solution of $x'=g(x)$, where $g$ is holomorphic on a neighborhood of the closed $2\varrho$-neighborhood $\Omega_{2\varrho}$ of the path $x([0,s_1])$, and let $C_g\ge1$ bound $|g|$ and $|g'|$ on $\Omega_{2\varrho}$. Let $J\ge1$ and $\eta\ge0$, and let $G$ be holomorphic on $\Omega_{2\varrho}$ with
\[
\Bigl|G(y)-y-\frac{g(y)}J\Bigr|\le\frac\eta J\qquad(y\in \Omega_{2\varrho}).
\]
\begin{enumerate}
\item If $|y_0-x(0)|\le d_0$ and $e^{C_g}(d_0+\eta+C_g^2/J)<\varrho$, then $y_m=G^m(y_0)$ is defined for $0\le m\le Js_1$, and $|y_m-x(m/J)|\le e^{C_g}(d_0+\eta+C_g^2/J)$.
\item If $(C_g+\eta)/J<\varrho/4$, then $G$ has a holomorphic right inverse $G^{-1}$ on the $\varrho$-neighborhood of $x([0,s_1])$, with $|G^{-1}(y)-y+g(y)/J|\le(\eta+2C_g(C_g+\eta)/J)/J$; $G^{-1}(y)$ is the only preimage of $y$ in $D(y,2(C_g+\eta)/J)$. The same holds with any compact set in place of $x([0,s_1])$, and $\Omega_{2\varrho}$ its closed $2\varrho$-neighborhood.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $d_m=|y_m-x(m/J)|$, and suppose that $d_m<\varrho$. The segment from $x(m/J)$ to $y_m$ lies in $\Omega_{2\varrho}$, and $|x((m+1)/J)-x(m/J)-g(x(m/J))/J|\le C_g^2/(2J^2)$ by Taylor's formula, since $x''=g'(x)g(x)$. Hence
\[
d_{m+1}\le\Bigl(1+\frac{C_g}J\Bigr)d_m+\frac1J\Bigl(\eta+\frac{C_g^2}J\Bigr),
\]
and by induction $d_m\le e^{C_gm/J}(d_0+(m/J)(\eta+C_g^2/J))$, which is less than $\varrho$ for $m\le Js_1$.

(b) Let $y$ lie in the $\varrho$-neighborhood and $r=2(C_g+\eta)/J<\varrho/2$. On the circle $|x-y|=r$ we have $|G(x)-x|\le(C_g+\eta)/J<|x-y|$, so by Rouch\'e's theorem $G-y$ has exactly one zero $x=G^{-1}(y)$ in $D(y,r)$, which depends holomorphically on $y$. Then $x-y=-(g(x)+\eta')/J$ with $|\eta'|\le\eta$, and $|g(x)-g(y)|\le C_gr$.
\end{proof}

\subsection{The visits}\label{ssec:fl.visits}
The visits of the critical orbit move, in the directed coordinate, along the solutions of $x'=aV(x)$. The solution is fixed by its start, which we find at real multipliers. For $\mu=\rho\in(0,1)$ the conditions of \cref{st:vx.basins}(a) on the Blaschke product $B$ give $\gamma=(1-\mu)/(1-\bar\mu)=1$, and the zero of $B$ other than $0$ is $-\rho$. So the conformal map of the immediate basin $D_0$ of $0$ onto $\D$ conjugates $F$ to $b\mapsto b(b+\rho)/(1+\rho b)$, and in the coordinate $y$ on $D_0$ given by minus this map the return is
\[
B_\rho(y)=\frac{y(\rho-y)}{1-\rho y},\qquad y-B_\rho(y)=\frac{\lambda\,y(1+y)}{1-\rho y},\quad\lambda=1-\rho .
\]
The critical point of $B_\rho$ in $\D$ is $y_*=\rho/(1+\sqrt{1-\rho^2})$, the coordinate of the critical point $0$ of $F$. On $[0,y_*]$ the map $B_\rho$ is increasing, with $B_\rho'>0$ on $[0,y_*)$, and $0\le B_\rho(y)<y$ for $0<y\le y_*$. So $z_{mn}=F^m(0)$ has the coordinate $B_\rho^m(y_*)$, and these numbers decrease to $0$. Let
\[
Q(y)=\frac{4y}{(1+y)^2}=1-\Bigl(\frac{1-y}{1+y}\Bigr)^2,
\]
the solution of $y(1+y)Q'=(1-y)Q$ with $Q(1)=1$, an increasing bijection of $[0,1)$ onto itself. The map $B_\rho$ is nearly the time-$\lambda$ map of the flow of $\dot y=-y(1+y)/(1-y)$, and $Q$ turns this flow into $\dot Q=-Q$. Along the orbit of the critical point it nearly turns $B_\rho$ into multiplication by $e^{-\lambda}$, and in the limit it is the function $E$ of the directed coordinate, $E(x)=Q(y)$ on $D_0$ (proof of \cref{st:fl.real}).

\needspace{5\baselineskip}
\begin{lemma}\label{st:fl.real}
As $k\to\infty$ and $\mu=\rho\in(0,1)$ tends to $1$, uniformly for the integers $m\ge0$ with $\rho^m$ in a compact subset of $(0,1)$,
\[
\frac{u_m-w_0}{\delta_0}=-\frac1{2\pi i}\log\bigl(1-\rho^m\bigr)+o(1),
\]
with the real logarithm. This is $X(m\log\rho)+o(1)$ when $m\log\rho>-2\pi$.
\end{lemma}

\begin{proof}
\emph{The real orbit.} We first show that $Q(B_\rho^m(y_*))=e^{-m\lambda}+o(1)$ as $\lambda\to0$, uniformly for $m\lambda\le K$, for every $K$. Put $y_m=B_\rho^m(y_*)$ and $\ell_m=1-y_m$. As $1+B_\rho(y)=(1-y^2)/(1-\rho y)$ and $(\rho-y)(1-\rho y)=(1-\lambda)(1-y)^2-\lambda^2y$,
\[
Q(B_\rho(y))=Q(y)\Bigl(1-\lambda-\frac{\lambda^2y}{(1-y)^2}\Bigr).
\]
So $Q(y_m)\le(1-\lambda)^m\le e^{-m\lambda}$; as $1-Q(y)\le(1-y)^2$, we get $\ell_m^2\ge1-e^{-m\lambda}\ge\frac12\min(m\lambda,1)$. Since $y_m$ decreases, $\ell_m\ge1-y_*=(1-\rho+\sqrt{1-\rho^2})/(1+\sqrt{1-\rho^2})\ge\sqrt\lambda/2$, so the last term of the factor is at most $4\lambda$. Hence, for $m\lambda\le K$,
\[
\log Q(y_m)-\log Q(y_*)+m\lambda=\sum_{i<m}O\Bigl(\lambda^2+\frac{\lambda^2}{\ell_i^2}\Bigr)=O\bigl(\lambda(K+\log(2/\lambda))\bigr),
\]
and $Q(y_*)\to1$.

\emph{A limit.} Let $\Phi$ be the inverse of the coordinate $y$ in directed units, $\Phi(y)=(z-w_0)/\delta_0$ for the point $z\in D_0$ with coordinate $y$. It is univalent on $\D$, $\Phi(0)=0$, and it omits the value $1$, since $w_h$ does not lie in $D_0$. By Koebe's quarter theorem $|\Phi'(0)|\le4$, and by the growth theorem the maps $\Phi$ form a normal family. Let $\Phi_\infty$ be the limit along a subsequence. The conjugacy gives $R_0\circ\Phi=\Phi\circ B_\rho$, so
\[
V_0(\Phi(y))=\frac{R_0(\Phi(y))-\Phi(y)}{\rho-1}=\frac{\Phi(B_\rho(y))-\Phi(y)}{B_\rho(y)-y}\cdot\frac{y(1+y)}{1-\rho y} .
\]
By \cref{st:ed.variation}(a) the left side tends to $V(\Phi_\infty(y))$ locally uniformly on $\D$, and since $B_\rho(y)-y\to0$ the right side tends to $\Phi_\infty'(y)y(1+y)/(1-y)$. Multiplying by $E'(\Phi_\infty)$ and using $E'V=E$, we find that $Y=E\circ\Phi_\infty$ satisfies $y(1+y)Y'=(1-y)Y$ on $\D$. So does $Q$, which vanishes only at $0$, so $(Y/Q)'=0$ on $\D\setminus\{0\}$, and
\[
E(\Phi_\infty(y))=C\,Q(y)\qquad(y\in\D)
\]
for a constant $C$, possibly $0$.

\emph{The constant is $1$.} This says that $\Phi_\infty$ maps $[0,1)$ onto the half-line $i(-\infty,0]$, which consists of the zero $0$ of $V$ and the flow line of $V$ out of it along which $E$ increases from $0$ to $1$, so that $\operatorname{Im}\Phi_\infty(y)\to-\infty$ as $y\uparrow1$; for $C\ne1$ the image $\Phi_\infty([0,1))$ would be bounded. Suppose that $C\ne1$. Since $E$ omits the value $1$ and $Q([0,1))=[0,1)$, the segment $C[0,1]$ does not contain $1$, and neither does $C[0,s_C]$ for some $s_C>1$. The map $E$ is a covering of $\C\setminus\{1\}$, so there is a path $x_C(s)$, $0\le s\le s_C$, with $x_C(0)=0$ and $E(x_C(s))=Cs$, constant if $C=0$. Since $\Phi_\infty$ and $x_C\circ Q$ are lifts of $CQ$ on $[0,1)$ that start at $0$, we have $\Phi_\infty=x_C\circ Q$ on $[0,1)$. A solution of $x'=V(x)$ that starts at $x_C(s_0)$ with $s_0\le s_C/e$ is $s\mapsto x_C(s_0e^s)$, and it stays on the arc $x_C([0,s_C])$ up to time $1$. Now $R_0=\mathrm{id}-\lambda(V+o(1))$ on compact sets, by \cref{st:ed.variation}(a). By \cref{st:fl.compare}(b) for the compact set $x_C([0,s_C])$, with $J=1/\lambda$, $R_0$ has a right inverse $\mathrm{id}+\lambda(V+o(1))$ on a fixed neighborhood of $x_C([0,s_C])$, and by \cref{st:fl.compare}(a) its $M_\lambda$-fold iterate $G$, $M_\lambda=\lfloor1/\lambda\rfloor$, is defined and holomorphic on a fixed neighborhood $\Omega_C$ of $x_C([0,s_C/e])$ for small $\lambda$. It is a right inverse of $R_0^{M_\lambda}$, so $(R_0^{M_\lambda})'$ does not vanish on $G(\Omega_C)$.

By the first part of the proof, $Q(B_\rho^{M_\lambda}(y_*))\to1/e$. As $\Phi\to\Phi_\infty$ uniformly on compact subsets of $[0,1)$, the arc $\Phi([0,B_\rho^{M_\lambda}(y_*)])$ lies in $\Omega_C$ for small $\lambda$. On it we compare $G$ with $\Phi\circ B_\rho^{-M_\lambda}\circ\Phi^{-1}$, where $B_\rho^{-M_\lambda}$ is the increasing inverse of $B_\rho^{M_\lambda}$ from $[0,B_\rho^{M_\lambda}(y_*)]$ onto $[0,y_*]$. Both are continuous right inverses of $R_0^{M_\lambda}$ along the arc, and both fix $0$: the second since $B_\rho(0)=0$, and the first since each of its $M_\lambda$ factors, the right inverse of $R_0$ given by \cref{st:fl.compare}(b), takes $0$ to the only preimage of $0$ under $R_0$ in the disk of that lemma, which is $0$. Near the points $\Phi(B_\rho^{-M_\lambda}(y))$ with $y<B_\rho^{M_\lambda}(y_*)$ the map $R_0^{M_\lambda}=\Phi\circ B_\rho^{M_\lambda}\circ\Phi^{-1}$ is injective, because $(B_\rho^{M_\lambda})'>0$ on $[0,y_*)$. So the set of $y$ at which the two inverses agree is open and closed in $[0,B_\rho^{M_\lambda}(y_*))$, and they agree up to the endpoint. By continuity $G$ takes $\Phi(B_\rho^{M_\lambda}(y_*))$ to $\Phi(y_*)$, the coordinate of the critical point $0$ of $F^{M_\lambda}$. This contradicts $(R_0^{M_\lambda})'\ne0$ on $G(\Omega_C)$. Hence $C=1$.

So $E(\Phi_\infty(y))=Q(y)$, and on $[0,1)$ the map $\Phi_\infty$ is the lift of $Q$ under $E$ from $0$, that is, $\Phi_\infty(y)=-\log(1-Q(y))/(2\pi i)$ with the real logarithm. The limit does not depend on the subsequence. The visit $u_m$ has the coordinate $\Phi(B_\rho^m(y_*))$. If $\rho^m$ lies in a compact subset of $(0,1)$, then $m\lambda$ is bounded and $m\lambda=-m\log\rho+O(\lambda)$, so $Q(B_\rho^m(y_*))=\rho^m+o(1)$, and $B_\rho^m(y_*)$ lies in a compact subset of $(0,1)$. Hence $\Phi(B_\rho^m(y_*))=\Phi_\infty(B_\rho^m(y_*))+o(1)=-\log(1-\rho^m)/(2\pi i)+o(1)$.
\end{proof}

\phantomsection\label{gl:a0-flow}Let $a_0=\min(c_W/2,c_*/2,\pi)$, with the constant $c_W$ of \eqref{eq:ed.nohit} and the constant $c_*$ of \cref{st:fin.near}.

\needspace{5\baselineskip}
\begin{proposition}\label{st:fl.visits}
Let $K\subset\mathcal A$ be compact and $0<r\le1$. As $k$ and $J$ tend to infinity, uniformly for $a\in K$, the integers $j$ with $rJ\le j\le J$, and $0\le i<n$, at $\mu=e^{a/J}$,
\begin{equation}\label{eq:fl.3}
\frac{u_{j,i}-w_i}{\delta_i}=X(jv)+o(1).
\end{equation}
In particular $e_{j,i}/\delta_i\to1$.
\end{proposition}

\begin{proof}
For $a$ in a compact subset of $(-2\pi,0)$ this holds at $i=0$ by \cref{st:fl.real}, with $\rho=e^{a/J}$ and $m=j$, since $j\log\rho=jv$.

\emph{Small $|a|$.} For $0<|a|<a_0$ and $J\ge4$ we have $|\mu-1|\le2|a|/J<c_W/J\le2c_W/(J+4)$, so by \eqref{eq:ed.nohit} with $M=J+1$ the visit $u_J$ is not a point of $W$. Hence $(u_J-w_0)/\delta_0$ omits $0$ and $1$ on the part $\mathcal A_0$ of $\mathcal A$ over $0<|a|<a_0$. By Montel's theorem these functions form a normal family on $\mathcal A_0$. By the first paragraph every limit equals $X$ on $(-a_0,0)$, so it is finite and equals $X$ on the connected set $\mathcal A_0$ by the identity theorem. Thus $(u_J-w_0)/\delta_0=X(a)+o(1)$ locally uniformly on $\mathcal A_0$. Applied with $j$ in place of $J$ and $jv$ in place of $a$, at the same parameter, this gives $(u_j-w_0)/\delta_0=X(jv)+o(1)$ uniformly for $jv$ in compact subsets of $\mathcal A_0$; then $j\ge|jv|/|v|\to\infty$.

\emph{All of $K$.} Let $r_0\in(0,r]$ with $4\pi r_0<a_0$, and $J_0=\lceil r_0J\rceil$. For $a\in K$ the points $(J_0/J)a$ lie in the compact subset $\{sa:a\in K,\ r_0\le s\le2r_0\}$ of $\mathcal A_0$, so $(u_{J_0}-w_0)/\delta_0=X(J_0v)+o(1)$. In the directed coordinate at $w_0$ the return is $R_0(x)=x+(\mu-1)V_0(x)=x+(aV(x)+o(1))/J$ on compact sets, by \cref{st:ed.variation}(a), since $J(\mu-1)=a+O(1/J)$. The solutions $s\mapsto X(sa)$, $r_0\le s\le1$, of $x'=aV(x)$ lie in a compact subset of $\C$ for $a\in K$, and \cref{st:fl.compare}(a), with the solution $s\mapsto X((J_0/J+s)a)$, $0\le s\le1-J_0/J$, gives $(u_j-w_0)/\delta_0=X(jv)+o(1)$ for $J_0\le j\le J$, uniformly for $a\in K$.

\emph{All phases.} Since $u_{j,i}=f^i(u_j)$ and $w_i=f^i(w_0)$, we have $(u_{j,i}-w_i)/\delta_i=\hat f_{0,i}((u_j-w_0)/\delta_0)$, and $\hat f_{0,i}=\mathrm{id}+o(1)$ on compact sets, uniformly in $i$, by \cref{st:ed.phases}(a). Let $y_i=(u_{j,i}-w_i)/\delta_i$. With $i'\equiv i+h$ we have $w_{i'}-w_i=\delta_i$, hence
\[
\frac{e_{j,i}}{\delta_i}=1+\frac{\delta_{i'}}{\delta_i}\,y_{i'}-y_i\ \to\ 1,
\]
by \cref{st:ed.phases}(b).
\end{proof}

\subsection{Coarse bounds through the root}\label{ssec:fl.coarse}
At the root the cycle of $H$ has merged with the vertices, and the directed coordinate is not defined. We need that the critical orbit does not repeat and does not escape during almost $2\pi/|v|$ turns, uniformly through the root. For $|v|\le c_*/(2J)$ this is \cref{st:fin.near}(a); the point is to reach $|Jv|$ close to $2\pi$.

\needspace{5\baselineskip}
\begin{lemma}\label{st:fl.coarse}
For every $\varepsilon\in(0,2\pi)$ there are $k_\varepsilon$, $J_\varepsilon$ and $C_\varepsilon$ such that the following holds whenever $k\ge k_\varepsilon$, $J\ge J_\varepsilon$ and $|Jv|\le2\pi-\varepsilon$, at $c=\psi_H(e^v)$. The points $z_0,\dots,z_{Jn}$ are distinct, and $G_c(0)\le C_\varepsilon2^{-Jn}$.
\end{lemma}

\begin{proof}
Let $a=Jv$, and let $a_0$ be the number defined before \cref{st:fl.visits}. If $|a|\le a_0$, then $|\mu-1|\le2|a|/J\le c_*/J$, and \cref{st:fin.near}(a) with $N=J$ gives both assertions, with $G_c(0)<2^{-Jn}$. This includes the root, $a=0$.

\emph{Distinctness for $a_0\le|a|\le2\pi-\varepsilon$.} Suppose that for some sequence with $k,J\to\infty$ two of the points coincide, $z_s=z_{s'}$ with $s<s'\le Jn$. Applying $f^{Jn-s'}$ we get $u_J=z_{Jn}=z_{ln+i}=u_{l,i}$ with $ln+i<Jn$ and $0\le i<n$. We cover the annulus $a_0\le|a|\le2\pi-\varepsilon$ by finitely many compact sets that are simply connected, lift each of them to $\mathcal A$, and pass to a subsequence along which $a$ converges in one of the lifts, to $a_*$, and $l/J\to d\in[0,1]$. By \eqref{eq:fl.3} the visit $u_J$ has the bounded coordinate $X(a)+o(1)$ at $w_0$.

If $d=0$, then $(l+3)|\mu-1|\le2(l+3)|a|/J\to0$, and \cref{st:ed.phases}(c) with $M=l$ shows that $u_{l,i}=z_{ln+i}$ leaves every disk $D(w_0,A|\delta_0|)$, which is impossible.

If $d>0$, then by \eqref{eq:fl.3} the visit $u_{l,i}$ has the bounded coordinate $X(la/J)+o(1)$ at $w_i$. So the disks $D(w_0,A|\delta_0|)$ and $D(w_i,A|\delta_i|)$ meet for a fixed $A$, and by \cref{st:ed.variation}(c) we have $i\equiv rh\pmod n$ with an integer $r$, $|r|\le2A+1$, which is constant after extraction. By \cref{st:ed.phases}(b) the coordinate of $u_{l,i}$ at $w_0$ is then $r+X(la/J)+o(1)$, and in the limit
\[
X(a_*)=r+X(da_*).
\]
Applying $E$, which has period $1$, gives $e^{a_*}=e^{da_*}$, so $(1-d)a_*\in2\pi i\Z$. As $0<|(1-d)a_*|<2\pi$ unless $d=1$, we get $d=1$, and then $r=0$. So $i=0$ and $u_J=u_l$ with $l<J$ and $l/J\to1$. All the visits $u_m$, $l\le m\le J$, have the coordinates $X(a_*)+o(1)$ at $w_0$, and each step of $R_0$ there moves by $(\mu-1)V_0=(a_*V(X(a_*))+o(1))/J$. The leading term is not $0$, since $V(X(a_*))=e^{a_*}/(2\pi i(1-e^{a_*}))$. So the $J-l\ge1$ steps from $u_l$ to $u_J$ add up to $((J-l)/J)(a_*V(X(a_*))+o(1))\ne0$, a contradiction.

\emph{The height.} For large $J$ we have $|\mu|\le e^{2\pi/J}<1+\varepsilon_F/4$, so $|c|\le3$ by \cref{st:fin.orbit}, and then $G_c(z)\le\log\max(|z|,3)+\log\frac43$ for every $z$. So the points of $W$ have modulus at most $3$, as they do not escape, and $|\delta_0|\le6$. On the circle $|a|=2\pi-\varepsilon$, covered by finitely many compact lifted arcs, \eqref{eq:fl.3} with $j=J$ bounds $|u_J|$ by a constant $R_\varepsilon\ge3$. The visit $u_J$ is a polynomial in $c=\psi_H(e^{a/J})$, so it is holomorphic in $a$ on the disk $|a|<2\pi$, and $|u_J|\le R_\varepsilon$ on $|a|\le2\pi-\varepsilon$ by the maximum principle. Hence $G_c(0)=2^{-Jn}G_c(u_J)\le2^{-Jn}\log(4R_\varepsilon/3)$.
\end{proof}

\subsection{Charts at a turn}\label{ssec:fl.charts}
For $a\in\C$ with $|a|<2\pi$ put
\[
g_a(x)=\frac1{2\pi i}\Bigl(\frac a{1-e^a}\,e^{2\pi ix}-a\Bigr),
\]
where $a/(1-e^a)=-1$ at $a=0$, so that $g_0(x)=-e^{2\pi ix}/(2\pi i)$. Since $e^{2\pi iX(a)}=1/(1-e^a)$, we have $aV(X(a)+x)=g_a(x)$. In the charts at a turn the field $aV$ becomes $g_a$, which is single valued in $a$ and holomorphic through $a=0$; this carries the description of the return through the root.

\needspace{6\baselineskip}
\begin{proposition}\label{st:fl.charts}
Let $\varepsilon\in(0,2\pi)$. As $k$ and $J$ tend to infinity, the following holds at $\mu=e^{a/J}$, uniformly for $|a|\le2\pi-\varepsilon$, $0\le i<n$ and $x$ in compact subsets of $\C$.
\begin{enumerate}
\item $e_{J,i}\ne0$, and in the chart at the turn $J$ in the phase $i$ the return is
\begin{equation}\label{eq:fl.4}
x\mapsto x+\frac{g_a(x)+o(1)}J .
\end{equation}
\item For $0\le i<i_1<n$ the map $f^{i_1-i}$, written in the charts at the turn $J$ in the phases $i$ and $i_1$, is $x+o(1)$.
\item The same holds for the first derivatives. In particular, in the chart at the turn $J$ in the phase $i$ the visit $u_{J+1,i}$ has the coordinate $O_\varepsilon(1/J)$, and $e_{J+1,i}/e_{J,i}=1+O_\varepsilon(1/J)$.
\item For integers $m$ with $m/J$ in a compact subset of $(0,\infty)$ and $\max(m,J)|v|\le2\pi-\varepsilon$,
\begin{equation}\label{eq:fl.5}
\frac{u_m-u_J}{e_J}=X(mv)-X(Jv)+o(1),
\end{equation}
where $X(mv)-X(Jv)=-\frac1{2\pi i}\log\bigl((1-e^{mv})/(1-e^{Jv})\bigr)$ with the logarithm that is real at $v=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \cref{st:fl.coarse} with $J+2$ in place of $J$ and $\varepsilon/2$ in place of $\varepsilon$, which applies since $(1+2/J)(2\pi-\varepsilon)\le2\pi-\varepsilon/2$ for large $J$, the points $z_0,\dots,z_{(J+2)n}$ are distinct on the disk $|a|\le2\pi-\varepsilon$. So $e_{J,i}\ne0$, and the return in the chart at the turn $J$ in the phase $i$ is a holomorphic function of $a$ on this disk, for each $x$. So is $g_a(x)$. By the maximum principle it suffices to prove \eqref{eq:fl.4} on the circle $|a|=2\pi-\varepsilon$, which we cover by finitely many compact arcs of $\mathcal A$.

There let $y_i=(u_{J,i}-w_i)/\delta_i$, so that $y_i=X(a)+o(1)$ and $e_{J,i}/\delta_i\to1$ by \cref{st:fl.visits}, for every $i$. Both visits that define $e_{J,i}$ lie in the turn $J$, also when $i+h\ge n$. The chart at the turn $J$ in the phase $i$ is $x\mapsto y_i+(e_{J,i}/\delta_i)x$ in the directed coordinate at $w_i$, where the return is $y\mapsto y+(\mu-1)(V(y)+o(1))$ by \cref{st:ed.variation}(a). With $J(\mu-1)=a+O(1/J)$ the return in the chart becomes $x+J^{-1}(aV(X(a)+x)+o(1))=x+J^{-1}(g_a(x)+o(1))$.

(b) In the directed coordinates the map $f^{i_1-i}$ is $\hat f_{i,i_1-i}=\mathrm{id}+o(1)$ (\cref{st:ed.phases}(a)), and the origins of the two charts at the turn $J$ have the directed positions $y_i$ and $y_{i_1}$, both $X(a)+o(1)$, while their units are $\delta_i(1+o(1))$ and $\delta_{i_1}(1+o(1))$. So on the circle the map is $x+o(1)$, and the maximum principle in $a$ gives (b).

(c) The derivatives follow by Cauchy's estimate. The return maps $u_{J,i}$ and $u_{J,i'}$ to $u_{J+1,i}$ and $u_{J+1,i'}$, which have the coordinates $J^{-1}(g_a(0)+o(1))$ and $1+J^{-1}(g_a(1)+o(1))$ in the chart at the turn $J$ in the phase $i$, and $|g_a|$ is bounded on compact sets for $|a|\le2\pi-\varepsilon$.

(d) Let $J'=\max(m,J)$. Both sides of \eqref{eq:fl.5} are holomorphic in $v$ on the disk $J'|v|\le2\pi-\varepsilon$. For the left side this follows from \cref{st:fl.coarse} at the scale $J'+2$. On the right side, $(1-e^{mv})/(1-e^{Jv})$ has no zeros or poles in $J'|v|<2\pi$, and its value at $v=0$ is $m/J$. On the circle $J'|v|=2\pi-\varepsilon$, \eqref{eq:fl.3} at the scale $J'$ gives $u_m=w_0+\delta_0(X(mv)+o(1))$ and $u_J=w_0+\delta_0(X(Jv)+o(1))$, and $e_J/\delta_0\to1$ by \cref{st:fl.visits}. So the difference of the two sides is $o(1)$ on the circle, and by the maximum principle on the disk.
\end{proof}

\subsection{Counting turns}\label{ssec:fl.form}
To follow the critical orbit with errors that add up to $O(1/l)$ over many turns, we count turns with the meromorphic form
\begin{equation}\label{eq:fl.omega}
\omega=\frac{F'(z)+1}{2(F(z)-z)}\,dz .
\end{equation}
It does not change under affine changes of the coordinate, since $F-\mathrm{id}$ and $dz$ are multiplied by the same factor and $F'$ does not change. As $\omega=dz/(F-z)+\frac12\,d\log(F-z)$, it agrees to first order in $F'-1$ with Buff's form $(F'-1)\,dz/((F-z)\log F')$ \cite[\S3.2]{PZ24}. Its poles lie at the fixed points of $F$, and at a simple fixed point with multiplier $\mu\ne1$ its residue is $\frac12-\iota=(\mu+1)/(2(\mu-1))$, where $\iota=1/(1-\mu)$ is the holomorphic index \cite[\S9]{Mil90}; at $w_0$ it is $T/(2\pi i)+O(|v|)$, so one circuit around $w_0$ counts $T+O(|v|)$ turns. Along one step of $F$ its integral is $1$ up to a second order error.

\begin{remark*}
The factor $(F'+1)/2$ is needed. Even for $F(z)=(1+u)z$ with small $u>0$, the integral of $dz/(F(z)-z)$ from $1$ to $1+u$ is $\log(1+u)/u=1-u/2+O(u^2)$. The factor $(F'+1)/2=1+u/2$ cancels the linear error, which gives the summable error $O(j^{-2})$ at the turn $j$ in \cref{st:fl.transitions}.
\end{remark*}

\needspace{4\baselineskip}
\begin{lemma}\label{st:fl.step}
Let $F$ be holomorphic on $D(x_0,\varrho)$, in some affine coordinate, with $|F(x)-x|\le\eta\varrho$ there, $\eta\le\frac18$, and $F(x_0)\ne x_0$. Then the integral of $\omega$ along the segment from $x_0$ to $F(x_0)$, the \emph{step integral} at $x_0$, is $1+O(\eta^2)$, with an absolute constant.
\end{lemma}

\begin{proof}
Let $\Delta=F-\mathrm{id}$ and $d=\Delta(x_0)$, so $0<|d|\le\eta\varrho$. On $D(x_0,\varrho/2)$ Cauchy's estimates give $|\Delta'|\le2\eta$ and $|\Delta''|\le8\eta/\varrho$. For $y=x_0+sd$, $0\le s\le1$, Taylor's formula gives
\[
\frac{\Delta(y)}d=1+s\Delta'(x_0)+O(\eta^2),\qquad \Delta'(y)=\Delta'(x_0)+O(\eta^2),
\]
since $|d|\eta/\varrho\le\eta^2$. As $|s\Delta'(x_0)|\le\frac14$, along the segment
\[
\omega=\frac{1+\Delta'(y)/2}{\Delta(y)/d}\,ds=\Bigl(1+\bigl(\tfrac12-s\bigr)\Delta'(x_0)+O(\eta^2)\Bigr)ds,
\]
and the integral over $0\le s\le1$ is $1+O(\eta^2)$.
\end{proof}

In the chart at the turn $j$ in the phase $0$ let $\mathcal N$ be the open convex $\frac18$-neighborhood of the segment $[-\frac12,0]$, and $\mathcal N'$ the closed $\frac14$-neighborhood. When $F$ has no fixed point in $u_j+e_j\mathcal N$, we put
\[
A_j(P)=\int_{u_j}^P\omega,\qquad b_j(P)=-A_j(P)-2j\qquad(P\in u_j+e_j\mathcal N),
\]
integrated along any path in $u_j+e_j\mathcal N$. \phantomsection\label{gl:coordinates}We call $A_j$ the \emph{incoming} and $b_j$ the \emph{outgoing coordinate} at the turn $j$. We write $A_j(x)$ and $b_j(x)$ for their values at $u_j+e_jx$. The set $\mathcal N$ joins the position $0$ of $u_j$, where we use $A_j$, to the position $-\frac12$, where the critical orbit arrives after a passage and we use $b_j$. The sign and the shift $2j$ make $b_j(-\frac12)$ small against $j$ (\cref{st:fl.coordinates}(c)) and make one forward turn lower $j+b_j$ by one up to $O(j^{-2})$ (\cref{st:fl.transitions}(b)).

\needspace{6\baselineskip}
\begin{lemma}\label{st:fl.coordinates}
There are absolute constants $c_\omega\in(0,\frac18)$, $c_\omega'=\frac1{100}$ and $C$ such that the following holds for $j$ and $k$ beyond an absolute cutoff.
\begin{enumerate}
\item If $|jv|\le2c_\omega$, then $F$ has no fixed point in $u_j+e_j\mathcal N'$, and on $\mathcal N$
\[
-\frac{A_j(x)}j=E(x)+O(j|v|)+o(1),\qquad-\frac{A_j'(x)}j=E'(x)+O(j|v|)+o(1),
\]
where $o(1)$ tends to $0$ as $j,k\to\infty$, uniformly for $|jv|\le2c_\omega$.
\item If $|jv|\le2c_\omega$, then $A_j$ is univalent on $D(0,\frac1{50})$ and $b_j$ on $D(-\frac12,\frac1{50})$, and on these disks
\[
\pi j|x-y|\le|A_j(x)-A_j(y)|\le3\pi j|x-y|,\qquad\pi j|x-y|\le|b_j(x)-b_j(y)|\le3\pi j|x-y| .
\]
\item If $|jv|\le2c_\omega$, then for $|\beta|<c'_\omega j$ there is exactly one $x\in D(0,\frac1{200})$ with $A_j(x)=\beta$, and for $|b|<c'_\omega j$ exactly one $x\in D(-\frac12,\frac1{200})$ with $b_j(x)=b$.
\item If $|jv|\le c_\omega$, then $|\partial_vA_j(x)|\le Cj^2$ and $|\partial_vb_j(x)|\le Cj^2$ for fixed $x\in\mathcal N$, and the solutions $x$ in \textup{(c)} satisfy $|\partial_vx|\le Cj$ for fixed $\beta$ or $b$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{st:fl.charts}(a), with $J=j$, $a=jv$ and $\varepsilon=\pi$, the displacement $\Delta=F-\mathrm{id}$ in the chart satisfies $j\Delta=g_{jv}+o(1)$ on $\mathcal N'$, and $g_{jv}=g_0+O(j|v|)$ there. On $\mathcal N'$ we have $|g_0(x)|=e^{-2\pi\operatorname{Im}x}/(2\pi)\ge e^{-\pi/2}/(2\pi)$. So for small $c_\omega$ and large $j$ and $k$, $j\Delta$ is bounded away from $0$ on $\mathcal N'$, and $\Delta'=O(1/j)$ on $\mathcal N$ by Cauchy's estimate. Hence
\[
\omega=\frac{1+\Delta'/2}{\Delta}\,dx=j\Bigl(\frac1{g_0(x)}+O(j|v|)+o(1)\Bigr)dx=-j\bigl(E'(x)+O(j|v|)+o(1)\bigr)dx,
\]
as $1/g_0(x)=-2\pi ie^{-2\pi ix}=-E'(x)$. Integration from $0$, where $E(0)=0$, along segments in the convex set $\mathcal N$ gives (a).

(b) By (a), $A_j'(x)/(-2\pi ij)=e^{-2\pi ix}+O(j|v|)+o(1)$. On $D(0,\frac1{50})$ we have $|e^{-2\pi ix}-1|\le e^{2\pi/50}-1<\frac16$. For small $c_\omega$ and large $j$ and $k$ the error is less than $\frac14$, so $|A_j'(x)/(-2\pi ij)-1|<\frac12$ there. Integrating along the segment from $y$ to $x$ gives the two inequalities for $A_j$, and univalence. Since $b_j'=-A_j'$ and $e^{-2\pi i(y-1/2)}=-e^{-2\pi iy}$, the same argument applies to $b_j$ on $D(-\frac12,\frac1{50})$, with $b_j'(x)/(-2\pi ij)$ within $\frac12$ of $1$.

(c) By (b), $|A_j(x)|\ge\pi j/200$ on the circle $|x|=\frac1{200}$, and $A_j(0)=0$, so the image of $D(0,\frac1{200})$ under the univalent map $A_j$ contains the disk $|\beta|<\pi j/200$, which contains $|\beta|<j/100$. By (a), $b_j(-\frac12)=-A_j(-\frac12)-2j=j(E(-\frac12)-2)+j(O(j|v|)+o(1))$, and $E(-\frac12)=2$, so $|b_j(-\frac12)|<j/200$ for small $c_\omega$ and large $j$ and $k$. The image of $D(-\frac12,\frac1{200})$ contains the disk of radius $\pi j/200$ about $b_j(-\frac12)$, and hence the disk $|b|<j/100$.

(d) For fixed $x\in\mathcal N$ the coordinate $A_j(x)$ is a holomorphic function of $v$ on $|jv|<2c_\omega$, since the visits $u_j$, $u_{j,h}$ and the map $F$ are polynomials in $c=\psi_H(e^v)$, $e_j\ne0$ by \cref{st:fl.coarse}, and the path of integration meets no pole. By (a) it is bounded by $Cj$. Cauchy's estimate on the disk of radius $c_\omega/j$ about $v$ gives $|\partial_vA_j|\le Cj^2/c_\omega$, and $\partial_vb_j=-\partial_vA_j$. By the implicit function theorem the solutions in (c) are holomorphic in $v$, with $\partial_vx=-\partial_vA_j/A_j'$, which is $O(j)$ by (b); the same holds for $b_j$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{st:fl.transitions}
There is an absolute constant $C$ such that the following holds for $j$ and $k$ beyond an absolute cutoff and $|jv|\le c_\omega$.
\begin{enumerate}
\item \emph{Incoming.} Let $|\beta|<c'_\omega j/2$, and let $P=u_j+e_jx$ with $x$ the solution of $A_j(x)=\beta$ in \textup{\cref{st:fl.coordinates}(c)}. Then $F(P)$ is the point of the chart at the turn $j+1$ given by \textup{\cref{st:fl.coordinates}(c)} for the value
\[
A_{j+1}(F(P))=\beta+\chi_j^+(\beta,v),\qquad|\chi_j^+|\le\frac C{j^2},\quad|\partial_\beta\chi_j^+|\le\frac C{j^3},\quad|\partial_v\chi_j^+|\le\frac Cj .
\]
\item \emph{Outgoing.} Let $|b|<c'_\omega j/2$, and let $P=u_j+e_jx$ with $x$ the solution of $b_j(x)=b$ in \textup{\cref{st:fl.coordinates}(c)}. Then $F(P)$ is the point of the chart at the turn $j-1$ given by \textup{\cref{st:fl.coordinates}(c)} for the value
\[
b_{j-1}(F(P))=b+\chi_j^-(b,v),
\]
where $\chi_j^-$ satisfies the same bounds. More generally, $b_{j-1}(F(P))=b_j(P)+O(1/j^2)$ for every $P\in u_j+e_j\mathcal N$ such that $P$ and $F(P)$ lie in $u_{j-1}+e_{j-1}\mathcal N$.
\item The maps $\beta\mapsto\beta+\chi_j^\pm(\beta,v)$ are injective on $|\beta|<c'_\omega j/2$, their images contain the disk $|\beta|<c'_\omega j/4$, and their inverses there are $\beta\mapsto\beta+\tilde\chi_j^\pm(\beta,v)$, with $\tilde\chi_j^\pm$ satisfying the same bounds.
\end{enumerate}
\end{lemma}

\begin{proof}
For a point $z$ let $I(z)$ be the integral of $\omega$ along the segment from $z$ to $F(z)$. In the chart at the turn $j$ the displacement of $F$ is $O(1/j)$ on $\mathcal N'$, by \eqref{eq:fl.4}, and $F$ has no fixed point there. So \cref{st:fl.step}, on disks of radius $\frac18$, gives $I(z)=1+O(1/j^2)$ for every $z=u_j+e_jx$ with $x\in\mathcal N$, and the same holds in the chart at the turn $j-1$.

(a) The point $P$ has the position $x\in D(0,\frac1{200})$, and $F(P)$ has the position $x+O(1/j)$. By \cref{st:fl.charts}(c) the chart at the turn $j+1$ differs from the chart at the turn $j$ by a translation $O(1/j)$ and a factor $1+O(1/j)$, so the positions of $u_{j+1}$ and $F(P)$ in the chart at the turn $j+1$ lie in $D(0,\frac1{50})$. The four points $u_j$, $u_{j+1}$, $P$ and $F(P)$ lie in the image of $\mathcal N$ under the chart at the turn $j$, which is convex and contains no pole of $\omega$, and so
\[
A_{j+1}(F(P))-A_j(P)=\int_{u_{j+1}}^{F(P)}\omega-\int_{u_j}^P\omega=I(P)-I(u_j)=O\Bigl(\frac1{j^2}\Bigr).
\]
The value $\beta+\chi_j^+$ lies in the range of \cref{st:fl.coordinates}(c) at $j+1$, and $A_{j+1}$ is injective on $D(0,\frac1{50})$, so $F(P)$ is the point given there.

(b) In the chart at the turn $j-1$ the points $u_{j-1}$, $u_j=F(u_{j-1})$, $P$ and $F(P)$ have the positions $0$, $O(1/j)$, $-\frac12+O(\frac1{200}+\frac1j)$ and the same up to $O(1/j)$. They lie in the convex image of $\mathcal N$ under this chart (in the general case by hypothesis), and
\[
A_{j-1}(F(P))=\int_{u_{j-1}}^{u_j}\omega+\int_{u_j}^P\omega+\int_P^{F(P)}\omega=I(u_{j-1})+A_j(P)+I(P).
\]
Hence $b_{j-1}(F(P))=b_j(P)+2-I(u_{j-1})-I(P)=b+O(1/j^2)$. As in (a), $F(P)$ is the point given by \cref{st:fl.coordinates}(c) at $j-1$.

The functions $\chi_j^\pm$ are holomorphic in $(\beta,v)$ on $|\beta|<c'_\omega j$, $|jv|<\frac32c_\omega$, and bounded there by $C/j^2$, by the same argument. Cauchy's estimates on disks of radii $c'_\omega j/2$ in $\beta$ and $c_\omega/(2j)$ in $v$ give the bounds for the derivatives. For (c), $|\partial_\beta\chi_j^\pm|<\frac12$ gives injectivity on the convex disk, Rouch\'e's theorem gives the images, the inverse differs from the identity by at most $C/j^2$, and its derivatives are bounded by implicit differentiation.
\end{proof}

\begin{figure}[t]
\centering

\caption{A passage in the directed coordinate $x$ at $w_0$, in the limit of \cref{st:ed.variation,st:fl.visits}. Arrows: the direction of $V$. Thin curves: the level sets $|E|=1,\frac32,3$; the point $w_{rh}$ of $W$ lies near $r$. Dots: the positions $X(2\pi is/q)$ of the visits $u_s$, $m\le s\le q-m$, at $T=q=48$ with $m=2$, a larger ratio $m/q$ than in the proof, to be legible; in this drawing they sweep about $266^\circ$ around $w_0$ in the positive sense, along $|E|=1$ and across the arrows, since $\mu-1\approx2\pi i/T$ is nearly imaginary and so the steps follow $iV$. Shaded: the image under the chart at the turn $m$ of the set $\mathcal N$ defined before \cref{st:fl.coordinates}, in which the incoming coordinate $A_m$ is used near $u_m$, the position $0$, and the outgoing coordinate $b_m$ near the position $-\frac12$, where $u_{q-m}$ arrives. With the chord (dashed) the visits form the polygon $\mathcal C$ of Step~1 of the proof of \cref{st:fl.passage}, which winds once around $w_0$.}\label{fig:passage}
\end{figure}

\subsection{A passage}\label{ssec:fl.passage}
At $T=q+\tau$ with $\tau$ small against $q$, \phantomsection\label{gl:passage}the critical orbit leaves the region of the chart at the turn $j$, passes around the fixed point $w_0$ in about $q$ turns, and arrives near the position $-\frac12$ of the chart at the turn $l$ after $q-j-l$ turns. \Cref{st:fl.passage} follows the orbit of any point $P$ of the chart at the turn $j$, with incoming coordinate $\beta=A_j(P)$, and gives the outgoing coordinate of $F^{q-j-l}(P)$ at the turn $l$ as $\tau-\beta$ up to $O(1/l)$ (\cref{fig:passage}); for the critical orbit $P$ is the visit $u_j$, with $\beta=0$, on its first passage, and on a later passage it is the point $z_{(iq+j)n}$ at which the orbit comes back to this chart after $i$ returns, with $\beta=A_j(z_{(iq+j)n})$, the number $\beta_i$ of \cref{ssec:pa.setting} when $j=J$. Here $\tau$ enters through the residue of $\omega$ at $w_0$ (\cref{ssec:fl.form}). In this form of the classical passage through a parabolic point \cite{Lav89,Shi00}, uniform as $k\to\infty$, $j+b_j$ plays the part of the variable of the outgoing function $\Psi$ at the root (\cref{st:ro.outgoing}(b)). In this subsection $q$ is any integer subject to the bounds below. For the satellite of the main cardioid at the internal angle $\frac1{512}$, so that $n=k=512$ (an example with $k<q^2$, outside \eqref{eq:hyp}), at the root $T=q$ of the sibling for $q=384$, a computation gives the points $(f^{250}(u_s)-w_{250})/\delta_{250}$, $16\le s\le368$, in the directed coordinate at $w_{250}$, within $0.041$ of their limit positions $X(2\pi is/q)$ of \cref{fig:passage}, the largest distance being at $s=368$. At $w_0$ the distances are larger, the largest being $0.29$, also at $s=368$.

\needspace{6\baselineskip}
\begin{proposition}\label{st:fl.passage}
There are absolute constants $c_7\in(0,c'_\omega/4]$, $C$, $l_0$ and $k_0$ with the following property. Let $k\ge k_0$, let $q$, $j$ and $l$ be integers with $l_0\le l\le j\le c_7q$, and let $T=2\pi i/v=q+\tau$ and $\beta\in\C$ with
\[
|\tau|\le c_7j,\qquad|\beta|\le c_7j,\qquad|\tau-\beta|\le c_7l .
\]
Let $P$ be the point of the chart at the turn $j$ with $A_j(P)=\beta$ given by \textup{\cref{st:fl.coordinates}(c)}.
\begin{enumerate}
\item The point $F^{q-j-l}(P)$ lies within $\frac1{200}$ of the position $-\frac12$ in the chart at the turn $l$, and
\begin{equation}\label{eq:fl.6}
b_l\bigl(F^{q-j-l}(P)\bigr)=\tau-\beta+O\Bigl(\frac1l\Bigr),\qquad\Bigl|O\Bigl(\frac1l\Bigr)\Bigr|\le\frac Cl .
\end{equation}
\item If $|\tau|\le c_7j/4$ and $|b|\le c_7l/4$, then the equation $b_l(F^{q-j-l}(P))=b$ has exactly one solution $\beta$ with $|\beta-\tau|\le c_7l/2$, and $\beta=\tau-b+O(1/l)$.
\end{enumerate}
\end{proposition}

For $j=l$ and $\beta=0$ the point $P$ is $u_l$, and \eqref{eq:fl.6} says that $b_l(u_{q-l})=\tau+O(1/l)$ for $|\tau|\le c_7l$.

\begin{proof}
We fix an absolute $\varepsilon\in(0,\frac1{500})$ with $4\pi\varepsilon<c_\omega/2$ and put $m=\lfloor\varepsilon q\rfloor$. Then $c_7\le\varepsilon/2$ is chosen small in terms of $\varepsilon$, in Steps~1 and~2, and the cutoffs are chosen last; large $l$ forces large $q$. Since $|\tau|\le c_7j\le c_7^2q$, we have $|T|\ge q/2$, $|v|\le4\pi/q$ and $m|v|\le4\pi\varepsilon<c_\omega/2$; and $j\le c_7q<m$. For small $c_7$ and large $q$ we have $(q-m+2)|v|\le2\pi(1-\varepsilon/2)$, so the points $z_0,\dots,z_{(q-m+2)n}$ are distinct by \cref{st:fl.coarse}, and the charts at the turns up to $q-m$ are defined.

\emph{Step 1. The middle of the passage.} We show that the position of $u_{q-m}$ in the chart at the turn $m$ lies within $\varepsilon+\frac1{1000}$ of $-\frac12$, and that
\begin{equation}\label{eq:fl.middle}
b_m(u_{q-m})=\tau+O_\varepsilon(1/q).
\end{equation}
Let $J=q-m$ and $a=Jv=2\pi i(q-m)/(q+\tau)$. Then $a$ lies within $O(c_7^2+1/q)$ of $2\pi i(1-\varepsilon)$, in a compact disk $K_\varepsilon$ in the upper half-plane and inside $|a|<2\pi$ if $c_7$ is small and $q$ large. We use the lift of $K_\varepsilon$ to $\mathcal A$ along paths from $(-2\pi,0)$ in the upper half-plane. Along such a path $1-e^a$ stays off the negative real axis, so its argument varies continuously from $0$ in $(-\pi,\pi)$, and at $a=2\pi i\xi$, $0<\xi<1$, we have $1-e^{2\pi i\xi}=2\sin(\pi\xi)\,e^{i\pi(\xi-1/2)}$ with this argument. So
\[
X(2\pi i\xi)=\frac{1-2\xi}4+\frac i{2\pi}\log(2\sin\pi\xi)\qquad(0<\xi<1).
\]
By \eqref{eq:fl.3} at the scale $J$, the visits $x_s=(u_s-w_0)/\delta_0$, $m\le s\le q-m$, satisfy $x_s=X(sv)+o(1)$, and $X(sv)=X(2\pi is/q)+O_\varepsilon(|\tau|/q)$. As $\xi$ runs from $\varepsilon$ to $1-\varepsilon$, the real part of $X(2\pi i\xi)$ decreases from $\frac14-\frac\varepsilon2$ to $-\frac14+\frac\varepsilon2$, and its imaginary part increases up to $\xi=\frac12$, where it is $\log2/(2\pi)>0$, and then decreases; at both ends it equals $\log(2\sin\pi\varepsilon)/(2\pi)<0$. Closed by the horizontal chord from its end to its start, this arc is a closed curve $\Gamma_\varepsilon$ that winds once around $0$ in the positive sense, lies in the rectangle $\Sigma_\varepsilon=\{|\operatorname{Re}x|\le\frac12,\ |\operatorname{Im}x|\le1+|\log(2\sin\pi\varepsilon)|\}$, and keeps a distance $d_\varepsilon>0$ from $0$. Let $\mathcal C$ be the closed polygon through $x_m,x_{m+1},\dots,x_{q-m}$, closed by the segment from $x_{q-m}$ to $x_m$. Its other sides have length $|(\mu-1)V_0(x_s)|\le C_\varepsilon/q$, by \cref{st:ed.variation}(a), and its vertices are within $o(1)+O_\varepsilon(c_7^2+1/q)$ of $\Gamma_\varepsilon$. So for small $c_7$ and large $q$ and $k$ the polygon $\mathcal C$ lies in $\Sigma_\varepsilon$, keeps the distance $d_\varepsilon/2$ from $0$, and winds once around $0$.

The function $V$ has the single zero $0$ in $\Sigma_\varepsilon$, which is simple, and no zero on $\partial\Sigma_\varepsilon$. By \cref{st:ed.variation}(a) and Rouch\'e's theorem, $0$ is the only zero of $V_0$ in $\Sigma_\varepsilon$, that is, $w_0$ is the only fixed point of $F$ there, with multiplier $\mu$. By the residue theorem
\[
\int_\mathcal C\omega=2\pi i\,\frac{\mu+1}{2(\mu-1)}=2\pi i\Bigl(\frac1{e^v-1}+\frac12\Bigr)=\frac{2\pi i}v+O(|v|)=q+\tau+O\Bigl(\frac1q\Bigr).
\]
The side of $\mathcal C$ from $x_s$ to $x_{s+1}=R_0(x_s)$ is a step of $F$, and $|R_0-\mathrm{id}|\le C_\varepsilon/q$ on the disk of radius $d_\varepsilon/4$ about $x_s$. By \cref{st:fl.step} its integral is $1+O_\varepsilon(1/q^2)$, and the $q-2m$ steps contribute $q-2m+O_\varepsilon(1/q)$.

It remains to identify the integral along the chord. By \cref{st:fl.visits} at the scale $J$, $e_m/\delta_0\to1$, so the position of $u_{q-m}$ in the chart at the turn $m$ is
\[
\frac{\delta_0}{e_m}\bigl(x_{q-m}-x_m\bigr)=X\bigl(2\pi i(1-\tfrac mq)\bigr)-X\bigl(2\pi i\tfrac mq\bigr)+O_\varepsilon\Bigl(\frac{|\tau|}q\Bigr)+o(1)=-\frac12+\frac mq+O_\varepsilon(c_7^2)+o(1),
\]
which lies within $\varepsilon+\frac1{1000}$ of $-\frac12$ for small $c_7$ and large $q$ and $k$. So the chord is a segment in the image of the convex set $\mathcal N$ under the chart at the turn $m$, which contains no pole, and along it, from $u_{q-m}$ to $u_m$, the integral of $\omega$ is $-A_m(u_{q-m})$. Altogether
\[
q-2m-A_m(u_{q-m})+O_\varepsilon\Bigl(\frac1q\Bigr)=q+\tau+O\Bigl(\frac1q\Bigr),
\]
which is \eqref{eq:fl.middle}, since $b_m=-A_m-2m$.

\emph{Step 2. The displaced orbit.} Let $P_s=F^{s-j}(P)$ for $s\ge j$. By \cref{st:fl.transitions}(a), applied at the turns $j,j+1,\dots,m-1$,
\[
|A_s(P_s)-\beta|\le\sum_{s'=j}^{s-1}\frac C{s'^2}\le\frac{2C}j\qquad(j\le s\le m).
\]
Indeed, inductively $|A_s(P_s)|\le c_7j+2C/j<c'_\omega s/2$, so each $P_s$ is the point of the chart at the turn $s$ given by \cref{st:fl.coordinates}(c), and the lemma applies at the next step. At $s=m$ the lower bound in \cref{st:fl.coordinates}(b) gives $|P_m-u_m|\le|e_m|(c_7j+2C/j)/(\pi m)$, and as $e_m/\delta_0\to1$ the directed coordinates satisfy
\[
|x(P_m)-x_m|\le\frac C\varepsilon\Bigl(c_7^2+\frac1q\Bigr),\qquad x(z)=\frac{z-w_0}{\delta_0} .
\]
On a fixed neighborhood of $\Sigma_\varepsilon$ we have $|R_0'-1|=|\mu-1||V_0'|\le C'_\varepsilon/q$, by \cref{st:ed.variation}(a). So for $m\le s\le q-m$, as long as the points stay in this neighborhood,
\[
|x(P_s)-x_s|\le\Bigl(1+\frac{C'_\varepsilon}q\Bigr)^{q}|x(P_m)-x_m|\le e^{C'_\varepsilon}\frac C\varepsilon\Bigl(c_7^2+\frac1q\Bigr).
\]
We now choose $c_7$ so small, in terms of $\varepsilon$, that $e^{C'_\varepsilon}Cc_7^2/\varepsilon<\min(d_\varepsilon/16,1/2000)$. For large $q$ the distance $|x(P_s)-x_s|$ then stays below $\min(d_\varepsilon/8,1/1000)$, and the induction goes through.

Let $\eta_s$ be the integral of $\omega$ along the segment from $u_s$ to $P_s$, for $m\le s\le q-m$. The points $u_s$, $P_s$, $u_{s+1}$ and $P_{s+1}$ lie in the disk of radius $d_\varepsilon/4$ about $x_s$, which contains no pole, and so
\[
\eta_{s+1}-\eta_s=I(P_s)-I(u_s)=O_\varepsilon\Bigl(\frac1{q^2}\Bigr),
\]
with $I$ as in the proof of \cref{st:fl.transitions}, by \cref{st:fl.step} for both steps; if $P_s=u_s$, both sides vanish. In the chart at the turn $m$ the segment from $u_m$ to $P_m$ lies in $D(0,\frac1{200})$, so $\eta_m=A_m(P_m)=\beta+O(1/j)$. Summation over the $q-2m$ steps gives $\eta_{q-m}=\beta+O(1/j)+O_\varepsilon(1/q)$. In the chart at the turn $m$ the points $u_{q-m}$ and $P_{q-m}$ are within $\varepsilon+\frac2{1000}<\frac1{200}$ of $-\frac12$, and the segment between them lies in the image of $\mathcal N$, so $\eta_{q-m}=A_m(P_{q-m})-A_m(u_{q-m})$. With \eqref{eq:fl.middle} and $q\ge j$,
\begin{equation}\label{eq:fl.entry}
b_m(P_{q-m})=b_m(u_{q-m})-\eta_{q-m}=\tau-\beta+O_\varepsilon\Bigl(\frac1j\Bigr).
\end{equation}
In particular $P_{q-m}$ is the point of the chart at the turn $m$ given by \cref{st:fl.coordinates}(c) for this value.

\emph{Step 3. Down to the turn $l$.} For $l\le r\le m$ the point after $q-j-r$ turns is $P_{q-r}$. The outgoing transitions of \cref{st:fl.transitions}(b), from the turn $m$ down to the turn $r$, add at most $\sum_{r'=r+1}^mC/r'^2\le C/r$. Together with the error in \eqref{eq:fl.entry}, which they carry along, the total error relative to $\tau-\beta$ is
\begin{equation}\label{eq:fl.descent}
\bigl|b_r(P_{q-r})-(\tau-\beta)\bigr|\le\frac{C_\varepsilon}j+\frac Cr\qquad(l\le r\le m),
\end{equation}
which is $O(1/l)$, since $j\ge l$ and $r\ge l$. In particular $|b_r(P_{q-r})|\le c_7l+(C_\varepsilon+C)/l<c'_\omega r/2$ for $l\ge l_0$, so the numbers stay in the ranges of \cref{st:fl.coordinates}(c) and \cref{st:fl.transitions}(b). By \cref{st:fl.transitions}(b) each $P_{q-r}$ is then the point of the chart at the turn $r$ given by \cref{st:fl.coordinates}(c), and the transition applies at the next step. At $r=l$, \eqref{eq:fl.descent} gives \eqref{eq:fl.6}, and $P_{q-l}=F^{q-j-l}(P)$.

(b) Fix $\tau$ with $|\tau|\le c_7j/4$ and $b$ with $|b|\le c_7l/4$. For $|\beta-\tau|\le c_7l/2$ we have $|\beta|\le3c_7j/4$ and $|\tau-\beta|\le c_7l$, so (a) applies. The function $\beta\mapsto b_l(F^{q-j-l}(P))$ is holomorphic on this disk, as a composition of the inverse of $A_j$, a polynomial and $b_l$. On its boundary $|\tau-\beta-b|\ge c_7l/4>C/l$ for $l\ge l_0$, so by \eqref{eq:fl.6} and Rouch\'e's theorem the equation $b_l(F^{q-j-l}(P))=b$ has exactly one solution in the disk, as $\tau-\beta=b$ has. By the same formula it satisfies $\beta=\tau-b+O(1/l)$.
\end{proof}
\section{The rays that bound the wake of \texorpdfstring{$H$}{H}}\label{sec:rays}

The path of the crossing in \cref{sec:crossing} leaves the ray of the sibling along an equipotential to one of the two parameter rays that bound the wake of $H$, and follows that ray. At a parameter of depth $nd$ on one of these rays, the visit $u_J$ with $J=\lfloor d/2\rfloor$ is the point of depth $n(d-J)$ on an external ray at the angle of one of the rays that land at the vertices for $c\in H$. The points of these rays lie near edges $(w_i,w_{i+h})$, at a position in the chart of the edge given by the time ratio, the depth in turns over the scale (\cref{st:ra.levels}). In the flow picture of \cref{sec:flow} the visit meets them when $Jv=\pm i\pi$, after half a circuit around $w_0$ (\cref{st:ra.matching}). So $T=2\pi iJ/(Jv)$ is about $\pm d$, and the sign $+$ gives the ray of the smaller angle $\vartheta_0$ (\cref{st:ra.side}). On this ray the passage of \cref{st:fl.passage} gives $|T-d|\le C_\vartheta U$ for $d\ge C_\vartheta U$ and $k\ge k_\vartheta$ (\cref{st:ra.displacement}), and the last subsection joins the ray to the ray of $S$ at the angle $\gamma$ (\cref{st:cn.connector}).

These positions are found at real multipliers. The rays enter at the center of $H$ after $O(U)$ turns (\cref{st:ct.entry,st:ra.center}), and one holomorphic motion for each point carries this entry to $\mu=e^{-1/J}$ for $J$ in a range $[J_0,2J_0]$, as its dilatation $(1+|\mu|)/(1-|\mu|)$ is bounded only away from $\mu=1$ (\cref{st:ra.move}). As halving the scale doubles the level (\cref{st:ra.scale}), a descent through the scales connects this range with large scales (\cref{st:ra.descent,st:ra.levels}). Petersen and Zakeri prove that under perturbation of a polynomial with a non-degenerate parabolic fixed point, and under conditions on the perturbed cycle, the external rays that land at this point converge uniformly in the potential \cite[Corollary~1.1]{PZ24}; there the limit polynomial and the period are fixed, while \cref{st:ra.levels,st:ra.samples} hold for the rays at the vertices with constants independent of $k$.

\subsection{Portrait rays and edges}\label{ssec:ra.setting}
Until \cref{ssec:cn.connector}, $H$ is a satellite component of the main molecule whose denominators are all at most $p$, of period $n$ and with last denominator $k$, and $U=1+\log^2(2p)$. By \cref{sec:strip} this applies to $H$ and to $S$; for $S$ the period $n$ is replaced by $nq$ and $k$ by $q$.

For an angle $\vartheta$ and a real number $d'$ \phantomsection\label{gl:point-angle}we call the point with Böttcher coordinate $\exp(2^{-d'}+2\pi i\vartheta)$ the \emph{point of angle $\vartheta$ and depth $d'$}. It exists wherever $2^{-d'}>G_c(0)$, in particular for all $c\in M$, and there it depends holomorphically on $c$, since it is obtained from a point near $\infty$ by pulling back under $f_c$ along a path on which no critical value of the iterate occurs. The map $f$ takes it to the point of angle $2\vartheta$ and depth $d'-1$. A parameter $c\notin M$ has the depth of its critical point (\cref{sec:intro}); at depth $d'$ its potential in the parameter plane is $G_M(c)=G_c(c)=2^{1-d'}$, and its external angle is the external angle of the critical value $c$ in the dynamical plane \cite[Appendix~A]{Mil00}.

\emph{Portrait rays.} For $c\in H$ exactly $k$ external rays land at each vertex (\cref{st:vx.order}(a)). Their angles do not depend on $c\in H$, since the vertices form a repelling cycle with one portrait throughout the wake of $H$ \cite[Theorem~1.2 and Corollary~9.2]{Mil00}, and they have period $n$ under doubling \cite[Lemma~2.7]{Mil00}. At the center $f^{n_-}$ permutes the rays at one vertex cyclically (\cref{st:vx.order}(b)), and as the angles are constant, so it does for all $c\in H$. \phantomsection\label{gl:portrait}We call these $n$ rays, whose angles form the orbit portrait of the vertices \cite[\S1]{Mil00}, the \emph{portrait rays} of $H$. They form one cycle under $f$, and $F$ maps each of them onto itself. For a portrait ray $\rho$ we write $\rho(s)$ for its point of depth $ns$. It exists and depends holomorphically on $\mu$ wherever $2^{-ns}>G_c(0)$, in particular for all $s$ if $|\mu|<1$, and $F(\rho(s+1))=\rho(s)$.

\emph{Edges.} Near $\mu=1$ the $k$ points $w_i,w_{i+h},\dots,w_{i+(k-1)h}$ of $W$ tend to one vertex, the continuation $\alpha_i(\mu)$ of the vertex $W_i(0)$ of \cref{st:cy.root}(c), and $\alpha_{i+h}=\alpha_i$. \phantomsection\label{gl:vertex-of}We call $\alpha_i$ the \emph{vertex of $w_i$}, and say that the edge $(w_i,w_{i+h})$ of \cref{ssec:cy.setting}, with its chart, is \emph{at} $\alpha_i$. There are $k$ edges at each vertex. For $\lambda>0$ \phantomsection\label{gl:middle}the \emph{middle} of an edge at level $\lambda$ is the point
\[
x=\frac12+\frac i{2\pi}\log(e^\lambda-1)
\]
of its chart. It is the only point with $0\le\operatorname{Re}x\le1$ at which $E(x)=1-e^{-2\pi ix}$ (\cref{ssec:fl.notation}) is real and equal to $e^\lambda$, since $E(\frac12+iy)=1+e^{2\pi y}$. At real multipliers a point of fixed angle and depth that lies in a collar lies near a middle, and so do the points of the portrait rays (\cref{st:ra.scale,st:ra.levels}).

\subsection{Collars at real multipliers}\label{ssec:ra.collars}
In this subsection and in \cref{ssec:ra.levels} the multiplier is real, $\mu=e^{-1/J}$ with $J>0$ real, so that $\mu\to1$ means $J\to\infty$. For $\lambda>0$ and $R=e^\lambda$ put
\[
x_\lambda(\chi)=\frac i{2\pi}\log\bigl(1+e^{\lambda-i\chi}\bigr)\qquad(0\le\chi\le2\pi),
\]
with the logarithm real at $\chi=0$ and continued in $\chi$. Since the circle $\chi\mapsto1+Re^{-i\chi}$ winds once negatively around $0$, we have $x_\lambda(2\pi)=x_\lambda(0)+1$, and $E(x_\lambda(\chi))=-Re^{-i\chi}$, so $|E|=R$ on this arc. For an edge $(w_i,w_{i+h})$ \phantomsection\label{gl:arc}the \emph{arc} of level $\lambda$ is the curve
\[
x_{i,\lambda}(\chi)=x_\lambda(\chi)+\frac\chi{2\pi}\Bigl(\frac{\delta_{i+h}}{\delta_i}-1\Bigr)x_\lambda(0)\qquad(0\le\chi\le2\pi)
\]
in the chart of the edge. It starts at $x_\lambda(0)$, and it ends at $1+(\delta_{i+h}/\delta_i)x_\lambda(0)$, which is the point $w_{i+h}+\delta_{i+h}x_\lambda(0)$, the start of the arc of the next edge $(w_{i+h},w_{i+2h})$. So the $k$ arcs of level $\lambda$ at a vertex $\alpha$ form a closed curve $\Gamma_R$. \phantomsection\label{gl:seams}We call $\Delta_R$ its inside, $\overline{\Delta_R}$ the closed inside, and the common points $w_i+\delta_ix_\lambda(0)$ of consecutive arcs the \emph{seams}. For a compact interval $I\subset(0,\infty)$ \phantomsection\label{gl:collar}the union of the curves $\Gamma_{e^\lambda}$, $\lambda\in I$, is the \emph{collar} of $I$, and the union of the arcs of one edge with $\lambda\in I$ is its \emph{panel}. \Cref{fig:edges} shows these objects in the chart of an edge.

\begin{figure}[t]
\centering

\caption{Left, schematic: a vertex $\alpha$ with $k=5$, the points $w_i,w_{i+h},\dots$ of its edges in the positive order around it, and the curves $\Gamma_R$, $R=e^\lambda$, for $\lambda=0.35,\lambda_1,1.15,\lambda_2,2.4$, the larger levels inside. Light: the collar of $I=[\lambda_1,\lambda_2]$; dark: the panel of the edge $(w_i,w_{i+h})$; thick: the seams, for $\lambda\in I$; circles: the middles. Right: the same objects in the chart of the edge, in the limit $\delta_{i+h}/\delta_i\to1$, drawn from a computation: the arcs are the level curves $|E|=e^\lambda$ over $[0,1]$, with the seams over $w_i$ and $w_{i+h}$ and the middles over $\frac12$; $\Delta_R$ lies above its arc.}\label{fig:edges}
\end{figure}

The uncorrected arc $x_\lambda$ is one period of the level set $\{|E|=R\}$, which is the graph of a function of $\operatorname{Re}x$ of period $1$, with the set $\{|E|>R\}$ above it. Its real part increases, with
\begin{equation}\label{eq:ra.slope}
\frac{d}{d\chi}\operatorname{Re}x_\lambda(\chi)=\frac{R(R+\cos\chi)}{2\pi|1+Re^{-i\chi}|^2}\ge\frac{R(R-1)}{2\pi(R+1)^2},
\end{equation}
and at the abscissa $u$ its height $y$ is given by
\[
e^{2\pi y}=\cos2\pi u+\sqrt{R^2-\sin^22\pi u},\qquad\frac{\partial y}{\partial\lambda}=\frac{R^2}{2\pi e^{2\pi y}\sqrt{R^2-\sin^22\pi u}}>0,
\]
the positive root of $1-2e^{2\pi y}\cos2\pi u+e^{4\pi y}=R^2$. On a compact interval of levels both lower bounds are positive and uniform. The map $(\chi,\lambda)\mapsto x_\lambda(\chi)$ is a diffeomorphism of $\mathbb R\times(0,\infty)$ onto $\{|E|>1\}$, by the two bounds and $x_\lambda(\chi+2\pi)=x_\lambda(\chi)+1$.

\needspace{6\baselineskip}
\begin{lemma}\label{st:ra.collars}
Let $I\subset(0,\infty)$ be a compact interval. For large $k$ and $J$, every $\lambda\in I$, $R=e^\lambda$ and every vertex $\alpha$:
\begin{enumerate}
\item $\Gamma_R$ is a Jordan curve that winds once positively around $\alpha$. The closed inside $\overline{\Delta_R}$ contains $\alpha$ and no point of $W$, the closed insides at different vertices are disjoint, $\Gamma_{R'}\subset\Delta_R$ for $\log R'\in I$, $R'>R$, and $\Gamma_R\subset D(0,C_I)$.
\item In the chart of each edge at $\alpha$ the arc of level $\lambda$ is the graph of a function of $\operatorname{Re}x$ over an interval $[0,1+o(1)]$, within $o(1)$, together with its first derivatives in $\operatorname{Re}x$ and in $\lambda$, of the height function of $\{|E|=R\}$. Near the arc, $\Delta_R$ lies above it.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{st:ed.phases}(b), $\delta_{i+h}/\delta_i\to1$, so the correction in $x_{i,\lambda}$ and its first derivatives in $\chi$ and $\lambda$ are $o(1)$ on $[0,2\pi]\times I$. With \eqref{eq:ra.slope} this gives (b), apart from the last sentence. Let $A_I$ be a number that is not an integer and bounds $|x_\lambda(\chi)|+1$ for $\lambda\in I$; then all arcs lie in the disks $D(w_i,A_I|\delta_i|)$ of their charts, and \cref{st:ed.variation}(b) applies to these disks.

The rest of the proof, (a) and the last sentence of (b), is planar topology, and we give it in \cref{rt:collars}.
\end{proof}

On the collar of $I$ \phantomsection\label{gl:level}we define the \emph{level} by $\ell=\log R$ on $\Gamma_R$. It is well defined, since the curves are disjoint. \phantomsection\label{gl:level-o}We say that a point has level $\sigma+o(1)$ if for every fixed $\varepsilon\in(0,\sigma)$ it eventually lies in $\Delta_{e^{\sigma-\varepsilon}}$ and not in $\overline{\Delta_{e^{\sigma+\varepsilon}}}$.

\begin{remark}\label{st:ra.region}
Let $0<\lambda_1<\lambda_2$ be fixed. For large $k$ and $J$ the union of the curves $\Gamma_{e^{\lambda'}}$, $\lambda_1\le\lambda'\le\lambda_2$, is the image of a closed annulus under a continuous injective map that takes its two boundary circles to $\Gamma_{e^{\lambda_1}}$ and $\Gamma_{e^{\lambda_2}}$, so by invariance of domain it is the closed region between these two curves. So a point of $\Delta_{e^{\lambda_1}}$ outside $\overline{\Delta_{e^{\lambda_2}}}$ lies on the collar of $[\lambda_1,\lambda_2]$, with a level in $[\lambda_1,\lambda_2]$; in particular a point of level $\sigma+o(1)$ eventually lies on the collar of $[\lambda_1,\lambda_2]$ if $\lambda_1<\sigma<\lambda_2$.
\end{remark}

\needspace{6\baselineskip}
\begin{lemma}\label{st:ra.step}
Let $I'$ be a compact interval in the interior of a compact interval $I\subset(0,\infty)$. For large $k$ and $J$, at $\mu=e^{-1/J}$:
\begin{enumerate}
\item On the panel of an edge in the collar of $I'$, $\ell$ is the restriction of a continuously differentiable function $\ell_i$ on a neighborhood of the panel, and in the chart of the edge $\ell_i-\log|E|$ is $o(1)$ with its first derivatives. In the chart at $w_i$ the same holds for $\ell_{i+h}$ near the seams at $w_{i+h}$, and for $\ell_{i-h}$ near the seams at $w_i$.
\item Let $z$ be in the collar of $I'$. Then the segment from $z$ to $F(z)$ lies in the collar of $I$, and for $0\le s\le1$
\[
\ell\bigl(z+s(F(z)-z)\bigr)=\ell(z)-\frac{s(1+o(1))}J .
\]
\item If $\lambda\in I'$, then $F(\overline{\Delta_{e^\lambda}})\subset\overline{\Delta_{e^{\lambda'}}}$, where $\lambda'$ is the least level on $F(\Gamma_{e^\lambda})$, and $\lambda'=\lambda-(1+o(1))/J$.
\item \emph{(The depth test.)} \phantomsection\label{gl:depth-test}Let $\lambda>0$ be fixed. Every point of $\overline{\Delta_{e^\lambda}}$ outside $K_c$ has depth at least $n(\lambda-o(1))J$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In the chart of the edge $(w_i,w_{i+h})$ let $\Phi_i(\chi,\lambda)=x_{i,\lambda}(\chi)$, now for $(\chi,\lambda)$ in a compact rectangle $Q$ whose interior contains $[0,2\pi]\times I'$, with the same formula. Then $\Phi_i-\Phi_0$ is $o(1)$ with its first derivatives on $Q$, and $\Phi_0$ is a diffeomorphism with invertible derivative, by the bounds after \eqref{eq:ra.slope}. So $\Phi_i$ is injective on $Q$ with a continuously differentiable inverse whose derivative is within $o(1)$ of that of $\Phi_0^{-1}$. Let $\ell_i$ be the second coordinate of $\Phi_i^{-1}$ on $\Phi_i(\operatorname{int}Q)$. It equals $\ell$ on the panel, and $\ell_i-\log|E|=\lambda\circ\Phi_i^{-1}-\lambda\circ\Phi_0^{-1}$ is $o(1)$ with its first derivatives, since $\log|E\circ\Phi_0|=\lambda$. In the chart at $w_i$ the chart at $w_{i+h}$ is $x'=(\delta_i/\delta_{i+h})(x-1)=x-1+o(1)$ in $C^1$ on bounded sets, and $\log|E|$ has period $1$; this gives the last assertion.

(b) In the chart at $w_i$ we have $F(z)-z=(\mu-1)V_i(x)$, and $\mu-1=-(1+o(1))/J$. By \cref{st:ed.variation}(a), $V_i=V+o(1)$ with first derivatives on bounded sets, so the step is $-(V(x)+o(1))/J$. Its length is $O(1/J)$ in the chart, uniformly in the edge.

\emph{The segment stays in the collar.} Fix a compact interval $I_1$ with $I'\subset\operatorname{int}I_1$ and $I_1\subset\operatorname{int}I$, and use (a) for $I_1$ in place of $I'$. Let $z$ lie on the panel of $(w_i,w_{i+h})$. In its chart the panels of $(w_{i-h},w_i)$, $(w_i,w_{i+h})$ and $(w_{i+h},w_{i+2h})$ over $I_1$ are the image of the map
\[
\Phi(\chi,\lambda)=\begin{cases}\frac{\delta_{i-h}}{\delta_i}\bigl(x_{i-h,\lambda}(\chi+2\pi)-1\bigr),&-2\pi\le\chi\le0,\\ x_{i,\lambda}(\chi),&0\le\chi\le2\pi,\\ 1+\frac{\delta_{i+h}}{\delta_i}x_{i+h,\lambda}(\chi-2\pi),&2\pi\le\chi\le4\pi,\end{cases}
\]
on $Q=[-2\pi,4\pi]\times I_1$. Let $\Phi_0(\chi,\lambda)=x_\lambda(\chi)$, with $x_\lambda$ continued by the same formula to $[-2\pi,4\pi]$, so that $x_\lambda(\chi\pm2\pi)=x_\lambda(\chi)\pm1$. In the chart at $w_i$ the charts at $w_{i\pm h}$ are $x\mapsto\pm1+o(1)+(1+o(1))x$, by \cref{st:ed.phases}(b), with first derivatives within $o(1)$ of those of the translations; so on each of the three parts of $Q$ the difference $\Phi-\Phi_0$ is $o(1)$ with its first derivatives. As $\Phi_0$ is injective, $\Phi_0([0,2\pi]\times I')$ has a distance $d_0>0$ from $\Phi_0(\partial Q)$ that depends only on $I'$ and $I_1$, and $\Phi_0(\partial Q)$ winds once around every point within $3d_0/4$ of $\Phi_0([0,2\pi]\times I')$. Once $|\Phi-\Phi_0|<d_0/4$ on $Q$, the curve $\Phi(\partial Q)$ also winds once around every point within $d_0/4$ of $z$, so these points lie in $\Phi(Q)$, in the collar of $I_1$. For large $J$ the step is shorter than $d_0/4$. The step misses $\Phi(\partial Q)$, so it can meet only the seams $\Phi(\{\chi\}\times I_1)$ with $\chi\in\{0,2\pi\}$. These are at distance $1+o(1)$ apart, so the step meets at most one of them, in a point or along a subsegment. Off the seams $\ell$ is one of $\ell_i$ and $\ell_{i\pm h}$; along a seam both functions agree with $\ell$, so either of them gives the derivative of $\ell$ in the direction of the seam. So $\ell$ is continuous and piecewise continuously differentiable along the segment, and by (a)
\[
\frac{d}{ds}\ell\bigl(z+s(F(z)-z)\bigr)=\operatorname{Re}\Bigl(\frac{E'(x)}{E(x)}\cdot\frac{-V(x)}J\Bigr)+o(1/J)=-\frac{1+o(1)}J,
\]
since $E'V=E$. Integration along the segment gives (b).

(c) By (b) the levels on $F(\Gamma_{e^\lambda})$ are $\lambda-(1+o(1))/J$, so $\lambda'=\lambda-(1+o(1))/J$ and $F(\Gamma_{e^\lambda})\subset\overline{\Delta_{e^{\lambda'}}}$, since higher levels lie inside. Let $w$ be a point outside $\overline{\Delta_{e^{\lambda'}}}$. It can be joined to $\infty$ without meeting $\overline{\Delta_{e^{\lambda'}}}$, so the winding number of $F(\Gamma_{e^\lambda})$ around $w$ is $0$, and by the argument principle $F-w$ has no zero in $\Delta_{e^\lambda}$.

(d) Let $0<\varepsilon<\lambda$ and apply (c) on the collar of $[\varepsilon/2,2\lambda]$. A point $z$ of $\overline{\Delta_{e^\lambda}}$ satisfies $F^m(z)\in\overline{\Delta_{e^{\varepsilon}}}$ for $0\le m\le m_0=\lfloor(\lambda-\varepsilon)J/(1+o(1))\rfloor$, and $\overline{\Delta_{e^\varepsilon}}\subset D(0,C_\varepsilon)$ by \cref{st:ra.collars}(a). Since $c\in M$, the escape potential is at most a constant $C'_\varepsilon$ on $D(0,C_\varepsilon)$. Hence $G_c(z)=2^{-nm_0}G_c(F^{m_0}(z))\le C'_\varepsilon2^{-nm_0}$, and the depth of $z$ is at least $nm_0-\log_2C'_\varepsilon=n(\lambda-\varepsilon-o(1))J$. As $\varepsilon$ is arbitrary, this proves (d).
\end{proof}

A point of fixed angle and fixed depth is defined and holomorphic for $\mu\in\D$. The next lemma compares its position at two real multipliers.

\needspace{6\baselineskip}
\begin{lemma}[change of scale]\label{st:ra.scale}
Let $I\subset(0,\infty)$ be a compact interval. For large $k$ and $J$ the following holds. Let $y$ be a point whose angle and depth are independent of $\mu$ (they may depend on $k$ and $J$) that lies on $\Gamma_{e^\lambda}$, $\lambda\in I$, at $\mu=e^{-1/J}$, in the panel of an edge. Then
\begin{enumerate}
\item at $\mu=e^{-1/J}$ the point $y$ lies within $o(1)$ of the middle of this edge at level $\lambda$, in its chart;
\item at $\mu=e^{-2/J}$ the point $y$ lies within $o(1)$ of the middle of the same edge at level $2\lambda$, in its chart, and it has level $2\lambda+o(1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
It suffices to prove the assertions along a subsequence of any sequence with $k,J\to\infty$, and we may assume $\lambda\to\lambda_\infty\in I$. Let $(w_i,w_{i+h})$ be the edge and put $\mu=e^{a/J}$, $\operatorname{Re}a<0$. On this half-plane the labels are single valued, and
\[
x(a)=\frac{y-w_i}{\delta_i}
\]
is holomorphic and omits $0$ and $1$, since $y$ escapes and $w_i,w_{i+h}$ do not. At $a=-1$ it is bounded by \cref{st:ra.collars}. By Montel's theorem a subsequence converges locally uniformly to a holomorphic function $\hat x$, finite since $\hat x(-1)$ is finite. The point $\hat x(-1)$ lies on the level set $|E|=e^{\lambda_\infty}$, so $\hat x$ is not constantly $0$ or $1$, and by Hurwitz's theorem it omits $0$ and $1$.

Fix $a$ with $\operatorname{Re}a<0$. We claim that $E(\hat x(a))e^{as}=1$ for some $s>0$. Otherwise the path $s\mapsto E(\hat x(a))e^{as}$, $0\le s\le\infty$, with the value $0$ at $s=\infty$, avoids $1$. The map $E\colon\C\to\C\setminus\{1\}$ is a covering, so the path lifts to a path $x(s)$ from $\hat x(a)$ that tends to an integer $m$ as $s\to\infty$. It solves $\dot x=aV(x)$, since $\frac d{ds}E(x(s))=aE(x(s))$ and $E'V=E$. Now $F$ in the chart at $w_i$ is $x\mapsto x+(\mu-1)(V(x)+o(1))$ with $\mu-1=(a+o(1))/J$, so by \cref{st:fl.compare}(a), applied to the field $SaV$ with $\lfloor SJ\rfloor$ in place of $J$, the point $F^{\lfloor SJ\rfloor}(y)$ is within $o(1)$ of $x(S)$ for every fixed $S>0$. In the directed coordinate $x'$ at $w_{i+mh}$, which is $x-m+o(1)$ by \cref{st:ed.phases}(b), the return is $R(x')=\mu x'+(\mu-1)O(|x'|^2)$ for $|x'|\le1$, since $V_{i+mh}(0)=0$, $V_{i+mh}'(0)=1$ and $V_{i+mh}''$ is bounded by \cref{st:ed.variation}(a) and Cauchy's estimate. As $|\mu|\le1+\operatorname{Re}a/(2J)$ and $|\mu-1|\le2|a|/J$ for large $J$, the disk $|x'|<r_a=|\operatorname{Re}a|/(8C|a|)$ is mapped into itself. Choose $S$ with $|x(S)-m|<r_a/4$. Then $F^{\lfloor SJ\rfloor}(y)$ lies in this disk for large $k$ and $J$, and the orbit of $y$ is bounded, which contradicts $G_c(y)>0$.

So $E(\hat x(a))=e^{-as(a)}$ with $s(a)>0$, as $E$ omits $1$. Here $s(a)=-\log|E(\hat x(a))|/\operatorname{Re}a$ is unique and continuous, and near each point $s(a)=-a^{-1}\log E(\hat x(a))$ for a branch of the logarithm, so $s$ is holomorphic. A real holomorphic function is constant, and $s(-1)=\lambda_\infty$. Hence $E(\hat x(a))=e^{-\lambda_\infty a}$, which is real and larger than $1$ for $a<0$. So $\operatorname{Re}\hat x(a)\in\frac12+\Z$ on the negative axis, and it is constant there. At $a=-1$ the point lies on the arc of the edge, whose real parts are in $[0,1]$ in the limit; so $\operatorname{Re}\hat x=\frac12$, and $\hat x(-1)$ and $\hat x(-2)$ are the middles at the levels $\lambda_\infty$ and $2\lambda_\infty$. This gives (a) and the first part of (b), and the level follows from \cref{st:ra.step}(a) at the scale $J/2$, applied to the collar of a neighborhood of $2I$.
\end{proof}

\subsection{Entry at real multipliers}\label{ssec:ra.entry}
We use the based disks of \cref{ssec:ac.setup} at every parameter $\psi_H(\mu)$, $\mu\in\D$, and write $\pi_\mu$ for the based disk at a vertex at $\psi_H(\mu)$ and $\pi=\pi_0$ for that at the center. The disks $\D_A$, and at the center the coverings $f^r\colon X_r\to X$ and the inverse lifts $I_r$, are those of \cref{ssec:ac.setup}.
For a point $y$ on an external ray that lands at $\alpha$, \phantomsection\label{gl:lift-point}the \emph{lift} of $y$ is the end point of the lift, starting at $0$, of the part of the ray from $\alpha$ to $y$, together with $\alpha$, to the based disk at $\alpha$. It lies over $y$.

At the center the rays $R^\pm$ of \cref{ssec:ct.sides}, at the vertex of $D_1$ next to its arm, enter every disk $\D_A$ after $O(U)$ turns, for fixed $A$. \phantomsection\label{gl:C0p}There is an absolute $C_{\rm in}$, and for every $A\ge1$ there are $C_A$ and $k_A$, such that for $k\ge k_A$ the lift of the point of depth $d'$ of each of these two rays lies in $\D_A$ for every real $d'\ge n(C_{\rm in}U+C_A)$. This is \cref{st:ct.entry}(b), since $\log^2(10p)\le7U$. The first lemma passes from $R^\pm$ to all portrait rays.

\needspace{6\baselineskip}
\begin{lemma}[all portrait rays]\label{st:ra.center}
Let $A\ge1$ and $k\ge k_A$. At the center of $H$, for every portrait ray $\rho$ that lands at a vertex $\alpha$ and every real $d'\ge n(C_{\rm in}U+C_A+1)$, the lift of the point of depth $d'$ of $\rho$ to the based disk at $\alpha$ lies in $\D_A$, so that this point lies in $\pi(\D_A)$.
\end{lemma}

\begin{proof}
Let $\alpha_1$ be the vertex of $D_1$ and $\rho_1$ one of the rays $R^\pm$. The $n$ portrait rays form one cycle under $f$ (\cref{ssec:ra.setting}), so there is $0\le r<n$ with $f^r(\rho)=\rho_1$, and then $f^r(\alpha)=\alpha_1$. Let $y$ be the point of depth $d'$ of $\rho$. Its image $f^r(y)$ is the point of depth $d'-r\ge n(C_{\rm in}U+C_A)$ of $\rho_1$, so its lift $u_1$ to the based disk at $\alpha_1$ lies in $\D_A$.

The arc $\beta$ of $\rho$ from $\alpha$ to $y$ lies in $X_r$, since its images under $f^j$, $j\le r$, escape except at the repelling vertex, so it is the lift from $\alpha$, under the covering $f^r\colon X_r\to X$, of $\beta_1=f^r(\beta)$. As $f^r\circ\pi_\alpha\circ I_r=\pi_{\alpha_1}$, uniqueness of lifts makes $I_r(u_1)$ the lift of $y$, and $|I_r(u_1)|\le|u_1|<1-A/k$ by Schwarz's lemma.
\end{proof}

By \cref{ssec:ra.setting} the lemma applies to $S$ with its own period $nq$ and last denominator $q$, with the same $p$ and $U$.

\needspace{6\baselineskip}
\begin{lemma}[short loops]\label{st:ra.loops}
Let $R>1$. There is $C_R$ with the following property. For large $k$ and $J$, every point of $\Gamma_R$ at $\mu=e^{-1/J}$ lies on a loop of length at most $C_R$ in the hyperbolic metric of $X$ that winds once around a point of $W$.
\end{lemma}

\begin{proof}
Let $\Gamma^0$ be the uncorrected arc $x_{\log R}([0,2\pi])$, a compact set at a positive distance from $\Z$. For each point $x_0$ of a neighborhood of $\Gamma^0$ choose a loop that goes from $x_0$ to the circle $|x|=\frac14$ along a path that avoids $\Z$, runs once around this circle and returns. By compactness we may take these loops of Euclidean length at most $C'_R$ and at distance at least $\eta>0$ from $\Z$, with $C'_R$ and $\eta$ depending only on $R$. Now take a point of $\Gamma_R$, in the chart of its edge. By \cref{st:ra.collars}(b) it lies within $o(1)$ of $\Gamma^0$, so it is the starting point of such a loop. Choose a noninteger $A_R>1$ such that $D(0,A_R-1)$ in the chart contains these loops. By \cref{st:ed.variation}(b) and \cref{st:ed.phases}(b), the points of $W$ in $D(w_i,A_R|\delta_i|)$ are the points $w_{i+mh}$, $|m|<A_R$, and in the chart they lie within $o(1)$ of the integers, so the disks of radius $\eta/2$ about the points of the loop miss $W$, and the density of the hyperbolic metric of $X$ is at most $4/\eta$ on the loop, in the units of the chart. So the loop has length at most $C_R=4C'_R/\eta$. It winds once around $w_i$, so it is not contractible in $X$.
\end{proof}

The next lemma carries a point from the center to a real multiplier by one holomorphic motion, chosen for this point.

\needspace{6\baselineskip}
\begin{lemma}[moved disks]\label{st:ra.move}
Let $R>1$, and let $J_0$ be so large that \cref{st:ra.collars} at the level $\log R$ and \cref{st:ra.loops} hold for $J\ge J_0$ and large $k$. There is $A\ge1$, depending only on $R$ and $J_0$, with the following property for large $k$. Let $y$ be a point of any angle and any depth, write $y(\mu)$ for its position at the parameter $\psi_H(\mu)$, and let $\alpha$ be a vertex and $J_0\le J\le2J_0$. If $y(0)\in\pi(\D_A)$ in the based disk at $\alpha$ at the center, then $y(e^{-1/J})$ lies in $\Delta_R$ at the continuation of $\alpha$.
\end{lemma}

\begin{proof}
\emph{Constants.} Put $\mu_1=e^{-1/(2J_0)}$ and $K=(1+\mu_1)/(1-\mu_1)$. The $K$-quasiconformal maps of $\D$ onto itself that fix $0$ form a compact family, so they map the closed disk $|u|\le\tanh(C_R/2)$ into a disk $|u|\le r_*$ with $r_*<1$ depending only on $K$ and $C_R$. Put $B'=\log\frac{1+r_*}{1-r_*}$. Composing with automorphisms of $\D$, every $K$-quasiconformal map $g$ of $\D$ onto itself satisfies $d_\D(g(u),g(u'))\le B'$ whenever $d_\D(u,u')\le C_R$. By \cref{st:ac.embed}, at the center $\pi$ is injective on $\D_{a_1}$ for large $k$. Choose $A\ge a_1$ with $\log(A/a_1)>B'$, and let $k>2A$ be large. With $d_\D(0,t)=\log\frac{1+t}{1-t}$, the hyperbolic distance from a point of $\D_A$ to the complement of $\D_{a_1}$ is at least
\[
\log\frac{2k-a_1}{a_1}-\log\frac{2k-A}A=\log\frac A{a_1}+\log\frac{2k-a_1}{2k-A}>B'.
\]

\emph{The motion.} For $\mu\in\D$ the points of $W$ form the attracting cycle of $\psi_H(\mu)$, of exact period $n$ and multiplier $\mu\ne1$, and the vertices form a repelling cycle of exact period $n_-$ (\cref{ssec:ra.setting}). By the implicit function theorem both cycles continue holomorphically along paths, and as $\D$ is simply connected their points are holomorphic functions of $\mu$ on $\D$. The points of each cycle are distinct, the two cycles are disjoint since their exact periods differ, and all these points differ from $y(\mu)$, which escapes, and from $\infty$. By S{\l}odkowski's theorem \cite{Slo91} this holomorphic motion of a finite set extends to a holomorphic motion $h_\mu$, $\mu\in\D$, of the sphere with $h_0=\mathrm{id}$, and $h_\mu$ is quasiconformal with dilatation at most $(1+|\mu|)/(1-|\mu|)$ \cite[Theorem~1]{BR86}.

Let $\mu=e^{-1/J}$. Then $\mu\le\mu_1$, and $h=h_\mu$ is $K$-quasiconformal. It maps $X$ at the center onto $X$ at $\mu$, the vertex $\alpha$ to its continuation, and $y(0)$ to $y(\mu)$. Let $\hat h\colon\D\to\D$ be its lift with $\hat h(0)=0$ and $\pi_\mu\circ\hat h=h\circ\pi$. It is a homeomorphism, and it is $K$-quasiconformal, since locally it is $h$ written in charts of the coverings.

\emph{The moved disk misses the curve.} Suppose that $z=h(\pi(u))$ lies on $\Gamma_R$ for some $u\in\D_A$. By \cref{st:ra.loops} there is a loop $\gamma$ through $z$ of hyperbolic length at most $C_R$ in $X$ at $\mu$ that winds once around a point of $W$, so it is not contractible. Its lift under $\pi_\mu$ that starts at $\hat h(u)$ ends at a point $u_2\ne\hat h(u)$, and $d_\D(\hat h(u),u_2)\le C_R$. The map $\hat h^{-1}$ is $K$-quasiconformal, so $u'=\hat h^{-1}(u_2)$ satisfies $u'\ne u$ and $d_\D(u,u')\le B'$, and hence $u'\in\D_{a_1}$. But $\pi(u')=h^{-1}(\pi_\mu(u_2))=h^{-1}(z)=\pi(u)$, which contradicts the injectivity of $\pi$ on $\D_{a_1}$.

So the connected set $h(\pi(\D_A))$ does not meet $\Gamma_R$. It contains the vertex $\alpha$ at $\mu$, which lies in $\Delta_R$ by \cref{st:ra.collars}(a), so it lies in $\Delta_R$. If $y(0)\in\pi(\D_A)$ at the center, then $y(\mu)=h(y(0))\in\Delta_R$.
\end{proof}

The constants are fixed in the order $R$, $J_0$, $A$, and then the cutoff for $k$.

\needspace{6\baselineskip}
\begin{proposition}[entry]\label{st:ra.entry}
Let $\lambda>0$. For every large $J_0$ there are $C_{\lambda,J_0}$ and $k_{\lambda,J_0}$ such that for $k\ge k_{\lambda,J_0}$, $J_0\le J\le2J_0$ and $\mu=e^{-1/J}$, every point of depth at least $nC_{\lambda,J_0}U$ of a portrait ray that lands at a vertex $\alpha$ lies in $\Delta_{e^\lambda}$ at $\alpha$.
\end{proposition}

\begin{proof}
Let $R=e^\lambda$, let $J_0$ be as in \cref{st:ra.move}, and let $A$ be the number given there, which depends only on $\lambda$ and $J_0$. By \cref{st:ra.center}, for $k\ge k_A$ every point of depth at least $n(C_{\rm in}U+C_A+1)$ of a portrait ray at $\alpha$ lies in $\pi(\D_A)$ at the center, in the based disk at $\alpha$. As $U\ge1$, this depth is at most $nC_{\lambda,J_0}U$ with $C_{\lambda,J_0}=C_{\rm in}+C_A+1$. By \cref{st:ra.move}, at $\mu=e^{-1/J}$ the point lies in $\Delta_R$ at $\alpha$.
\end{proof}

\subsection{Levels at growing scales}\label{ssec:ra.levels}
The entry at the scales $J\in[J_0,2J_0]$ is used at large scales by going down from a large scale to these (\cref{st:ra.descent}): halving the scale takes the level $\lambda$ to $2\lambda+o(1)$ (\cref{st:ra.scale}), and in the collar applying $F$ lowers the level by $(1+o(1))/J$ per turn at the scale $J$ (\cref{st:ra.step}).

\needspace{6\baselineskip}
\begin{lemma}[descent]\label{st:ra.descent}
Let $\lambda>0$ and $0<10\varepsilon<\lambda$. For every large $J_0$ and large $k$ the following holds. Let $y$ be a point of angle $\vartheta$ and depth $d'$ that has a level in $[\lambda-\varepsilon,\lambda+\varepsilon]$ at $\mu=e^{-1/J}$, $J\ge2J_0$. Then there is an integer $m$ with $0\le m\le(\lambda+5\varepsilon)J/2$ such that at $\mu=e^{-2/J}$ the point of angle $2^{nm}\vartheta$ and depth $d'-nm$, which is $F^m(y)$, has a level in $[\lambda-\varepsilon,\lambda]$. Repeating this, the scale reaches $[J_0,2J_0)$ after a total of at most $(\lambda+5\varepsilon)J$ applications of $F$.
\end{lemma}

\begin{proof}
Let $\varepsilon'<\varepsilon/(\lambda+4\varepsilon)$, and choose $J_0$ with $2(1+\varepsilon')/J_0<\varepsilon$, and $J_0$ and $k$ so large that, at all scales at least $J_0$, the error $o(1)$ of the level in \cref{st:ra.scale}(b), for levels in $[\lambda-\varepsilon,\lambda+\varepsilon]$, is less than $\varepsilon$, and the relative error $o(1)$ of \cref{st:ra.step}(b) on the collar of $[\lambda/2,3\lambda]$ is less than $\varepsilon'$. At $\mu=e^{-2/J}$ the point $y$ has a level in $[2\lambda-3\varepsilon,2\lambda+3\varepsilon]$, by \cref{st:ra.scale}(b). Each application of $F$ lowers the level by between $2(1-\varepsilon')/J$ and $2(1+\varepsilon')/J$, and keeps the point in the collar of $[\lambda/2,3\lambda]$ as long as the level is above $\lambda$. Stop at the first level at most $\lambda$. This takes at most
\[
1+\frac{(\lambda+3\varepsilon)J}{2(1-\varepsilon')}<1+\frac{(\lambda+4\varepsilon)J}2\le\frac{(\lambda+5\varepsilon)J}2
\]
applications, as $\varepsilon J/2\ge1$, and the last one lowers the level by less than $\varepsilon$. The total over the scales $J,J/2,J/4,\dots$ is at most $(\lambda+5\varepsilon)(J/2+J/4+\cdots)\le(\lambda+5\varepsilon)J$.
\end{proof}

\needspace{8\baselineskip}
\begin{proposition}[levels]\label{st:ra.levels}
Let $k\to\infty$ and $J/U\to\infty$, with $\mu=e^{-1/J}$, let $s/J$ lie in a compact subset of $(0,\infty)$, and let $\rho$ be a portrait ray at a vertex $\alpha$.
\begin{enumerate}
\item The point $\rho(s)$ has level $s/J+o(1)$, and it lies within $o(1)$ of the middle at level $s/J$ of an edge at $\alpha$, in the chart of this edge.
\item For every compact interval $I\subset(0,\infty)$ there are $k_I$ and $C_{14}(I)$ such that for $k\ge k_I$ the edge in \textup{(a)} is defined and does not depend on $J\ge C_{14}(I)U$ and on $s$ with $s/J\in I$, nor on $I$. We call it the \emph{edge of $\rho$}.
\item The disks of radius $\frac18$ about the middles of different edges at a level in $I$, each in the chart of its edge, are disjoint for large $k$ and $J$.
\item The map that takes $\rho$ to its edge is a bijection from the $n$ portrait rays onto the $n$ edges, and it takes the rays at $\alpha$ to the edges at $\alpha$. If the edge of $\rho$ is $(w_i,w_{i+h})$, then the edge of $f^l(\rho)$ is $(w_{i+l},w_{i+l+h})$, $0\le l<n$.
\end{enumerate}
\end{proposition}

\begin{proof}
We prove (c) before (b), which uses it.

(a) We may assume that $s/J$ converges, to $\sigma>0$. \emph{Upper bound.} Let $\lambda>\sigma$. The depth of $\rho(s)$ is $ns=n(\sigma+o(1))J$, so by the depth test (\cref{st:ra.step}(d)) the point is not in $\overline{\Delta_{e^\lambda}}$ for large $k$ and $J$.

\emph{Lower bound.} Let $0<\lambda<\sigma$ and $0<10\varepsilon<\min(\lambda,\sigma-\lambda)$, and let $J_0$ be large enough for \cref{st:ra.descent} with $\lambda,\varepsilon$ and for \cref{st:ra.entry} at the level $\lambda+2\varepsilon$. Suppose that a point $\rho(s')$ with $s'\ge s$ has a level in $[\lambda-\varepsilon,\lambda+\varepsilon]$. By \cref{st:ra.descent} there are a scale $J'\in[J_0,2J_0)$ and an integer $m\le(\lambda+5\varepsilon)J$ such that $F^m(\rho(s'))=\rho(s'-m)$ has a level at most $\lambda$ at $\mu=e^{-1/J'}$. Its depth is at least
\[
n\bigl(s-(\lambda+5\varepsilon)J\bigr)=n(\sigma-\lambda-5\varepsilon+o(1))J\ge nC_{\lambda+2\varepsilon,J_0}U
\]
for large $J/U$. By \cref{st:ra.entry} it lies in $\Delta_{e^{\lambda+2\varepsilon}}$, so its level is larger than $\lambda+2\varepsilon$, a contradiction. Hence no point of the ray of depth at least $ns$ has a level in $[\lambda-\varepsilon,\lambda+\varepsilon]$. These points and $\alpha$ form a connected set that contains $\alpha\in\Delta_{e^\lambda}$ and does not meet $\Gamma_{e^\lambda}$, so it lies in $\Delta_{e^\lambda}$. So for every fixed pair $0<\lambda_1<\sigma<\lambda_2$, eventually $\rho(s)$ lies in $\Delta_{e^{\lambda_1}}$, by this argument with $\lambda=\lambda_1$, and outside $\overline{\Delta_{e^{\lambda_2}}}$, by the upper bound. Hence $\rho(s)$ lies on the collar of $[\lambda_1,\lambda_2]$, with a level in $[\lambda_1,\lambda_2]$ (\cref{st:ra.region}), and as $\lambda_1$ and $\lambda_2$ are arbitrary, its level is $\sigma+o(1)$. The position follows from \cref{st:ra.scale}(a).

(c) If two such disks meet, \cref{st:ed.variation}(c) puts the two edges in charts at $w_i$ and $w_{i+bh}$ with $|b|\le C$, and by \cref{st:ed.phases}(b) the second middle lies within $o(1)$ of the first one plus $b$ in the chart at $w_i$. So $b=0$.

(b) By (a), uniformly for $s/J$ in a compact interval enlarged to contain $1$, the point $\rho(s)$ lies within $\frac18$ of a middle for $k\ge k_I$ and $J\ge C_{14}(I)U$; otherwise a sequence with $k\to\infty$, $J/U\to\infty$ would contradict (a). For fixed $J$ the point depends continuously on $s$, and the middles of the edges depend continuously on the level, so by (c) the edge does not change with $s$. At $s=J$ the point depends continuously on $J$, and the edges depend continuously on $\mu\in(0,1)$, so the edge does not change on the interval $J\ge C_{14}(I)U$. Since every enlarged interval contains $1$, the edge does not depend on $I$.

(d) The map $f^l$ takes $\rho(s)$ to the point of depth $ns-l$ of $f^l(\rho)$. Since $l/(nJ)<1/J$ and the middle of an edge depends continuously on the level, (a) puts this point within $o(1)$ of the middle at level $s/J$ of the edge of $f^l(\rho)$. By \cref{st:ed.phases}(a), $f^l$ is within $o(1)$ of the identity from the chart at $w_i$ to the chart at $w_{i+l}$, so the point also lies within $o(1)$ of the middle at level $s/J$ of $(w_{i+l},w_{i+l+h})$. By (c) this is the edge of $f^l(\rho)$. The $n$ portrait rays form one cycle under $f$, so their edges are the $n$ edges. By (a) and \cref{st:ra.collars}(a), the point $\rho(s)$ lies in the collar at $\alpha$, whose arcs lie in the charts of the edges at $\alpha$.
\end{proof}

\subsection{Complex multipliers and the two parameter rays}\label{ssec:ra.complex}
Let $\alpha_0$ be the vertex of $w_0$. By \cref{st:ra.levels}(d), for large $k$ exactly one portrait ray has the edge $(w_{-h},w_0)$ and exactly one has the edge $(w_0,w_h)$, and both land at $\alpha_0$. We call them $\rho^+$ and $\rho^-$, and write $\rho^\pm(s)$ for their points of depth $ns$. The signs are those of $\operatorname{Re}T$ on the arcs $c^\pm$ of \cref{st:ra.matching}, on which the critical orbit meets $\rho^\pm$, and at the center $f$ maps $\rho^\pm$ onto the rays $R^\pm$ of \cref{ssec:ct.sides} (\cref{st:ra.side}, \cref{ssec:st.incidence}). The next proposition places the points $\rho^\pm(s)$ in the chart at the turn $J$; with it, \cref{st:ra.matching} finds the parameters at which the critical orbit lies on $\rho^\pm$.

\needspace{6\baselineskip}
\begin{proposition}\label{st:ra.samples}
Let $K$ be a compact set of pairs $(\sigma,a)$ with $\sigma>0$ and $|a|\max(1,\sigma)<2\pi$. Let $k\to\infty$ and let $J\to\infty$ through integers, with $J/U\to\infty$, and put $\sigma=s/J$ and $a=Jv$. Then, uniformly for $(\sigma,a)\in K$, the points $\rho^\pm(s)$ exist and
\begin{equation}\label{eq:ra.7}
\frac{\rho^\pm(s)-u_J}{e_J}=\mp\frac12-\frac1{2\pi i}\log\frac{e^{-\sigma a}-1}{1-e^a}+o(1),
\end{equation}
with the logarithm real at $a=0$, and the derivatives in $a$ converge in the same way on compact sets in the interior of $K$. We call $\sigma=s/J$ the \emph{time ratio}.
\end{proposition}

For fixed $\sigma$ the quotient in the logarithm is holomorphic and has no zero on the disk $|a|\max(1,\sigma)<2\pi$, and its value at $a=0$ is $\sigma$, so the logarithm is defined on the whole disk.

\begin{proof}
It suffices to prove the assertion along sequences on which $\sigma$ converges, to a number that we also call $\sigma$; the right side of \eqref{eq:ra.7} is continuous in $\sigma$. Fix $R_0$ with $R_0\max(1,\sigma)<2\pi$ and a small $\varepsilon'>0$ with $R_0(\max(1,\sigma)+2\varepsilon')<2\pi$, and put $J_1=\lceil J(\max(1,\sigma)+\varepsilon')\rceil$. On $|a|\le R_0$ we have $J_1|v|\le2\pi-\varepsilon$ for some $\varepsilon>0$, so by \cref{st:fl.coarse} the points $z_0,\dots,z_{J_1n}$ are distinct and $G_c(0)\le C_\varepsilon2^{-J_1n}<2^{-ns}$, as $J_1-s\ge\varepsilon'J/2$. So the points $\rho^\pm(s)$ exist and are holomorphic in $a$, and $e_J\ne0$. Hence the left side of \eqref{eq:ra.7} is holomorphic on $|a|<R_0$, including $a=0$.

\emph{The negative axis.} Let $a<0$. Then $\mu=e^{a/J}=e^{-1/J'}$ with $J'=J/|a|$, and $s/J'\to-\sigma a$. By \cref{st:ra.levels}(a), $\rho^-(s)$ lies within $o(1)$ of $\frac12+\frac i{2\pi}\log(e^{-\sigma a}-1)$ in the chart at $w_0$, and $\rho^+(s)$ within $o(1)$ of the same point in the chart at $w_{-h}$, which is the point $-\frac12+\frac i{2\pi}\log(e^{-\sigma a}-1)+o(1)$ in the chart at $w_0$, by \cref{st:ed.phases}(b). By \eqref{eq:fl.3}, $(u_J-w_0)/\delta_0=X(a)+o(1)$ with $X(a)=-\log(1-e^a)/(2\pi i)$ and the logarithm real, and $e_J/\delta_0\to1$ by \cref{st:fl.visits}. Subtracting and dividing gives \eqref{eq:ra.7} locally uniformly on $(-R_0,0)$.

\emph{Complex $a$.} On the disk $0<|a|<R_0$ slit along the positive axis the labels are single valued. There the directed coordinates $(\rho^\pm(s)-w_0)/\delta_0$ are holomorphic and omit $0$ and $1$, so they form a normal family. Every limit is finite on the negative axis, where it equals $\mp\frac12-\frac1{2\pi i}\log(e^{-\sigma a}-1)$, so by the identity theorem it is the continuation of this function, and the whole sequence converges. By \eqref{eq:fl.3} and $e_J/\delta_0\to1$ on compact subsets of the slit disk, the left side of \eqref{eq:ra.7} converges there to the right side without the error term. Near a point of the positive axis we continue the labels from one side over a disk that avoids $0$; the same argument, with the limit known on the overlap with the slit disk, gives the convergence there. The left side of \eqref{eq:ra.7} does not depend on the labels, so it converges locally uniformly on $0<|a|<R_0$, and the limit is the right side, which is holomorphic on $|a|<R_0$. The difference of the two sides is holomorphic on $|a|<R_0$ and tends to $0$ uniformly on a circle $|a|=R_1<R_0$, so by the maximum principle it tends to $0$ uniformly on $|a|\le R_1$, and Cauchy's estimate gives the derivatives.
\end{proof}

\needspace{8\baselineskip}
\begin{proposition}[the two rays at the root]\label{st:ra.matching}
\begin{enumerate}
\item Let $k\to\infty$ and $d/U\to\infty$, and put $J=\lfloor d/2\rfloor$. For each sign the equation
\[
u_J=\rho^\pm(d-J)
\]
has exactly one solution $a=Jv$ in the disk $|a\mp i\pi|<1$. It is simple, and $a=\pm i\pi+o(1)$. At the solution the parameter has depth $nd$.
\item There are $k_\pm$ and $C_\pm$ such that for $k\ge k_\pm$ and $d\ge C_\pm U$ the solution exists, is unique and simple in $|a\mp i\pi|<1$, and satisfies $|a\mp i\pi|<\frac14$; in particular $|v|\le(\pi+\frac14)/\lfloor d/2\rfloor$. We write $c^\pm(d)$ for these parameters.
\item For $k\ge k_\pm$ the parameters $c^\pm(d)$, $d\ge C_\pm U$, form two arcs that depend continuously on $d$, lie on two parameter rays and land at the root of $H$. The angles of these rays are the angles $\vartheta_0<\vartheta_1$ of the two parameter rays that land at the root of $H$, and the angle of $\rho^\pm$ is $2^{n-1}$ times the angle of the ray of $c^\pm$.
\end{enumerate}
\end{proposition}

The equation in (a) says that the visit $u_J$ lies on $\rho^\pm$, at the depth $n(d-J)$. The choice $J=\lfloor d/2\rfloor$ makes the time ratio $(d-J)/J$ tend to $1$, and then the right side of \eqref{eq:ra.7} is linear in $a$ up to $o(1)$, with its zero at $\pm i\pi$.

\begin{proof}
(a), (b) Let $s=d-J$. Then $J\le s<J+2$, so $s/J\to1$ uniformly. At $\sigma=1$ the quotient in \eqref{eq:ra.7} is $e^{-a}$, whose logarithm real at $0$ is $-a$, so
\[
\frac{\rho^\pm(s)-u_J}{e_J}=\mp\frac12+\frac a{2\pi i}+o(1)
\]
uniformly on $|a\mp i\pi|\le1$, a compact subset of $|a|<2\pi$. The limit vanishes only at $a=\pm i\pi$, and it has modulus $r/(2\pi)$ on the circle $|a\mp i\pi|=r$. Let the error be less than $\frac1{32}$, which holds for $k\ge k_\pm$ and $d\ge C_\pm U$ (\cref{ssec:st.setting}). Since $\frac1{32}<\frac1{8\pi}$, Rouch\'e's theorem on the circles of radii $1$ and $\frac14$ gives exactly one zero, counted with multiplicity, in $|a\mp i\pi|<1$, and it lies in $|a\mp i\pi|<\frac14$. As the error tends to $0$, so does $|a\mp i\pi|$. At the solution $u_J$ has depth $n(d-J)$, so $0$ has depth $nd$, and $|v|=|a|/J\le(\pi+\frac14)/J$.

(c) For $J$ fixed and $2J\le d\le2J+2$ the equation depends continuously on $d$ and holomorphically on $a$, and its zero is simple, so the solution depends continuously on $d$ on this closed interval; here \eqref{eq:ra.7} is used with the index $J$ up to the right endpoint $d=2J+2$, where the time ratio is $1+2/J$. At $d=2J+2$ we have $u_{J+1}=F(u_J)=F(\rho^\pm(J+2))=\rho^\pm(J+1)$, so the solution solves the equation of the next interval, with $J+1$ in place of $J$. Its new variable $a'=(J+1)v$ satisfies $|a'\mp i\pi|\le\frac14(1+\frac1J)+\frac{\pi}J<1$ for $J\ge6$, so by uniqueness it is the solution of the next interval at its left endpoint. Hence $c^\pm(d)$ depends continuously on $d\ge C_\pm U$.

On each interval $[2J,2J+2]$ the external angle $\vartheta$ of $c^\pm(d)$ is the angle of the critical value $z_1$, and $u_J=f^{Jn-1}(z_1)$ has the angle of $\rho^\pm$. So $2^{Jn-1}\vartheta$ is the angle of $\rho^\pm$, and $\vartheta$ lies in a finite set. The external angle is continuous on $\C\setminus M$, so it is constant on each arc. As $d\to\infty$ we have $v\to0$ by (b), so the arcs land at the root $\psi_H(1)$. At equal depth $c^+(d)\ne c^-(d)$, since $v$ lies in disjoint disks and $T\mapsto c$ is injective for large $|T|$ (\cref{st:ch.strip}(a)). Two points of one parameter ray with the same potential coincide, so the two angles differ. Exactly two parameter rays land at the root of $H$ \cite[Remark~9.4]{Mil00}, and their angles are $\vartheta_0$ and $\vartheta_1$, of period $n$ under doubling \cite[Theorem~1.2 and Lemma~2.7]{Mil00}. Hence $\{\vartheta(c^+),\vartheta(c^-)\}=\{\vartheta_0,\vartheta_1\}$ for the angles $\vartheta(c^\pm)$ of the two arcs, and since $2^n\vartheta(c^\pm)=\vartheta(c^\pm)$, the angle of $\rho^\pm$ is $2^{Jn-1}\vartheta(c^\pm)=2^{n-1}\vartheta(c^\pm)$.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{st:ra.side}
For $k\ge k_\pm$ the arc $c^+$ lies on the ray of the smaller angle $\vartheta_0$. So $\rho^+$ is the portrait ray of angle $2^{n-1}\vartheta_0$, and its image $f(\rho^+)$, the portrait ray of angle $\vartheta_0$, has the edge $(w_{1-h},w_1)$.
\end{proposition}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.4,line cap=round,line join=round,font=\small]
\begin{scope}
\clip (0,0) circle (2);
\fill[black!10] (-2,-2) rectangle (0,2);
\fill[black!28] (1.047,0) circle (1.047);
\draw[line width=0.4pt] (1.047,0) circle (1.047);
\draw[line width=0.3pt,black!50] (-2,0) -- (2,0);
\draw[line width=0.3pt,black!50] (0,-2) -- (0,2);
\draw[line width=0.4pt,densely dotted] (-2,2) -- (0,0) -- (2,2);
\draw[line width=0.4pt,densely dotted] (-2,-2) -- (0,0) -- (2,-2);
\draw[line width=1pt] plot[smooth,tension=0.7] coordinates {(0.6,2.3) (0.5,1.6) (0.36,1.15) (0.24,0.9) (0.14,0.65) (0.06,0.4) (0.025,0.24) (0.005,0.12) (0,0)};
\draw[line width=1pt] plot[smooth,tension=0.7] coordinates {(0.5,-2.3) (0.35,-1.3) (0.2,-0.75) (0.06,-0.4) (0.012,-0.2) (0,0)};
\end{scope}
\draw[line width=0.4pt] (0,0) circle (2);
\draw[line width=1.4pt] (-1,0.9) -- (1,0.9);
\fill (-1,0.9) circle (1.2pt);
\fill (1,0.9) circle (1.2pt);
\fill (0,0) circle (1.2pt);
\node[anchor=north east,inner sep=1.5pt] at (0,0) {$0$};
\node[anchor=west,inner sep=2pt] at (0.47,1.55) {$c^+$};
\node[anchor=west,inner sep=2pt] at (0.4,-1.35) {$c^-$};
\node at (-1.1,-0.5) {$H$};
\node at (1.25,-0.42) {$\operatorname{Im}T>C_0$};
\node[anchor=north west,inner sep=1pt] at (1.42,-1.42) {$|v|=r$};
\end{tikzpicture}
\caption{The disk $|v|<r$ in the proof of \cref{st:ra.side}, schematic. Light: $H$, where $\operatorname{Re}v<0$. Dark: the part of the disk $|v-\pi/C_0|<\pi/C_0$, where $\operatorname{Im}T>C_0$; it lies in the parent of $H$, outside the closed wake. Dotted: the sectors $|\arg v\mp\frac\pi2|<\frac\pi4$, which contain the tails of $c^+$ and $c^-$. The tails lie outside $H$ and the dark disk (\cref{st:ch.strip}(c)). The horizontal segment at the height $y<r/2$ goes from $H$ into the dark disk, and it meets the boundary of the wake only where the tail of $c^+$ crosses it, here once; in general the downward crossings exceed the upward ones by one.}\label{fig:side}
\end{figure}

\begin{proof}
The Böttcher map of $\C\setminus M$ preserves orientation, so the external angles increase to the left of the outward direction along a parameter ray. Outward along $c^+$ is upward in $v$, and the wake lies to its left, so the angle of $c^+$ is the lower end $\vartheta_0$ of the angles of the wake. The count of crossings below makes this precise, as the tail of $c^+$ need not be monotone in $\operatorname{Im}v$. We work in the plane of $v$ near $0$. By \cref{st:ra.matching}(b) the arc $c^+$ lies in the sector $|\arg v-\frac\pi2|<\frac\pi4$ and $c^-$ in the sector $|\arg v+\frac\pi2|<\frac\pi4$. Fix a starting depth $d_1\ge C_\pm U$ beyond which both arcs lie in the chart of \cref{st:ch.strip}, and parametrize the tails $d\ge d_1$ by $v$. Choose $r>0$ so small that the disk $|v|<r$ misses the parts of both parameter rays of depth at most $nd_1$, where $G_M\ge2^{1-nd_1}$ while $G_M=0$ at the root, and that $2\pi/r>C_0$ and $2\pi/r>R_T$. Then $|v^+(d_1)|\ge r$, and by the sector bound $\operatorname{Im}v^+(d_1)\ge r/\sqrt2$.

The parameter ray of $c^+$ is a real analytic curve. Let $0<y<r/2$ be a regular value of $\operatorname{Im}v$ on its tail. The tail starts at a height larger than $y$ and tends to $0$, so on a compact interval of depths it crosses the line $\operatorname{Im}v=y$ finitely many times, transversally, and the downward crossings, as $d$ increases, exceed the upward ones by one. By the sector bound every crossing has $|\operatorname{Re}v|<y<r/2$. The tail of $c^-$ lies below the real axis.

Consider the segment $\operatorname{Im}v=y$, $|\operatorname{Re}v|\le r/2$ (\cref{fig:side}). At its left end $\operatorname{Im}T=2\pi\operatorname{Re}v/|v|^2<0$, so the parameter lies in $H$, which lies in the wake of $H$ \cite[Lemma~6.1]{Mil00}. At its right end
\[
\operatorname{Im}T=\frac{\pi r}{(r/2)^2+y^2}>\frac{2\pi}r>C_0,
\]
so the parameter lies in $H^-$, outside the closed wake (\cref{st:ch.strip}(b)). The boundary of the wake consists of the root and the two parameter rays, so the segment meets it only at its crossings with the tail of $c^+$, and it leaves the wake once more often than it enters.

Let $\vartheta(c^+)$ be the angle of the ray of $c^+$. Near a crossing the logarithm $\Lambda=G_M+2\pi i\vartheta$ of the Böttcher coordinate of the parameter plane is a conformal function of $v$, and along the ray its imaginary part is constant and its real part $2^{1-nd}$ decreases. So if $\dot v$ is the derivative of $v$ along the tail with respect to $d$, then $\Lambda'(v)\dot v$ is a negative real number, and moving to the right along the segment changes $\Lambda$ at the rate $\Lambda'(v)=\Lambda'(v)\dot v/\dot v$, whose imaginary part has the sign of $\operatorname{Im}\dot v$. So at a downward crossing the external angle decreases through $\vartheta(c^+)$ as we move to the right, and at an upward crossing it increases. Outside $M$ the wake consists of the parameters with angles in $(\vartheta_0,\vartheta_1)$ \cite[Theorem~1.2 and the proof of Theorem~3.1]{Mil00}. If $\vartheta(c^+)=\vartheta_1$, a downward crossing would enter the wake and an upward one would leave it, so the segment would enter once more often than it leaves. Hence $\vartheta(c^+)=\vartheta_0$. The last assertion follows from \cref{st:ra.levels}(d) with $l=1$.
\end{proof}

\subsection{The displacement along the ray of \texorpdfstring{$\vartheta_0$}{theta0}}\label{ssec:ra.displacement}
Through \cref{st:cn.connector} the ray of $\vartheta_0$ gives the start of the ray of $S$ in the proof of \cref{st:ch.ray}, which needs $T=q+O(U)$ there; so on this ray we need $T$ up to an additive error $O(U)$, while on the ray of $\vartheta_1$ only the sign of $\operatorname{Re}T$ is used (\cref{sec:crossing}).

\needspace{4\baselineskip}
\begin{proposition}\label{st:ra.displacement}
There are $k_\vartheta$ and $C_\vartheta$ such that for $k\ge k_\vartheta$ and $d\ge C_\vartheta U$ the point $c^+(d)$ of depth $nd$ on the parameter ray of angle $\vartheta_0$ satisfies
\[
|T-d|\le C_\vartheta U .
\]
On the ray of angle $\vartheta_1$ the point $c^-(d)$ satisfies $T=-d(1+o(1))$ as $k\to\infty$ and $d/U\to\infty$.
\end{proposition}

\begin{proof}
At $c^\pm(d)$ we have $T=2\pi iJ/a$ with $J=\lfloor d/2\rfloor$ and $a=\pm i\pi+o(1)$, so $T=\pm d(1+o(1))$; this is the assertion for $c^-$.

Let $c=c^+(d)$, $Q=\lfloor d\rfloor$ and $s=d-Q\in[0,1)$. For $1\le r<Q$ the visit $u_{Q-r}$ has depth $n(d-Q+r)=n(r+s)$, and its external angle is $2^{(Q-r)n-1}\vartheta_0=2^{n-1}\vartheta_0$, the angle of $\rho^+$ (\cref{st:ra.side}). So
\[
u_{Q-r}=\rho^+(r+s)\qquad(1\le r<Q).
\]
Let $\varepsilon>0$ be small; in particular $\varepsilon\le c_7$ and $4\pi\varepsilon<c_\omega$, with the constants of \cref{st:fl.coordinates,st:fl.passage}. Put $l=\lfloor\varepsilon Q\rfloor$. Since $T-Q=o(Q)$, \cref{st:fl.passage} with the integer $Q$ in the role of $q$, $j=l$ and $\beta=0$, so that $P=u_l$, gives by \eqref{eq:fl.6}
\[
b_l(u_{Q-l})=T-Q+O(1/l),
\]
if $k$ and $d/U$ are large.

For $\lceil CU\rceil\le r\le l$ we apply \eqref{eq:ra.7} at the scale $r$ with time ratio $(r+s)/r\to1$ and $|rv|\le2\pi\varepsilon(1+o(1))$. The limit there is $-\frac12+rv/(2\pi i)$, so $\rho^+(r+s)$ lies within $\frac1{100}$ of $-\frac12$ in the chart at $r$, if $\varepsilon$ is small and then $C$ and $k$ are large. In particular these points lie in the neighborhood $\mathcal N$ of $[-\frac12,0]$ on which $b_r$ is defined, and $F$ has no fixed point there (\cref{st:fl.coordinates}(a)). For $P=\rho^+(r+s)$ and $F(P)=\rho^+(r-1+s)$, \cref{st:fl.transitions}(b), in its general form, gives
\[
b_{r-1}(F(P))-b_r(P)=2-\int_{u_{r-1}}^{u_r}\omega-\int_P^{F(P)}\omega=O(r^{-2}),
\]
since both step integrals are $1+O(r^{-2})$ by \cref{st:fl.step}; this does not require $b_r(P)$ to be small. Summing from $r=l$ down to $r_0=\lceil CU\rceil$ gives
\[
b_{r_0}(u_{Q-r_0})=T-Q+O(1/l)+O(1/r_0)=T-Q+O(1).
\]
On the other hand $-A_{r_0}/r_0=E(x)+O(r_0|v|)+o(1)$ is bounded on $\mathcal N$ (\cref{st:fl.coordinates}(a)), so $b_{r_0}(u_{Q-r_0})=O(r_0)=O(U)$. Hence $T-Q=O(U)$ and $T-d=O(U)$. Every condition used above holds for $k\ge k_\vartheta$ and $d\ge C_\vartheta U$ with suitable $k_\vartheta$ and $C_\vartheta$, by the form of the limits with cutoffs (\cref{ssec:st.setting}).
\end{proof}

\subsection{The connector}\label{ssec:cn.connector}
From now on $H$ and $S$ are as in \cref{sec:strip}, and $\gamma$ is the smaller of the two angles of the parameter rays that land at the root of $S$ (\cref{st:st.angles}).

\needspace{5\baselineskip}
\begin{lemma}\label{st:cn.connector}
For large $p$ let $c_0$ be the point of depth $n(q-4)$ on the parameter ray of angle $\vartheta_0$, and $c_\gamma$ the point of the same depth on the parameter ray of angle $\gamma$. Then $T=q+O(U)$ at $c_0$, and along the arc of the equipotential from $c_0$ to $c_\gamma$ through the angles in $[\vartheta_0,\gamma]$ the coordinate $T$ changes by $O(2^{-3n})$.
\end{lemma}

\begin{proof}
Since $U=o(q)$, \cref{st:ra.displacement} applies with $d=q-4$ and gives $T=q+O(U)$ at $c_0$. Both points have the parameter potential $G_0=2^{1-n(q-4)}$, and by \eqref{eq:st.gamma} for $\gamma_q=\gamma$,
\[
0<\gamma-\vartheta_0<2^{-n(q-1)}=2^{-3n-1}G_0 .
\]
This factor $2^{-3n}$ is what the depth $n(q-4)$ provides.
Let $\Lambda(c)=G_M(c)+2\pi i\vartheta(c)$ be the logarithm of the Böttcher coordinate of the parameter plane, and $\Lambda_0=G_0+2\pi i\vartheta_0$. A branch of $\Lambda^{-1}$ is univalent on $D(\Lambda_0,G_0)$, which lies in the half-plane $\operatorname{Re}\Lambda>0$, and the arc is the image of the segment from $\Lambda_0$ to $\Lambda_0+2\pi i(\gamma-\vartheta_0)$, of length less than $\pi2^{-3n}G_0$, which lies in $D(\Lambda_0,G_0/2)$. By Koebe's quarter theorem $|(\Lambda^{-1})'(\Lambda_0)|G_0/4\le\dist(c_0,M)$, and by the distortion theorem $|(\Lambda^{-1})'|\le C|(\Lambda^{-1})'(\Lambda_0)|$ on $D(\Lambda_0,G_0/2)$. So every point $c$ of the arc satisfies
\[
|c-c_0|\le C2^{-3n}\dist(c_0,M).
\]
Let $c_0=\psi_H(\mu_0)$ with $v_0=\log\mu_0=2\pi i/T_0$. As $c_0\notin H\cup H^-$, \cref{st:ch.strip}(c) gives $0\le\operatorname{Re}v_0\le C_0|v_0|^2/(2\pi)$, and $|v_0|\le4\pi/q$. The point $\mu_0/|\mu_0|$ lies on the unit circle, so $\psi_H(\mu_0/|\mu_0|)\in\partial H\subset M$, and $|\mu_0-\mu_0/|\mu_0||\le2\operatorname{Re}v_0\le C/q^2$. By \cref{st:2.3}(a), $|\psi_H'|\le Cs_H$ on the segment between these two points, so $\dist(c_0,M)\le Cs_H/q^2$ and $|c-c_0|\le C2^{-3n}s_H/q^2$.

By \cref{st:2.2,st:2.3}(a) the chart $\psi_H$ is univalent on $D(\mu_0,\varkappa/2)$ with $|\psi_H'(\mu_0)|\ge s_H/C$, so by Koebe's theorems its inverse is defined on $D(c_0,s_H/C)$ and has derivative at most $C/s_H$ on $D(c_0,s_H/(2C))$. Along the arc $\mu$ therefore moves by $O(2^{-3n}/q^2)$, and so does $v$. As $|dT/dv|=2\pi/|v|^2\le Cq^2$ there, $T$ moves by $O(2^{-3n})$.
\end{proof}
\section{Two coordinates at the root}\label{sec:root}

The passages of \cref{sec:passages,sec:chains} are described in two coordinates of the return at the root of $H$, which we construct here: an incoming coordinate $\phi$ on the basin of $0$ and an outgoing entire function $\Psi$, with $\phi\circ F_*=\phi+1$ and $F_*\circ\Psi(y+1)=\Psi(y)$. They are the attracting Fatou coordinate and the repelling Fatou parametrization with the sign of the variable reversed \cite[Theorem~7.7 and Corollaries~7.9 and~7.11]{Mil90}, and together they give the lifted horn map of parabolic implosion \cite{Dou94,Lav89,Shi00}. We construct them again because we need them normalized against the charts at the turns, with the explicit error \eqref{eq:ro.8}, and with bounds uniform in $k$. So $\phi$ is the limit of the incoming coordinates $A_j$ of the charts. The conjugacy of the return on $D_0$ to $\hat z\mapsto\hat z-1/\hat z$ (\cref{st:cc.model}) brings the orbits into the charts, and with the incoming transitions this gives the existence of the limit and its bounds on hyperbolic balls; the construction as a limit gives the normalization \eqref{eq:ro.8}. Likewise $\Psi$ is the limit of the inverses of the outgoing coordinates, carried forward by the return. For \cref{sec:chains} we show that $\phi$ is univalent on large domains, describe the horn map as $\operatorname{Im}y\to\pm\infty$, and bound linearly in $m'$ the hyperbolic diameters of the pullbacks under the return of the set of points near $u_a$ at which $\phi$ lies within $m'$ of $a$, each measured in the corresponding pullback of a slightly larger domain on which $\phi$ is univalent (\cref{st:ro.diameter}); for \cref{sec:passages}, a zero of $\Psi$ places critical points of the iterates of $F_*$.

\subsection{Setting and basins}\label{ssec:ro.setting}
In this section the parameter is the root $r_H=\psi_H(1)$ of a satellite component $H$ of the main molecule, of period $n$, with last denominator $k$, so $\mu=1$ and $v=0$, and we write $F_*=f^n$ for its return; the limit is $k\to\infty$. There the cycle $W$ has merged with the vertices, which form a parabolic cycle of period $n_-$ with multiplier $\xi$ (\cref{st:cy.root}). At $v=0$ we use the charts at the turns $j$ based on the visits (\cref{ssec:fl.notation}), in which \cref{st:fl.charts} describes the return, and the integral estimates of \cref{st:fl.step,st:fl.coordinates,st:fl.transitions} for the form $\omega$ of \eqref{eq:fl.omega} with $F=F_*$. The difference in \eqref{eq:fl.5} extends to the root, because the quotient inside the logarithm tends to $m/J$. At $v=0$, \eqref{eq:fl.4} says that $F_*$ in the chart at the turn $j$, in every phase, is
\[
x\mapsto x+j^{-1}\bigl(g_0(x)+o(1)\bigr),\qquad g_0(x)=-\frac{e^{2\pi ix}}{2\pi i},
\]
and with $\varpi=e^{-2\pi ix}$ the flow of $g_0$ is $\varpi\mapsto\varpi+t$. Since $g_0$ has no zero, $\omega$ has no pole on any fixed compact set of a chart, for large $j$ and $k$.

For $0\le i<n$ let $D_i$ be the component of the interior of $K_{r_H}$ that contains $z_i$. For $|\mu|<1$ the component that contains $z_i$ is the immediate basin $D_i$ of $w_i$ of \cref{ssec:cy.setting}, so the notation agrees.

\needspace{6\baselineskip}
\begin{lemma}\label{st:ro.basins}
For large $k$:
\begin{enumerate}
\item The sets $D_0,\dots,D_{n-1}$ are distinct and $F_*(D_i)=D_i$. They are the immediate basins of the parabolic cycle, $k$ at each vertex, and on $D_i$ the iterates of $F_*$ tend locally uniformly to a vertex, the vertex of $D_i$. In particular $u_j\to\alpha$, the vertex of $D_0$, and $e_j\to0$.
\item For large $j$, in the chart at the turn $j$ in phase $i$, the disks $|x|<\frac1{100}$ and $|x-1|<\frac1{100}$ lie in $D_i$ and in $D_{i+h}$, respectively.
\item For large $j$, in the chart at the turn $j$ in phase $0$, the disk $|x+1|<\frac1{200}$ lies in $D_{n-h}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $N$ be the number of attracting directions of $F_*$ at a vertex; $k$ divides $N$ \cite[Lemma~7.6]{Mil90}. Let $P$ be an attracting petal at a vertex $\beta$ and $B$ the component of the interior of $K_{r_H}$ that contains it. The iterates of $F_*$ form a normal family on $B$, and every limit is holomorphic and equal to $\beta$ on $P$, so $F_*^m\to\beta$ locally uniformly on $B$. The immediate basins of different petals are disjoint, and each of them contains a critical point of $F_*$ \cite[Theorem~7.2 and Corollary~7.10]{Mil90}. As $F_*$ maps $P$ into itself, $F_*(B)=B$. Let $y\in B$ be a critical point, with $f^i(y)=0$, $0\le i<n$. If $i=0$, then $B=D_0$. Otherwise $f^i(B)$ is the component that contains $0$, which is $D_0$, and $B=F_*(B)=f^{n-i}(D_0)=D_{n-i}$. So the immediate basins of the $n_-N\ge n$ petals, which are disjoint, are among $D_0,\dots,D_{n-1}$; hence $N=k$, and these sets are distinct and are the immediate basins. Finally $u_j=F_*^j(0)\to\alpha$, and $e_j=f^h(u_j)-u_j\to f^h(\alpha)-\alpha=0$, since $h$ is a multiple of $n_-$.

(b) Let $L_1(x)$ be the time-one map of the flow of $g_0$, that is $\varpi(L_1(x))=\varpi(x)+1$, with $L_1$ continuous and $L_1(0)=\frac i{2\pi}\log2$. On the closed disks of radius $\frac1{100}$ about $0$ and $1$ we have $|\varpi-1|\le e^{\pi/50}-1<\frac1{10}$, so $\operatorname{Re}\varpi>0$ and the flow lines stay in a compact set for $0\le t\le1$. There $L_1(x+1)=L_1(x)+1$, and $|L_1'|=|\varpi|/|\varpi+1|<\frac34$, since $\varpi$ is within $\frac1{10}$ of $1$.
Let $\hat F_j$ be $F_*^j$ written in the chart at the turn $j$ in phase $i$. By \eqref{eq:fl.4} and \cref{st:fl.compare}(a), $\hat F_j\to L_1$ on a neighborhood of the two closed disks, and so with first derivatives on them, by Cauchy's estimate. The map from the chart at the turn $j$ to the chart at the turn $2j$, in phase $i$, is
\[
\Theta_j(x)=\frac{\hat F_j(x)-\hat F_j(0)}{\hat F_j(1)-\hat F_j(0)},
\]
since $F_*^j$ maps $u_{j,i}$ and $u_{j,i+h}$ to $u_{2j,i}$ and $u_{2j,i+h}$; when $i+h$ passes $n$, the index $i+h$ stands for $i+h-n$, and the two visits still belong to the same turn, as in the definition of $e_{j,i}$ in \cref{ssec:fl.notation}. So $\Theta_j\to L_1-L_1(0)$, and for large $j$ the map $\Theta_j$ fixes $0$ and $1$, has derivative of modulus less than $\frac34$ on the two disks, and maps each disk into itself. Repeating with $2j,4j,\dots$, the forward orbit of a point of one of the disks stays in compact sets of the charts at the turns $2^mj$, by the flow, and the units of these charts are bounded. So the two open disks lie in the interior of $K_{r_H}$, and since they contain $u_{j,i}$ and $u_{j,i+h}$, they lie in $D_i$ and $D_{i+h}$.

(c) Let $\varrho_j=e_{j,n-h}/e_j$. Since $e_{j,n-h}=u_j-u_{j,n-h}$, the point $u_{j,n-h}$ has the position $-\varrho_j$ in the chart at the turn $j$ in phase $0$. The function $\varrho_j$ is holomorphic in $\mathfrak a=jv$ on $|\mathfrak a|\le1$, since $e_j\ne0$ there by \cref{st:fl.coarse} at the scale $j+2$. On $|\mathfrak a|=1$ we have $e_{j,n-h}/\delta_{n-h}\to1$ and $e_j/\delta_0\to1$ by \eqref{eq:fl.3}, as in the proof of \cref{st:fl.charts}(a), and $\delta_0/\delta_{n-h}\to1$ by \cref{st:ed.phases}(b). By the maximum principle $\varrho_j\to1$ at $\mathfrak a=0$. If $|\varrho_j-1|<\frac1{500}$, the disk $|x+1|<\frac1{200}$ lies in the disk of radius $(\frac1{200}+\frac1{500})/(1-\frac1{500})=\frac7{998}<\frac1{100}$ about $u_{j,n-h}$ in the chart at the turn $j$ in phase $n-h$, which lies in $D_{n-h}$ by (b).
\end{proof}

In particular, in the chart at the turn $j$ in phase $0$ the domain $D_0$ omits the point $-\varrho_j=-1+o(1)$.

\subsection{The incoming coordinate}\label{ssec:ro.incoming}
By \cref{st:cc.model}(b) there is a conformal map $\Phi_0\colon\HH\to D_0$ with $\Phi_0(i)=0$ and $F_*\circ\Phi_0=\Phi_0\circ g$, where $g(\hat z)=\hat z-1/\hat z$; the parent $H^-$ may be the main cardioid. As $g(i)=2i$, we have $\Phi_0(2i)=u_1$. We write $A_j$ and $b_j=-A_j-2j$ for the incoming and the outgoing coordinate at the turn $j$, defined on the neighborhood $\mathcal N$ of $[-\frac12,0]$ in the chart (\cref{ssec:fl.form}), and $c'_\omega=\frac1{100}$ for the constant of \cref{st:fl.coordinates}; the Lipschitz bounds and the inverses of \cref{st:fl.coordinates}(b),(c) hold at $v=0$.

\needspace{6\baselineskip}
\begin{proposition}\label{st:ro.incoming}
For large $k$ the following holds.
\begin{enumerate}
\item For $z\in D_0$ the limit
\[
\phi(z)=\lim_{j\to\infty}A_j\bigl(F_*^j(z)\bigr)
\]
exists, locally uniformly. The function $\phi$, the attracting Fatou coordinate, is holomorphic on $D_0$, $\phi\circ F_*=\phi+1$ and $\phi(0)=0$, so $\phi(u_j)=j$. On the hyperbolic ball of $D_0$ of radius $b$ about $0$ we have $|\phi|\le C_b$, with $C_b$ depending only on $b$.
\item There is an absolute $j_\phi$ such that for $j\ge j_\phi$ and every point $P$ within $\frac1{200}$ of $0$ in the chart at the turn $j$ in phase $0$ with $|A_j(P)|\le c'_\omega j/4$
\begin{equation}\label{eq:ro.8}
\phi(P)=j+A_j(P)+O(1/j).
\end{equation}
In particular \eqref{eq:ro.8} holds on the disk $|x|<r_\phi$, where $r_\phi=c'_\omega/(12\pi)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $b>0$, let $\hat z\in\HH$ with $d_\HH(\hat z,i)\le b$, and put $\hat z_j=g^j(\hat z)$ and $iy_j=g^j(i)$. Then $y_0=1$, $y_{j+1}=y_j+1/y_j$ and $y_j^2\ge1+2j$. Since $\operatorname{Im}\hat z_{j+1}=\operatorname{Im}\hat z_j\,(1+|\hat z_j|^{-2})$, the imaginary part increases, and it more than doubles at every $j$ with $|\hat z_j|<1$. It starts at least at $e^{-b}$ and is less than $1$ at such $j$, so there are at most $1+b/\log2$ of them. Let $s_j=\hat z_j^2$. Then $s_{j+1}=s_j-2+1/s_j$, so $-\operatorname{Re}s_j$ increases by $2-\operatorname{Re}(1/s_j)$, which is at least $1$ if $|\hat z_j|\ge1$ and at least $2-e^{2b}$ always, as $|s_j|\ge(\operatorname{Im}\hat z_j)^2\ge e^{-2b}$. Hence $|s_j|\ge j-C_b$. With $y_{j+1}^2=y_j^2+2+y_j^{-2}$ we get
\[
s_{j+1}+y_{j+1}^2=\bigl(s_j+y_j^2\bigr)\Bigl(1+\frac1{s_jy_j^2}\Bigr).
\]
The factors are at most $1+e^{2b}$, and at most $1+1/((j-C_b)(1+2j))$ for $j>C_b$, so $|s_j+y_j^2|\le C_b$. As $\hat z_j$ and $iy_j$ lie in $\HH$, we have $|\hat z_j+iy_j|\ge y_j$, so $|\hat z_j-iy_j|\le C_b/y_j$. For large $j$ the segment from $iy_j$ to $\hat z_j$ lies in $\operatorname{Im}\ge y_j/2$, and $d_\HH(\hat z_j,iy_j)\le2C_b/y_j^2\le C_b/j$. As $\Phi_0$ is an isometry and $\Phi_0(iy_j)=u_j$, every point $z$ of the hyperbolic ball $B_b$ of $D_0$ of radius $b$ about $0$ satisfies
\[
d_{D_0}\bigl(F_*^j(z),u_j\bigr)\le C_b/j .
\]
In the chart at the turn $j$ in phase $0$ the domain $D_0$ omits $-\varrho_j$, so by Koebe's quarter theorem its hyperbolic density is at least $1/(2|x+\varrho_j|)\ge\frac14$ on $|x|\le\frac12$. A path from $0$ of hyperbolic length $\ell<\frac18$ therefore stays in $|x|\le4\ell$. Hence $F_*^j(z)$ has the position $O_b(1/j)$ in this chart, and $|A_j(F_*^j(z))|\le C_b$ by the Lipschitz bound. By \cref{st:fl.transitions}(a), $A_{j+1}(F_*^{j+1}(z))-A_j(F_*^j(z))=O(j^{-2})$. So the limit exists uniformly on $B_b$, and $|\phi|\le C_b$ there. As $D_0$ is the union of these balls, $\phi$ is holomorphic on $D_0$. We have $\phi(0)=\lim A_j(u_j)=0$. For $P$ near $u_{j+1}$ in the chart at the turn $j$, $A_j(P)=\int_{u_j}^{u_{j+1}}\omega+A_{j+1}(P)$, and the step integral is $1+O(j^{-2})$ by \cref{st:fl.step}. With $P=F_*^{j+1}(z)$ and $j\to\infty$ this gives $\phi(F_*(z))=\phi(z)+1$.

(b) The point $P$ lies in $D_0$, by \cref{st:ro.basins}(b), and it is the point given by \cref{st:fl.coordinates}(c) for the value $A_j(P)$. On the disk $|x|<r_\phi$ we have $|A_j|\le3\pi jr_\phi=c'_\omega j/4$ by the Lipschitz bound, which gives the last assertion. By the incoming transitions, the numbers $A_{j+m}(F_*^m(P))$, $m\ge0$, change by $O((j+m)^{-2})$ at each step, so they stay below $c'_\omega(j+m)/2$ in modulus and converge to $A_j(P)+O(1/j)$ (\cref{st:fl.transitions}(a)). By the inverse Lipschitz bound, $F_*^m(P)$ has the position $O(j/m)$ in the chart at the turn $m+j$. Consecutive charts differ by a translation $O(1/m)$ and a factor $1+O(1/m)$ (\cref{st:fl.charts}(c)), so $u_m$, $u_{m+j}$ and $F_*^m(P)$ lie in the disk of radius $O(j/m)$ about $0$ in the chart at the turn $m$, which has no pole of $\omega$. There
\[
A_m\bigl(F_*^m(P)\bigr)=\int_{u_m}^{u_{m+j}}\omega+A_{m+j}\bigl(F_*^m(P)\bigr)=j+O(j/m^2)+A_{m+j}\bigl(F_*^m(P)\bigr),
\]
as the integral is the sum of $j$ step integrals $1+O(m^{-2})$. Letting $m\to\infty$ gives $\phi(P)=j+A_j(P)+O(1/j)$.
\end{proof}

The domains $\Omega_a(r)$ of the next lemma, on which $\phi$ is univalent, are those that \cref{st:ro.diameter} pulls back and \cref{st:ch.inverse} uses.

\needspace{6\baselineskip}
\begin{lemma}\label{st:ro.omega}
There are absolute $c_\Omega>0$ and $a_\Omega$ with the following property for large $k$. Let $a\ge a_\Omega$ be an integer and $0<r\le2c_\Omega a$, and let $\Omega_a(r)$ be the component of $\phi^{-1}(D(a,r))$ that contains $u_a$.
\begin{enumerate}
\item The map $\phi$ takes $\Omega_a(r)$ conformally onto $D(a,r)$, and $\Omega_a(r)$ lies in the disk $|x|<r_\phi/2$ of the chart at the turn $a$.
\item $\Omega_a(r)$ contains $u_j$ for every integer $j$ with $|j-a|<r$.
\item If $a'\ge a_\Omega$ is an integer, $0<r'\le2c_\Omega a'$ and $D(a',r')\subset D(a,r)$, then $\Omega_{a'}(r')\subset\Omega_a(r)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \eqref{eq:ro.8}, $\phi-a-A_a=O(1/a)$ on the disk $|x|<r_\phi$ of the chart at the turn $a$, so by Cauchy's estimate $\phi'=A_a'+O(1/a)$ on $|x|<r_\phi/2$. At $v=0$ we have $A_a'(x)=-2\pi ia\,(e^{-2\pi ix}+o(1))$ by \cref{st:fl.coordinates}(a), and $|e^{-2\pi ix}-1|\le e^{\pi r_\phi}-1<\frac14$ there. So $\operatorname{Re}(\phi'/(-2\pi ia))>\frac12$ on the convex disk $|x|<r_\phi/2$, and $\phi$ is injective on it. On its boundary $|\phi-a|\ge|A_a|-O(1/a)\ge\pi ar_\phi/2-O(1/a)>2c_\Omega a\ge r$ if $c_\Omega<\pi r_\phi/8$ and $a$ is large. So the image of the disk is a Jordan domain that contains $a=\phi(u_a)$ and whose boundary misses $\overline{D(a,r)}$; it contains $D(a,r)$. The set of points of the disk at which $\phi\in D(a,r)$ is therefore mapped conformally onto $D(a,r)$, it is connected, and it is closed in $\phi^{-1}(D(a,r))$, since the boundary circle maps outside $\overline{D(a,r)}$. So it is the component $\Omega_a(r)$.

(b) By \eqref{eq:fl.5} at $v=0$, $(u_j-u_a)/e_a=-\log(j/a)/(2\pi i)+o(1)$ for $|j-a|<2c_\Omega a$, and $|\log(j/a)|\le4c_\Omega$ if $c_\Omega\le\frac14$. So $u_j$ lies in the disk $|x|<r_\phi/2$ if $c_\Omega<\pi r_\phi/8$ and $a$ is large, and $\phi(u_j)=j\in D(a,r)$. By the proof of (a), $u_j\in\Omega_a(r)$.

(c) The set $\Omega_{a'}(r')$ is connected, lies in $\phi^{-1}(D(a,r))$ and contains $u_{a'}$, which lies in $\Omega_a(r)$ by (b), since $|a'-a|<r$.
\end{proof}

\subsection{The outgoing function}\label{ssec:ro.outgoing}
For large $l$ and $|y|<c'_\omega l$ let $P_l(y)$ be the point within $\frac1{200}$ of $-\frac12$ in the chart at the turn $l$ in phase $0$ with $b_l(P_l(y))=y$. By \cref{st:fl.transitions}(b), the point $P=P_m(b)$ with $|b|<c'_\omega m/2$ satisfies $F_*(P)=P_{m-1}(b+\chi_m^-(b,0))$, with $|\chi_m^-|\le C/m^2$ and $|\partial_b\chi_m^-|\le C/m^3$. The variable of $\Psi$ is the turn plus the outgoing coordinate; $\Psi(l+y)$ has the outgoing coordinate $y+O(1/l)$ at the turn $l$ for $l\ge l_\Psi$ and $|y|<c_7'l$, by \cref{st:ro.outgoing}(a),(b).

\needspace{8\baselineskip}
\begin{proposition}\label{st:ro.outgoing}
There are absolute constants $c_7'\in(0,c'_\omega/8]$ and $l_\Psi$ such that for large $k$ the following holds.
\begin{enumerate}
\item For $l\ge l_\Psi$ and $|y|<c_7'l$ the limit $\Psi_l(y)=\lim_{m\to\infty}F_*^{m-l}(P_m(y))$ exists, uniformly. It lies within $\frac1{50}$ of $-\frac12$ in the chart at the turn $l$, and
\[
b_l\bigl(\Psi_l(y)\bigr)=y+O(1/l),\qquad\frac{d}{dy}\,b_l\bigl(\Psi_l(y)\bigr)=1+O(l^{-2}).
\]
\item There is an entire function $\Psi$, whose reflection $\Psi_{\mathrm{rep}}(w)=\Psi(-w)$ is the repelling Fatou parametrization, such that $\Psi(l+y)=\Psi_l(y)$ for $l\ge l_\Psi$ and $|y|<c_7'l$, and
\[
F_*\bigl(\Psi(y+1)\bigr)=\Psi(y)\qquad(y\in\C).
\]
\item For $l\ge l_\Psi$ the map $y\mapsto\Psi(l+y)$ is univalent on $|y|<c_7'l$, and its derivative has modulus between $|e_l|/(4\pi l)$ and $|e_l|/l$.
\item For each fixed $H$ with $k$ above the cutoff, $\Psi(l+y)\to\alpha$ as $l\to\infty$, uniformly in $|y|<c_7'l$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $|y|<2c_7'l$ and $m\ge l$. Starting from $b_m=y$ at $P_m(y)$ and applying the outgoing transitions from $m$ down to $l$, the coordinate changes by $O(i^{-2})$ at the index $i$, so it stays within $O(1/l)$ of $y$, in particular below $c'_\omega i/2$ in modulus for large $l$, and $F_*^{m-l}(P_m(y))$ is the point near $-\frac12$ in the chart at the turn $l$ with $b_l=y+O(1/l)$. As maps of the coordinate the transitions have Lipschitz constants $1+O(i^{-3})$ on these convex disks, and their product is bounded. The point $F_*(P_{m+1}(y))$ has $b_m=y+O(m^{-2})$, so the coordinates $b_l$ of $F_*^{m+1-l}(P_{m+1}(y))$ and of $F_*^{m-l}(P_m(y))$ differ by $O(m^{-2})$. Hence the points converge uniformly, the limit $\Psi_l$ is holomorphic, and $b_l(\Psi_l(y))=y+O(1/l)$ on $|y|<2c_7'l$. Cauchy's estimate on the disk of half the radius gives the derivative.

(b) For $l\ge0$ and $y\in\C$ put $\Psi_l(y)=\lim_{m\to\infty}F_*^{m-l}(P_m(y))$. If $L\ge\max(l,l_\Psi)$ and $|y|<c_7'L$, the limit exists and equals $F_*^{L-l}(\Psi_L(y))$, by (a) and the continuity of $F_*^{L-l}$. So each $\Psi_l$ is entire, and $F_*\circ \Psi_{l+1}=\Psi_l$. We claim that
\[
\Psi_{l+1}(y)=\Psi_l(y+1)\qquad(l\ge0,\ y\in\C).
\]
Let first $l\ge l_\Psi$, $|y|<c_7'l$ and $|y+1|<c_7'l$. In the chart at the turn $m$ the point $P=P_{m+1}(y)$ lies within $\frac1{50}$ of $-\frac12$, since consecutive charts differ by $O(1/m)$, and $A_m(P)=\int_{u_m}^{u_{m+1}}\omega+A_{m+1}(P)$ with a step integral $1+O(m^{-2})$. Hence
\[
b_m(P)=-A_{m+1}(P)-2m-1+O(m^{-2})=b_{m+1}(P)+1+O(m^{-2})=y+1+O(m^{-2}).
\]
So the coordinates $b_m$ of $P_{m+1}(y)$ and $P_m(y+1)$ differ by $O(m^{-2})$, and by the Lipschitz bound so do the coordinates $b_l$ of $F_*^{m-l}(P_{m+1}(y))$ and $F_*^{m-l}(P_m(y+1))$. As $m\to\infty$ the first point tends to $\Psi_{l+1}(y)$ and the second to $\Psi_l(y+1)$. This proves the claim for these $y$, and for all $y$ by the identity theorem. For $l<l_\Psi$ take $L\ge l_\Psi+1$ with $|y|,|y+1|<c_7'(L-1)$. Then $\Psi_{l+1}(y)=F_*^{L-l-1}(\Psi_L(y))$ and $\Psi_l(y+1)=F_*^{L-1-l}(\Psi_{L-1}(y+1))=F_*^{L-1-l}(\Psi_L(y))$, by the claim at the index $L-1\ge l_\Psi$.

Put $\Psi=\Psi_0$. By the claim, $\Psi_l(y)=\Psi_0(y+l)=\Psi(l+y)$ for all $l\ge0$. Hence $F_*(\Psi(y+1))=F_*(\Psi_1(y))$, and this is $\Psi_0(y)=\Psi(y)$.

(c) On the convex disk $|y|<c_7'l$ the derivative of $b_l\circ \Psi_l$ has positive real part, so $\Psi_l$ is injective. As $|b_l'|$ lies between $\pi l$ and $3\pi l$ in the units of the chart, the derivative of $x\circ \Psi_l$ has modulus between $(1-O(l^{-2}))/(3\pi l)$ and $(1+O(l^{-2}))/(\pi l)$, and $\Psi(l+y)=u_l+e_lx$.

(d) By (a), $|\Psi(l+y)-\alpha|\le|u_l-\alpha|+|e_l|$, which tends to $0$ by \cref{st:ro.basins}(a).
\end{proof}

A zero $\tau_*$ of $\Psi$ places critical points of the iterates of $F_*$, which \cref{st:pa.outgoing} uses; for $1\le i<l$ the point $\Psi(l+\tau_*-i)$ is mapped to $0$ by $F_*^{l-i}$, so it is a critical point of $F_*^l$.

\needspace{4\baselineskip}
\begin{lemma}\label{st:ro.zero}
For large $k$ there is $\tau_*\in\C$ with $\Psi(\tau_*)=0$ and $|\tau_*|\le C$, where $C$ is the constant of \cref{st:ch.child}.
\end{lemma}

\begin{proof}
Fix $H$ with $k$ above the cutoffs. For $N\ge N_{\min}$ let $S_N$ be the component attached to $H$ at the internal angle $1/N$ and $c_N$ its center. By \cref{st:ch.child}, $T=N+\tau_N$ at $c_N$ with $|\tau_N|\le C$. Let $l\ge l_\tau=\max(l_0,l_\Psi,C/c_7,2C/c_7')$, with the constants $c_7$ and $l_0$ of \cref{st:fl.passage} and $c_7'$ of \cref{st:ro.outgoing}. For $N\ge l/c_7$, \cref{st:fl.passage} with $N$ in the role of $q$, $j=l$ and $\beta=0$, so that the starting point is $u_l$, gives at $c_N$ by \eqref{eq:fl.6}
\[
b_l(u_{N-l})=\tau_N+O(1/l).
\]
As $N\to\infty$ we have $c_N\to r_H$, and the charts at the turn $l$ and the coordinates $b_l$ depend continuously on the parameter, with $e_l\ne0$ at $r_H$. Choose a sequence $N\to\infty$ along which $\tau_N\to\tau_*$ and, by a diagonal argument, $u_{N-l}(c_N)\to P^*_l$ for every $l\ge l_\tau$. At the root we then have $b_l(P^*_l)=\tau_*+O(1/l)$ and $F_*(P^*_{l+1})=P^*_l$, and $F_*^l(P^*_l)=0$, since $F^l(u_{N-l})=u_N=0$ at the center $c_N$, whose critical orbit has period $Nn$.

Let $m\ge l\ge l_\tau$. Then $P^*_m=P_m(\tau_*+O(1/m))$ and $P^*_l=F_*^{m-l}(P^*_m)$. By the Lipschitz bound of the outgoing transitions the coordinates $b_l$ of $F_*^{m-l}(P^*_m)$ and of $F_*^{m-l}(P_m(\tau_*))$ differ by $O(1/m)$. Letting $m\to\infty$ gives $b_l(P^*_l)=b_l(\Psi_l(\tau_*))$, so $P^*_l=\Psi_l(\tau_*)=\Psi(l+\tau_*)$, and $\Psi(\tau_*)=F_*^l(\Psi(l+\tau_*))=F_*^l(P^*_l)=0$.
\end{proof}

\needspace{5\baselineskip}
\begin{lemma}\label{st:ro.branches}
Let $V\subset\C$ be a simply connected domain that does not meet the closure of $\{z_m:m\ge1\}$, and let $y_0\in\C$ with $z_0'=\Psi(y_0)\in V$. Then $\Psi'(y_0)\ne0$, and there is a holomorphic map $\Psi^{-1}\colon V\to\C$ with $\Psi^{-1}(z_0')=y_0$ and $\Psi\circ\Psi^{-1}=\mathrm{id}$ on $V$.
\end{lemma}

\begin{proof}
The critical values of $F_*^L$ are among $z_1,\dots,z_{nL}$, so $F_*^L$ has an inverse branch $\Upsilon_L$ on $V$ with $\Upsilon_L(z_0')=\Psi(y_0+L)$. For large $L$ we have $|y_0|<c_7'L/2$, so $\Psi'(y_0+L)\ne0$ by \cref{st:ro.outgoing}(c). Differentiating $F_*^L\circ\Psi(\cdot+L)=\Psi$ at $y_0$ gives $\Psi'(y_0)\ne0$, as $\Psi(y_0+L)$ is not a critical point of $F_*^L$, and
\[
|\Upsilon_L'(z_0')|=\frac{|\Psi'(y_0+L)|}{|\Psi'(y_0)|}\le C_{y_0}\frac{|e_L|}L .
\]
Let $\gamma$ be a path in $V$ from $z_0'$. Let $R\colon\D\to V$ be a Riemann map with $R(0)=z_0'$, and $r_\gamma<1$ with $\gamma\subset R(D(0,r_\gamma))$. As $\Upsilon_L\circ R$ is univalent, the distortion theorem bounds the diameter of $\Upsilon_L(\gamma)$ by $C_\gamma|\Upsilon_L'(z_0')|\le C_{\gamma,y_0}|e_L|/L$. On the other hand $\Psi$ is univalent on $D(y_0+L,c_7'L/2)$, with $|\Psi'(y_0+L)|\ge|e_L|/(4\pi L)$, so by Koebe's quarter theorem the image of this disk contains the disk of radius $c_7'|e_L|/(32\pi)$ about $\Upsilon_L(z_0')$. For large $L$ it contains $\Upsilon_L(\gamma)$. Let $\chi_L$ be the inverse of $\Psi$ on $D(y_0+L,c_7'L/2)$. Then $z\mapsto\chi_L(\Upsilon_L(z))-L$ is continuous on $\gamma$, starts at $y_0$, and $\Psi(\chi_L(\Upsilon_L(z))-L)=F_*^L(\Upsilon_L(z))=z$. So the inverse branch of $\Psi$ with the value $y_0$ at $z_0'$ continues along every path in $V$, and by the monodromy theorem it defines $\Psi^{-1}$ on $V$.
\end{proof}

\subsection{The two ends}\label{ssec:ro.ends}
Let
\[
\mathcal E=\{y\in\C:F_*^j(\Psi(y))\in D_0\text{ for some }j\ge0\},\qquad G(y)=y+\phi\bigl(F_*^j(\Psi(y))\bigr)-j\quad(y\in\mathcal E),
\]
where $j$ is any index with $F_*^j(\Psi(y))\in D_0$. Since $F_*(D_0)=D_0$ and $\phi\circ F_*=\phi+1$, $G$ does not depend on $j$. The set $\mathcal E$ is open, and $\mathcal E+1=\mathcal E$, because $F_*^{j+1}(\Psi(y+1))=F_*^j(\Psi(y))$. For the same reason $G(y+1)=G(y)$, and $G$ is holomorphic; $w\mapsto G(-w)$ is the lifted horn map minus the identity. In \cref{sec:chains} we use \cref{st:ro.ends}(a), and of (b) only that $\operatorname{Im}y<-Y$ implies $y\in\mathcal E$ and $|G(y)|\le1$, and that $G(y)\to0$ as $\operatorname{Im}y\to-\infty$, for which any rate would do.

\needspace{5\baselineskip}
\begin{proposition}\label{st:ro.ends}
There is an absolute $Y\ge1$ such that for large $k$:
\begin{enumerate}
\item if $\operatorname{Im}y>Y$, then $F_*^j(\Psi(y))\notin D_0$ for all $j\ge0$, that is, $y\notin\mathcal E$;
\item if $\operatorname{Im}y<-Y$, then $y\in\mathcal E$ and $|G(y)|\le C/|\operatorname{Im}y|\le1$.
\end{enumerate}
\end{proposition}

\begin{figure}[t]
\centering
\begin{tikzpicture}[line cap=round,line join=round,>=stealth,font=\small]
\draw[line width=0.9pt] (-2.400,0.360) -- (2.400,0.360);
\draw[->,line width=0.9pt] (-0.600,0.360) -- (-0.528,0.360);
\draw[line width=0.9pt,densely dashed] (-2.400,-0.360) -- (2.400,-0.360);
\draw[->,line width=0.9pt] (-0.600,-0.360) -- (-0.528,-0.360);
\fill (-2.400,0.000) circle (1.2pt);
\fill (2.400,0.000) circle (1.2pt);
\draw[fill=white,line width=0.5pt] (0,0) circle (1.6pt);
\node[anchor=east,inner sep=2.5pt] at (-2.400,0.000) {$-1$};
\node[anchor=west,inner sep=2.5pt] at (2.400,0.000) {$1$};
\node[anchor=west,inner sep=2.5pt] at (0.000,0.000) {$0$};
\node[anchor=south,inner sep=2pt] at (0.000,0.360) {$\operatorname{Im}y<0$};
\node[anchor=north,inner sep=2pt] at (0.000,-0.360) {$\operatorname{Im}y>0$};
\node[anchor=west,inner sep=1pt] at (-3.360,0.720) {$\varpi$};
\draw[line width=0.3pt,black!45] (4.580,0) -- (9.620,0);
\draw[line width=0.9pt] (7.185,0.006) -- (7.207,-0.123) -- (7.233,-0.243) -- (7.247,-0.300) -- (7.261,-0.354) -- (7.277,-0.406) -- (7.294,-0.456) -- (7.312,-0.504) -- (7.331,-0.551) -- (7.351,-0.596) -- (7.372,-0.638) -- (7.394,-0.680) -- (7.417,-0.719) -- (7.442,-0.756) -- (7.467,-0.792) -- (7.493,-0.826) -- (7.522,-0.859) -- (7.551,-0.889) -- (7.581,-0.918) -- (7.612,-0.944) -- (7.644,-0.968) -- (7.677,-0.990) -- (7.710,-1.010) -- (7.745,-1.028) -- (7.780,-1.044) -- (7.816,-1.057) -- (7.852,-1.068) -- (7.889,-1.076) -- (7.926,-1.082) -- (7.964,-1.086) -- (8.000,-1.087) -- (8.036,-1.086) -- (8.074,-1.082) -- (8.111,-1.076) -- (8.148,-1.068) -- (8.184,-1.057) -- (8.220,-1.044) -- (8.255,-1.028) -- (8.290,-1.010) -- (8.323,-0.990) -- (8.356,-0.968) -- (8.388,-0.944) -- (8.419,-0.918) -- (8.449,-0.889) -- (8.478,-0.859) -- (8.507,-0.826) -- (8.533,-0.792) -- (8.558,-0.756) -- (8.583,-0.719) -- (8.606,-0.680) -- (8.628,-0.638) -- (8.649,-0.596) -- (8.669,-0.551) -- (8.688,-0.504) -- (8.706,-0.456) -- (8.723,-0.406) -- (8.739,-0.354) -- (8.753,-0.300) -- (8.767,-0.243) -- (8.793,-0.123) -- (8.815,0.006);
\draw[->,line width=0.9pt] (7.994,-1.087) -- (8.006,-1.087);
\draw[line width=0.9pt,densely dashed] (7.015,0.006) -- (6.993,-0.123) -- (6.967,-0.243) -- (6.953,-0.300) -- (6.939,-0.354) -- (6.923,-0.406) -- (6.906,-0.456) -- (6.888,-0.504) -- (6.869,-0.551) -- (6.849,-0.596) -- (6.828,-0.638) -- (6.806,-0.680) -- (6.783,-0.719) -- (6.758,-0.756) -- (6.733,-0.792) -- (6.707,-0.826) -- (6.678,-0.859) -- (6.649,-0.889) -- (6.619,-0.918) -- (6.588,-0.944) -- (6.556,-0.968) -- (6.523,-0.990) -- (6.490,-1.010) -- (6.455,-1.028) -- (6.420,-1.044) -- (6.384,-1.057) -- (6.348,-1.068) -- (6.311,-1.076) -- (6.274,-1.082) -- (6.236,-1.086) -- (6.200,-1.087) -- (6.164,-1.086) -- (6.126,-1.082) -- (6.089,-1.076) -- (6.052,-1.068) -- (6.016,-1.057) -- (5.980,-1.044) -- (5.945,-1.028) -- (5.910,-1.010) -- (5.877,-0.990) -- (5.844,-0.968) -- (5.812,-0.944) -- (5.781,-0.918) -- (5.751,-0.889) -- (5.722,-0.859) -- (5.693,-0.826) -- (5.667,-0.792) -- (5.642,-0.756) -- (5.617,-0.719) -- (5.594,-0.680) -- (5.572,-0.638) -- (5.551,-0.596) -- (5.531,-0.551) -- (5.512,-0.504) -- (5.494,-0.456) -- (5.477,-0.406) -- (5.461,-0.354) -- (5.447,-0.300) -- (5.433,-0.243) -- (5.407,-0.123) -- (5.385,0.006);
\draw[->,line width=0.9pt] (6.206,-1.087) -- (6.194,-1.087);
\fill (5.300,0.000) circle (1.2pt);
\fill (7.100,0.000) circle (1.2pt);
\fill (8.900,0.000) circle (1.2pt);
\node[anchor=south,inner sep=3pt] at (5.300,0.000) {$-1$};
\node[anchor=south,inner sep=4pt] at (7.100,0.000) {$-\frac12$};
\node[anchor=south,inner sep=3pt] at (8.900,0.000) {$0$};
\node[anchor=west,inner sep=1pt] at (4.580,0.720) {$x$};
\end{tikzpicture}
\caption{The two cases in the proof of \cref{st:ro.ends}, drawn from a computation in the limit flow of $g_0$ (\cref{ssec:ro.setting}), with $\operatorname{Re}y'=0$ and $|\operatorname{Im}y|/l=0.15$. Left: the plane of $\varpi=e^{-2\pi ix}$ near $[-1,1]$, where the flow is $\varpi\mapsto\varpi+t$; the segment $\varpi(x_0)+[0,2]$ passes above $0$ if $\operatorname{Im}y<0$ (solid) and below $0$ if $\operatorname{Im}y>0$ (dashed). Right: the chart near $[-1,0]$, with the lifts of the two segments from the position $x_0$ near $-\frac12$. They end within $0.03$ of $0$ and of $-1$; for the smaller values of $|\operatorname{Im}y|/l$ in the proof the ends lie in the disks of \cref{st:ro.basins}(b),(c), in $D_0$ and in $D_{n-h}$.}\label{fig:ends}
\end{figure}

\begin{proof}
Let $\Lambda\ge1$ be large, to be fixed as an absolute constant, and let $|\operatorname{Im}y|\ge Y$. Write $y=y'+m$ with $m\in\Z$ and $0\le\operatorname{Re}y'<1$, and put $l=\lceil\Lambda|\operatorname{Im}y|\rceil$. In this proof $o(1)$ refers to $Y\to\infty$ and $k\to\infty$ for fixed $\Lambda$. We have $|y'|\le1+|\operatorname{Im}y|\le2l/\Lambda<c_7'l$ for $\Lambda>2/c_7'$, so by \cref{st:ro.outgoing} the point $\Psi(l+y')$ lies within $\frac1{50}$ of $-\frac12$ in the chart at the turn $l$, with $b_l=y'+O(1/l)$. At $v=0$ we have $-A_l/l=E(x)+o(1)$ there (\cref{st:fl.coordinates}(a)), so its position $x_0$ satisfies $E(x_0)=2+y'/l+o(1)$, that is,
\[
\varpi(x_0)=-1-\frac{y'}l+o(1).
\]
The segment $\varpi(x_0)+[0,2]$ has the imaginary part $-\operatorname{Im}y/l+o(1)$, and the quotient $|\operatorname{Im}y|/l$ lies between $1/(2\Lambda)$ and $1/\Lambda$. So it stays at distance at least $1/(3\Lambda)$ from $0$, and its lift under $\varpi$ from $x_0$ stays in a compact set of the chart that depends only on $\Lambda$. By \eqref{eq:fl.4} and \cref{st:fl.compare}(a), applied to $2l$ steps of the doubled field, the point $F_*^{2l}(\Psi(l+y'))=\Psi(y'-l)$ has a position $x_1$ within $o(1)$ of the end of this lift, where $\varpi=1-y'/l+o(1)$. At $x_0$ the argument of $\varpi$ is $\pi+O(1/\Lambda)+o(1)$, and $\operatorname{Re}x=-\arg\varpi/(2\pi)$ along the lift.

If $\operatorname{Im}y>0$, the segment passes below $0$ (\cref{fig:ends}), the argument increases to $2\pi+O(1/\Lambda)+o(1)$, and $|x_1+1|\le C/\Lambda+o(1)$. If $\operatorname{Im}y<0$, it passes above $0$, the argument decreases to $O(1/\Lambda)+o(1)$, and $|x_1|\le C/\Lambda+o(1)$. Fix $\Lambda$ with $C/\Lambda<\min(\frac1{400},r_\phi/4)$. For large $Y$ and $k$, \cref{st:ro.basins}(c) gives $\Psi(y'-l)\in D_{n-h}$ in the first case, and \cref{st:ro.basins}(b) gives $\Psi(y'-l)\in D_0$, at a position $|x_1|<r_\phi/2$, in the second.

The points $\Psi(y)$ and $\Psi(y'-l)$ have a common forward image: $F_*^{l+m}(\Psi(y))=\Psi(y'-l)$ if $l+m\ge0$, and $\Psi(y)=F_*^{-l-m}(\Psi(y'-l))$ otherwise. The basins $D_0$ and $D_{n-h}$ are invariant and disjoint. So in the first case no forward image of $\Psi(y)$ lies in $D_0$, which is (a), and in the second case $y\in\mathcal E$.

In the second case $\omega$ has no pole on a fixed disk of the chart at the turn $l$ that contains the lift and the segments from $0$ to $x_0$ and to $x_1$. The integral of $\omega$ along the $2l$ steps from $\Psi(l+y')$ to $\Psi(y'-l)$ is $2l+O(1/l)$, a sum of step integrals $1+O(l^{-2})$. With $A_l(\Psi(l+y'))=-b_l-2l=-y'-2l+O(1/l)$ this gives
\[
A_l\bigl(\Psi(y'-l)\bigr)=-y'+O(1/l),
\]
and \eqref{eq:ro.8} gives $\phi(\Psi(y'-l))=l-y'+O(1/l)$. As $F_*^l(\Psi(y'))=\Psi(y'-l)$, we get $G(y')=y'+\phi(\Psi(y'-l))-l=O(1/l)$, and $G(y)=G(y')$. The constant depends only on $\Lambda$, so $|G(y)|\le C/|\operatorname{Im}y|$, which is at most $1$ for large $Y$.
\end{proof}

\subsection{An inverse diameter bound}\label{ssec:ro.diameter}
For integers $a\ge a_\Omega$ and $m'\ge1$ with $r=m'+\frac12\le2c_\Omega a$ let
\[
K_a(m')=\bigl\{z\in\Omega_a(r):|\phi(z)-a|\le m'\bigr\}.
\]
In the proof, at most $2m'+1$ of the steps of a pullback by $F_*$ are branched, and doubling the diameter at each of them would give a bound exponential in $m'$; at all but boundedly many of them we follow instead the largest distance from the critical point $0$, which grows by an additive constant. This gives a bound linear in $m'$, whose square root enters the error of \cref{st:ch.inverse}.

\needspace{5\baselineskip}
\begin{proposition}\label{st:ro.diameter}
There is an absolute $C_\Omega$ such that for large $k$ the following holds. Let $a$ and $m'$ be as above, $L\ge0$, and $V$ a component of $F_*^{-L}(\Omega_a(r))$. Then $V$ is simply connected, and $V\cap F_*^{-L}(K_a(m'))$ has hyperbolic diameter at most $C_\Omega(m'+1)$ in $V$.
\end{proposition}

\begin{proof}
Put $V_j=F_*^{L-j}(V)$ and $K_j=V_j\cap F_*^{-j}(K_a(m'))$ for $0\le j\le L$, so that $V_0=\Omega_a(r)$, $V_L=V$, and $F_*$ maps $V_j$ properly onto $V_{j-1}$ and $K_j$ into $K_{j-1}$. Each $V_j$ is a component of $F_*^{-j}(\Omega_a(r))$, and it is simply connected: if a Jordan curve in $V_j$ surrounds a domain $U$, then $F_*^j(\overline U)$ lies in the hull of $F_*^j$ of the curve by the maximum principle, hence in the simply connected $\Omega_a(r)$, and $U\subset V_j$.

A critical point $y\ne0$ of $F_*$ satisfies $f^i(y)=0$ with $0<i<n$, so $F_*(y)\in D_{n-i}$ and $F_*^j(y)\in D_{n-i}$ for $j\ge1$. As $D_{n-i}$ is disjoint from $D_0\supset\Omega_a(r)$, the only possible critical point of $F_*$ in $V_j$, $j\ge1$, is $0$. It is simple, since $F_*'(z)=\prod_{i<n}2f^i(z)$ and $f^i(0)=z_i\in D_i$ is not $0$ for $0<i<n$. By the Riemann--Hurwitz formula each map $F_*\colon V_j\to V_{j-1}$ is conformal or has degree $2$ and is branched at $0$. \phantomsection\label{gl:branches}We then say that the step $j$ branches. If it does, then $u_j=F_*^j(0)\in\Omega_a(r)$, so $|j-a|<r$ by $\phi(u_j)=j$, hence $|j-a|\le m'$ and $u_j\in K_a(m')$; so $0\in K_j$ and $u_1\in K_{j-1}$.

Let $\Delta_j$ be the hyperbolic diameter of $K_j$ in $V_j$. As $\phi$ is an isometry of $\Omega_a(r)$ onto $D(a,r)$, $\Delta_0=2\log\frac{r+m'}{r-m'}=2\log(4m'+1)$. A conformal step keeps the diameter. At a branching step, in disk coordinates centered at $0\in V_j$ and $u_1\in V_{j-1}$ the map is $w\mapsto w^2$ up to a rotation, and $d_\D(0,t)-d_\D(0,t^2)=\log\frac{(1+t)^2}{1+t^2}\le\log2$. So for $z\in K_j$
\begin{equation}\label{eq:ro.branch}
d_{V_j}(0,z)\le d_{V_{j-1}}\bigl(u_1,F_*(z)\bigr)+\log2,
\end{equation}
and as $u_1\in K_{j-1}$, $\Delta_j\le2\Delta_{j-1}+2\log2$.

Let $B_\phi$ be the hyperbolic ball of $D_0$ of radius $\log4$ about $0$. It contains $u_1=\Phi_0(2i)$, since $d_\HH(i,2i)=\log2$, and the distance from $0$ to $u_1$ in the hyperbolic metric of $B_\phi$ is $\log\frac72$: in the disk model of $D_0$ centered at $0$, $B_\phi$ is the disk of radius $\frac35$ and $u_1$ has modulus $\frac13$. By \cref{st:ro.incoming}(a) there is an absolute integer $C_\phi$ with $|\phi|<C_\phi$ on $B_\phi$. Let $1\le j\le L$ with $|j-a|\le m'-C_\phi$. Then $\phi(F_*^j(B_\phi))=j+\phi(B_\phi)\subset D(a,m')$, and $F_*^j(B_\phi)$ is connected and contains $u_j\in\Omega_a(r)$ (\cref{st:ro.omega}(b)), so $F_*^j(B_\phi)\subset\Omega_a(r)$. If moreover $u_1\in V_j$, then $B_\phi\subset V_j$, as $B_\phi$ is connected and contains $u_1$; so $0\in V_j$, the step $j$ branches, and $d_{V_j}(0,u_1)\le d_{B_\phi}(0,u_1)=\log\frac72$.

A branching step $j+1$ gives $u_1=F_*(0)\in V_j$. So among the indices $j$ with $1\le j\le L$ and $|j-a|\le m'-C_\phi$, those whose steps branch form an initial segment $j_1\le j\le j_2$. Let $\Delta_j'$ be the largest distance in $V_j$ from $0$ to a point of $K_j$, for $j_1\le j\le j_2$. By \eqref{eq:ro.branch}, $\Delta'_{j_1}\le\Delta_{j_1-1}+\log2$, and for $j_1<j\le j_2$, as $d_{V_{j-1}}(u_1,0)\le\log\frac72$,
\[
\Delta'_j\le\Delta'_{j-1}+\log\frac72+\log2=\Delta'_{j-1}+\log7 .
\]
As $j_2-j_1\le2m'$, this gives $\Delta_{j_2}\le2\Delta'_{j_2}\le2\Delta_{j_1-1}+2\log2+4m'\log7$. The other branching steps have $m'-C_\phi<|j-a|\le m'$, so there are at most $2C_\phi$ of them, and each at most doubles the diameter and adds $2\log2$. Since $(2\Delta+2\log2)+3\log2\le2(\Delta+3\log2)$, the quantity $\Delta_j+3\log2$ at most doubles at each of these steps, and over the block it at most doubles and increases by $4m'\log7$. Starting from $\Delta_0=2\log(4m'+1)$ we get
\[
\Delta_L\le2^{2C_\phi+1}\bigl(2\log(4m'+1)+4m'\log7+3\log2\bigr)\le C_\Omega(m'+1),
\]
with $C_\Omega$ depending only on $C_\phi$.
\end{proof}
\section{The points at the angles of the sibling}\label{sec:angles}

Along the ray of the sibling the critical orbit passes near the points of the external rays at the angles $\gamma_d$, $1\le d\le q$. The angle $\gamma_d$ has the same first $n(d-1)$ binary digits as $\vartheta_0$ (\cref{st:st.angles}(c)), so at depths well below $n(d-1)$ the two rays are close compared with the height. We show that for $U=o(d)$ the point at the angle $\gamma_d$ lies where the point of the portrait ray at the angle $\vartheta_0$ of the same depth lies: at real multipliers by a descent through scales (\cref{st:an.real,st:an.level}), and near $T=q$, for $d=o(q)$, by normality in the multiplier (\cref{st:an.complex}). This gives the outgoing coordinates from which the passages start (\cref{st:an.start}).

We keep the setting of \cref{sec:strip}, with the angles $\gamma_d$ of \cref{st:st.angles}(c). For $1\le d\le q$ and real $s$ let $y_d(s)$ be the point of depth $n(d+s)-1$ on the external ray of $f_c$ at the angle $\gamma_d$. It is defined, and depends holomorphically on $c$, wherever $G_c(0)<2^{1-n(d+s)}$; in particular at every parameter of $H$. The $-1$ makes $y_d(s)$ a point of the orbit of the critical value; at a parameter of depth $n((m+1)q+s)$ on the ray of the sibling, $y_d(s)=z_{(mq+q-d)n+1}$, as in \eqref{eq:pa.period}. Since $2^n\gamma_{d+1}\equiv\gamma_d$ and $F$ lowers the depth by $n$,
\begin{equation}\label{eq:an.step}
F\bigl(y_{d+1}(s)\bigr)=y_d(s)\qquad(1\le d<q).
\end{equation}
By \eqref{eq:st.gamma}, $0<\gamma_d-\vartheta_0<2^{-n(d-1)}$, which at $s=-4$ is less than $2^{-3n}$ times the height $2^{1-n(d-4)}$ of $y_d(s)$. This factor $2^{-3n}$ is what the cut at $s=-4$ provides in \cref{st:cn.connector,st:an.level,st:pa.last}. The portrait ray of angle $\vartheta_0$ has the edge $(w_{1-h},w_1)$ (\cref{st:ra.side}), at the vertex $\alpha_1$ of $w_1$; at the center of $H$ this is the vertex of $D_1$ (\cref{st:st.incidence}(a)). The curves $\Gamma_R$, their insides $\Delta_R$ and the levels below are those at $\alpha_1$, as in \cref{ssec:ra.collars}.

\subsection{Real multipliers}\label{ssec:an.real}
At a fixed scale the points $y_d(s)$ enter the inside $\Delta_R$ of every curve $\Gamma_R$ after $O(U)$ turns, as the portrait rays do (\cref{st:ra.entry}). At the center of $H$, \cref{st:ct.phaseone} bounds the distance from $0$ of the lifted point at a first index, since $y_d(s)$ ends the path of a pair, and by \cref{st:ac.gain}(a) every further turn lowers this distance by a fixed amount until the point enters a fixed disk; \cref{st:ra.move} carries this to a compact interval of real multipliers.

\needspace{4\baselineskip}
\begin{lemma}\label{st:an.real}
For every $R>1$ and every sufficiently large $J_0$, depending on $R$, there is a number $C$, depending only on $R$ and $J_0$, with the following property for large $p$. At $\mu=e^{-1/J}$ with $J_0\le J\le2J_0$,
\begin{equation}\label{eq:an.1}
y_d(s)\in\Delta_R\qquad\bigl(CU\le d\le q,\ s\ge-4\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Put $L=\log(10p)$. We first work at the center $c_H$, in the notation of \cref{ssec:ac.setup,ssec:sp.setting}.
Let $d_0=\lceil2L^2\rceil+6$, and let $d_0\le d\le q$ and $s\ge-4$. By \cref{st:st.incidence}, the external ray of angle $\gamma_d$ lands at the landing point of the internal ray of $D_1$ of angle $\varphi_d=2^{q-d}/(2^q-1)$. This angle is periodic under doubling and lies in $(0,\frac12)$. So $(1,\varphi_d,\gamma_d)$ is a pair, by the remark after \cref{st:sp.pair}, and $\varphi_d$ is its own representative in \cref{st:sp.join}.
Let $\hat y_d(s)\in\D$ be the end of its lifted path at depth $n(d+s)-1$ (\cref{st:sp.join}),
in the based disk $\pi$ at $\alpha_1$. Thus $\pi(\hat y_d(s))=y_d(s)$, and $\hat y_d(s)$ is the end of the lift from $0$ of the path that follows the arm of $D_1$ to internal modulus $\frac12$, the circle of radius $\frac12$ in the internal coordinate of $D_1$ from angle $0$ to angle $\varphi_d$, the internal ray of angle $\varphi_d$ to its landing point, and the external ray of angle $\gamma_d$ down to $y_d(s)$.

At $d=d_0$ the depth $n(d_0+s)-1$ is at least $2nL^2+2n-1>2nL^2$. All denominators of the chain of $H$ are at most $p$, and $k<p$, so for large $p$ \cref{st:ct.phaseone} gives
\begin{equation}\label{eq:an.center}
d_\D\bigl(0,\hat y_{d_0}(s)\bigr)\le C'\log(2p)\qquad(s\ge-4),
\end{equation}
with an absolute constant $C'$.

Next, $\hat y_{d+1}(s)=I(\hat y_d(s))$ for $d_0\le d<q$, where $I=I_n$ is the lift of the branch of $F^{-1}$ that fixes $\alpha_1$ (\cref{ssec:ac.setup}).
Continued along the path of $(d,s)$, this branch maps the arm of $D_1$ into itself, acts in $D_1$ off the arm as the branch $g_0$ of \cref{st:st.incidence}(b), which takes the square root of the internal modulus and halves the internal angle, and takes the ray of angle $\gamma_d$ to the ray of angle $\gamma_{d+1}$, raising the depth by $n$. So it takes the path for $(d,s)$ to the path for $(d+1,s)$, except that the circular arc and the start of the internal ray lie at internal modulus $2^{-1/2}$ instead of $\frac12$; sliding this modulus back to $\frac12$ is a homotopy in $D_1\setminus\{w_1\}$ with fixed endpoints. Since $I$ lifts the branch and fixes $0$, the claim follows.

Let $A'\ge1$. By \cref{st:ac.gain}(a) with $a=A'$, which applies once $k\ge2A'$, the map $I$ lowers $d_\D(0,\cdot)$ by at least $\varpi_{A'}$ at the points outside $\D_{A'}$, and by the Schwarz lemma it maps $\D_{A'}$ into itself. With \eqref{eq:an.center} this gives
\begin{equation}\label{eq:an.entry}
\hat y_d(s)\in\D_{A'}\qquad\bigl(d_0+1+C'\log(2p)/\varpi_{A'}\le d\le q,\ s\ge-4\bigr).
\end{equation}

Now fix $R>1$, let $J_0$ be so large that \cref{st:ra.move} applies, and take for $A'$ the number $A$ given there; it depends only on $R$ and $J_0$. By \eqref{eq:an.entry}, the point $y_d(s)=\pi(\hat y_d(s))$ lies in $\pi(\D_{A'})$ at the center, in the based disk at $\alpha_1$, as soon as $d\ge d_0+1+C'\log(2p)/\varpi_{A'}$, and then \cref{st:ra.move} puts it in $\Delta_R$ at $\mu=e^{-1/J}$ for $J_0\le J\le2J_0$. Since $L\le\log5+\log(2p)\le\frac52\log(2p)$, we have $L^2\le7U$, so this holds for $d\ge CU$ with $C$ depending only on $A'$. This proves \eqref{eq:an.1}.
\end{proof}

The proof of the next lemma follows that of \cref{st:ra.levels}(a), with \cref{st:an.real} in place of \cref{st:ra.entry}. The descent of \cref{st:ra.descent} moves a point of level close to $\lambda$ at the scale $J$ to one at a scale in $[J_0,2J_0)$, by halving the scale and applying $F$, and here each application of $F$ lowers the index $d$ by one, by \eqref{eq:an.step}. The total loss of index is about $\lambda J$, so for $\lambda$ below the limit of $d/J$ the remaining index divided by $U$ tends to infinity, and \eqref{eq:an.1} applies at the end. What differs is the start. The path $s'\mapsto y_d(s')$ starts at $s'=-4$, where $y_d(-4)$ lies close to the point of the same depth on the ray of angle $\vartheta_0$, whose level is known.

\needspace{4\baselineskip}
\begin{lemma}\label{st:an.level}
Let $\sigma>0$. Consider records $p\to\infty$, real numbers $J\to\infty$, integers $d$ and real numbers $s$ with $1\le d\le q$, $s\ge-4$ and
\[
d/J\to\sigma,\qquad U=o(d),\qquad s=o(d).
\]
At $\mu=e^{-1/J}$ the point $y_d(s)$ has level $\sigma+o(1)$, and in the chart of the edge $(w_{1-h},w_1)$ it lies within $o(1)$ of the point of depth $nd-1$ on the external ray of angle $\vartheta_0$.
\end{lemma}

\begin{proof}
\emph{Upper bound.} The depth of $y_d(s)$ is $n(d+s)-1=n(\sigma+o(1))J$, since $s=o(d)$. By the depth test, \cref{st:ra.step}(d), every point of $\overline{\Delta_{e^{\sigma+\delta}}}$ outside $K_c$ has depth at least $n(\sigma+\delta-o(1))J$. So $y_d(s)\notin\overline{\Delta_{e^{\sigma+\delta}}}$ for every fixed $\delta>0$.

\emph{No point of level close to $\lambda$.} Fix $\lambda\in(0,\sigma)$ and $\delta>0$ with $10\delta<\min(\lambda,\sigma-\lambda)$. We show that for large $p$ no point $y_d(s')$ with $s'\ge-4$ has a level in $[\lambda-\delta,\lambda+\delta]$ at $\mu=e^{-1/J}$. Let $J_0$ be large, in terms of $\lambda$ and $\delta$ only, so that \cref{st:ra.descent} applies, and \cref{st:an.real} applies with $R=e^{\lambda+2\delta}$; let $C$ be its constant for these $R$ and $J_0$. Suppose that $y_d(s')$ has a level in $[\lambda-\delta,\lambda+\delta]$. By \cref{st:ra.descent}, starting from the scale $J$, there are a scale $L_*\in[J_0,2J_0)$ and a number $m_*\le(\lambda+5\delta)J$ of applications of $F$ such that $F^{m_*}(y_d(s'))$ has a level in $[\lambda-\delta,\lambda]$ at $\mu=e^{-1/L_*}$. By \eqref{eq:an.step}, $F^{m_*}(y_d(s'))=y_{d_*}(s')$ with $d_*=d-m_*$, and
\[
d_*\ge d-(\lambda+5\delta)J\ge(\sigma-\lambda-6\delta)J\ge4\delta J
\]
for large $p$; all indices used lie in $[d_*,d]\subset[1,q]$. Since $U=o(J)$, the index $d_*$ divided by $U$ tends to infinity, so $d_*\ge CU$ for large $p$. So \eqref{eq:an.1} puts $y_{d_*}(s')$ in $\Delta_{e^{\lambda+2\delta}}$ at $\mu=e^{-1/L_*}$, whereas its level is at most $\lambda$, and $\Gamma_{e^{\lambda'}}$ does not meet $\Delta_{e^{\lambda+2\delta}}$ for $\lambda'\le\lambda$ (\cref{st:ra.collars}(a)). This contradiction proves the claim.

\emph{The point at $s=-4$.} Let $y'$ be the point of depth $n(d-4)-1$ on the ray of angle $\vartheta_0$. It lies within $o(1)$ of the middle $\frac12+i\log(e^\sigma-1)/(2\pi)$ of the edge $(w_{1-h},w_1)$, in its chart, by \cref{st:ra.levels}(a) and \cref{st:ra.side}, since $(d-4)/J\to\sigma$ and $U=o(J)$. The angles of $y_d(-4)$ and $y'$ differ by less than $2^{-n(d-1)}$, and their height is $2^{1-n(d-4)}$. In the logarithm of the B\"ottcher coordinate the inverse is univalent on the disk of radius half the height about the coordinate of $y'$, and it omits $w_1\in K_c$. So Koebe's quarter theorem and the distortion theorem give $|y_d(-4)-y'|\le C2^{-3n}|y'-w_1|$, and $y_d(-4)=y'+O(2^{-3n})$ in the chart. Hence $y_d(-4)$ has level $\sigma+o(1)$, by \cref{st:ra.step}(a). In particular it lies in $\Delta_{e^{\lambda+\delta}}$.

\emph{Lower bound.} As $s'$ runs from $-4$ to $s$, the point $y_d(s')$ moves continuously, starts in $\Delta_{e^\lambda}$, and never reaches $\Gamma_{e^\lambda}$, by the claim. So $y_d(s)\in\Delta_{e^\lambda}$. Since $\lambda<\sigma$ was arbitrary, the level of $y_d(s)$ is $\sigma+o(1)$.

\emph{The position.} All $s'$ between $-4$ and $s$ satisfy the hypotheses, so the points $y_d(s')$ have levels $\sigma+o(1)$, uniformly in $s'$, and lie on the collar of $[\frac\sigma2,2\sigma]$ (\cref{st:ra.region}). By \cref{st:ra.scale}(a), each of them lies within $o(1)$ of the middle of the edge in whose panel it lies, in the chart of that edge. The disks of radius $\frac18$ about the middles of different edges are disjoint (\cref{st:ra.levels}(c)). At $s'=-4$ the edge is $(w_{1-h},w_1)$, and by continuity it stays the same up to $s'=s$. The point of depth $nd-1$ on the ray of angle $\vartheta_0$ lies within $o(1)$ of the same middle, by \cref{st:ra.levels}(a). This proves the lemma.
\end{proof}

\subsection{Complex multipliers}\label{ssec:an.complex}
The visits $u_{j,i}$ and the units $e_{j,i}$ are those of \cref{ssec:fl.notation}.

\needspace{4\baselineskip}
\begin{lemma}\label{st:an.complex}
There is an absolute $\varepsilon>0$ with the following property. Consider records $p\to\infty$, integers $d$ and real numbers $s$ with $1\le d\le q$, $s\ge-4$, $U=o(d)$ and $s=o(d)$, and parameters $\psi_H(e^v)$ with $v=a/d$ and $|a|<\varepsilon$. There $y_d(s)$ is defined, and
\begin{equation}\label{eq:an.complex}
\frac{y_d(s)-u_{d,1}}{e_{d,1}}=-\frac12+\frac a{2\pi i}+o(1),
\end{equation}
uniformly on compact subsets of $|a|<\varepsilon$. In particular, if also $d=o(q)$, the left side is $-\frac12+o(1)$ at every parameter $\psi_H(e^{2\pi i/T})$ with $|T-q|\le q^{1/4}$.
\end{lemma}

\begin{proof}
Let $\varepsilon\le\pi/7$. Then $|(3d+4)v|<\pi$, and \cref{st:fl.coarse} with $3d+4$ in place of $J$ shows that $z_0,\dots,z_{(3d+4)n}$ are distinct and $G_c(0)\le C2^{-(3d+4)n}$. Hence every $z_m$ with $m\le(d+1)n$ has height at most $C2^{-(2d+3)n}$, which is less than the height $2^{1-n(d+s)}$ of $y_d(s)$ for large $p$, since $s=o(d)$. So $y_d(s)$ is defined, it differs from $u_{d,1}$ and from $u_{d,1}+e_{d,1}=z_{dn+((1+h)\bmod n)}$, and $e_{d,1}\ne0$. The left side of \eqref{eq:an.complex} is therefore a holomorphic function of $a$ on $|a|<\varepsilon$ that omits $0$ and $1$, and these functions form a normal family of maps into the sphere.

For $-\varepsilon/2\le a\le-\varepsilon/4$ put $J=-d/a$, so that $e^v=e^{-1/J}$ and $d/J=-a$. \Cref{st:an.level}, applied along subsequences on which $a$ converges, puts $y_d(s)$ within $o(1)$, in the chart of the edge $(w_{1-h},w_1)$, of the point $y'$ of depth $nd-1$ on the ray of angle $\vartheta_0$. This point is $f(\rho^+(d))$, where $\rho^+$ is the portrait ray of angle $2^{n-1}\vartheta_0$ (\cref{st:ra.side}). Formula \eqref{eq:ra.7} at the scale $d$, with time ratio $1$, gives
\[
\frac{\rho^+(d)-u_d}{e_d}=-\frac12-\frac1{2\pi i}\log\frac{e^{-a}-1}{1-e^a}+o(1)=-\frac12+\frac a{2\pi i}+o(1),
\]
and $f$, written in the charts at the turn $d$ in phases $0$ and $1$, is $x+o(1)$ (\cref{st:fl.charts}(b)), so $(y'-u_{d,1})/e_{d,1}=-\frac12+a/(2\pi i)+o(1)$. Finally $\delta_{1-h}/e_{d,1}\to1$, by \eqref{eq:fl.3} and \cref{st:ed.phases}(b), as in the proof of \cref{st:fl.charts}(a). This proves \eqref{eq:an.complex} for $-\varepsilon/2\le a\le-\varepsilon/4$.

Every limit of a subsequence of the functions on $|a|<\varepsilon$ is holomorphic or identically $\infty$, and it equals $-\frac12+a/(2\pi i)$ on this segment. By the identity theorem it equals $-\frac12+a/(2\pi i)$ on the whole disk. This proves \eqref{eq:an.complex}. If $|T-q|\le q^{1/4}$ and $d=o(q)$, then $a=dv=2\pi id/T\to0$.
\end{proof}

\subsection{The start of the outgoing coordinates}\label{ssec:an.start}
Let
\[
l_*=\lfloor q^{1/25}\rfloor,\qquad l_1=\lceil q^{3/50}\rceil,\qquad l=\lfloor q^{1/10}\rfloor .
\]
These and the other powers of $q$ of the second step are listed below, each with its role and with the comparisons that the proofs need; $U=O_\theta(\log^2q)$, and factors that are powers of $\log q$ are left out.
\phantomsection\label{gl:scales}
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.32\textwidth}@{}}
\toprule
scale & role & needs\\
\midrule
$l_*=\lfloor q^{1/25}\rfloor$ & the depths $s\le l_*$ of \cref{st:an.start}, after which \cref{st:pa.avoid,st:pa.outgoing} take over; the turn down to which \cref{st:pa.entering} follows the portrait ray, and its error $O(l_*)$ & $l_*=o(l_1)$, $l_*=o(\rho)$\\
$l_1=\lceil q^{3/50}\rceil$ & the least turn at which \cref{st:an.complex} is applied & $U=o(l_1)$, $q^{1/100}l_1=o(l)$ (\cref{st:pa.outgoing})\\
$l=\lfloor q^{1/10}\rfloor$ & the outgoing chart of the points $\zeta_l(s)$ & $l^2=o(q)$, $U=o(l)$, $l=o(\rho)$\\
$J=\lfloor q^{2/5}\rfloor$ & the incoming chart of the returns (\cref{ssec:pa.setting}) & $J^2=o(q)$, $q^{1/3}=o(J)$\\
$q^{1/3}$ & a bound for $|\tau|$ and for the coordinates $\beta_i$ & $\rho=o(q^{1/3})$, $q^{1/3}=o(J)$\\
$\rho\in[q^{3/20},q^{1/4}]$ & the margins of the blocks (\crefrange{st:pa.entering}{st:pa.last}) & $l=o(\rho)$, $\rho\le q^{1/4}$\\
$\rho_1=q^{1/5}$ & the first margin (\cref{st:ch.ray}); the error $R$ of \cref{st:ch.inverse} there is $O(q^{1/6})$ & $l=o(\rho_1)$, $q^{1/6}=o(\rho_1)$, $\rho_1=o(q^{1/4})$\\
\bottomrule
\end{tabular}
\end{center}
For $0\le j<q$ and real $s$ let $\zeta_j(s)$ be the point of depth $n(j+s)$ on the external ray of angle $2^{(q-j)n-1}\gamma$, wherever it is defined. Since $f^{n-1}$ multiplies angles by $2^{n-1}$ and lowers the depth by $n-1$,
\begin{equation}\label{eq:an.zeta}
\zeta_j(s)=f^{n-1}\bigl(y_{j+1}(s)\bigr),\qquad F\bigl(\zeta_{j+1}(s)\bigr)=\zeta_j(s),
\end{equation}
where the deeper of the two points exists, with $j<q-1$ in the second identity.

\needspace{4\baselineskip}
\begin{lemma}\label{st:an.start}
For large $p$ the following holds at every parameter $\psi_H(e^{2\pi i/T})$ with $|T-q|\le q^{1/4}$. For $-4\le s\le l_*$ the point $\zeta_l(s)$ is defined, it lies within $\frac1{50}$ of $-\frac12$ in the chart at $l$, and
\[
b_l\bigl(\zeta_l(s)\bigr)=o(l_1),
\]
uniformly in $s$.
\end{lemma}

\begin{proof}
By \cref{st:fl.coarse} with $\lfloor q/3\rfloor$ in place of $J$ we have $G_c(0)\le C2^{-n\lfloor q/3\rfloor}$, so the points of depth at most $n(l+l_*+1)$ on all external rays are defined. Let $l_1\le j\le l$, $-4\le s\le l_*$ and $d=j+1$. Then $d>l_1=\lceil q^{3/50}\rceil$ and $U=O_\theta(\log^2q)$, so $d/U\to\infty$; also $s=o(d)$ and $d=o(q)$. So \cref{st:an.complex} gives $(y_{j+1}(s)-u_{j+1,1})/e_{j+1,1}=-\frac12+o(1)$, uniformly in $j$ and $s$. By \cref{st:fl.charts}(b) and Rouch\'e's theorem, $y_{j+1}(s)=f(P)$ for a point $P$ at $-\frac12+o(1)$ in the chart at the turn $j+1$ in phase $0$. By \eqref{eq:an.zeta}, $\zeta_j(s)=F(P)$, and by \eqref{eq:fl.4} at the scale $j+1$, where $(j+1)|v|\to0$, the point $F(P)$ is at $-\frac12+o(1)$ in the chart at $j+1$. The charts at $j$ and $j+1$ differ by a translation $O(1/j)$ and a factor $1+O(1/j)$ (\cref{st:fl.charts}(c)), so $\zeta_j(s)$ is at $-\frac12+o(1)$ in the chart at $j$. There $-A_j/j=E(x)+O(j|v|)+o(1)$ with $E(-\frac12)=2$ (\cref{st:fl.coordinates}(a)), so
\[
b_j\bigl(\zeta_j(s)\bigr)=o(j)\qquad(l_1\le j\le l).
\]
In particular these points are those given by \cref{st:fl.coordinates}(c) for their coordinates, which lie in the range of the outgoing transitions of \cref{st:fl.transitions}(b). Since $F(\zeta_j(s))=\zeta_{j-1}(s)$, each transition from $j$ to $j-1$ changes the coordinate by $O(j^{-2})$, and
\[
b_l\bigl(\zeta_l(s)\bigr)=b_{l_1}\bigl(\zeta_{l_1}(s)\bigr)+O\Bigl(\sum_{j>l_1}j^{-2}\Bigr)=o(l_1).\qedhere
\]
\end{proof}
\section{Passages along the ray of the sibling}\label{sec:passages}

At a parameter on the ray of the sibling we sample the critical orbit once in every $q$ turns, in the chart at the turn $J=\lfloor q^{2/5}\rfloor$, as long as these returns are defined; in between it passes near the points $\zeta_j(s)$ at the angles of the sibling. \Cref{sec:chains} rests on two results of this section. \Cref{st:pa.branch} describes each return by a point of the plane of the outgoing function at the root of $H$, and \cref{st:pa.last} gives the incoming coordinate of the critical orbit at the end of each block. \Cref{st:pa.entering,st:pa.avoid,st:pa.outgoing} prepare \cref{st:pa.last}, which needs the outgoing coordinates of \cref{st:an.start} continued over a whole block of $q$ turns. The difficulty is that the points $\zeta_l(s)$ are lifts of $\zeta_0(s)$ by $F^l$, near critical points of $F^l$. We follow the portrait ray at the angle $2^{n-1}\vartheta_0$ down to depths close to $nq$ (\cref{st:pa.entering}) and show that the points $\zeta_0(s)$ stay in disks free of critical values of $F^l$ (\cref{st:pa.avoid}), over which the lifts are univalent (\cref{st:pa.outgoing}).

\subsection{Setting}\label{ssec:pa.setting}
Throughout this section $c$ is a point of the parameter ray of $S$ at the angle $\gamma$. Its depth is $nd$, that is, $G_c(0)=2^{-nd}$, with $d\ge q-4$ (from here on $d$ is this depth in turns, no longer the index of an angle $\gamma_d$), and $c=\psi_H(e^{2\pi i/T})$ with
\[
T=q+\tau,\qquad|\tau|\le q^{1/3},
\]
so that $|v|\le4\pi/q$. This bound on $\tau$ is an assumption on $c$, not a property of the ray known in advance: at the depth $n(q-4)$ it holds by \cref{st:cn.connector}, which gives $\tau=O(U)$ there, and the proof of \cref{st:ch.ray} extends it to all depths at least $n(q-4)$ by a continuity argument that applies the results of this section only at depths where it is already known. The points of depth less than $n(q-4)$ on all external rays are defined at $c$. Besides $l_*<l_1<l$ of \cref{ssec:an.start} we use
\[
J=\lfloor q^{2/5}\rfloor,\qquad\beta_i=A_J\bigl(z_{(iq+J)n}\bigr)\quad(i\ge0),
\]
the latter whenever $z_{(iq+J)n}$ lies within $\frac1{50}$ of $u_J$ in the chart at $J$. Thus $\beta_0=0$.

The critical value $c=z_1$ has the external angle $\gamma$ \cite[Appendix~A]{Mil00} and the height $2^{1-nd}$, and $\gamma$ has period $qn$ under doubling. So $z_{(mq+j)n}$ has the angle $2^{jn-1}\gamma$ and the depth $n(q-j+s)$ if $d=(m+1)q+s$, which gives, with the points $\zeta_j(s)$ of \cref{ssec:an.start},
\begin{equation}\label{eq:pa.period}
z_{(mq+j)n}=\zeta_{q-j}(s)\qquad\bigl(d=(m+1)q+s,\ m\ge0,\ 1\le j\le q\bigr).
\end{equation}
For $m\ge0$ and margins $\rho'$, $\rho$, the \phantomsection\label{gl:block-def}\emph{$m$-th block} is the part of the ray at the depths $nd$ with $d=(m+1)q+s$ and $-\rho'\le s\le q-\rho$; it starts $\rho'$ turns before the multiple $(m+1)q$ and ends $\rho$ turns before the next one. For $m\ge1$ the margins lie in $[q^{3/20},q^{1/4}]$, and the proof of \cref{st:ch.ray} takes $\rho'=\rho_m$, $\rho=\rho_{m+1}$, and $\rho'=4$, $\rho=\rho_1$ for $m=0$. In \crefrange{st:pa.entering}{st:pa.outgoing} we fix $c$ and vary the depth on the dynamical rays, in \cref{st:pa.avoid,st:pa.outgoing} through $s$, whereas in \cref{st:pa.last} we fix $m$ and let $c$ run along the parameter ray with $d=(m+1)q+s$.

Since $A_j(P)=\int_{u_j}^P\omega$, moving the origin from $u_{j+1}$ to $u_j$ adds \phantomsection\label{gl:step-integral}the step integral from $u_j$ to $u_{j+1}$ (\cref{st:fl.step}), as long as the paths stay in a disk without poles of $\omega$.

At the root $r_H=\psi_H(1)$, with its return $F_*=f_{r_H}^n$, let $\phi$ be the incoming coordinate on the basin $D_0$ of $0$ (\cref{st:ro.incoming}), $\Psi$ the outgoing function (\cref{st:ro.outgoing}) and $\Omega_a(r)$ the domains of \cref{st:ro.omega}. For $x\in\C$ with $F_*^J\Psi(x)\in\Omega_J(c_\Omega J)$ put
\[
\Phi_J(x)=\phi\bigl(F_*^J\Psi(x)\bigr)-J .
\]
Thus $x\mapsto\Phi_J(-x)$ is the lifted horn map, normalized by the charts (\cref{sec:root}), and $\Phi_J(x)=G(x)-x$ with the function $G$ of \cref{ssec:ro.ends}, on the smaller domain of $\Phi_J$.

\subsection{Past the critical point}\label{ssec:pa.branch}
One return of the critical orbit to the incoming chart at $J$ takes $q$ turns. In the first $q-2J$ of them the orbit makes a passage from the incoming chart at $J$ to the outgoing chart at $J$, which \cref{st:fl.passage} describes at the parameter itself. In the last $2J$ turns it goes back past the critical point, from the outgoing chart to the incoming chart. Only this part has critical points, and only it is compared with the orbit at the root of $H$: a holomorphic motion carries it to the root (\cref{st:pa.motion}), where $\Psi$ and $\phi$ describe it (\cref{st:pa.branch}).

\needspace{4\baselineskip}
\begin{lemma}\label{st:pa.motion}
There is an absolute $c_8>0$ with the following property for large $p$. Let $K\in\{l,J\}$, let $\mathcal V_K$ be the disk $|v|<c_8/K$, and write points in the chart $z=u_K+e_Kx$ at the parameters $\psi_H(e^v)$, $v\in\mathcal V_K$.
\begin{enumerate}
\item There are holomorphic motions $h_v$ and $H_v$ of the Riemann sphere over $\mathcal V_K$, with $h_0=H_0=\mathrm{id}$, which fix $0$, $1$ and $\infty$, such that $h_v$ follows the points $z_1,\dots,z_{(4K+2)n}$ and $F_v^{2K}\circ H_v=h_v\circ F_0^{2K}$ in the chart.
\item The roots of $f^j=0$, $1\le j\le Kn$, are simple, distinct from one another and from $u_K$ and $u_K+e_K$. They depend holomorphically on $v\in \mathcal V_K$ and extend, with $0$, $1$ and $\infty$, to a holomorphic motion of the sphere over $\mathcal V_K$ that fixes $0$, $1$ and $\infty$.
\item For every $A>0$ there is $D_A$ with $|g_v(x)-x|\le D_AK|v|$ and $|g_v^{-1}(x)-x|\le D_AK|v|$ for each of these motions $g_v$, for $|x|\le A$ and $|v|\le c_8/(2K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $c_8\le\pi/6$. Then $|(4K+2)v|<\pi$ on $\mathcal V_K$, and by \cref{st:fl.coarse} the points $z_0,\dots,z_{(4K+2)n}$ are distinct. In particular $e_K\ne0$, and $0$ and $1$ in the chart are the points $z_{Kn}$ and $z_{Kn+h}$.

(a) The points $z_1,\dots,z_{(4K+2)n}$, written in the chart, and $\infty$ form a holomorphic motion of a finite set over the disk $\mathcal V_K$, which contains $0$ and $1$. It extends to a holomorphic motion $h_v$ of the sphere \cite{Slo91}. Let $m'=2Kn$ and $\Pi_v(x)=(f_v^{m'}(u_K+e_Kx)-u_K)/e_K$, a polynomial in $x$ whose coefficients are holomorphic in $v$ and whose leading coefficient does not vanish. Its critical points are the roots of $f^j=0$, $0\le j<m'$, and its critical values are $z_1,\dots,z_{m'}$. A root of $f^j=0$ is simple and is not a root of $f^{j'}=0$ for $j'\ne j$, $j'<m'$, since otherwise $z_{|j-j'|}=0$ or $z_{j-j''}=0$ for some $j''<j$; so it is a critical point of local degree exactly two, and it is the only kind of point over $z_{m'-j}$ at which $\Pi_v$ is not locally injective. Hence the number of preimages of each marked point, counted with and without multiplicity, does not depend on $v$. Every point $x$ at $v=0$ can therefore be continued as the preimage of $h_v(\Pi_0(x))$: near a simple preimage by the implicit function theorem, near a critical point as the simple root of $f^j=0$. No preimage escapes to $\infty$ along a compact path, since the leading coefficient does not vanish. As $\mathcal V_K$ is simply connected, the monodromy theorem gives a holomorphic motion $H_v$ with $\Pi_v\circ H_v=h_v\circ \Pi_0$. The points $0$ and $1$ are continued as $z_{Kn}$ and $z_{Kn+h}$, which are preimages of the marked points $z_{3Kn}$ and $z_{3Kn+h}$, and they are not critical; so $H_v$ fixes $0$ and $1$, and both motions fix $\infty$.

(b) The roots of $f^j=0$, $1\le j\le Kn$, are simple, and two of them, or one of them and $z_{Kn}$ or $z_{Kn+h}$, cannot coincide, since otherwise some $z_i$ with $0<i\le(2K+1)n$ would vanish. So they move holomorphically without collisions, and with $0$, $1$, $\infty$ they extend to a holomorphic motion of the sphere \cite{Slo91}.

(c) Let $g_v$ be one of these motions and $x\in\C\setminus\{0,1\}$. The map $v\mapsto g_v(x)$ takes $\mathcal V_K$ into $\C\setminus\{0,1\}$, so by the Schwarz--Pick lemma $g_v(x)$ has distance at most $\log3$ from $x$ in the hyperbolic metric of $\C\setminus\{0,1\}$ when $|v|\le c_8/(2K)$. A neighborhood of bounded radius of a bounded set in this metric is bounded, so $g_v(x)$ stays in a disk $|x|\le A'$ with $A'$ depending only on $A$; at $x=0$ and $x=1$ there is nothing to prove. The displacement $v\mapsto g_v(x)-x$ is holomorphic on $|v|<c_8/(2K)$, bounded there by $A+A'$, and vanishes at $0$, so the Schwarz lemma gives $|g_v(x)-x|\le D_AK|v|$. For the inverse let $y=g_v^{-1}(x)$; it lies within hyperbolic distance $\log3$ of $x$, hence in a disk whose radius depends only on $A$, and $|x-y|=|g_v(y)-y|$ is bounded as before.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{st:pa.branch}
There is an absolute constant $B\ge1$ with the following property for large $p$. Let $m\ge1$, and suppose that $\beta_0,\dots,\beta_m$ are defined at $c$, with $|\beta_i|\le q^{1/3}$. Then for $1\le i\le m$ there are points $x_i\in\C$ with $F_*^J\Psi(x_i)\in\Omega_J(c_\Omega J)$ and
\begin{equation}\label{eq:pa.9}
|x_i-\tau+\beta_{i-1}|\le B,\qquad|\Phi_J(x_i)-\beta_i|\le B .
\end{equation}
On every interval of the ray on which these hypotheses hold the points $x_i$ can be chosen to depend continuously on $c$.
\end{lemma}

\begin{proof}
Let $1\le i\le m$ and $P=z_{((i-1)q+J)n}$, the point with $A_J(P)=\beta_{i-1}$. Since $|\tau|,|\beta_{i-1}|\le q^{1/3}$ and $q^{1/3}=o(J)$, \cref{st:fl.passage}(a) applies with both indices equal to $J$ and gives, for the exit point $Q=F^{q-2J}(P)=z_{(iq-J)n}$,
\[
b_J(Q)=\tau-\beta_{i-1}+O(1/J).
\]
The entry point $F^{2J}(Q)=z_{(iq+J)n}$ has $A_J=\beta_i$. Both points lie in the chart at $J$, within $\frac1{200}$ of $-\frac12$ and of $0$ respectively. Let $h_v$, $H_v$ be the motions of \cref{st:pa.motion} for $K=J$. Since $|v|\le4\pi/q\le c_8/(2J)$ for large $p$, the points $Q_0=H_v^{-1}(Q)$ and $P_0=h_v^{-1}(z_{(iq+J)n})$ at the root satisfy $F_*^{2J}(Q_0)=P_0$, and they differ from $Q$ and $z_{(iq+J)n}$ by $O(J|v|)=O(J/q)$ in the chart. The coordinates have $x$-derivatives $O(J)$ and $v$-derivatives $O(J^2)$ at fixed $x$ (\cref{st:fl.coordinates}(b),(d)). So at the root
\[
b_J(Q_0)=\tau-\beta_{i-1}+O(1/J)+O(J^2/q),\qquad A_J(P_0)=\beta_i+O(J^2/q),
\]
and $J^2/q\le q^{-1/5}$. The map $y\mapsto b_J(\Psi(J+y))$ is $y+O(1/J)$ on $|y|<c_7'J$, with derivative $1+O(J^{-2})$, where $c_7'$ is the constant of \cref{st:ro.outgoing}, by (a) there. By Rouch\'e's theorem it takes the value $b_J(Q_0)$ at exactly one point $x_i$ with $|x_i|<c_7'J/2$, and $x_i=\tau-\beta_{i-1}+O(1)$. Since $b_J$ is univalent near $-\frac12$, we get $\Psi(J+x_i)=Q_0$, and by the equation $F_*\circ\Psi(y+1)=\Psi(y)$ of \cref{st:ro.outgoing}(b)
\[
P_0=F_*^{2J}\Psi(J+x_i)=F_*^J\Psi(x_i).
\]
The point $P_0$ lies within $o(1)$ of $u_J$ in the chart, so \eqref{eq:ro.8} gives
\[
\phi(P_0)=J+A_J(P_0)+O(1/J)=J+\beta_i+o(1).
\]
The preimage under $A_J$ of the segment from $0$ to $A_J(P_0)$ is a path from $u_J$ to $P_0$ within $o(1)$ of $u_J$ in the chart, on which $|\phi-J|<c_\Omega J$, by the same estimate. So $P_0$ lies in the component $\Omega_J(c_\Omega J)$ of $\phi^{-1}(D(J,c_\Omega J))$ that contains $u_J$, and $\Phi_J(x_i)=\beta_i+o(1)$. This proves \eqref{eq:pa.9}.

The motions are jointly continuous in $v$ and in the point, so $Q_0$ depends continuously on $c$ along the ray, and so does $x_i$, as the only solution in $|x_i|<c_7'J/2$.
\end{proof}

The errors in \eqref{eq:pa.9} do not depend on $i$ or $m$: each return is described by its own passage, and nothing is carried from one return to the next.

\subsection{The portrait ray at depths close to \texorpdfstring{$nq$}{nq}}\label{ssec:pa.entering}
Let $w(s)=\rho^+(s)$ be the point of depth $ns$ on the external ray of angle $2^{n-1}\vartheta_0$, the portrait ray $\rho^+$ (\cref{ssec:ra.complex}, \cref{st:ra.side}). We locate the point of depth $n(q-y+r)$ of this ray in the incoming chart at the turn $y$ by following the inverse branch selected at $r=0$. \Cref{st:pa.avoid} uses it at the depths $ns$ close to $nq$, where the points $\zeta_0(s)$ lie near $-w(s)$, and \cref{st:pa.last} for the last entry of a block when $s\le-4$.

\needspace{4\baselineskip}
\begin{lemma}\label{st:pa.entering}
There is an absolute $\varepsilon>0$ such that, for every $\eta\in(0,c'_\omega/10]$, the following holds for large $p$. Let $q^{3/20}\le\rho\le q^{1/4}$ and $|\tau|\le\eta\rho$. Then for all integers $y$ with $\rho/2\le y\le\varepsilon q$ and all real $r\in[0,1]$ the point $w(q-y+r)$ lies within $\frac1{200}$ of $u_y$ in the chart at $y$, and
\begin{equation}\label{eq:pa.10}
A_y\bigl(w(q-y+r)\bigr)=\tau+O(l_*).
\end{equation}
\end{lemma}

\begin{proof}
The depth $n(q-y+r)$ is at most $n(q-\rho/2+1)<n(q-4)$, so these points are defined. Let $c_7$ be the constant of the passage (\cref{st:fl.passage}), and let $\varepsilon\le\min(c_7,\frac1{1000})$ be so small that $2\pi\varepsilon(1+o(1))\le c_\omega$, so that \cref{st:fl.coordinates,st:fl.transitions} apply at all turns $l_*\le j\le\varepsilon q$, and small enough for the estimates below; let $y_\varepsilon=\lfloor\varepsilon q\rfloor$.

\emph{The outgoing side.} For $l_*\le j\le y_\varepsilon$ and $0\le r\le1$, \eqref{eq:ra.7} at the scale $j$, with time ratio $(j+r)/j\to1$ and $|jv|\le2\pi\varepsilon(1+o(1))$, puts $w(j+r)$ at $-\frac12+jv/(2\pi i)+o(1)$ in the chart at $j$; the logarithm in this formula is $-jv+o(1)$ there. These positions are within $\frac1{200}$ of $-\frac12$, and the outgoing coordinates are at most $C\varepsilon j+o(j)<c'_\omega j/2$, by \cref{st:fl.coordinates}(a), since $E(-\frac12+x)=2+O(|x|)$. At $j=l_*$ they are $o(l_*)$, as $l_*|v|\to0$. Since $F(w(j+r))=w(j-1+r)$, the outgoing transitions of \cref{st:fl.transitions}(b) from $j$ down to $l_*$ give
\begin{equation}\label{eq:pa.out}
b_j\bigl(w(j+r)\bigr)=O(l_*)\qquad(l_*\le j\le y_\varepsilon,\ 0\le r\le1).
\end{equation}

\emph{The entering side at $y_\varepsilon$.} Apply \eqref{eq:ra.7} at the scale $y_\varepsilon$ to $w(q-y_\varepsilon+r)$, with time ratio $t'=(q-y_\varepsilon+r)/y_\varepsilon\to(1-\varepsilon)/\varepsilon$ and $a=y_\varepsilon v\to2\pi i\varepsilon$, so that $|a|t'\to2\pi(1-\varepsilon)$. Along the segment $a=i\varepsilon\sigma$, $0\le\sigma\le2\pi$, with $t'=(1-\varepsilon)/\varepsilon$, the quotient in the logarithm is
\[
\frac{e^{-i(1-\varepsilon)\sigma}-1}{1-e^{i\varepsilon\sigma}}=e^{-i\sigma/2}\,\frac{\sin((1-\varepsilon)\sigma/2)}{\sin(\varepsilon\sigma/2)} .
\]
The ratio of sines is positive for $0<\sigma\le2\pi$ and equals $1$ at $\sigma=2\pi$, so the logarithm, real at $\sigma=0$, ends at $-\pi i$. Hence $w(q-y_\varepsilon+r)$ is at $o(1)$ in the chart at $y_\varepsilon$, and $A_{y_\varepsilon}(w(q-y_\varepsilon+r))=o(y_\varepsilon)$ by the upper Lipschitz bound in \cref{st:fl.coordinates}(b). The point $F^{q-2y_\varepsilon}(w(q-y_\varepsilon+r))$ is $w(y_\varepsilon+r)$. \Cref{st:fl.passage}(a) with both indices equal to $y_\varepsilon$ and \eqref{eq:pa.out} at $j=y_\varepsilon$ give
\[
O(l_*)=b_{y_\varepsilon}\bigl(w(y_\varepsilon+r)\bigr)=\tau-A_{y_\varepsilon}\bigl(w(q-y_\varepsilon+r)\bigr)+O(1/y_\varepsilon),
\]
which is \eqref{eq:pa.10} at $y=y_\varepsilon$.

\emph{Descent.} Suppose the lemma holds at some $y$ with $\rho/2<y\le y_\varepsilon$, for all $r\in[0,1]$. Since $|\tau|\le\eta\rho\le2\eta y\le c'_\omega y/5$ and $l_*=o(\rho)$, the value $A_y(w(q-y+r))$ lies in the disk $|\beta|<c'_\omega(y-1)/4$, and the point $w(q-y+r)$ lies within $\frac1{200}$ of $u_y$ in the chart at $y$, by the induction. By \cref{st:fl.transitions}(a),(c) and the uniqueness in \cref{st:fl.coordinates}(c), it has exactly one preimage $P_r$ under $F$ that lies within $\frac1{200}$ of $u_{y-1}$ in the chart at $y-1$ and has $|A_{y-1}(P_r)|<c'_\omega(y-1)/2$, and
\[
A_{y-1}(P_r)=A_y\bigl(w(q-y+r)\bigr)+O(y^{-2}).
\]
The point $w(q-y+1+r)$ is a preimage of $w(q-y+r)$. At $r=0$ it is the point $w(q-y+1)$, which is $w(q-y+r)$ with $r=1$, so the induction hypothesis \eqref{eq:pa.10} at $y$ gives $A_y(w(q-y+1))=\tau+O(l_*)$, and moving the origin from $u_y$ back to $u_{y-1}$ adds a step integral:
\[
A_{y-1}\bigl(w(q-y+1)\bigr)=\tau+1+O(l_*)+O(y^{-2}).
\]
So $w(q-y+1)=P_0$. The set of $r\in[0,1]$ with $w(q-y+1+r)=P_r$ is closed, and it is open by the same uniqueness, since both points move continuously with $r$ and $A_{y-1}(P_r)$ stays inside the disk $|\beta|<c'_\omega(y-1)/2$. So it is all of $[0,1]$, and
\[
A_{y-1}\bigl(w(q-(y-1)+r)\bigr)=A_y\bigl(w(q-y+r)\bigr)+O(y^{-2}).
\]
The unit added at $r=0$ only selects the preimage. Summing the errors from $y_\varepsilon$ down to $y$ adds $O(1/\rho)$ in all, which proves \eqref{eq:pa.10} for every $y$ with $\rho/2\le y\le y_\varepsilon$.
\end{proof}

\subsection{Disks without critical values}\label{ssec:pa.avoid}
The point $\zeta_0(s)$ is close to $-w(s)$, and the critical values of $F^l$ stay away from $-w(s)$ on the scale of the unit of the chart that contains $w(s)$. For $l_*\le s\le q$ let
\[
m_s=\lfloor s\rfloor\quad\text{if }s\le s_*,\qquad m_s=\lceil q-s\rceil\quad\text{if }s>s_*,\qquad s_*=(1-\varepsilon/2)q,
\]
with the $\varepsilon$ of \cref{st:pa.entering}. \phantomsection\label{gl:turn-s}We locate $w(s)$ in the chart at the turn $m_s$.

\needspace{4\baselineskip}
\begin{lemma}\label{st:pa.avoid}
There are absolute constants $\eta\in(0,c'_\omega/10]$, $c_D>0$ and $C_D$ with the following property for large $p$. Let $q^{3/20}\le\rho\le q^{1/4}$ and $|\tau|\le\eta\rho$. Then $F'(\zeta_0(s))=-1+o(1)$ for $l_*\le s\le q-\rho$, and $[l_*,q-\rho]$ is the union of at most $C_D\log(2q)$ closed intervals $I$, each with a disk $D_I$ of radius $c_D|e_{m_{s_I}}|$ about $-w(s_I)$, where $s_I$ is the left end of $I$, such that $D_I$ contains no critical value of $F^l$ and $\zeta_0(s)$ lies in the concentric disk of half the radius for every $s\in I$.
\end{lemma}

\begin{proof}
\emph{The position of $w(s)$.} For $l_*\le s\le s_*$, \eqref{eq:ra.7} at the scale $m_s$, with time ratio $s/m_s\to1$ and $|sv|\le2\pi(1-\varepsilon/2)+o(1)$, puts $w(s)$ at $-\frac12+m_sv/(2\pi i)+o(1)$ in the chart at $m_s$. For $s_*<s\le q-\rho$ we have $\rho\le m_s\le\varepsilon q$, and $w(s)=w(q-m_s+r)$ with $r=s-q+m_s\in[0,1)$; so \eqref{eq:pa.10} and the lower Lipschitz bound in \cref{st:fl.coordinates}(b) put $w(s)$ at $O(\eta)+o(1)$ in the chart at $m_s$, since $|\tau|\le\eta\rho\le\eta m_s$ and $l_*=o(m_s)$.

\emph{The point $\zeta_0(s)$.} By \cref{st:st.angles}(d), the angle $2^{qn-1}\gamma$ of $\zeta_0(s)$ differs from the antipode of $2^{n-1}\vartheta_0$ by $(\gamma-\vartheta_0)/2<2^{-n(q-1)}$. The B\"ottcher coordinate is odd, since $f_c$ is even and the coordinate is tangent to the identity at $\infty$; so $-\zeta_0(s)$ is the point of depth $ns$ at an angle within $2^{-n(q-1)}$ of that of $w(s)$. In the logarithm of the B\"ottcher coordinate, the disk of radius half the height $2^{-ns}$ about the coordinate of $w(s)$ lies above the critical height $2^{-nd}$, since $d\ge q-4>s+1$, and the inverse coordinate is univalent on it. Fix $c_{u}\in(0,\varepsilon/4)$. The image of this disk omits $u_{\lfloor c_{u}m_s\rfloor}$, whose height $2^{-n(d-\lfloor c_{u}m_s\rfloor)}$ is less than $2^{-n(s+1)}$, because $d-\lfloor c_{u}m_s\rfloor>s+1$ in both ranges of $s$. By \eqref{eq:fl.5} this point is at a bounded position in the chart at $m_s$, since the ratio of the indices tends to $c_{u}$ and $m_s|v|\le2\pi-\varepsilon$; so its distance from $w(s)$ is $O(|e_{m_s}|)$. Koebe's quarter theorem bounds the derivative of the inverse coordinate at the center by $O(|e_{m_s}|2^{ns})$, and the distortion theorem gives
\begin{equation}\label{eq:pa.antipode}
|\zeta_0(s)+w(s)|\le C2^{-n(\rho-1)}|e_{m_s}| .
\end{equation}
Since $F$ is even, $F'$ is odd, and \eqref{eq:fl.4} in the chart at $m_s$ gives $F'(-\zeta_0(s))=1+O(1/m_s)$. So $F'(\zeta_0(s))=-1+o(1)$.

\emph{The critical values.} We show that there are $c_D>0$ and $\eta_0>0$ such that for $\eta\le\eta_0$ and large $p$ the disk of radius $2c_D|e_{m_s}|$ about $-w(s)$ contains no critical value of $F^l$, for every $s\in[l_*,q-\rho]$. Otherwise there are records $p\to\infty$, numbers $\eta\to0$, depths $s$ and critical values $P=z_{jn+i}$, $0\le i<n$, $1\le jn+i\le ln$, with $|P+w(s)|=o(|e_{m_s}|)$. As for $\zeta_0(s)$, $F'(P)\to-1$. If $j\to\infty$ along a subsequence, then \eqref{eq:fl.4} at the turn $j$ and phase $i$, at the origin of that chart, gives $F'(P)\to1$, since $j|v|\le l|v|\to0$. So we may assume that $j$ is constant and $s/q\to\chi\in[0,1]$.

Since $F$ is even, $F(P)$ and $F(w(s))=w(s-1)$ are $o(|e_{m_s}|)$ apart. In the chart at $m_s$ the map $F$ has derivative $1+O(1/m_s)$ and second derivative $O(1/m_s)$ on compact sets, by \eqref{eq:fl.4}. So as long as the orbit $w(s-\nu)$ stays in a fixed compact part of this chart, the points $F^{\nu}(P)$ and $w(s-\nu)$ stay $o(|e_{m_s}|)$ apart for $1\le\nu\le Cm_s$, since each step multiplies their distance by at most $1+C'/m_s$ and $(1+C'/m_s)^{Cm_s}=O(1)$, and the derivatives of $F$ at them differ by $o(1/m_s)$. The comparison starts at $\nu=1$: at $\nu=0$ the derivatives tend to $-1$ and $1$, and only after one step does the evenness of $F$ bring the two points together. We compare them after $1+\nu_1$ steps. At a point at position $x$ in a chart at a turn $j_2$ with $j_2|v|$ bounded away from $2\pi$, \eqref{eq:fl.4} gives
\begin{equation}\label{eq:pa.derivative}
j_2\bigl(F'-1\bigr)=\frac{j_2v}{1-e^{j_2v}}\,e^{2\pi ix}+o(1),
\end{equation}
and the point $F^{1+\nu_1}(P)=z_{(j+1+\nu_1)n+i}$ is the origin of the chart at the turn $j_2=j+1+\nu_1$ in phase $i$. In the chart at $m_s$ we use $\varpi=e^{-2\pi ix}$, as in \cref{ssec:ro.setting}; when $m_sv\to0$ the limiting flow of \eqref{eq:fl.4} is $d\varpi/dt=1$, with time measured in units of $m_s$ turns.
\begin{itemize}
\item If $\chi=0$, then $m_s=\lfloor s\rfloor$, $m_sv\to0$, and $\varpi\to-1$ at $w(s-1)$. Take $\nu_1=\lfloor m_s/4\rfloor$. Along the orbit $\varpi$ follows the segment from $-1$ to $-\frac34$, which avoids $0$, so the orbit stays in a compact part of the chart, and $m_s(F'-1)\to\frac43$ at $w(s-1-\nu_1)$. At the critical orbit $j_2/m_s\to\frac14$, and $m_s(F'-1)\to-4$.
\item If $\chi=1$, then $m_s=\lceil q-s\rceil$, $m_sv\to0$, and $\varpi\to1$, since $\eta\to0$. Take $\nu_1=m_s$. Now $\varpi$ follows the segment from $1$ to $2$, and the limits are $-\frac12$ and $-1$.
\item If $0<\chi<1$, then $m_s/q$ is bounded below. Take $\nu_1=\lfloor\varepsilon'q\rfloor$ with $0<\varepsilon'<\chi$ so small that $\nu_1+1$ steps of size $O(1/m_s)$ keep the orbit in a slightly larger compact part of the chart. The point $w(s-1-\nu_1)$ lies, by \eqref{eq:ra.7} at the scale $j_3=\lfloor s\rfloor-1-\nu_1$, at $-\frac12+j_3v/(2\pi i)+o(1)$ in the chart at $j_3$, and $j_3/q\to\chi-\varepsilon'$, $j_2/q\to\varepsilon'$. So $q(F'-1)$ tends to
\[
\frac{2\pi i}{1-e^{-2\pi i(\chi-\varepsilon')}}\qquad\text{and}\qquad\frac{2\pi i}{1-e^{2\pi i\varepsilon'}}
\]
at the two points. These are equal only if $e^{-2\pi i\chi}=1$.
\end{itemize}
In each case the derivatives at the two points differ by $o(1/m_s)$, while the limits of the scaled differences $m_s(F'-1)$, or $q(F'-1)$ in the last case, are different. This contradiction gives $c_D$ and $\eta_0$.

\emph{The intervals.} Fix $\delta'\in(0,1]$. Cut $[l_*,q-\rho]$ at $s_*$, divide $[l_*,s_*]$ by the points $l_*(1+\delta')^\nu$ and $[s_*,q-\rho]$ by the points $q-(q-s_*)(1+\delta')^{-\nu}$, and keep the points that lie in the respective intervals. This gives at most $C_{\delta'}\log(2q)$ intervals $I$. For such an interval put $m=m_{s_I}$; the disk $D_I$ has the radius $c_D|e_m|$, and by the choice of $c_D$ the disk of radius $2c_D|e_m|$ about $-w(s_I)$ contains no critical value of $F^l$.

Let first $I\subset[l_*,s_*]$, or let $s_I=s_*$. Then $m=\lfloor s_I\rfloor$. In the second case $s-s_*\le(q-s_*)\delta'/(1+\delta')\le\varepsilon q/4$ for $s\in I$, so $s\le(1-\varepsilon/4)q$. In both cases $s/m\in[1,1+C\delta'+o(1)]$ and $|sv|\le2\pi(1-\varepsilon/4)+o(1)$ on $I$. So \eqref{eq:ra.7} at the fixed scale $m$ is smooth in the time ratio $s/m$, with a margin that depends only on $\varepsilon$, and the position of $w(s)$ in the chart at $m$ varies by $O(\delta')+o(1)$ on $I$. The proof of \eqref{eq:pa.antipode} also applies on $I$ with $m$ in place of $m_s$: the point $u_{\lfloor c_{u}m\rfloor}$ is at a bounded position in the chart at $m$, by \eqref{eq:fl.5}, and its height is less than $2^{-n(s+1)}$, since $d-\lfloor c_{u}m\rfloor>s+1$, as $c_{u}<\varepsilon/4$. So $|\zeta_0(s)+w(s)|\le C2^{-n(\rho-1)}|e_m|$ on $I$.

Let now $s_I>s_*$. Then $m_s=\lceil q-s\rceil$ for $s\in I$, and $m_s/m=1+O(\delta')+o(1)$. By \eqref{eq:fl.5} the origins $u_{m_s}$ are at $O(\delta')+o(1)$ in the chart at $m$, and the units $e_{m_s}$ and $e_m$ have ratio $1+O(\delta')+o(1)$, as consecutive charts differ by factors $1+O(1/m)$ (\cref{st:fl.charts}(c)). Since $w(s)$ is at $O(\eta)+o(1)$ in the chart at $m_s$, its position in the chart at $m$ varies by $O(\delta'+\eta)+o(1)$ on $I$, and \eqref{eq:pa.antipode} gives $|\zeta_0(s)+w(s)|\le C2^{-n(\rho-1)}|e_m|$.

In all cases $|\zeta_0(s)+w(s_I)|\le(C(\delta'+\eta)+o(1))|e_m|$ for $s\in I$. Choose $\delta'$ with $C\delta'<c_D/4$, then $\eta\le\eta_0$ with $C\eta<c_D/4$ and $\eta\le c'_\omega/10$, and let $C_D=C_{\delta'}$. For large $p$ the point $\zeta_0(s)$ then lies in the disk of radius $c_D|e_m|/2$ about $-w(s_I)$ for every $s\in I$, and $D_I$ contains no critical value of $F^l$.
\end{proof}

From now on $\eta$ is the constant of \cref{st:pa.avoid}.

\subsection{The outgoing coordinate of the points at the angles}\label{ssec:pa.outgoing}
The point $\zeta_l(s)$ is the lift of $\zeta_0(s)$ by $F^l$. Over each disk of \cref{st:pa.avoid} the lift is univalent, and its size is controlled by the distance to the critical points of $F^l$; the zero of $\Psi$ gives critical points within $O(1)$ of the negative integers in the outgoing coordinate. The outgoing coordinate itself points in that direction once it is not small, since $F'(\zeta_0(s))$ is close to $-1$. So on each of the at most $C_D\log(2q)$ disks it grows at most by the factor $1+C\delta$ and a term $O(l_*)$, and it stays $o(l)$.

\needspace{4\baselineskip}
\begin{lemma}\label{st:pa.outgoing}
For large $p$, if $q^{3/20}\le\rho\le q^{1/4}$ and $|\tau|\le\eta\rho$, then $\zeta_l(s)$ lies within $\frac1{50}$ of $-\frac12$ in the chart at $l$ and
\begin{equation}\label{eq:pa.11}
\bigl|b_l\bigl(\zeta_l(s)\bigr)\bigr|=o(l)\qquad(-4\le s\le q-\rho).
\end{equation}
\end{lemma}

\begin{proof}
For $-4\le s\le l_*$ this is \cref{st:an.start}, which gives $o(l_1)$. Let $s\ge l_*$, and write $b=b_l(\zeta_l(s))$ while $\zeta_l(s)$ is in the outgoing chart at $l$.

\emph{Direction.} For every $\delta>0$ there is $c_{\delta}>0$ such that $|b/|b|+1|<\delta$ whenever $l_*\le|b|\le c_{\delta}l$, for large $p$. If not, there are records $p\to\infty$ and depths $s$ with $|b|\ge l_*$, $|b|/l\to0$ and $b/|b|\to\upsilon$, where $|\upsilon|=1$ and $\upsilon\ne-1$. Fix a large $\Lambda$ and let $j_1=\lceil\Lambda|b|\rceil<l$. The outgoing transitions from $l$ down to $j_1$ change the coordinate by $O(1/j_1)$ in all, and $|b|+O(1/j_1)<c'_\omega j_1/2$ if $\Lambda>4/c'_\omega$; so they apply (\cref{st:fl.transitions}(b)), and $b_{j_1}(\zeta_{j_1}(s))=b+O(1/j_1)$. In the chart at $j_1$, where $j_1|v|\to0$, we have $-A_{j_1}/j_1=2+b_{j_1}/j_1\to2+\upsilon/\Lambda$ and $-A_{j_1}/j_1=E(x)+o(1)=1-\varpi+o(1)$, so $\varpi\to-1-\upsilon/\Lambda$ at $\zeta_{j_1}(s)$. Over $j_1$ turns the limiting flow of \eqref{eq:fl.4} moves $\varpi$ along the segment from $-1-\upsilon/\Lambda$ to $-\upsilon/\Lambda$, which avoids $0$ because $\upsilon\ne-1$. So the orbit stays in a compact part of the chart, by \cref{st:fl.compare}, and $\zeta_0(s)=F^{j_1}(\zeta_{j_1}(s))$ is at a bounded position there. Then $F'(\zeta_0(s))\to1$ by \eqref{eq:fl.4}, contrary to \cref{st:pa.avoid}.

\emph{Critical points.} Decreasing $c_{\delta}$, we may assume $4c_{\delta}<c_7'$. Let $\tau_*$ be the zero of $\Psi$ of \cref{st:ro.zero}, with $|\tau_*|\le C$. For integers $1\le i\le2c_{\delta}l+2$ the point $\Psi(l+\tau_*-i)$ at the root satisfies $F_*^{l-i}\Psi(l+\tau_*-i)=\Psi(\tau_*)=0$, with $l-i\ge1$, so it is a critical point of $F_*^l$, and its outgoing coordinate is $\tau_*-i+O(1/l)$. By \cref{st:pa.motion}(b) with $K=l$ these roots of $f^{(l-i)n}=0$ move to roots at the parameter $c$, still critical points of $F^l$, and their coordinates change by $O(l^2/q)$. So at $c$ there are critical points $\mathfrak c_i$ of $F^l$ with $b_l(\mathfrak c_i)=-i+O(1)$. If $l_*\le|b|\le c_{\delta}l$, let $i$ be the integer nearest to $|b|$; then $|b-b_l(\mathfrak c_i)|\le\delta|b|+O(1)$. If $|b|<l_*$, let $i=1$. In both cases the lower Lipschitz bound for $b_l$ in \cref{st:fl.coordinates}(b) gives
\begin{equation}\label{eq:pa.crit}
\dist\bigl(\zeta_l(s),\mathfrak c_i\bigr)\le C(l_*+\delta|b|)|e_l|/l,
\end{equation}
with $C$ independent of $\delta$ and $c_{\delta}$.

\emph{One interval.} Let $I$ be an interval of \cref{st:pa.avoid}, with the disk $D_I$ of radius $R_I$, and let $\Upsilon_I$ be the branch of $F^{-l}$ on $D_I$ that takes $\zeta_0(s_I)$ to $\zeta_l(s_I)$. It exists and is univalent, since $D_I$ contains no critical value of $F^l$, and $\zeta_l(s)=\Upsilon_I(\zeta_0(s))$ for $s\in I$ by the uniqueness of lifts. The image $\Upsilon_I(D_I)$ contains no critical point of $F^l$. Koebe's quarter theorem on the disk of radius $R_I/2$ about $\zeta_0(s_I)$ gives $R_I|\Upsilon_I'(\zeta_0(s_I))|\le8\dist(\zeta_l(s_I),\mathfrak c_i)$, and the distortion theorem bounds the diameter of the image of the disk of radius $R_I/2$ about $-w(s_I)$, which contains the points $\zeta_0(s)$, $s\in I$, by $CR_I|\Upsilon_I'(\zeta_0(s_I))|$. So if the coordinate $b_I=|b_l(\zeta_l(s_I))|$ is at most $c_{\delta}l/2$, then by \eqref{eq:pa.crit} the points $\zeta_l(s)$, $s\in I$, stay within $C(l_*+\delta b_I)/l$ of $\zeta_l(s_I)$ in the chart at $l$. For small $c_{\delta}$ and large $p$ this keeps them within $\frac1{50}$ of $-\frac12$, and the upper Lipschitz bound in \cref{st:fl.coordinates}(b) gives
\begin{equation}\label{eq:pa.growth}
\bigl|b_l\bigl(\zeta_l(s)\bigr)\bigr|\le(1+C_{\Upsilon}\delta)b_I+C_{\Upsilon}l_*\qquad(s\in I),
\end{equation}
with \phantomsection\label{gl:C6b}$C_{\Upsilon}$ independent of $\delta$ and $c_{\delta}$.

\emph{All intervals.} With $C_D$ fixed by \cref{st:pa.avoid}, choose $\delta$ with $C_D\log(1+C_{\Upsilon}\delta)<\frac1{100}$, then $c_{\delta}$ for this $\delta$, then $p$ large. At $s=l_*$ the coordinate is at most $l_1$. Along the at most $C_D\log(2q)$ intervals, \eqref{eq:pa.growth} bounds the coordinate by
\[
(1+C_{\Upsilon}\delta)^{C_D\log(2q)}\bigl(l_1+C_DC_{\Upsilon}l_*\log(2q)\bigr)\le C(2q)^{1/100}\bigl(q^{3/50}+q^{1/25}\log(2q)\bigr)=o(l),
\]
since $\frac1{100}+\frac3{50}<\frac1{10}$. In particular it stays below $c_{\delta}l/2$, so the hypothesis of this bound holds at the start of every interval. This proves \eqref{eq:pa.11}.
\end{proof}

\subsection{The last entry of a block}\label{ssec:pa.last}
At the depth $d=(m+1)q+s$ the critical orbit enters the chart at $J$ for the last time in the block at $z_{(mq+J)n}=\zeta_{q-J}(s)$, by \eqref{eq:pa.period}. For $s\le-4$ this point lies close to a point of the portrait ray, and \eqref{eq:pa.10}, moved to the chart at $J$ by step integrals, gives its coordinate. For $s\ge-4$ it is the preimage of $\zeta_l(s)$ under $F^{q-J-l}$ given by the inverse passage of \cref{st:fl.passage}(b), and \eqref{eq:pa.11} gives its coordinate; that the critical orbit takes this preimage follows by an open and closed argument in $s$, from $s=-4$.

\needspace{4\baselineskip}
\begin{lemma}\label{st:pa.last}
There is an absolute constant $C_{\beta}$ with the following property for large $p$. Let $m\ge1$ and $q^{3/20}\le\rho'\le\rho\le q^{1/4}$, and let $c$ run through the points of the ray of depth $nd$, $d=(m+1)q+s$, for $s$ in an interval $[-\rho',s_1]$ with $s_1\le q-\rho$, on which $|\tau|\le\eta\rho$. Then $\beta_m$ is defined and
\begin{equation}\label{eq:pa.12}
\beta_m-\tau=
\begin{cases}
\lceil-s\rceil+O(l_*+1),&-\rho'\le s\le\min(s_1,-4),\\
o(l),&-4\le s\le s_1 .
\end{cases}
\end{equation}
In particular $|\beta_m-\tau|\le C_{\beta}\rho'$ and $|\operatorname{Im}(\beta_m-\tau)|\le l$.
\end{lemma}

\begin{proof}
\emph{The first range.} Let $-\rho'\le s\le\min(s_1,-4)$ and $P=z_{(mq+J)n}=\zeta_{q-J}(s)$. Put $y=J+\lceil-s\rceil$ and $r=s+\lceil-s\rceil\in[0,1)$, so that $q-y+r=q-J+s$ and $\rho/2\le y\le\varepsilon q$. By \eqref{eq:pa.10}, $A_y(w(q-J+s))=\tau+O(l_*)=o(J)$, so $w(q-J+s)$ is at $o(1)$ from $u_y$ in the chart at $y$. As $y/J\to1$ and $y|v|\to0$, \eqref{eq:fl.5} puts all origins $u_j$, $J\le j\le y$, at $o(1)$ in the chart at $J$, and the units have ratios $1+o(1)$. In this pole-free neighborhood the coordinates at $J$ and at $y$ of the point $w(q-J+s)$ differ by the step integrals from $u_J$ to $u_y$:
\[
A_J\bigl(w(q-J+s)\bigr)-A_y\bigl(w(q-J+s)\bigr)=\sum_{j=J}^{y-1}\int_{u_j}^{u_{j+1}}\omega=\lceil-s\rceil+O(\rho'/J^2).
\]
The leading term is real.

The angle of $P$ is $2^{Jn-1}\gamma$, which differs from the angle $2^{n-1}\vartheta_0$ of $w(q-J+s)$ by $(\gamma_{q-J}-\vartheta_0)/2<2^{-n(q-J-1)}$, by \cref{st:st.angles}(d) and \eqref{eq:st.gamma}. Both points have the depth $n(q-J+s)$, and the ratio of the angular gap to the height is at most $2^{n(1+s)}\le2^{-3n}$. As in the proof of \cref{st:pa.avoid}, the inverse B\"ottcher coordinate is univalent on the disk of radius half the height about the coordinate of $w(q-J+s)$, and its image omits $u_{\lfloor J/2\rfloor}$, whose depth $n(d-\lfloor J/2\rfloor)$ exceeds $n(q-J+s+1)$; this point is at a bounded position in the chart at $J$, by \eqref{eq:fl.5}. Koebe's quarter theorem and the distortion theorem give $|P-w(q-J+s)|=O(2^{-3n}|e_J|)$, and the coordinate $A_J$ changes by $O(J2^{-3n})=o(1)$, as $n\ge k\ge p^\theta\ge q^2$. So $P$ lies within $\frac1{50}$ of $u_J$, and
\[
\beta_m=A_J(P)=\tau+\lceil-s\rceil+O(l_*+1).
\]

\emph{The second range.} Let $s_1\ge-4$ and $-4\le s\le s_1$; then $-4$ lies in the interval, as $\rho'>4$. By \eqref{eq:pa.period} with $j=q-l$, the point $P(s)=z_{(mq+J)n}$ satisfies $F^{q-J-l}(P(s))=\zeta_l(s)$, and $|b_l(\zeta_l(s))|=o(l)$ by \eqref{eq:pa.11}. Since $|\tau|\le\eta\rho=o(J)$, \cref{st:fl.passage}(b) with $j=J$ gives exactly one $\beta(s)$ with $|\beta(s)-\tau|\le c_7l/2$ such that the point $Q(s)$ of the chart at $J$ with $A_J(Q(s))=\beta(s)$ satisfies $b_l(F^{q-J-l}(Q(s)))=b_l(\zeta_l(s))$, and
\[
\beta(s)=\tau-b_l\bigl(\zeta_l(s)\bigr)+O(1/l)=\tau+o(l).
\]
By \cref{st:fl.passage}(a) and \cref{st:pa.outgoing}, the points $F^{q-J-l}(Q(s))$ and $\zeta_l(s)$ lie within $\frac1{50}$ of $-\frac12$ in the chart at $l$, where $b_l$ is injective, so $F^{q-J-l}(Q(s))=\zeta_l(s)$. By the uniqueness, and since $\tau$, $\zeta_l(s)$ and the coordinates vary continuously along the ray, $\beta(s)$ and $Q(s)$ are continuous in $s$.

Consider the set of $s\in[-4,s_1]$ at which $P(s)$ lies within $\frac1{200}$ of $u_J$ in the chart at $J$ and $|A_J(P(s))-\tau|<c_7l/2$. At such $s$ the uniqueness gives $P(s)=Q(s)$, so $P(s)$ has the position $o(1)$ and $A_J(P(s))-\tau=o(l)$. Hence the set is closed, and it is open since $P(s)$ is continuous. At $s=-4$ the first range gives $|A_J(P(-4))-\tau|=O(l_*+1)$ and the position $o(1)$, so the set contains $-4$. So it is all of $[-4,s_1]$, and $\beta_m=\beta(s)=\tau+o(l)$.

The last assertions follow, since $\rho'\ge q^{3/20}$ is larger than $l_*$ and than $l$.
\end{proof}
\section{Successive passages and the ray of the sibling}\label{sec:chains}

The crossing in \cref{sec:crossing} needs the part of the ray of the sibling from depth $n(q-4)$ to its landing point within $q^{1/4}$ of $T=q$, and we prove this here (\cref{st:ch.ray}). In a block, $m$ successive passages through the chart at $J$ give points $x_1,\dots,x_m$ in the plane of the outgoing function at the root, tied together by \eqref{eq:pa.9}. In the model case in which the function $G$ of \cref{ssec:ro.ends} vanishes identically and there are no errors, the relations are $x_i=-y_i$, $x_i=\tau-\beta_{i-1}$ and $y_i=\beta_i$, with $y_i=\Phi_J(x_i)$, so that $\beta_i=-i\tau$ and $\tau-\beta_m=(m+1)\tau$, and the last coordinate determines $\tau$ with the gain $m+1$. We show that the real part of $\tau$ still varies over an interval of the ray by at most the variation of $\operatorname{Re}(\tau-\beta_m)$ divided by $m+1$, up to an error $6(m+1)R$ (\cref{st:ch.extrema}). Only variations over an interval can be compared, since $G$ need not be small at any single point $x_i$ (\cref{fig:horn}). The proof rests on an inverse estimate with an error $R$ (\cref{st:ch.inverse}), which comes from an area bound for the components of the sets where the incoming coordinate $\Phi_j(x)$ along the outgoing function differs from $-x$ by more than $1$ in real part (\cref{st:ch.cylinder}). With \cref{st:pa.branch,st:pa.last} this gives \cref{st:ch.ray}.

\subsection{Setting}\label{ssec:ch.setting}
In \cref{ssec:ch.setting,ssec:ch.cylinder,ssec:ch.inverse,ssec:ch.extrema} we work at the root $r_H$, with $\phi$, $\Psi$ and $\Omega_a(r)$ as in \cref{ssec:pa.setting}, the constants $a_\Omega$ and $c_\Omega$ of \cref{st:ro.omega}, and $\Phi_j(x)=\phi(F_*^j\Psi(x))-j$ for every $j$. Let $\alpha$ be the vertex of $D_0$, the limit of the origins $u_j$ (\cref{st:ro.basins}(a)); it is fixed by $F_*$, and $F_*'(\alpha)=1$. Let $\mathcal E$ and $G$ be the open set and the holomorphic function of \cref{ssec:ro.ends}, so that $\mathcal E+1=\mathcal E$ and $G(z+1)=G(z)$, and let $Y$ be the number of \cref{st:ro.ends}: the set $\mathcal E$ lies in the half-plane $\operatorname{Im}z<Y$ and contains the half-plane $\operatorname{Im}z<-Y$, on which $|G(z)|\le C/|\operatorname{Im}z|\le1$. If $F_*^j\Psi(x)\in\Omega_j(c_\Omega j)$, then $x\in\mathcal E$ and $G(x)=x+\Phi_j(x)$.

\needspace{6\baselineskip}
\subsection{An area bound}\label{ssec:ch.cylinder}

\needspace{4\baselineskip}
\begin{lemma}\label{st:ch.cylinder}
For sufficiently large $p$, let $V$ be a component of $\{z\in\mathcal E:\operatorname{Re}G(z)>1\}$ or of $\{z\in\mathcal E:\operatorname{Re}G(z)<-1\}$. Then no two distinct points of $V$ differ by an integer, $V$ lies in the strip $-Y\le\operatorname{Im}z<Y$, and its area is at most $2Y$.
\end{lemma}

\begin{figure}[t]
\centering

\caption{The plane of the outgoing function at the root, computed for the satellite of the main cardioid at the internal angle $\frac1{32}$, so that $n=k=32$. This example, like that of \cref{fig:crossing-computed}, has $k<q^2$ and so lies outside the range \eqref{eq:hyp}, which with $q=\lfloor p^{\theta/2}\rfloor$ requires $k=q_{j-1}\ge q^2$. Light gray: the points $x\notin\mathcal E$. Dark gray: $\{\operatorname{Re}G>1\}$; medium gray: $\{\operatorname{Re}G<-1\}$; in each set, components that differ by the translation by $1$ alternate between two shades of its gray. In the computation no component contains two points that differ by an integer, as in \cref{st:ch.cylinder}. The largest components of the two sets reach down to the heights $0.42$ and $0.48$, and up toward the point $x_\dagger\approx0.32+1.16i$ and its translates, where $\Psi(x_\dagger)=-\alpha$, the preimage of $\alpha$ other than $\alpha$ under $z\mapsto z^2+r_H$. Black dots: the points $\tau_*+i$, $i\in\Z$, where $\tau_*$ is the zero of $\Psi$ of \cref{st:ro.zero}; for $i\ge0$ the map $F_*^i$ takes $\Psi(\tau_*+i)$ to the critical point $0$, so these points place critical points of the iterates of $F_*$. Dots: the points $x_1=\tau$, $x_2$, $x_3$ of \eqref{eq:pa.9} at the root without its errors, $x_{i+1}=x_i+\tau-G(x_i)$, where $\tau=0.205+0.096i$ is the value at the point of depth $216n$ of the ray of the sibling for $q=48$; square: the fourth point $x_4=x_3+\tau-G(x_3)$ of the same recursion. Open circles: the points $i\tau$ of the model case $G=0$. The step from $x_3$ to $x_4$ leaves the row of open circles, since $G(x_3)$ is not small: $G$ need not be small at any single point (see the opening of \cref{sec:chains}).}\label{fig:horn}
\end{figure}

\begin{proof}
Since $|G|\le1$ below $-Y$, the set $V$ lies in the strip. Its pieces in the unit strips $\{k\le\operatorname{Re}z<k+1\}$, translated into $\{0\le\operatorname{Re}z<1\}$, are then disjoint by the first assertion, which gives the area bound. We prove the first assertion for a component of $\{\operatorname{Re}G>1\}$; the other case is the same with the inequalities reversed.

Suppose that $z'$ and $z'+m_1$, $m_1\ne0$ an integer, lie in $V$. Join them by a polygonal path in $V$ and project it to the cylinder $\C/\Z$. The projection is a closed polygon of winding number $m_1\ne0$ about the cylinder. After a small perturbation inside the projection of $V$ it has finitely many double points, and splitting it at a double point gives two closed polygons whose winding numbers add up to that of the given one. Repeating this we obtain a simple closed polygon with nonzero winding number, hence with winding number $\pm1$. Its preimage in $\C$ is a simple proper line $\Gamma$, invariant under $z\mapsto z+1$, and it lies in the union of the translates $V+k$, which are components of $\{\operatorname{Re}G>1\}$, any two of them equal or disjoint. As $\Gamma$ is connected and invariant, $\Gamma\subset V$. So $\Gamma$ lies in $\mathcal E$, in the strip $-Y\le\operatorname{Im}z<Y$, and $\operatorname{Re}G>1$ on $\Gamma$.

\emph{The minimum principle.} Suppose that the part of the plane below $\Gamma$ lies in $\mathcal E$. In the coordinate $\varpi=e^{-2\pi iz}$ it becomes a Jordan domain about $\varpi=0$ without this point, bounded by the image of $\Gamma$. The periodic function $G$ is a bounded holomorphic function of $\varpi$ near $0$ with limit $0$, so it extends holomorphically to the Jordan domain with the value $0$ at $\varpi=0$, and it is continuous on its closure, as $\Gamma\subset\mathcal E$. Its real part is larger than $1$ on the boundary and vanishes at $0$, which contradicts the minimum principle for harmonic functions. It remains to show that the part of the plane below $\Gamma$ lies in $\mathcal E$. Let $\Gamma'$ be the line $\operatorname{Im}z=-Y-2$.

\emph{The images of the lines.} The set $\mathcal O$ of points that some iterate of $F_*$ maps into $D_0$ is open, and it lies in the interior of the filled Julia set. The set $\Psi(\Gamma)$ is connected and lies in $\mathcal O$, so it lies in a component $V_0$ of $\mathcal O$. Since $\Gamma+1=\Gamma$, we have $F_*(\Psi(\Gamma))=\Psi(\Gamma-1)=\Psi(\Gamma)$, so the connected set $F_*(V_0)\subset\mathcal O$ meets $V_0$, and $F_*(V_0)\subset V_0$. As an iterate of a point of $\Psi(\Gamma)$ lies in $D_0$, the component $V_0$ meets $D_0$. But $D_0$ is a component of the interior of the filled Julia set, so $V_0=D_0$ and $\Psi(\Gamma)\subset D_0$. The same argument gives $\Psi(\Gamma')\subset D_0$.

\emph{Injectivity on the right.} Let $\mathcal B$ be the band $-Y-2\le\operatorname{Im}z\le Y+2$, which contains $\Gamma$ and $\Gamma'$. Choose a disk $D(\alpha,r_\alpha)$ on which $F_*$ is injective, and $X$ such that $\Psi$ maps $\mathcal B_X=\mathcal B\cap\{\operatorname{Re}z\ge X\}$ into $D(\alpha,r_\alpha)$ (\cref{st:ro.outgoing}(d)). Then $\Psi$ is injective on $\mathcal B_X$ and does not take the value $\alpha$ there. Indeed, if $\Psi(z')=\Psi(z'')$ for $z',z''\in\mathcal B_X$, then $\Psi(z'+1)$ and $\Psi(z''+1)$ lie in $D(\alpha,r_\alpha)$ and have the same image under $F_*$, so they are equal; by induction $\Psi(z'+m)=\Psi(z''+m)$ for all $m\ge0$. For large $m$ the points $z'+m$ and $z''+m$ lie in the disk of radius $c_7'a$ about the integer $a=m+\lfloor\operatorname{Re}z'\rfloor$, where $\Psi$ is univalent (\cref{st:ro.outgoing}(c)), so $z'=z''$. If $\Psi(z)=\alpha$, then in the same way $\Psi(z+m)=\alpha$ for all $m\ge0$, and $z+m$ and $z+m+1$ give two points of such a disk with the same image.

\emph{A Jordan curve.} Parametrize $\Gamma$ by a map $\gamma_\Gamma$ of $\mathbb R$ with $\gamma_\Gamma(u+1)=\gamma_\Gamma(u)+1$, and $\Gamma'$ by $u\mapsto u-i(Y+2)$. For $u_0$ large, $\Psi$ maps the right tails $\gamma_\Gamma([u_0,\infty))$ and $[u_0,\infty)-i(Y+2)$ onto disjoint simple arcs in $D_0$, which tend to $\alpha$ and do not contain it. Join their initial points by a simple compact arc $\kappa$ in $D_0$, and keep the part of $\kappa$ between its last point on the first arc before its first point on the second arc. This part, the two arcs from these points on, and $\alpha$ form a Jordan curve $\mathcal J$ in the filled Julia set. The filled Julia set is full, so the interior of $\mathcal J$ lies in its interior; this interior is connected and meets $D_0$ near the compact arc, so it lies in $D_0$.

\emph{The region between the lines.} The arc $\kappa$ is compact and does not contain $\alpha$. So there is $X'\ge X$ such that $\Psi(\mathcal B_{X'})$ does not meet $\kappa$. Since $\operatorname{Re}\gamma_\Gamma(u)-u$ is bounded, we may take $X'$ so large that $\Psi$ maps the points of $\Gamma$ and $\Gamma'$ in $\mathcal B_{X'}$ into $\mathcal J$. Then a point $z\in\mathcal B_{X'}$ has $\Psi(z)\in\mathcal J$ if and only if it lies on $\Gamma$ or on $\Gamma'$, by the injectivity on $\mathcal B_X$. The line $\operatorname{Im}z=Y+2$ does not meet $\mathcal E$, so its image does not meet the interior of $\mathcal J$, and on $\mathcal B_{X'}$ it does not meet $\mathcal J$. Let $z\in\mathcal B_{X'}$ lie below $\Gamma$ and above $\Gamma'$, on a vertical line through no vertex of $\Gamma$ and containing no edge of $\Gamma$. The vertical segment from $z$ up to the height $Y+2$ does not meet $\Gamma'$, and it meets $\Gamma$ transversally an odd number of times, since $\Gamma$ separates $z$ from the line at the height $Y+2$. The map $\Psi$ is a homeomorphism near each of these points, and the image of the segment changes sides of $\mathcal J$ exactly there. So $\Psi(z)$ lies inside $\mathcal J$, and $z\in\mathcal E$. For the other points $z$ of $\mathcal B_{X'}$ between the lines, a small disk about $z$ misses $\Gamma\cup\Gamma'$, its image misses $\mathcal J$, and the disk contains points of the first kind; so again $\Psi(z)$ lies inside $\mathcal J$. Since $\mathcal E$ and the region between the lines are invariant under $z\mapsto z+1$, the whole region between the lines lies in $\mathcal E$, and so does the whole part of the plane below $\Gamma$.
\end{proof}

\subsection{An inverse estimate}\label{ssec:ch.inverse}
For a bounded set $X$ of real numbers we write $\operatorname{osc}X$ for $\sup X-\inf X$, and $\operatorname{osc}g$ for the oscillation of a real function $g$ on its domain. The next lemma pulls a domain of \cref{st:ro.omega} that contains $F_*^j\Psi(x)$ back, by an iterate of $F_*$ and a branch of $\Psi^{-1}$ (\cref{st:ro.branches}), to a simply connected domain $\mathcal D$ that contains the path $x$; by \cref{st:ro.diameter} the path has diameter $O(1+\operatorname{osc}\operatorname{Re}\Phi_j(x)+\sup|\operatorname{Im}\Phi_j(x)|)$ in the hyperbolic metric of $\mathcal D$. So the hyperbolic geodesic of $\mathcal D$ between two points of the path has length of the same order. Far enough to the right each connected part of this geodesic lies in one component of $\{\operatorname{Re}G>1\}$, and far enough to the left in one component of $\{\operatorname{Re}G<-1\}$. These components have area at most $2Y$ (\cref{st:ch.cylinder}). Along such a part we place disks at unit steps of the geodesic, with radii comparable to its speed; they lie in one component and overlap boundedly, and their number is at most the length of the geodesic plus one. So the Cauchy--Schwarz inequality bounds the sum of their radii, and with it the Euclidean length of the part, by a constant times the square root of that number.

\needspace{4\baselineskip}
\begin{lemma}\label{st:ch.inverse}
There are absolute constants $A$ and $j_0$ with the following property for sufficiently large $p$. Let $j\ge j_0$ be an integer, and let $x$ be a continuous map from a compact interval to $\C$ with $F_*^j\Psi(x)\in\Omega_j(c_\Omega j)$. Put $y=\Phi_j(x)=G(x)-x$, and suppose that $|y|\le c_\Omega j/20$. Let
\[
h_1=1+\sup|\operatorname{Im}y|,\qquad \mathcal X=\operatorname{osc}\operatorname{Re}y,\qquad R=A\bigl(h_1+\sqrt{1+\mathcal X}\bigr).
\]
Then $\operatorname{osc}\operatorname{Re}x\le R$, or
\begin{equation}\label{eq:ch.1}
-\max\operatorname{Re}y-R\le\operatorname{Re}x\le-\min\operatorname{Re}y+R
\end{equation}
on the whole interval. In particular $\operatorname{osc}\operatorname{Re}x\le \mathcal X+2R$.
\end{lemma}

\begin{proof}
The last assertion follows from the first, since \eqref{eq:ch.1} gives $\operatorname{osc}\operatorname{Re}x\le \mathcal X+2R$.

Let $y_0$ be an integer nearest to the midpoint of the interval $[\min\operatorname{Re}y,\max\operatorname{Re}y]$, and
\[
M=\bigl\lceil \mathcal X/2+h_1+1\bigr\rceil,\qquad a=j+y_0 .
\]
Then $|y-y_0|\le \mathcal X/2+\frac12+h_1-1<M$ on the interval. As $\mathcal X\le c_\Omega j/10$ and $h_1\le1+c_\Omega j/20$, we have $|y_0|+M+1\le c_\Omega j$ once $j\ge100/c_\Omega$. Let $j_0\ge\max(2a_\Omega+2,100/c_\Omega)$. Then $a\ge j/2\ge a_\Omega$, the disk $D(a,M+\frac12)$ lies in $D(j,c_\Omega j)$, and $M+\frac12\le c_\Omega j\le2c_\Omega a$. By \cref{st:ro.omega}(c), $\Omega_a(M+\frac12)\subset\Omega_j(c_\Omega j)$, and as $\phi$ is injective on $\Omega_j(c_\Omega j)$ (\cref{st:ro.omega}(a)) with $\phi(F_*^j\Psi(x))=j+y\in\overline{D(a,M)}$, the path $F_*^j\Psi(x)$ lies in the set $K_a(M)$ of the points of $\Omega_a(M+\frac12)$ at which $|\phi-a|\le M$ (\cref{ssec:ro.diameter}).

Take an integer $m_0>|y_0|+M+1$. Then $F_*^{j+m_0}\Psi(x+m_0)=F_*^j\Psi(x)$, so the path $\Psi(x+m_0)$ lies in a component $V$ of the preimage of $\Omega_a(M+\frac12)$ under $F_*^{j+m_0}$, and by \cref{st:ro.diameter} its diameter in the hyperbolic metric of $V$ is at most $C_\Omega(M+1)$, with the absolute constant $C_\Omega$ of that proposition. The domain $V$ is simply connected, by the same proposition, and it does not meet the closure of $\{z_m:m\ge1\}$. Indeed, this closure consists of the points $z_m$ and of points of the parabolic cycle, which lie in the Julia set. If $z_m\in V$ with $m=in+r$, $0\le r<n$, then $z_{m+(j+m_0)n}\in\Omega_a(M+\frac12)\subset D_0$; since $z_m$ lies in the basin of $z_r$, which is invariant under $F_*$, we get $r=0$, and then $\phi(z_{(i+j+m_0)n})=i+j+m_0\ge j+m_0$, which is not in $D(a,M+\frac12)$. So \cref{st:ro.branches} gives an inverse branch $\Psi^{-1}$ of $\Psi$ on $V$ with $\Psi^{-1}(\Psi(x_*+m_0))=x_*+m_0$, where $x_*$ is the value of $x$ at the left end of the interval. As $\Psi'\ne0$ along $x+m_0$, the uniqueness of lifts gives $\Psi^{-1}(\Psi(x+m_0))=x+m_0$ on the whole interval. Let $\mathcal D=\Psi^{-1}(V)-m_0$, where $\Psi^{-1}(V)$ is the image of $V$ under this branch; it is a simply connected domain that contains the path $x$, whose diameter in the hyperbolic metric of $\mathcal D$ is at most $C_\Omega(M+1)$. For $z\in\mathcal D$ we have $F_*^j\Psi(z)=F_*^{j+m_0}\Psi(z+m_0)\in\Omega_a(M+\frac12)$, so $z\in\mathcal E$ and
\begin{equation}\label{eq:ch.D}
|G(z)-z-y_0|<M+\tfrac12\qquad(z\in\mathcal D).
\end{equation}

Let $r_\pm=-y_0\pm(M+2)$. By \eqref{eq:ch.D}, $\operatorname{Re}G>\frac32$ at the points of $\mathcal D$ to the right of $r_+$, and $\operatorname{Re}G<-\frac32$ at those to the left of $r_-$. Let $z(u)$, $0\le u\le u_1$, be the hyperbolic geodesic of $\mathcal D$ between two points of the path $x$, parametrized by arclength, so that $u_1\le C_\Omega(M+1)$. We show that every connected part of it to the right of $r_+$, and every connected part to the left of $r_-$, has horizontal extent at most $2+C'\sqrt{M+1}$, with an absolute $C'$.

Let $P=z([u_2,u_3])$ be a connected part to the right of $r_++2$; it lies in one component $V'$ of $\{\operatorname{Re}G>1\}$. Let $\delta(u)$ be the distance from $z(u)$ to $\partial\mathcal D$, and $\sigma(u)=\frac12\min(1,\delta(u))$. By Koebe's quarter theorem the hyperbolic density of $\mathcal D$ is at least $1/(2\delta)$, so $|z'(u)|\le2\delta(u)$; in particular $\delta$ changes at most by the factor $e^2$ over a unit interval of $u$. The disk of radius $\delta(u)$ about $z(u)$ lies in $\mathcal D\subset\{\operatorname{Im}z<Y\}$, and $\operatorname{Im}z(u)\ge-Y$ since $\operatorname{Re}G(z(u))>1$; so $\delta(u)\le2Y$ and $|z'(u)|\le4(2Y+1)\sigma(u)$. The disk $D(z(u),\sigma(u))$ lies in $\mathcal D$ to the right of $r_+$, hence in $V'$. It is contained in the hyperbolic disk of radius $\log3$ about $z(u)$ in $D(z(u),\delta(u))$, hence in the hyperbolic disk of radius $\log3$ about $z(u)$ in $\mathcal D$. For the points $u_2+i$, $0\le i\le u_3-u_2$, these hyperbolic disks of $\mathcal D$ overlap at most three at a time, since $z$ is a geodesic and $2\log3<3$. So, by \cref{st:ch.cylinder},
\[
\sum_i\pi\sigma(u_2+i)^2\le3\area(V')\le6Y ,
\]
and by the Cauchy--Schwarz inequality the Euclidean length of $P$ is at most
\[
4(2Y+1)e^2\sum_i\sigma(u_2+i)\le4(2Y+1)e^2\sqrt{u_1+1}\,\sqrt{6Y/\pi}\le C'\sqrt{M+1}.
\]
Now let $P'$ be a connected part to the right of $r_+$. If it stays to the right of $r_++2$, its horizontal extent is at most its length, and if it stays in $\operatorname{Re}z\le r_++2$, its extent is at most $2$. Otherwise take a point of $P'$ with $\operatorname{Re}z\le r_++2$ and any point $z^*$ of $P'$ with $\operatorname{Re}z^*>r_++2$, and follow $P'$ from the first one to $z^*$, forward or backward. The part from the last point on the line $\operatorname{Re}z=r_++2$ to $z^*$ lies to the right of this line, except for its first point, so $\operatorname{Re}z^*\le r_++2+C'\sqrt{M+1}$. Hence the extent of $P'$ is at most $2+C'\sqrt{M+1}$. Parts to the left of $r_-$ are treated in the same way with the components of $\{\operatorname{Re}G<-1\}$.

Apply this to the geodesic between two points of the path $x$ at which $\operatorname{Re}x$ attains its maximum and its minimum. If the geodesic stays to the right of $r_+$ or to the left of $r_-$, then $\operatorname{osc}\operatorname{Re}x\le2+C'\sqrt{M+1}$. Otherwise it meets the band $r_-\le\operatorname{Re}z\le r_+$, and the parts of the geodesic from its endpoints to the band give
\[
r_--2-C'\sqrt{M+1}\le\operatorname{Re}x\le r_++2+C'\sqrt{M+1}
\]
on the whole interval. As $|y_0-\frac12(\max\operatorname{Re}y+\min\operatorname{Re}y)|\le\frac12$, $M\le \mathcal X/2+h_1+2$ and $\sqrt{M+1}\le\sqrt{1+\mathcal X}+h_1+2$, both cases give the assertion with $A=2C'+8$.
\end{proof}

\subsection{Passing the extrema forward}\label{ssec:ch.extrema}
In each return the passage ties the point $x_i$ in the plane of $\Psi$ to $\tau-\beta_{i-1}$, and the $2J$ turns back past the critical point take it to the incoming coordinate $y_i=\Phi_J(x_i)$ (\cref{st:pa.branch}). The next proposition keeps the gain $m+1$ of the model case for the oscillation of $\operatorname{Re}\tau$, up to an error $6(m+1)R$, where $R$ bounds the errors of \cref{st:ch.inverse} for the paths $x_i$.

\needspace{4\baselineskip}
\begin{proposition}\label{st:ch.extrema}
For sufficiently large $p$, let $j\ge j_0$ and $m\ge1$ be integers, and $B\ge1$. On a compact interval $I$ let $\tau,\beta_0,\dots,\beta_m$ and $x_1,\dots,x_m$ be continuous complex functions with $F_*^j\Psi(x_i)\in\Omega_j(c_\Omega j)$, and put $y_i=\Phi_j(x_i)$. Suppose that $\beta_0=0$ and
\[
|x_i-\tau+\beta_{i-1}|\le B,\qquad|y_i-\beta_i|\le B,\qquad|\beta_i|+B\le c_\Omega j/20\qquad(1\le i\le m)
\]
on $I$. Let $x_{m+1}=\tau-\beta_m$, and let $R\ge2B$ be at least the number $R$ of \cref{st:ch.inverse} for every path $x_i$, $1\le i\le m$, on $I$. Then
\begin{equation}\label{eq:ch.2}
\operatorname{osc}_I\operatorname{Re}\tau\le\frac{\operatorname{osc}_I\operatorname{Re}x_{m+1}}{m+1}+6(m+1)R,
\end{equation}
and
\begin{equation}\label{eq:ch.back}
\operatorname{osc}_I\operatorname{Re}\beta_{i-1}\le\operatorname{osc}_I\operatorname{Re}\tau+\operatorname{osc}_I\operatorname{Re}\beta_i+4B+2R\qquad(1\le i\le m).
\end{equation}
\end{proposition}

\begin{proof}
On $I$ we have $|y_i|\le|\beta_i|+B\le c_\Omega j/20$, so \cref{st:ch.inverse} applies to each path $x_i$, on $I$ and on every closed subinterval, where the number $R$ of the lemma is not larger. It gives $\operatorname{osc}\operatorname{Re}x_i\le\operatorname{osc}\operatorname{Re}y_i+2R\le\operatorname{osc}\operatorname{Re}\beta_i+2B+2R$, and \eqref{eq:ch.back} follows, as $\beta_{i-1}=\tau-x_i+O(B)$ with an error of modulus at most $B$.

We write $X_i=\operatorname{Re}x_i$ and $Y_i=\operatorname{Re}y_i$, and show by induction on $i\in\{1,\dots,m+1\}$: on every closed subinterval $I'\subset I$ with $\operatorname{osc}_{I'}\operatorname{Re}\tau\ge(6i-2)R$,
\begin{equation}\label{eq:ch.induction}
\max_{I'}X_i\ge i\max_{I'}\operatorname{Re}\tau-E_i,\qquad\min_{I'}X_i\le i\min_{I'}\operatorname{Re}\tau+E_i,\qquad E_i=(3i^2-2i)R .
\end{equation}
For $i=1$ this holds on every subinterval, since $|x_1-\tau|\le B$ and $E_1=R\ge B$.

Let $1\le i\le m$, and let $I'$ be a closed subinterval on which $\operatorname{osc}\operatorname{Re}\tau\ge(6i+4)R$. Write $\Theta=\max_{I'}\operatorname{Re}\tau$. Start at a point of $I'$ where $\operatorname{Re}\tau=\Theta$ and move toward a point where $\operatorname{Re}\tau$ is minimal, and stop at the first point where $\operatorname{Re}\tau=\Theta-(6i-2)R$. On the closed interval $I''$ so obtained, $\operatorname{Re}\tau$ ranges over $[\Theta-(6i-2)R,\Theta]$. By \eqref{eq:ch.induction} on $I''$,
\[
\operatorname{osc}_{I''}X_i\ge i(6i-2)R-2E_i=2iR>R .
\]
So the first alternative of \cref{st:ch.inverse} fails on $I''$, and \eqref{eq:ch.1} holds there. At a point of $I''$ where $X_i$ is maximal it gives $-\min_{I''}Y_i\ge\max_{I''}X_i-R\ge i\Theta-E_i-R$. At a point of $I''$ where $Y_i$ is minimal,
\[
X_{i+1}\ge\operatorname{Re}\tau-Y_i-2B\ge\Theta-(6i-2)R+i\Theta-E_i-R-2B\ge(i+1)\Theta-E_i-6iR,
\]
since $|x_{i+1}-\tau+\beta_i|\le B$ (or $x_{m+1}=\tau-\beta_m$) and $|y_i-\beta_i|\le B$. As $E_{i+1}-E_i=(6i+1)R$, this is the first inequality of \eqref{eq:ch.induction} for $i+1$. Starting at a minimum of $\operatorname{Re}\tau$ and moving toward a maximum, the other side of \eqref{eq:ch.1} gives the second one.

If $\operatorname{osc}_I\operatorname{Re}\tau<(6m+4)R$, then \eqref{eq:ch.2} holds. Otherwise \eqref{eq:ch.induction} with $i=m+1$ on $I$ gives
\[
\operatorname{osc}_IX_{m+1}\ge(m+1)\operatorname{osc}_I\operatorname{Re}\tau-2E_{m+1},
\]
and $2E_{m+1}/(m+1)=(6m+2)R$, which again gives \eqref{eq:ch.2}.
\end{proof}

\subsection{The ray of the sibling}\label{ssec:ch.ray}
We return to the setting of \cref{ssec:pa.setting}, with $c$ on the parameter ray of $S$ at the angle $\gamma$. One turn of $S$ consists of $q$ turns of $H$, so a depth $nd$ is $d/q$ turns of $S$.

\needspace{4\baselineskip}
\begin{proposition}\label{st:ch.ray}
For large $p$, every point of the parameter ray of $S$ at the angle $\gamma$ of depth at least $n(q-4)$, and its landing point, satisfy
\[
|T-q|<q^{1/4}.
\]
\end{proposition}

\begin{proof}
In this proof constants may depend on $\theta$.

\emph{The tail.} By \cref{ssec:ra.setting} the results of \cref{sec:rays} apply to $S$ in place of $H$, with $nq$ and $q$ in place of $n$ and $k$ and the same $U$. Let $k_\pm$ and $C_\pm$ be the constants of \cref{st:ra.matching}(b) for $S$, let \phantomsection\label{gl:C8}$C_U\ge\max(1,C_\pm)$, and let $p$ be so large that $q\ge k_\pm$. Write the parameters near the root of $S$ as $\psi_S(\nu)$, where $\nu$ is the multiplier of the cycle of $S$. By \cref{st:ra.matching}(b),(c) for $S$, the point of depth $nqd'$, $d'\ge C_UU$, of each of the two parameter rays that land at the root of $S$ is a parameter $\psi_S(\nu)$ with $|\log\nu|\le(\pi+\frac14)/\lfloor d'/2\rfloor$. The ray at the angle $\gamma$ is one of them (\cref{st:st.angles}(b)). At its point of depth $nd$ with $d\ge C_UUq$ we put $d'=d/q$ and get $|\log\nu|\le Cq/d\le C/(C_UU)$. For large $p$ this gives $|\nu|<1+1/C_1$, and \eqref{eq:66b} gives $|T-q|\le C$ at these points; at the landing point $T=q$ (\cref{st:ch.child}).

\emph{Margins.} Let $\eta$ be the constant of \cref{st:pa.avoid}, $C_{\beta}$ that of \cref{st:pa.last}, $B$ that of \cref{st:pa.branch}, and \phantomsection\label{gl:C9}$C_{\rho}\ge2(2C_{\beta}+2)/\eta$. Let
\[
m_*=\lceil C_UU\rceil+2,\qquad\rho_1=q^{1/5},\qquad\rho_{m+1}=\rho_m\Bigl(1+\frac{C_{\rho}}{m+1}\Bigr)\quad(1\le m\le m_*).
\]
Then $\rho_{m_*+1}\le\rho_1(m_*+1)^{C_{\rho}}$, and $m_*=O(\log^2q)$, as $p\le(q+1)^{2/\theta}$. So $q^{1/5}\le\rho_m<q^{1/4}$ for $1\le m\le m_*+1$, for large $p$.

\emph{Continuity.} The closed disk $|T-q|\le q^{1/4}$ lies in $|T|>R_T$, where $T\mapsto c$ is injective (\cref{st:ch.strip}(a)). On a closed interval of depths, the depths at which the parameter of the ray lies in the image of this disk form a closed set, on which $T$ is a continuous function of the depth; and the image of the open disk is open. So if this set contains the left end of the interval and $|T-q|\le b$ on it for some $b<q^{1/4}$, then it is the whole interval. Each bound on $\tau=T-q$ below is obtained in this way. At the points of the ray that lie in the image of $|T|>R_T$ we have $0\le\operatorname{Im}T\le C_0$ by \cref{st:ch.strip}(c), as the ray lies outside $M$.

\phantomsection\label{gl:block2}\emph{Block $0$.} This is the block $0$ of \cref{ssec:pa.setting}, with $\rho'=4$ and $\rho=\rho_1$: $d=q+s$ with $-4\le s\le q-\rho_1$. At $s=-4$, \cref{st:cn.connector} gives $T=q+O(U)$ at the point of depth $n(q-4)$ of the ray of $H$ at the angle $\vartheta_0$, and a change of $T$ by $O(2^{-3n})$ along the arc of the equipotential from there to the angle $\gamma$; so $\tau=O(U)$. While $|\tau|\le c_7l$, \cref{st:fl.passage}(a) with both indices equal to $l$ and $\beta=0$ gives $b_l(u_{q-l})=\tau+O(1/l)$. By \eqref{eq:pa.period} with $m=0$, $u_{q-l}=\zeta_l(s)$, and $c_7l\le\eta\rho_1$, so \eqref{eq:pa.11} with $\rho=\rho_1$ gives $b_l(\zeta_l(s))=o(l)$. Hence $\tau=o(l)$, uniformly, at the depths of the block at which $|\tau|\le c_7l$. We apply the continuity test with the radius $c_7l$ in place of $q^{1/4}$: at $s=-4$ we have $\tau=O(U)=o(l)$, and on the set of depths where $|\tau|\le c_7l$ the bound $|\tau|<c_7l/2$ holds for large $p$, so there is no first exit. Hence $|\tau|=o(l)$ on the whole of block $0$; in particular $|\tau|\le\eta\rho_1/2$ at its end $d=2q-\rho_1$.

\emph{The blocks $1\le m\le m_*$.} These are the blocks of \cref{ssec:pa.setting} with $\rho'=\rho_m$ and $\rho=\rho_{m+1}$, that is, $d=(m+1)q+s$ with $-\rho_m\le s\le q-\rho_{m+1}$; let \phantomsection\label{gl:C10}$C'_{\beta}=5C_{\beta}+3$. We show by induction on $m$: if at $s=-\rho_m$ we have $|\tau|\le\eta\rho_m/2$, and $\beta_0,\dots,\beta_{m-1}$ are defined with moduli at most $C'_{\beta}m\rho_m$, then on the whole block $|\tau|\le\eta\rho_{m+1}/2$, and $\beta_0,\dots,\beta_m$ are defined with moduli at most $C'_{\beta}(m+1)\rho_{m+1}$. For $m=1$ the hypothesis is given by block $0$, since $\beta_0=0$, and the conclusion at $s=q-\rho_{m+1}$ is the hypothesis for $m+1$. Note that $C'_{\beta}(m_*+1)\rho_{m_*+1}=o(q^{1/3})$.

Let $\mathcal I$ be the maximal closed initial interval of the block on which $|\tau|\le\eta\rho_{m+1}$ and $\beta_0,\dots,\beta_{m-1}$ are defined with moduli at most $q^{1/3}$; it is not empty, by the hypothesis at $s=-\rho_m$. As $q^{1/3}=o(J)$, these coordinates stay inside the incoming chart at $J$ while their moduli are at most $q^{1/3}$. On $\mathcal I$, \cref{st:pa.last} with $\rho'=\rho_m$ and $\rho=\rho_{m+1}$ defines $\beta_m$ and gives
\[
|\beta_m-\tau|\le C_{\beta}\rho_m,\qquad|\operatorname{Im}(\beta_m-\tau)|\le l ,
\]
so $|\beta_m|\le(\eta+C_{\beta})\rho_{m+1}<q^{1/3}/2$. Then \cref{st:pa.branch} gives continuous $x_1,\dots,x_m$ on $\mathcal I$ with \eqref{eq:pa.9}, and $|\beta_i|+B\le c_\Omega J/20$ for large $p$. These are the hypotheses of \cref{st:ch.extrema} with $j=J$.

We bound the imaginary parts. Each $x_i$ lies in $\mathcal E$, so either $|\operatorname{Im}x_i|\le Y$ or $|G(x_i)|\le1$. In the first case $|\operatorname{Im}\beta_{i-1}|\le C_0+Y+B$, as $|\operatorname{Im}\tau|\le C_0$. In the second, $G(x_i)=x_i+y_i$ differs from $\tau-\beta_{i-1}+\beta_i$ by at most $2B$, which gives $|\operatorname{Im}\beta_{i-1}|\le|\operatorname{Im}\beta_i|+C_0+2B+1$. Starting from $|\operatorname{Im}\beta_m|\le C_0+l$ we get $|\operatorname{Im}\beta_i|\le C(l+m+1)$ for all $i$, and the same bound for $\operatorname{Im}x_i$ and $\operatorname{Im}y_i$. The real ranges of the $y_i$ are at most $2q^{1/3}+2B$. So the numbers $R$ of \cref{st:ch.inverse} for the paths $x_i$ are at most $Cq^{1/6}$, as $l+m+1=O(q^{1/10})$, and we take $R=Cq^{1/6}$ in \cref{st:ch.extrema}.

By \eqref{eq:ch.2}, since $\operatorname{osc}_{\mathcal I}\operatorname{Re}(\tau-\beta_m)\le2C_{\beta}\rho_m$,
\[
\operatorname{osc}_{\mathcal I}\operatorname{Re}\tau\le\frac{2C_{\beta}\rho_m}{m+1}+6(m+1)R .
\]
As $(m_*+1)^2R=o(\rho_1)$ and $|\operatorname{Im}\tau|\le C_0$, the change of $\tau$ on $\mathcal I$ is at most $(2C_{\beta}+1)\rho_m/(m+1)$ for large $p$. By the choice of $C_{\rho}$,
\[
|\tau|\le\frac{\eta\rho_m}2+\frac{(2C_{\beta}+1)\rho_m}{m+1}<\frac{\eta\rho_m}2+\frac{\eta C_{\rho}\rho_m}{2(m+1)}=\frac{\eta\rho_{m+1}}2
\]
on $\mathcal I$. For the other coordinates, $\operatorname{osc}\operatorname{Re}\beta_m\le\operatorname{osc}\operatorname{Re}\tau+2C_{\beta}\rho_m$, and \eqref{eq:ch.back} gives
\[
\operatorname{osc}_{\mathcal I}\operatorname{Re}\beta_i\le(m+1)\operatorname{osc}_{\mathcal I}\operatorname{Re}\tau+2C_{\beta}\rho_m+(m+1)(4B+2R)\le(4C_{\beta}+1)\rho_m\qquad(0\le i\le m)
\]
for large $p$. With the bound on the imaginary parts, every $\beta_i$ varies by at most $(4C_{\beta}+2)\rho_m$ on $\mathcal I$. So on $\mathcal I$ the moduli of $\beta_0,\dots,\beta_{m-1}$ are at most $C'_{\beta}m\rho_m+(4C_{\beta}+2)\rho_m\le C'_{\beta}(m+1)\rho_{m+1}$, and that of $\beta_m$ is at most $(\eta+C_{\beta})\rho_{m+1}\le C'_{\beta}\rho_{m+1}$. All of them are less than $q^{1/3}/2$. Hence none of the bounds that define $\mathcal I$ is attained at its right end, unless this end is the end of the block, and $\mathcal I$ is the whole block. This completes the induction.

\emph{The overlap.} The blocks cover the depths $nd$ with $q-4\le d\le(m_*+2)q-\rho_{m_*+1}$, and $(m_*+2)q-\rho_{m_*+1}>(m_*+1)q>C_UUq$. On them $|\tau|\le\eta q^{1/4}/2$, and on the tail $|\tau|\le C$. This proves the proposition.
\end{proof}
\section{The crossing, and the proofs of the main theorems}\label{sec:crossing}

If $|\mu-1|$ reached $20\pi/q$ on $N$, the copy would contain a continuum that joins the two vertical sides of the rectangle
\[
\mathcal R=\bigl\{q/2\le\operatorname{Re}T\le2q,\ -1\le\operatorname{Im}T\le C_0+1\bigr\}
\]
without meeting its horizontal sides. The ray of the sibling (\cref{st:ch.ray}), an arc of an equipotential, a part of a ray that bounds the wake of $H$ and two vertical segments form a path that crosses $\mathcal R$ from the lower side to the upper side and misses $N$, and the two crossings would have to meet (\cref{st:cr.crossing}). The idea of a path that passes the integer $q$ in the coordinate $T$ is Kapiamba's, who encloses a limb by a path that stays near an integer in the reciprocal of his log-multiplier coordinate \cite[Proposition~4.19 and p.~44]{Kap25}. In \cref{ssec:cr.proofs} we deduce \cref{thm:multiplier,thm:main}.

\subsection{The crossing}\label{ssec:cr.crossing}
Let $H'$ be the main component of the copy $N$ of \cref{ssec:st.setting}; then $H'$ is attached to $H$ at the internal angle $t$, and $N=N_{H'}$ in the notation of \cref{st:ch.copy},
with the root $\hat c=\psi_H(e(t))$. Let $\mu(c)$ be the multiplier of the cycle of period $n$ continued from $H$ to a neighborhood of $N$;
at $\hat c$ it equals $e(t)$, and near the root $r_H$ of $H$ it is the variable $\mu$ of the chart.

\needspace{4\baselineskip}
\begin{proposition}\label{st:cr.crossing}
Let $C$ be the constant of \cref{st:ch.copy}.
For large $p$, at every point of $N$,
\begin{equation}\label{eq:cr.bounds}
|\mu-1|<\frac{20\pi}q,\qquad0\le\log|\mu|\le\frac{800\pi C_0}{q^2},
\end{equation}
and the diameter of $N$ is at most $42\pi Cs_H/q$.
\end{proposition}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.98,line cap=round,line join=round,>=stealth,font=\small]
\fill[black!7] (0.000,0.000) rectangle (9.000,1.500);
\draw[black!45,line width=0.3pt] (0.000,1.500) -- (9.000,1.500);
\begin{scope}
\clip (0,0) rectangle (9.000,4.500);
\draw[line width=0.4pt] (-0.113,3.515) -- (-0.103,3.502) -- (-0.091,3.462) -- (-0.068,3.321) -- (-0.058,3.292) -- (-0.051,3.299) -- (-0.046,3.317) -- (-0.015,3.476) -- (-0.001,3.513) -- (0.012,3.517) -- (0.021,3.503) -- (0.033,3.464) -- (0.057,3.322) -- (0.067,3.293) -- (0.074,3.301) -- (0.079,3.318) -- (0.109,3.477) -- (0.124,3.514) -- (0.137,3.518) -- (0.146,3.504) -- (0.158,3.465) -- (0.182,3.324) -- (0.192,3.295) -- (0.198,3.302) -- (0.203,3.320) -- (0.234,3.478) -- (0.249,3.515) -- (0.261,3.519) -- (0.271,3.506) -- (0.283,3.466) -- (0.307,3.325) -- (0.316,3.296) -- (0.323,3.303) -- (0.328,3.321) -- (0.359,3.479) -- (0.373,3.516) -- (0.386,3.521) -- (0.396,3.507) -- (0.407,3.467) -- (0.431,3.326) -- (0.441,3.297) -- (0.448,3.304) -- (0.453,3.322) -- (0.484,3.480) -- (0.498,3.517) -- (0.511,3.522) -- (0.520,3.508) -- (0.532,3.468) -- (0.556,3.327) -- (0.566,3.298) -- (0.573,3.305) -- (0.578,3.323) -- (0.608,3.481) -- (0.623,3.518) -- (0.636,3.523) -- (0.645,3.509) -- (0.657,3.469) -- (0.681,3.328) -- (0.691,3.299) -- (0.697,3.306) -- (0.703,3.323) -- (0.733,3.482) -- (0.748,3.519) -- (0.760,3.524) -- (0.770,3.510) -- (0.782,3.470) -- (0.806,3.328) -- (0.815,3.299) -- (0.822,3.306) -- (0.827,3.324) -- (0.858,3.483) -- (0.873,3.520) -- (0.885,3.524) -- (0.895,3.510) -- (0.907,3.471) -- (0.930,3.329) -- (0.940,3.300) -- (0.947,3.307) -- (0.952,3.325) -- (0.983,3.484) -- (0.997,3.521) -- (1.010,3.525) -- (1.020,3.511) -- (1.031,3.472) -- (1.055,3.330) -- (1.065,3.301) -- (1.072,3.308) -- (1.077,3.326) -- (1.108,3.484) -- (1.122,3.522) -- (1.135,3.526) -- (1.144,3.512) -- (1.156,3.473) -- (1.180,3.331) -- (1.190,3.301) -- (1.197,3.308) -- (1.202,3.326) -- (1.232,3.485) -- (1.247,3.522) -- (1.260,3.527) -- (1.269,3.513) -- (1.281,3.473) -- (1.305,3.331) -- (1.315,3.302) -- (1.322,3.309) -- (1.327,3.327) -- (1.357,3.486) -- (1.372,3.523) -- (1.385,3.527) -- (1.394,3.513) -- (1.406,3.474) -- (1.430,3.332) -- (1.440,3.303) -- (1.446,3.310) -- (1.451,3.327) -- (1.482,3.486) -- (1.497,3.523) -- (1.509,3.528) -- (1.519,3.514) -- (1.531,3.474) -- (1.555,3.332) -- (1.564,3.303) -- (1.571,3.310) -- (1.576,3.328) -- (1.607,3.487) -- (1.622,3.524) -- (1.634,3.528) -- (1.644,3.514) -- (1.656,3.475) -- (1.680,3.333) -- (1.689,3.304) -- (1.696,3.311) -- (1.701,3.328) -- (1.732,3.487) -- (1.747,3.525) -- (1.759,3.529) -- (1.769,3.515) -- (1.781,3.475) -- (1.804,3.333) -- (1.814,3.304) -- (1.821,3.311) -- (1.826,3.329) -- (1.857,3.488) -- (1.871,3.525) -- (1.884,3.529) -- (1.894,3.515) -- (1.905,3.476) -- (1.929,3.334) -- (1.939,3.305) -- (1.946,3.312) -- (1.951,3.329) -- (1.982,3.488) -- (1.996,3.525) -- (2.009,3.530) -- (2.018,3.516) -- (2.030,3.476) -- (2.054,3.334) -- (2.064,3.305) -- (2.071,3.312) -- (2.076,3.330) -- (2.107,3.489) -- (2.121,3.526) -- (2.134,3.530) -- (2.143,3.516) -- (2.155,3.477) -- (2.179,3.335) -- (2.189,3.305) -- (2.196,3.312) -- (2.201,3.330) -- (2.231,3.489) -- (2.246,3.526) -- (2.259,3.531) -- (2.268,3.517) -- (2.280,3.477) -- (2.304,3.335) -- (2.314,3.306) -- (2.321,3.313) -- (2.326,3.331) -- (2.356,3.489) -- (2.371,3.527) -- (2.384,3.531) -- (2.393,3.517) -- (2.405,3.478) -- (2.429,3.336) -- (2.439,3.306) -- (2.445,3.313) -- (2.451,3.331) -- (2.481,3.490) -- (2.496,3.527) -- (2.509,3.531) -- (2.518,3.518) -- (2.530,3.478) -- (2.554,3.336) -- (2.564,3.307) -- (2.570,3.314) -- (2.575,3.331) -- (2.606,3.490) -- (2.621,3.527) -- (2.633,3.532) -- (2.643,3.518) -- (2.655,3.478) -- (2.679,3.336) -- (2.688,3.307) -- (2.695,3.314) -- (2.700,3.332) -- (2.731,3.490) -- (2.746,3.528) -- (2.758,3.532) -- (2.768,3.518) -- (2.780,3.479) -- (2.804,3.337) -- (2.813,3.307) -- (2.820,3.314) -- (2.825,3.332) -- (2.856,3.491) -- (2.871,3.528) -- (2.883,3.532) -- (2.893,3.519) -- (2.905,3.479) -- (2.928,3.337) -- (2.938,3.308) -- (2.945,3.314) -- (2.950,3.332) -- (2.981,3.491) -- (2.996,3.528) -- (3.008,3.533) -- (3.018,3.519) -- (3.030,3.479) -- (3.053,3.337) -- (3.063,3.308) -- (3.070,3.315) -- (3.075,3.332) -- (3.106,3.491) -- (3.120,3.529) -- (3.133,3.533) -- (3.143,3.519) -- (3.155,3.480) -- (3.178,3.337) -- (3.188,3.308) -- (3.195,3.315) -- (3.200,3.333) -- (3.231,3.492) -- (3.245,3.529) -- (3.258,3.533) -- (3.268,3.519) -- (3.279,3.480) -- (3.303,3.338) -- (3.313,3.308) -- (3.320,3.315) -- (3.325,3.333) -- (3.356,3.492) -- (3.370,3.529) -- (3.383,3.534) -- (3.392,3.520) -- (3.404,3.480) -- (3.428,3.338) -- (3.438,3.309) -- (3.445,3.316) -- (3.450,3.333) -- (3.481,3.492) -- (3.495,3.529) -- (3.508,3.534) -- (3.517,3.520) -- (3.529,3.481) -- (3.553,3.338) -- (3.563,3.309) -- (3.570,3.316) -- (3.575,3.333) -- (3.606,3.492) -- (3.620,3.530) -- (3.633,3.534) -- (3.642,3.520) -- (3.654,3.481) -- (3.678,3.338) -- (3.688,3.309) -- (3.695,3.316) -- (3.700,3.334) -- (3.730,3.493) -- (3.745,3.530) -- (3.758,3.534) -- (3.767,3.520) -- (3.779,3.481) -- (3.803,3.339) -- (3.813,3.309) -- (3.820,3.316) -- (3.825,3.334) -- (3.855,3.493) -- (3.870,3.530) -- (3.883,3.535) -- (3.892,3.521) -- (3.904,3.481) -- (3.928,3.339) -- (3.938,3.310) -- (3.944,3.316) -- (3.950,3.334) -- (3.980,3.493) -- (3.995,3.530) -- (4.008,3.535) -- (4.017,3.521) -- (4.029,3.481) -- (4.053,3.339) -- (4.063,3.310) -- (4.069,3.317) -- (4.075,3.334) -- (4.105,3.493) -- (4.120,3.531) -- (4.133,3.535) -- (4.142,3.521) -- (4.154,3.482) -- (4.178,3.339) -- (4.188,3.310) -- (4.194,3.317) -- (4.200,3.335) -- (4.230,3.493) -- (4.245,3.531) -- (4.257,3.535) -- (4.267,3.521) -- (4.279,3.482) -- (4.303,3.340) -- (4.312,3.310) -- (4.319,3.317) -- (4.324,3.335) -- (4.355,3.494) -- (4.370,3.531) -- (4.382,3.535) -- (4.392,3.522) -- (4.404,3.482) -- (4.428,3.340) -- (4.437,3.310) -- (4.444,3.317) -- (4.449,3.335) -- (4.480,3.494) -- (4.495,3.531) -- (4.507,3.536) -- (4.517,3.522) -- (4.529,3.482) -- (4.553,3.340) -- (4.562,3.310) -- (4.569,3.317) -- (4.574,3.335) -- (4.605,3.494) -- (4.620,3.531) -- (4.632,3.536) -- (4.642,3.522) -- (4.654,3.482) -- (4.678,3.340) -- (4.687,3.311) -- (4.694,3.318) -- (4.699,3.335) -- (4.730,3.494) -- (4.745,3.532) -- (4.757,3.536) -- (4.767,3.522) -- (4.779,3.483) -- (4.803,3.340) -- (4.812,3.311) -- (4.819,3.318) -- (4.824,3.335) -- (4.855,3.494) -- (4.870,3.532) -- (4.882,3.536) -- (4.892,3.522) -- (4.904,3.483) -- (4.928,3.340) -- (4.937,3.311) -- (4.944,3.318) -- (4.949,3.336) -- (4.980,3.495) -- (4.995,3.532) -- (5.007,3.536) -- (5.017,3.522) -- (5.029,3.483) -- (5.052,3.341) -- (5.062,3.311) -- (5.069,3.318) -- (5.074,3.336) -- (5.105,3.495) -- (5.120,3.532) -- (5.132,3.536) -- (5.142,3.523) -- (5.154,3.483) -- (5.177,3.341) -- (5.187,3.311) -- (5.194,3.318) -- (5.199,3.336) -- (5.230,3.495) -- (5.244,3.532) -- (5.257,3.537) -- (5.267,3.523) -- (5.279,3.483) -- (5.302,3.341) -- (5.312,3.311) -- (5.319,3.318) -- (5.324,3.336) -- (5.355,3.495) -- (5.369,3.532) -- (5.382,3.537) -- (5.392,3.523) -- (5.404,3.483) -- (5.427,3.341) -- (5.437,3.312) -- (5.444,3.318) -- (5.449,3.336) -- (5.480,3.495) -- (5.494,3.533) -- (5.507,3.537) -- (5.517,3.523) -- (5.528,3.484) -- (5.552,3.341) -- (5.562,3.312) -- (5.569,3.319) -- (5.574,3.336) -- (5.605,3.495) -- (5.619,3.533) -- (5.632,3.537) -- (5.641,3.523) -- (5.653,3.484) -- (5.677,3.341) -- (5.687,3.312) -- (5.694,3.319) -- (5.699,3.336) -- (5.730,3.495) -- (5.744,3.533) -- (5.757,3.537) -- (5.766,3.523) -- (5.778,3.484) -- (5.802,3.341) -- (5.812,3.312) -- (5.819,3.319) -- (5.824,3.336) -- (5.855,3.495) -- (5.869,3.533) -- (5.882,3.537) -- (5.891,3.523) -- (5.903,3.484) -- (5.927,3.342) -- (5.937,3.312) -- (5.944,3.319) -- (5.949,3.337) -- (5.980,3.496) -- (5.994,3.533) -- (6.007,3.537) -- (6.016,3.524) -- (6.028,3.484) -- (6.052,3.342) -- (6.062,3.312) -- (6.069,3.319) -- (6.074,3.337) -- (6.105,3.496) -- (6.119,3.533) -- (6.132,3.538) -- (6.141,3.524) -- (6.153,3.484) -- (6.177,3.342) -- (6.187,3.312) -- (6.194,3.319) -- (6.199,3.337) -- (6.230,3.496) -- (6.244,3.533) -- (6.257,3.538) -- (6.266,3.524) -- (6.278,3.484) -- (6.302,3.342) -- (6.312,3.312) -- (6.319,3.319) -- (6.324,3.337) -- (6.354,3.496) -- (6.369,3.533) -- (6.382,3.538) -- (6.391,3.524) -- (6.403,3.484) -- (6.427,3.342) -- (6.437,3.313) -- (6.444,3.319) -- (6.449,3.337) -- (6.479,3.496) -- (6.494,3.534) -- (6.507,3.538) -- (6.516,3.524) -- (6.528,3.485) -- (6.552,3.342) -- (6.562,3.313) -- (6.569,3.319) -- (6.574,3.337) -- (6.604,3.496) -- (6.619,3.534) -- (6.632,3.538) -- (6.641,3.524) -- (6.653,3.485) -- (6.677,3.342) -- (6.687,3.313) -- (6.694,3.320) -- (6.699,3.337) -- (6.729,3.496) -- (6.744,3.534) -- (6.757,3.538) -- (6.766,3.524) -- (6.778,3.485) -- (6.802,3.342) -- (6.812,3.313) -- (6.818,3.320) -- (6.824,3.337) -- (6.854,3.496) -- (6.869,3.534) -- (6.882,3.538) -- (6.891,3.524) -- (6.903,3.485) -- (6.927,3.342) -- (6.937,3.313) -- (6.943,3.320) -- (6.949,3.337) -- (6.979,3.496) -- (6.994,3.534) -- (7.007,3.538) -- (7.016,3.524) -- (7.028,3.485) -- (7.052,3.343) -- (7.062,3.313) -- (7.068,3.320) -- (7.074,3.338) -- (7.104,3.497) -- (7.119,3.534) -- (7.132,3.538) -- (7.141,3.525) -- (7.153,3.485) -- (7.177,3.343) -- (7.187,3.313) -- (7.193,3.320) -- (7.199,3.338) -- (7.229,3.497) -- (7.244,3.534) -- (7.257,3.539) -- (7.266,3.525) -- (7.278,3.485) -- (7.302,3.343) -- (7.312,3.313) -- (7.318,3.320) -- (7.324,3.338) -- (7.354,3.497) -- (7.369,3.534) -- (7.382,3.539) -- (7.391,3.525) -- (7.403,3.485) -- (7.427,3.343) -- (7.437,3.313) -- (7.443,3.320) -- (7.448,3.338) -- (7.479,3.497) -- (7.494,3.534) -- (7.506,3.539) -- (7.516,3.525) -- (7.528,3.485) -- (7.552,3.343) -- (7.561,3.313) -- (7.568,3.320) -- (7.573,3.338) -- (7.604,3.497) -- (7.619,3.534) -- (7.631,3.539) -- (7.641,3.525) -- (7.653,3.485) -- (7.677,3.343) -- (7.686,3.314) -- (7.693,3.320) -- (7.698,3.338) -- (7.729,3.497) -- (7.744,3.534) -- (7.756,3.539) -- (7.766,3.525) -- (7.778,3.486) -- (7.802,3.343) -- (7.811,3.314) -- (7.818,3.320) -- (7.823,3.338) -- (7.854,3.497) -- (7.869,3.535) -- (7.881,3.539) -- (7.891,3.525) -- (7.903,3.486) -- (7.927,3.343) -- (7.936,3.314) -- (7.943,3.320) -- (7.948,3.338) -- (7.979,3.497) -- (7.994,3.535) -- (8.006,3.539) -- (8.016,3.525) -- (8.028,3.486) -- (8.052,3.343) -- (8.061,3.314) -- (8.068,3.321) -- (8.073,3.338) -- (8.104,3.497) -- (8.119,3.535) -- (8.131,3.539) -- (8.141,3.525) -- (8.153,3.486) -- (8.177,3.343) -- (8.186,3.314) -- (8.193,3.321) -- (8.198,3.338) -- (8.229,3.497) -- (8.244,3.535) -- (8.256,3.539) -- (8.266,3.525) -- (8.278,3.486) -- (8.302,3.343) -- (8.311,3.314) -- (8.318,3.321) -- (8.323,3.338) -- (8.354,3.497) -- (8.369,3.535) -- (8.381,3.539) -- (8.391,3.525) -- (8.403,3.486) -- (8.427,3.343) -- (8.436,3.314) -- (8.443,3.321) -- (8.448,3.338) -- (8.479,3.497) -- (8.494,3.535) -- (8.506,3.539) -- (8.516,3.526) -- (8.528,3.486) -- (8.552,3.344) -- (8.561,3.314) -- (8.568,3.321) -- (8.573,3.339) -- (8.604,3.498) -- (8.619,3.535) -- (8.631,3.539) -- (8.641,3.526) -- (8.653,3.486) -- (8.677,3.344) -- (8.686,3.314) -- (8.693,3.321) -- (8.698,3.339) -- (8.729,3.498) -- (8.744,3.535) -- (8.756,3.540) -- (8.766,3.526) -- (8.778,3.486) -- (8.802,3.344) -- (8.811,3.314) -- (8.818,3.321) -- (8.823,3.339) -- (8.854,3.498) -- (8.869,3.535) -- (8.881,3.540) -- (8.891,3.526) -- (8.903,3.486) -- (8.927,3.344) -- (8.934,3.317) -- (8.939,3.315) -- (8.948,3.339) -- (8.979,3.498) -- (8.994,3.535) -- (9.006,3.540) -- (9.016,3.526) -- (9.023,3.506) -- (9.034,3.453) -- (9.053,3.338) -- (9.059,3.317) -- (9.064,3.315) -- (9.073,3.339) -- (9.104,3.498) -- (9.119,3.535);
\draw[line width=1pt] (3.000,0.000) -- (3.000,1.500);
\draw[line width=1pt] (2.493,3.522) -- (2.496,3.527) -- (2.509,3.531) -- (2.518,3.518) -- (2.525,3.498) -- (2.537,3.444) -- (2.555,3.330) -- (2.564,3.307) -- (2.570,3.314) -- (2.575,3.331) -- (2.606,3.490) -- (2.621,3.527) -- (2.633,3.532) -- (2.643,3.518) -- (2.655,3.478) -- (2.679,3.336) -- (2.688,3.307) -- (2.695,3.314) -- (2.700,3.332) -- (2.731,3.490) -- (2.746,3.528) -- (2.758,3.532) -- (2.768,3.518) -- (2.780,3.479) -- (2.804,3.337) -- (2.813,3.307) -- (2.820,3.314) -- (2.825,3.332) -- (2.856,3.491) -- (2.871,3.528) -- (2.883,3.532) -- (2.893,3.519) -- (2.905,3.479) -- (2.934,3.314) -- (2.938,3.306) -- (2.951,3.308) -- (2.958,3.299) -- (2.966,3.258) -- (2.972,3.188) -- (2.974,3.078) -- (2.971,2.896) -- (2.984,2.695) -- (2.985,2.688) -- (2.990,2.683) -- (2.994,2.653) -- (2.997,2.657) -- (3.000,2.644) -- (3.002,2.649) -- (3.003,2.641) -- (3.005,2.646) -- (3.006,2.641) -- (3.007,2.644) -- (3.008,2.640) -- (3.009,2.643) -- (3.010,2.640) -- (3.012,2.642) -- (3.019,2.629) -- (3.024,2.590) -- (3.028,2.525) -- (3.037,2.120) -- (3.033,2.043) -- (3.037,1.938) -- (3.031,1.730) -- (3.023,1.610);
\draw[line width=1pt,dash pattern=on 0pt off 2.4pt] (3.023,1.610) -- (3.000,1.500);
\draw[line width=1pt] (2.493,3.522) -- (2.493,4.500);
\end{scope}
\draw[line width=0.4pt] (0,0) rectangle (9.000,4.500);
\fill (3.000,1.500) circle (1.2pt);
\fill (2.493,3.522) circle (1.2pt);
\draw[line width=0.3pt,black!45,densely dashed] (2.912,1.050) rectangle (3.088,3.750);
\draw[line width=0.4pt] (0.000,0.000) -- ++(0,-0.08) node[below,inner sep=1.5pt] {$q/2$};
\draw[line width=0.4pt] (3.000,0.000) -- ++(0,-0.08) node[below,inner sep=1.5pt] {$q$};
\draw[line width=0.4pt] (6.000,0.000) -- ++(0,-0.08) node[below,inner sep=1.5pt] {$3q/2$};
\draw[line width=0.4pt] (9.000,0.000) -- ++(0,-0.08) node[below,inner sep=1.5pt] {$2q$};
\draw[line width=0.4pt] (0.000,1.500) -- ++(-0.08,0) node[left,inner sep=1.5pt] {$0$};
\draw[line width=0.4pt] (0.000,3.000) -- ++(-0.08,0) node[left,inner sep=1.5pt] {$i$};
\draw[line width=0.4pt] (0.000,4.500) -- ++(-0.08,0) node[left,inner sep=1.5pt] {$2i$};
\node at (0.750,0.750) {$H$};
\node[above,inner sep=2pt] at (6.500,3.495) {$\scriptstyle\text{ray bounding the wake of }H$};
\node[right,inner sep=2pt] at (3.000,0.675) {$\scriptstyle\text{(a)}$};
\node[right,inner sep=2pt] at (3.037,2.175) {$\scriptstyle\text{(b)}$};
\node[anchor=south east,inner sep=1.5pt] at (2.468,3.600) {$\scriptstyle\text{(c),(d)}$};
\node[right,inner sep=2pt] at (2.493,4.200) {$\scriptstyle\text{(e)}$};
\fill[black!7] (10.100,0.000) rectangle (14.300,0.900);
\draw[black!45,line width=0.3pt] (10.100,0.900) -- (14.300,0.900);
\begin{scope}
\clip (10.100,0.000) rectangle (14.300,5.400);
\draw[line width=0.4pt] (7.133,4.763) -- (7.436,4.597) -- (7.544,4.550) -- (7.663,4.520) -- (7.720,4.514) -- (7.791,4.515) -- (7.883,4.528) -- (8.006,4.564) -- (8.177,4.637) -- (8.419,4.754) -- (8.744,4.882) -- (9.095,4.956) -- (9.398,4.965) -- (9.626,4.937) -- (9.791,4.898) -- (9.912,4.858) -- (10.074,4.791) -- (10.178,4.739) -- (10.410,4.610) -- (10.512,4.562) -- (10.576,4.539) -- (10.661,4.521) -- (10.718,4.515) -- (10.789,4.516) -- (10.881,4.529) -- (11.004,4.564) -- (11.175,4.637) -- (11.417,4.754) -- (11.742,4.882) -- (12.093,4.957) -- (12.396,4.965) -- (12.624,4.938) -- (12.789,4.898) -- (12.910,4.859) -- (13.072,4.791) -- (13.176,4.740) -- (13.408,4.611) -- (13.510,4.563) -- (13.574,4.540) -- (13.659,4.521) -- (13.716,4.516) -- (13.787,4.517) -- (13.879,4.529) -- (14.003,4.565) -- (14.173,4.638) -- (14.415,4.755) -- (14.740,4.883) -- (15.091,4.957) -- (15.394,4.966) -- (15.622,4.938) -- (15.787,4.899) -- (15.909,4.859) -- (16.000,4.823) -- (16.127,4.764) -- (16.406,4.611) -- (16.480,4.575) -- (16.572,4.541) -- (16.657,4.522) -- (16.714,4.516) -- (16.785,4.517) -- (16.877,4.530) -- (17.001,4.565) -- (17.171,4.638);
\draw[line width=1pt] (12.200,0.000) -- (12.200,0.900);
\draw[line width=1pt] (0.030,4.944) -- (0.102,4.954) -- (0.404,4.963) -- (0.632,4.935) -- (0.797,4.896) -- (0.919,4.856) -- (1.081,4.789) -- (1.184,4.737) -- (1.416,4.608) -- (1.518,4.560) -- (1.621,4.527) -- (1.724,4.513) -- (1.795,4.514) -- (1.887,4.527) -- (2.011,4.562) -- (2.181,4.635) -- (2.423,4.753) -- (2.748,4.880) -- (3.099,4.955) -- (3.402,4.964) -- (3.630,4.936) -- (3.795,4.896) -- (3.916,4.857) -- (4.008,4.821) -- (4.135,4.762) -- (4.414,4.609) -- (4.488,4.572) -- (4.546,4.549) -- (4.619,4.528) -- (4.722,4.514) -- (4.793,4.515) -- (4.885,4.528) -- (5.009,4.563) -- (5.179,4.636) -- (5.421,4.753) -- (5.746,4.881) -- (6.097,4.956) -- (6.400,4.964) -- (6.628,4.936) -- (6.793,4.897) -- (6.914,4.858) -- (7.006,4.822) -- (7.133,4.763) -- (7.412,4.609) -- (7.486,4.573) -- (7.544,4.550) -- (7.617,4.529) -- (7.720,4.514) -- (7.791,4.515) -- (7.883,4.528) -- (8.006,4.564) -- (8.177,4.637) -- (8.419,4.754) -- (8.744,4.882) -- (9.095,4.956) -- (9.398,4.965) -- (9.626,4.937) -- (9.791,4.898) -- (9.912,4.858) -- (10.004,4.822) -- (10.131,4.763) -- (10.458,4.586) -- (10.542,4.550) -- (10.615,4.529) -- (10.718,4.513) -- (10.789,4.509) -- (11.013,4.515) -- (11.190,4.498) -- (11.387,4.416) -- (11.521,4.277) -- (11.576,4.148) -- (11.588,4.056) -- (11.585,3.995) -- (11.570,3.925) -- (11.505,3.768) -- (11.502,3.733) -- (11.510,3.693) -- (11.525,3.664) -- (11.553,3.628) -- (11.651,3.534) -- (11.728,3.445) -- (11.762,3.394) -- (11.805,3.312) -- (11.823,3.291) -- (11.851,3.277) -- (11.941,3.272) -- (11.970,3.266) -- (12.005,3.250) -- (12.051,3.213) -- (12.068,3.206) -- (12.135,3.214) -- (12.163,3.207) -- (12.195,3.188) -- (12.240,3.198) -- (12.282,3.183) -- (12.314,3.191) -- (12.345,3.181) -- (12.370,3.188) -- (12.395,3.181) -- (12.414,3.187) -- (12.435,3.180) -- (12.452,3.185) -- (12.469,3.179) -- (12.487,3.183) -- (12.499,3.178) -- (12.514,3.181) -- (12.525,3.177) -- (12.536,3.179) -- (12.548,3.174) -- (12.581,3.173) -- (12.649,3.157) -- (12.717,3.129) -- (12.784,3.080) -- (12.835,3.020) -- (12.873,2.951) -- (12.884,2.916) -- (12.892,2.903) -- (12.893,2.889) -- (12.902,2.874) -- (12.901,2.858) -- (12.912,2.841) -- (12.910,2.822) -- (12.922,2.802) -- (12.919,2.779) -- (12.932,2.754) -- (12.929,2.726) -- (12.944,2.694) -- (12.939,2.659) -- (12.960,2.616) -- (12.953,2.566) -- (12.975,2.532) -- (12.985,2.505) -- (12.980,2.429) -- (13.021,2.378) -- (13.045,2.337) -- (13.057,2.295) -- (13.061,2.221) -- (13.093,2.165) -- (13.100,2.139) -- (13.096,2.114) -- (13.076,2.089) -- (13.024,2.069) -- (13.006,2.018) -- (12.989,1.987) -- (12.999,1.962) -- (12.999,1.939) -- (13.009,1.927) -- (13.011,1.913) -- (13.076,1.822) -- (13.085,1.776) -- (13.070,1.720) -- (13.045,1.672) -- (13.042,1.657) -- (13.032,1.645) -- (13.029,1.620) -- (13.015,1.603) -- (13.019,1.564) -- (13.005,1.526) -- (13.004,1.493) -- (12.988,1.479) -- (12.967,1.481) -- (12.940,1.458) -- (12.935,1.427) -- (12.945,1.379) -- (12.940,1.359) -- (12.883,1.295) -- (12.879,1.276) -- (12.867,1.259) -- (12.862,1.243) -- (12.852,1.238) -- (12.842,1.242) -- (12.825,1.234) -- (12.818,1.218) -- (12.813,1.183) -- (12.771,1.151) -- (12.748,1.120);
\draw[line width=1pt,dash pattern=on 0pt off 2.4pt] (12.748,1.120) -- (12.200,0.900);
\end{scope}
\draw[line width=0.4pt] (10.100,0.000) rectangle (14.300,5.400);
\fill (12.200,0.900) circle (1.2pt);
\fill[white,draw=black,line width=0.4pt] (13.088,2.100) circle (1.1pt);
\fill[white,draw=black,line width=0.4pt] (12.994,1.482) circle (1.1pt);
\fill[white,draw=black,line width=0.4pt] (12.855,1.238) circle (1.1pt);
\fill[white,draw=black,line width=0.4pt] (12.748,1.120) circle (1.1pt);
\draw[line width=0.4pt] (10.700,0.000) -- ++(0,-0.08) node[below,inner sep=1.5pt] {$47.5$};
\draw[line width=0.4pt] (12.200,0.000) -- ++(0,-0.08) node[below,inner sep=1.5pt] {$q=48$};
\draw[line width=0.4pt] (13.700,0.000) -- ++(0,-0.08) node[below,inner sep=1.5pt] {$48.5$};
\draw[line width=0.4pt] (14.300,0.900) -- ++(0.08,0) node[right,inner sep=1.5pt] {$0$};
\draw[line width=0.4pt] (14.300,2.400) -- ++(0.08,0) node[right,inner sep=1.5pt] {$\frac12 i$};
\draw[line width=0.4pt] (14.300,3.900) -- ++(0.08,0) node[right,inner sep=1.5pt] {$i$};
\end{tikzpicture}
\caption{The rectangle of \cref{fig:crossing}, computed for the satellite $H$ of the main cardioid at the internal angle $\frac1{32}$, so that $n=k=32$, and for $q=48$. Left: $\frac q2\le\operatorname{Re}T\le2q$, $-1\le\operatorname{Im}T\le2$, with the horizontal scale $\frac1{12}$ of the vertical one; the upper side is cut at $\operatorname{Im}T=2$, while the rectangle of the text reaches up to $\operatorname{Im}T=C_0+1$. Light gray: $H$. Thin: the ray of the angle $\vartheta_0=1/(2^{32}-1)$ that bounds the wake of $H$; it makes one small wave in each turn of depth, seen at equal scales as the wavy curve at the top of the right panel. Thick: the path (a)--(e) of the proof of \cref{st:cr.crossing}, which leaves the ray of the sibling at its point of depth $44$ turns; here (c) is too short to be seen and (d) is a single point. Right: the dashed box at equal scales, with the ray of the sibling, computed down to the depth of $240$ turns, and open circles at the depths of $2q$, $3q$, $4q$ and $5q$ turns; the dotted segment from the last circle to the landing point $T=q$ is not computed. At the depth of $q-4=44$ turns, where \cref{st:ch.ray} starts for large $p$, the ray of the sibling is at the distance $4.3$ from $q$, more than $q^{1/4}\approx2.6$; so at this $q$ the bound $|T-q|<q^{1/4}$ holds only from the depth of about $46$ turns on, as far as the ray is computed. $N_j$ is not drawn.}\label{fig:crossing-computed}
\end{figure}

\begin{proof}
\emph{The copy in the strip.} Let $r=20\pi/q$, which is at most the number $r_0$ of \cref{st:ch.copy}
for large $p$. At the root, $|e(t)-1|\le2\pi t\le2\pi p^{-\theta}\le2\pi/q^2<r$. Suppose that $|\mu-1|\ge r$ somewhere on $N$, and let $Q$ be the component through $\hat c$ of $\{c\in N:|\mu(c)-1|\le r\}$. By \cref{st:ch.copy}(c),
$Q$ contains a point with $|\mu-1|=r$. By \cref{st:ch.copy}(a)
and~(b), every point of $Q$ has the coordinate $T=2\pi i/\log\mu$ of \cref{st:ch.strip}, with $\operatorname{Re}T>0$ and $0\le\operatorname{Im}T\le C_0$. At $\hat c$ we have $T=1/t\ge p^\theta\ge q^2>2q$, and at a point with $|\mu-1|=r$ we have $|\log\mu|=(1+o(1))\,20\pi/q$ and $|T|=(1+o(1))\,q/10<q/2$.

On $\mathcal R$ we have $|T|\ge q/2>R_T$, so $T\mapsto\psi_H(e^{2\pi i/T})$ is injective there (\cref{st:ch.strip}(a)), and we identify the points of $\mathcal R$ with their parameters. The set $Q$ is compact and connected. By \cref{st:ch.bump}
with $g=-\operatorname{Re}T$, the component $Q_1$ through $\hat c$ of $\{c\in Q:\operatorname{Re}T\ge q/2\}$ contains a point $P$ with $\operatorname{Re}T=q/2$. By \cref{st:ch.bump}
with $g=\operatorname{Re}T$ on $Q_1$, the component $Q_2$ through $P$ of $\{c\in Q_1:\operatorname{Re}T\le2q\}$ contains a point with $\operatorname{Re}T=2q$. So $Q_2\subset\mathcal R$ is compact and connected, it meets both vertical sides, and it does not meet the horizontal sides, since $0\le\operatorname{Im}T\le C_0$ on it.

\emph{A path across the rectangle.} We build a path in $\mathcal R$ from the lower side to the upper side that misses $N$ (\cref{fig:crossing}, p.~\pageref{fig:crossing}, and \cref{fig:crossing-computed}). The wake $\mathcal W$ of $H$ is bounded by the two parameter rays that land at the root $r_H$, and it is the set of parameters at which the cycle of the parent of $H$ is repelling with the portrait it has at $r_H$ \cite[Theorem~1.2]{Mil00}. It contains $H$ \cite[Lemma~6.1]{Mil00}, and hence the closure of $H$ minus $r_H$, since the closure of $H$ lies in $M$ and the boundary of $\mathcal W$ meets $M$ only at $r_H$. The copy $N$ is connected, lies in $M$ and does not contain $r_H$, so it misses the boundary of $\mathcal W$, and since $\hat c\in\partial H\setminus\{r_H\}$ lies in $\mathcal W$, we get $N\subset\mathcal W$. Moreover $N$ meets the closure of $H$ only at $\hat c$ (\cref{st:ch.wake}).
\begin{enumerate}
\item The segment from $T=q-i$ to $T=q$. Its points with $\operatorname{Im}T<0$ lie in $H$, by \cref{st:ch.strip}(b), and its endpoint $T=q$ is the root of $S$ (\cref{st:ch.child}), a point of $\partial H$ other than $\hat c$. So the segment misses $N$.
\item The ray of $S$ at the angle $\gamma$, from its landing point to its point $c_1$ of depth $n(q-4)$. By \cref{st:ch.ray} it lies in $|T-q|<q^{1/4}$, and $0\le\operatorname{Im}T\le C_0$ on it, by \cref{st:ch.strip}(c); so it lies in the interior of $\mathcal R$. Only its landing point is in $M$.
\item The arc of the equipotential of depth $n(q-4)$ from $c_1$ to the point $c_0$ of the same depth on the ray of $H$ at the angle $\vartheta_0$, through the angles in $[\vartheta_0,\gamma]$. Along it $T$ changes by $O(2^{-3n})$, and $T=q+O(U)$ at $c_0$, by \cref{st:cn.connector}. Its points lie outside $M$, so $0\le\operatorname{Im}T\le C_0$ on it, and it lies in the interior of $\mathcal R$. Let $T_1$ be the coordinate of $c_0$.
\item On the vertical line $\operatorname{Re}T=\operatorname{Re}T_1$, let $T_2$ be the highest point in $\mathcal R$ that lies on one of the two parameter rays that land at $r_H$. The set of such points is compact, since $r_H$ is not in $\mathcal R$, and it contains $T_1$. At such a point $|T|/q\to1$, so $|\lfloor q/2\rfloor v|\to\pi$, and \cref{st:fl.coarse} with $\lfloor q/2\rfloor$ in place of $J$ gives $G_c(0)\le C2^{-n\lfloor q/2\rfloor}$; so its depth $nd_2$ has $d_2\ge q/3$. By \cref{st:ra.displacement}, a point of depth $nd$ with $d\ge q/3$ has $T=-d(1+o(1))$ on the ray at the angle $\vartheta_1$, which has negative real part, and $T=d+O(U)$ on the ray at the angle $\vartheta_0$. So $T_2$ lies on the ray at the angle $\vartheta_0$, with $d_2=\operatorname{Re}T_2+O(U)=q+O(U)$. Follow this ray from $T_1$ to $T_2$. All depths in between are $n(q+O(U))$, so this part has $T=q+O(U)$; it lies outside $M$, so $0\le\operatorname{Im}T\le C_0$ on it, and it lies in the interior of $\mathcal R$.
\item The vertical segment from $T_2$ up to the upper side of $\mathcal R$. Its points above $T_2$ lie on neither ray that bounds $\mathcal W$, and $r_H\notin\mathcal R$, so they lie in one component of the complement of $\partial\mathcal W$. The upper side lies in the parent of $H$ and outside the closure of $\mathcal W$, by \cref{st:ch.strip}(b). Hence the segment above $T_2$ misses $\mathcal W$, and so $N$.
\end{enumerate}
The union of these parts is a path $\Gamma$ in $\mathcal R$ from the point $q-i$ of the lower side to a point of the upper side. Its other points lie in the interior of $\mathcal R$, and it misses $N$, hence $Q_2$.

\emph{The contradiction.} The compact sets $\Gamma$ and $Q_2$ have positive distance. Replace $\Gamma$ by a polygonal path with the same endpoints, within less than this distance of $\Gamma$ and with its other points in the interior of $\mathcal R$, and remove its loops; the result is a simple arc $\Gamma'$ that misses $Q_2$. By the Jordan curve theorem, applied to $\Gamma'$ closed up along either half of the boundary of $\mathcal R$, the set $\mathcal R\setminus\Gamma'$ has exactly two components, one containing the left side of $\mathcal R$ without its corners and the other containing the right side without its corners. The connected set $Q_2$ lies in $\mathcal R\setminus\Gamma'$ and meets both vertical sides away from the corners, which is impossible. Hence $|\mu-1|<20\pi/q$ on $N$.

\emph{The bounds.} Now \cref{st:ch.copy}(c)
gives $Q=N$, and puts $N$ in the closed disk of radius $Cs_H(20\pi/q+2\pi/q^2)$ about $\hat c$; its diameter is at most $42\pi Cs_H/q$. By \cref{st:ch.copy}(a)
and~(b), every point of $N$ has the coordinate $T$, with $0\le\operatorname{Im}T\le C_0$. With $v=\log\mu$ and \eqref{eq:chart:T}, and since $|v|\le2|\mu-1|$, this gives
\[
0\le\log|\mu|=\operatorname{Re}v\le\frac{C_0}{2\pi}|v|^2\le\frac{800\pi C_0}{q^2}.\qedhere
\]
\end{proof}

\needspace{4\baselineskip}
\subsection{Proof of \texorpdfstring{\cref{thm:multiplier,thm:main}}{Theorems 1.3 and 1.1}}\label{ssec:cr.proofs}
\begin{proof}[Proof of \cref{thm:multiplier}]
Let the nest, $\theta$, $j$ and $p$ be as in the theorem. In the setting of \cref{sec:strip}, where complex conjugation reduces the theorem to the case $0<t\le p^{-\theta}$, the copy $N_j$ is the copy $N=N_{H'}$ of \cref{ssec:cr.crossing}, and $\mu$ is the multiplier of the theorem. So the theorem is \cref{st:cr.crossing}, with the constant $\max(800\pi C_0,42\pi C)$, where $C$ is that of \cref{st:ch.copy},
and with $p_0$ the bound for large $p$ in the proposition, which depends only on $\theta$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Let $N_0\supset N_1\supset\cdots$ be a satellite nest with unbounded denominators. If $N_0\ne M$, let $M=N_0'\supset N_1'\supset\cdots$ be the satellite nest with the same rotation numbers. It has the same denominators, and if the diameters of the $N_j'$ tend to $0$, then so do those of the $N_j$, by \cref{st:pr.tuning}. So for the first assertion we may assume that $N_0=M$.

Let $\theta$, $b$ and $C'$ be the constants $\theta$, $b$ and $C$ of \cref{thm:disk}, let $C$ be the constant of \cref{thm:multiplier}, and let $p_0$ be so large that both theorems apply to this $\theta$ for $p\ge p_0$. The denominators are unbounded, so there are infinitely many records, and they tend to infinity. Let $p=q_j\ge p_0$ be a record, let $H$ be the main component of $N_{j-1}$, and let $s_H$ be its conformal radius at its center. If $q_{j-1}<p^\theta$ or $|t_j|\ge p^{-b}$, then by \cref{thm:disk} the copy $N_j$ lies in a disk of radius $C'p^{-9/10}s_H$. Otherwise $q_{j-1}\ge p^\theta$ and $|t_j|<p^{-b}<p^{-\theta}$, so \eqref{eq:hyp} holds, and by \cref{thm:multiplier} the diameter of $N_j$ is at most $Cs_H/\lfloor p^{\theta/2}\rfloor$.

By the Schwarz--Pick lemma $s_H\le2$, since $\psi_H$ maps $\D$ into $H\subset D(0,2)$. So the diameters of the copies $N_j$ at the records $q_j$ tend to $0$. The copies are nested, so their diameters decrease, and therefore all of them tend to $0$. By the first paragraph this holds also if $N_0\ne M$, and the copies intersect in one parameter $c$.

Local connectivity follows from Schleicher's results on fibers in the form of the criterion \cite[Lemma~B.16]{JasA}: if $c\in\tau_j(M)$ for a family of simple tunings $\tau_j$ with $\bigcap_j\tau_j(M)=\{c\}$, then the fiber of $c$ is trivial \cite[Theorem~3.1 and the proof of Corollary~3.2]{Sch99} and $M$ is locally connected at $c$ \cite[Proposition~3.5]{Sch04}. The tuning map of every small copy of $M$, primitive or satellite, is a simple tuning in the sense of the same paper \cite[Definition~B.1]{JasA}. For $j\ge1$ each $N_j$ is a small copy of $M$, the satellite copy of $N_{j-1}$ at $t_j$, also when $N_0$ is a small copy, so the criterion applies to the tuning maps of the $N_j$.
\end{proof}
\appendix
\addtocontents{toc}{\protect\needspace{4\baselineskip}}
\contentspart{Appendices}
\section{Deferred proofs}\label{app:routine}
This appendix contains the proofs of \cref{st:fin.orbit,st:fin.near}; the linearization at the fixed point on the boundary of a basin, used in the proof of \cref{st:vx.parent}; the proof that this fixed point is a vertex, a step in the proof of \cref{st:vx.order}(a); the proof of \cref{st:st.incidence}(b); and the end of the proof of \cref{st:ra.collars}.

\subsection{The critical orbit along the multiplier chart}\label{rt:fin.orbit}
We prove \cref{st:fin.orbit}, in its notation. We begin with (c) and the bound $|c|\le3$, which (a) and (b) use.

(c) Let $|\mu|<1$. The points of the attracting cycle are simple roots of the equation $F(z)=z$ at $c=\psi_H(\mu)$. We continue them along paths in $D(0,1+\varkappa)\setminus\{1\}$. As long as this is possible, their derivatives under $F$ are equal to $\mu$, by the identity theorem. The points stay bounded on compact sets of parameters, and a limit of them at a parameter $\mu\ne1$ is a root of $F(z)=z$ with derivative $\mu\ne1$, hence a simple root. So the continuation never stops, and different points of the cycle do not come together. A loop around $1$ generates the fundamental group of $D(0,1+\varkappa)\setminus\{1\}$, and it takes the cycle to itself as a set: for the main cardioid the cycle is the fixed point $\mu/2$, and for a satellite component this is part of Proposition~10.9(a) of \cite{JasB}, applied to the cycle born at the root of $H$. This proves (c). Part (a) of the same proposition also gives the last assertion of the lemma, on $W$ at $\mu=1$.

Next, $\psi_H$ maps $\D$ into $H\subset D(0,2)$, and hence $\overline\D$ into $\overline{D(0,2)}$. So $s_H\le2$ by the Schwarz--Pick lemma, and $|\psi_H'|\le2C$ on $D(0,1+\varkappa/2)$ by \cref{st:2.3}(a). If $\varepsilon_F\le\varkappa/2$ and $\varepsilon_F\le2/C$, it follows that $|c|\le3$ for $|\mu|<1+\varepsilon_F/4$. For the main cardioid this is clear from $\psi(\mu)=\mu/2-\mu^2/4$.

(a) and (b). We take $\varepsilon_F\le a$, where $a$ is the constant of \cite[Corollary~10.7]{JasB}. If $\mu=0$, then $c=c_H$, the critical orbit is periodic, and $G_c(0)=0$. Let $\mu\ne0$, and suppose that (a) or (b) fails. If (b) fails, then $z_s=z_{s'}$ for some $0\le s<s'\le jn$, and all positive images of $0$, the points $z_l$ with $l\ge1$, are among $z_1,\dots,z_{s'}$, so there are at most $jn$ of them. If (a) fails, then $G_c(c)=2G_c(0)\ge2^{1-jn}$. In both cases \cite[Corollary~10.7]{JasB}, with $jn/l$ in the role of $k$, applies to every cycle of exact period $l$ dividing $jn$ and with nonzero multiplier $m$, as $|c|\le3$, and gives $\log|m|\ge al^2/(jn)^2$. If $\mu\ne1$, we take the cycle $W$ of (c), with $l=n$ and $m=\mu$, and this contradicts $\log|\mu|<\varepsilon_F/j^2\le a/j^2$. If $\mu=1$, we take the parabolic cycle, of exact period $n_-$ and multiplier $\xi$ if $H$ is a satellite component, and the fixed point of multiplier $1$ at $c=\frac14$ for the main cardioid. Its multiplier has modulus $1$, a contradiction.

\subsection{The critical orbit near the root}\label{rt:fin.near}
We prove \cref{st:fin.near}, in its notation.

We have $|\mu|<1+\varepsilon_F/4$, so \cref{st:fin.orbit} applies with $j=2$; $W$ is defined for $\mu\ne1$, and $|c|\le3$.

(a) If $|\mu|\le1$, then $|\mu|<1+\varepsilon_F/j^2$ for every $j\ge2$, and \cref{st:fin.orbit} for all $j$ shows that the critical orbit is infinite and that $G_c(0)=0$. Let $|\mu|>1$. Then $|\mu-1|\le c_*/N$, and with $\Delta(m)=\inf_{h\ge1}|1-m^{-h}|$ as in \cite[\S10.5]{JasB}
\[
\Delta(\mu)\le|1-\mu^{-1}|=\frac{|\mu-1|}{|\mu|}<\frac{c_*}N\le\varepsilon_A .
\]
If the critical orbit is finite with $N'$ points, or unbounded with $N'$ the first index with $|z_{N'}|\ge10^4$, then \cite[Lemma~10.6(a),(b)]{JasB}, applied to $W$, give
\[
N'\ge\frac n{C_A\Delta(\mu)}>\frac{nN}{C_Ac_*}\ge4Nn\ge Nn+5,
\]
since $Nn\ge2$. In the finite case the $N'$ points $z_0,\dots,z_{N'-1}$ are distinct, and $G_c(0)=0$. In the escaping case $z_0,\dots,z_{N'}$ are distinct, since an orbit with a repetition is finite, and \cite[Corollary~10.7]{JasB} gives $G_c(z_{N'-1})<16$, so $G_c(0)=2^{1-N'}G_c(z_{N'-1})<2^{5-N'}<2^{-Nn}$. If the orbit is infinite and bounded, there is nothing to prove.

(b) If $z_l\in W$ for some $l\le(N-1)n$, then the critical orbit is finite and consists of at most $l+n\le Nn$ points, since $W$ has period $n$. This contradicts (a).

\subsection{Linearization at the fixed point on the boundary of a basin}\label{rt:linear}
In the setting of \cref{sec:vertices} let $c\in H$, let $y=b_i^{-1}(1)$ be the fixed point of $F$ on $\partial D_i$, and suppose that $y$ is a repelling fixed point of $f^m$ with multiplier $\lambda$, where $m$ divides $n$, and $r=n/m$. Let $\beta$ be the multiplier \eqref{eq:vx.beta} of $B$ at $1$. We construct a map $E$ that satisfies the hypothesis of \cref{st:cyl.area} with $\beta$, $\lambda$ and $r$, so that $\lambda^r$ has a logarithm $\nu$ with $|\nu|^2\le2\log|\lambda|\log\beta$.

Let $\Phi$ be the inverse of a linearizing coordinate of $B$ at its repelling fixed point $1$ that takes the inside of the circle to the upper half-plane. It is univalent on a half-disk $\HH\cap D(0,\rho)$, and $\Phi(\beta w)=B(\Phi(w))$ for $|w|<\rho/\beta$. Let $\psi$ be a linearizing coordinate of $f^m$ at $y$, univalent on a neighborhood $N$ of $y$, with $\psi\circ f^m=\lambda\psi$. As $b_i^{-1}$ extends continuously to $\overline\D$ (\cref{st:vx.basins}(b)), the point $b_i^{-1}(\Phi(w))$ lies in $N$ for small $w$, and $E(w)=\psi(b_i^{-1}(\Phi(w)))$ is a germ with $E(\beta w)=\lambda^rE(w)$, since $b_i^{-1}\circ B=F\circ b_i^{-1}=f^{mr}\circ b_i^{-1}$. We extend it to $\HH$ by $E(w)=\lambda^{rj}E(\beta^{-j}w)$ for large $j$. It does not vanish, since $y\notin D_i$.

Let $E(w)=\lambda^sE(w')$ with an integer $s$, which we may take nonnegative after exchanging $w$ and $w'$. The relation persists if we replace $w$ and $w'$ by $\beta^{-j}w$ and $\beta^{-j}w'$, and we take $j$ so large that $x=b_i^{-1}(\Phi(\beta^{-j}w))$ and the points $f^{tm}(x')$, $0\le t\le s$, where $x'=b_i^{-1}(\Phi(\beta^{-j}w'))$, lie in $N$. Then $\psi(x)=\psi(f^{sm}(x'))$, so $x=f^{sm}(x')$, by the injectivity of $\psi$ on $N$. As $x$ and $x'$ lie in $D_i$ and $f^{sm}(D_i)=D_{i+sm}$, the number $r$ divides $s$, and $x=F^{s/r}(x')$. In the coordinate $b_i$ this says $\Phi(\beta^{-j}w)=B^{s/r}(\Phi(\beta^{-j}w'))=\Phi(\beta^{s/r-j}w')$ for large $j$, and the injectivity of $\Phi$ gives $w/w'=\beta^{s/r}$. So $E(w)/E(w')\in\lambda^\Z$ only if $w/w'\in\beta^\Z$, as \cref{st:cyl.area} requires.

\subsection{The vertices on the boundaries of the basins}\label{rt:contact}
We show that for $c\in H$ the fixed point $y=b_i^{-1}(1)$ of $F$ on $\partial D_i$ is a point of $\VV$. If $y$ is a point of $\VV$ at one parameter of $H$, then this point of $\VV$ lies on $\partial D_i$ at every $c\in H$, by \cref{st:vx.basins}(c), and as it is fixed by $F$, it is $y$. So it suffices to consider real $\mu$ close to $1$. The point $y$ is a repelling fixed point of $F$, by \cref{st:vx.basins}(c), and \cref{rt:linear} with $m=n$ and $r=1$ gives a logarithm $\nu$ of $F'(y)$ with $|\nu|^2\le2\log|F'(y)|\log\beta\le2|\nu|\log\beta$, so $|\nu|\le2\log\beta$. Let $\mu$ increase to $1$ along the real axis. Then $\beta\to1$, by \eqref{eq:vx.beta}, so $F'(y)\to1$, and every limit point of $y$ is a fixed point of $F$ with multiplier $1$ at the root of $H$. At the root every cycle other than the parabolic one is repelling \cite[proof of Lemma~6.1]{Mil00}, so these limit points lie on the parabolic cycle, which is the limit of $\VV$. At the root each point $z_*$ of the parabolic cycle has $k$ attracting petals for $F$, as in \cref{ssec:cc.route} \cite[7.2, 7.6 and 7.10]{Mil90}, so it is a fixed point of $F$ of multiplicity $k+1$ \cite[(7.1) and 7.6]{Mil90}. By Rouch\'e's theorem there is a disk $D$ about $z_*$ in which $F$ has exactly $k+1$ fixed points, counted with multiplicity, at all parameters close to the root. As $\mu\uparrow1$ the points of $W$ tend to the parabolic cycle, $k$ of them to each of its points \cite[Proposition~10.9(a)]{JasB}, so for $\mu$ close to $1$ exactly $k$ of them lie in $D$. The continued point of $\VV$ near $z_*$ also lies in $D$; it is fixed by $F$, and it is not a point of $W$, since its period $n_-$ is less than $n$. So these $k+1$ distinct points are all the fixed points of $F$ in $D$. For real $\mu$ close to $1$ the point $y$ lies in such a disk about a point of the parabolic cycle, and it is not a point of $W$, since it lies in the Julia set. Hence $y\in\VV$ for real $\mu$ close to $1$.
\subsection{The rays of the angles \texorpdfstring{$\gamma_d$}{gamma d} at the center of \texorpdfstring{$H$}{H}}\label{ssec:rt.incidence}
We prove (b) of \cref{st:st.incidence}, in the notation of \cref{ssec:st.incidence}; (a) is proved and (c) is cited there.

The critical values of $F$ are the points of the critical orbit, and by (a) the only one in $\mathcal S_1$ is $c_H\in\Gamma$. The set $\Gamma\cap\mathcal S_1$ is an arc that ends on $\partial\mathcal S_1$, so $\Omega$ is a simply connected domain without critical values of $F$, and $F^{-1}$ has $2^n$ branches on $\Omega$, with disjoint images. On $\Omega\cap D_1$, the preimage under $b_1$ of $\D\setminus[0,1)$, the map $F$ is $b\mapsto b^2$, so exactly two of these branches take values in $D_1$ there. Let $g_0$ be the one with values in $b_1^{-1}(\{\operatorname{Im}b>0\})$ and $g_1$ the other one. They act on $\Omega\cap D_1$ as stated in (b). The map $F$ takes $\partial\mathcal S_1=R_c(\vartheta_0)\cup R_c(\vartheta_1)\cup\{\alpha_1\}$ into itself, since $2^n\vartheta_0\equiv\vartheta_0$ and $2^n\vartheta_1\equiv\vartheta_1$, and it takes $\Gamma$ into itself. As $F(g_i(\Omega))=\Omega$, the connected set $g_i(\Omega)$ meets neither $\partial\mathcal S_1$ nor $\Gamma$. It meets $D_1\subset\mathcal S_1$, so $g_i(\Omega)\subset\Omega$.

The points of $\mathcal S_1$ outside $K_c$ form the rays $R_c(x)$ with $\vartheta_0<x<\vartheta_1$, and in the B\"ottcher coordinate this set is $\{s\,e(x):s>1,\ \vartheta_0<x<\vartheta_1\}$. There $F$ is $w\mapsto w^{2^n}$, and $g_i$ maps this set into itself, since $F^{-1}(K_c)=K_c$ and $\Gamma\subset K_c$. So $g_i$ is a continuous branch of $w\mapsto w^{1/2^n}$ on it, and there is an integer $j_i\in[0,2^n)$ with $g_i(R_c(x))=R_c((j_i+x)/2^n)$ for all $x\in(\vartheta_0,\vartheta_1)$.

It remains to show that $j_0=A$ and $j_1=B$. Let $P_y$ be the landing point of the internal ray of angle $y$ of $D_1$. By (c) for the digits $01$ and $10$, the rays $R_c(0.\overline{AB})$ and $R_c(0.\overline{BA})$ land at $P_{1/3}$ and $P_{2/3}$. These points lie in $\overline{D_1}\setminus\{\alpha_1\}\subset\mathcal S_1$ and not on $\Gamma$, so in $\Omega$. The branch $g_0$ takes the internal ray of angle $\frac23$ onto the internal ray of angle $\frac13$, so $g_0(P_{2/3})=P_{1/3}$, as $b_1^{-1}$ is continuous on $\overline\D$ (\cref{st:vx.basins}(b)). Hence the ray $g_0(R_c(0.\overline{BA}))=R_c((j_0+0.\overline{BA})/2^n)$ lands at $P_{1/3}$, and so does $R_c(0.\overline{AB})=R_c((A+0.\overline{BA})/2^n)$. The map $F$ takes both rays onto $R_c(0.\overline{BA})$, multiplying the escape potential by $2^n$, and it is injective near $P_{1/3}$, which lies in the Julia set and is therefore not a critical point of $F$. So the two rays have common points near $P_{1/3}$, they coincide, and $j_0=A$. In the same way $g_1$ takes the internal ray of angle $\frac13$ onto that of angle $\frac23$, and the rays $R_c((j_1+0.\overline{AB})/2^n)$ and $R_c(0.\overline{BA})=R_c((B+0.\overline{AB})/2^n)$ both land at $P_{2/3}$, so $j_1=B$.

\subsection{The collars at a vertex}\label{rt:collars}
We complete the proof of \cref{st:ra.collars}, with the notation of its first paragraph.

\emph{Simplicity and disjointness.} In the chart at $w_i$ the panels of the edges $(w_i,w_{i+h})$ and $(w_{i+h},w_{i+2h})$ over $I$ form one map, the restriction to $[0,4\pi]\times I$ of the map $\Phi$ of the proof of \cref{st:ra.step}, formed with $I$ in place of $I_1$. Let $\Phi_0(\chi,\lambda)=x_\lambda(\chi)$, as in that proof. The two cases of $\Phi$ agree at $\chi=2\pi$, and on each half $\Phi-\Phi_0$ is $o(1)$ with its first derivatives, as shown there. So $\Phi_0^{-1}\circ\Phi$ is continuous and within $o(1)$ of the identity, and its two restrictions are continuously differentiable with derivatives within $o(1)$ of the identity. On the convex rectangle it is therefore the identity plus a map with Lipschitz constant $o(1)$, and it is injective.

Now let points of the arcs of the edges $(w_i,w_{i+h})$ and $(w_j,w_{j+h})$, of levels in $I$, coincide. Then the disks $D(w_i,A_I|\delta_i|)$ and $D(w_j,A_I|\delta_j|)$ meet, and by \cref{st:ed.variation}(c) we have $j=i+bh$ with $|b|\le2A_I+1$, so the two edges are at the same vertex. In the chart at $w_i$ the chart at $w_j$ is $x\mapsto b+o(1)+(1+o(1))x$, by \cref{st:ed.phases}(b). If $|b|\ge2$, the real parts of the two arcs lie within $o(1)$ of $[0,1]$ and of $[b,b+1]$, which is impossible. If $b=1$, the injectivity of $\Phi_0^{-1}\circ\Phi$ shows that two arcs of the two panels meet only if they have the same level and the point is the seam between them. If $b=0$, the two arcs lie in one panel, and by the same injectivity a point of the panel determines its level and its parameter $\chi$. The case $b=-1$ is the case $b=1$ with the roles exchanged. Hence the curves $\Gamma_R$, $\log R\in I$, are Jordan curves, they are disjoint, and curves at different vertices are disjoint.

\emph{The vertex and the points of $W$.} The curve $\Gamma_R$ winds once positively around the vertex $\alpha$. The vertex is a fixed point of $F$ outside $W$, so it lies in none of the disks $D(w_i,A_I|\delta_i|)$, by \cref{st:ed.variation}(b). In such a disk, which is convex, each arc is homotopic, with fixed ends and without meeting $\alpha$, to the path that goes from its start straight down to $w_i$, along the segment from $w_i$ to $w_{i+h}$ and straight up to its end. The vertical connectors of consecutive arcs cancel, so $\Gamma_R$ is homotopic in $\C\setminus\{\alpha\}$ to the polygon $w_i,w_{i+h},\dots,w_{i+(k-1)h}$. Now fix $k$ above the cutoffs and let $\mu$ increase from $e^{-1/J}$ to $1$. For each of these $\mu$ the vertex lies outside the disks $D(w_i,A_I|\delta_i|)$, which contain the sides of the polygon, so the winding number of the polygon around $\alpha$ is constant. As $\mu\to1$, the polygon is, by \cref{st:cy.root}(a), (c), up to an error that is small compared with its size, the regular polygon $\alpha+\varsigma\zeta_k^jd_i(0)$, $0\le j<k$, run through in the positive sense, so this winding number is one.

Near each arc the inside of $\Gamma_R$ lies above the arc, in the chart of its edge, since $\Gamma_R$ winds positively around $\alpha$ and the arc runs with increasing real part.

The points $w_i$ of $W$ whose vertex is $\alpha$ lie outside $\overline{\Delta_R}$. The segment from $w_i$ up to the seam $w_i+\delta_ix_\lambda(0)$ lies on the imaginary axis of the chart at $w_i$ and in $D(w_i,A_I|\delta_i|)$, and only the seam of it lies on $\Gamma_R$. Indeed, as in the proof of disjointness, an arc that meets this segment is the arc of $(w_{i+bh},w_{i+(b+1)h})$ for some $b$ with $|b|\le2A_I+1$, and its real parts in the chart at $w_i$ lie within $o(1)$ of $[b,b+1]$, so $b$ is $0$ or $-1$. The arc of $(w_i,w_{i+h})$ starts at the seam and the arc of $(w_{i-h},w_i)$ ends there, both with real part increasing. Near the seam, $\Gamma_R$ consists of the end of one arc and the start of the next, which in the chart at $w_i$ form a graph over the real part, by \cref{st:ra.collars}(b) and \cref{st:ed.phases}(b), with the inside above it. So the points of the segment just below the seam lie outside, and hence $w_i\notin\overline{\Delta_R}$.

The points of $W$ whose vertex is another vertex $\beta$, and the curve $\Gamma_R$ at $\beta$, lie outside $\overline{\Delta_R}$ at $\alpha$. Indeed this holds for $\mu$ close to $1$ with $k$ fixed, since then $\Gamma_R$ at $\alpha$ is close to $\alpha$ and the points and curve at $\beta$ are close to $\beta$. As $\mu$ decreases from such a value to $e^{-1/J}$, the curve at $\alpha$ never meets the curve at $\beta$, by the disjointness shown above, nor a point of $W$ at $\beta$, since by \cref{st:ed.variation}(b) the only points of $W$ in the disks $D(w_i,A_I|\delta_i|)$ that contain its arcs have the vertex $\alpha$. So the points and the curve at $\beta$ stay outside $\overline{\Delta_R}$ at $\alpha$, and the closed insides at different vertices are disjoint. Let $R'>R$ with $\log R'\in I$. In the chart of an edge, the vertical segment at the abscissa $\frac12$ from the arc of level $\log R$ up to the arc of level $\log R'$ meets $\Gamma_R$ only at its lower end, from which it enters $\Delta_R$. So $\Gamma_{R'}$, which is connected and disjoint from $\Gamma_R$, lies in $\Delta_R$. Finally $|c|\le2$, $W\subset D(0,3)$ and $|\delta_i|\le6$, so $\Gamma_R\subset D(0,3+6A_I)$.
\section*{Terms and constants}
This list shows where selected terms and constants are defined.

\newcommand{\glitem}[2]{\par\vskip 0pt plus 1pt\noindent\hangindent=1em\hangafter=1 #1\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfil\mbox{#2}{\parfillskip=0pt\finalhyphendemerits=0\par}}
\newcommand{\glhead}[1]{\par\medskip\noindent\textbf{#1}\par\nopagebreak\smallskip}

\begin{multicols}{2}
\glhead{Terms}
\glitem{\emph{absolute}}{\cref{sec:intro}, p.~\pageref{gl:absolute-intro}; \cref{ssec:st.setting}, p.~\pageref{gl:absolute}}
\glitem{\emph{admissible}}{\cref{st:sp.pair}, p.~\pageref{st:sp.pair}}
\glitem{\emph{arm}}{\cref{ssec:vx.basins}, p.~\pageref{gl:arm}}
\glitem{\emph{based disk}}{\cref{ssec:ac.setup}, p.~\pageref{gl:based-disk}}
\glitem{\emph{block}}{\cref{sec:intro}, p.~\pageref{gl:block}; \cref{ssec:pa.setting}, p.~\pageref{gl:block-def}}
\glitem{\emph{bound $A_0$ holds at $\mu$}}{\cref{ssec:mv.scales}, p.~\pageref{gl:scale}}
\glitem{\emph{chain}}{\cref{ssec:length:return}, p.~\pageref{gl:chain}}
\glitem{\emph{chart} of an edge}{\cref{ssec:cy.setting}, p.~\pageref{gl:edge}}
\glitem{\emph{chart at the turn $j$ in the phase $i$}}{\cref{ssec:fl.notation}, p.~\pageref{gl:chart-turn}}
\glitem{\emph{collar}}{\cref{ssec:ra.collars}, p.~\pageref{gl:collar}}
\glitem{\emph{cusp chart}}{\cref{ssec:chart:conv}, p.~\pageref{gl:cusp-chart}}
\glitem{\emph{cusp height}}{\cref{ssec:chart:conv}, p.~\pageref{gl:cusp-height}}
\glitem{\emph{deficit}}{\cref{ssec:ac.setup}, p.~\pageref{gl:deficit}}
\glitem{\emph{denominators of the chain}}{\cref{ssec:length:return}, p.~\pageref{gl:denominators}}
\glitem{\emph{depth} of a parameter}{\cref{sec:intro}, p.~\pageref{gl:depth-param}}
\glitem{\emph{depth} of a point}{\cref{ssec:length:return}, p.~\pageref{gl:height}}
\glitem{\emph{depth test}}{\cref{st:ra.step}(d), p.~\pageref{gl:depth-test}}
\glitem{\emph{directed coordinate}}{\cref{ssec:cy.setting}, p.~\pageref{gl:directed}}
\glitem{\emph{direction}}{\cref{st:cyl.directions}, p.~\pageref{st:cyl.directions}}
\glitem{\emph{edge}}{\cref{ssec:cy.setting}, p.~\pageref{gl:edge}}
\glitem{\emph{eventually}, $o(1)$}{\cref{ssec:st.setting}, p.~\pageref{gl:eventually}}
\glitem{\emph{excluded point}}{\cref{ssec:cc.class}, p.~\pageref{gl:cut}}
\glitem{\emph{form with cutoffs}}{\cref{ssec:st.setting}, p.~\pageref{gl:cutoffs}}
\glitem{\emph{half disk}, \emph{quarter disk} of a step}{\cref{ssec:mv.steps}, p.~\pageref{gl:half-disk}}
\glitem{\emph{height}}{\cref{ssec:length:return}, p.~\pageref{gl:height}}
\glitem{\emph{incoming coordinate} $A_j$}{\cref{ssec:fl.form}, p.~\pageref{gl:coordinates}}
\glitem{\emph{incoming coordinate} $\phi$}{\cref{st:ro.incoming}, p.~\pageref{st:ro.incoming}}
\glitem{\emph{initial step}}{\cref{ssec:mv.steps}, p.~\pageref{gl:initial-step}}
\glitem{\emph{inverse lift}}{\cref{ssec:ac.setup}, p.~\pageref{gl:inverse-lift}}
\glitem{\emph{inverse lift of order $j$}}{\cite[\S10.4]{JasB}}
\glitem{\emph{join}}{\cref{st:sp.join}, p.~\pageref{st:sp.join}}
\glitem{\emph{large $p$}}{\cref{ssec:st.setting}, p.~\pageref{gl:large-p}}
\glitem{\emph{length $l(d)$ of the pair at depth $d$}}{\cref{st:sp.pair}, p.~\pageref{st:sp.pair}}
\glitem{\emph{level}}{\cref{ssec:ra.collars}, p.~\pageref{gl:level}}
\glitem{\emph{level} $\sigma+o(1)$}{\cref{ssec:ra.collars}, p.~\pageref{gl:level-o}}
\glitem{\emph{lift} of a marked motion}{\cref{ssec:mv.steps}, p.~\pageref{gl:lift-motion}}
\glitem{\emph{lifted path}}{\cref{st:sp.join}, p.~\pageref{st:sp.join}}
\glitem{\emph{main molecule}}{\cref{ssec:length:return}, p.~\pageref{gl:chain}}
\glitem{\emph{marked motion}}{\cref{ssec:mv.steps}, p.~\pageref{gl:marked-motion}}
\glitem{\emph{middle}}{\cref{ssec:ra.setting}, p.~\pageref{gl:middle}}
\glitem{\emph{multiplier chart}}{\cref{ssec:chart:charts}, p.~\pageref{gl:multiplier-chart}}
\glitem{\emph{outgoing coordinate} $b_j$}{\cref{ssec:fl.form}, p.~\pageref{gl:coordinates}}
\glitem{\emph{outgoing function} $\Psi$}{\cref{st:ro.outgoing}, p.~\pageref{st:ro.outgoing}}
\glitem{\emph{pair}}{\cref{st:sp.pair}, p.~\pageref{st:sp.pair}}
\glitem{\emph{panel}}{\cref{ssec:ra.collars}, p.~\pageref{gl:collar}}
\glitem{\emph{parent}}{\cref{ssec:length:return}, p.~\pageref{gl:parent}}
\glitem{\emph{partial return}}{\cref{ssec:ed.setting}, p.~\pageref{gl:partial-return}}
\glitem{\emph{passage}}{\cref{ssec:fl.passage}, p.~\pageref{gl:passage}}
\glitem{\emph{path} of a pair}{\cref{st:sp.pair}, p.~\pageref{st:sp.pair}}
\glitem{\emph{phase}}{proof of \cref{st:le.tune}, p.~\pageref{gl:phases}}
\glitem{\emph{portrait rays}}{\cref{ssec:ra.setting}, p.~\pageref{gl:portrait}}
\glitem{\emph{positive image}}{\cite[\S10.5]{JasB}}
\glitem{\emph{ray of the sibling}}{\cref{sec:intro}, p.~\pageref{gl:ray-sibling}}
\glitem{\emph{record}}{\cref{sec:intro}, p.~\pageref{gl:record}}
\glitem{\emph{satellite nest}}{\cref{sec:intro}, p.~\pageref{gl:nest}}
\glitem{\emph{scale} $J$}{\cref{ssec:fl.notation}, p.~\pageref{gl:scale-J}}
\glitem{\emph{sectors}}{\cref{ssec:ct.piece}, p.~\pageref{gl:sectors}}
\glitem{\emph{sibling}}{\cref{sec:intro}, p.~\pageref{gl:sibling}}
\glitem{\emph{small filled Julia sets}}{proof of \cref{st:le.tune}, p.~\pageref{gl:phases}}
\glitem{\emph{spacing}}{\cref{ssec:cy.setting}, p.~\pageref{gl:spacing}}
\glitem{\emph{step}}{\cref{ssec:mv.steps}, p.~\pageref{gl:step}}
\glitem{\emph{step integral}}{\cref{st:fl.step}, p.~\pageref{st:fl.step}}
\glitem{\emph{time ratio}}{\cref{st:ra.samples}, p.~\pageref{st:ra.samples}}
\glitem{\emph{turn}}{\cref{sec:intro}, p.~\pageref{gl:turn}}
\glitem{\emph{vertex} of $w_i$}{\cref{ssec:ra.setting}, p.~\pageref{gl:vertex-of}}
\glitem{\emph{vertices}}{\cref{ssec:vx.basins}, p.~\pageref{gl:vertices}}
\glitem{\emph{visit}}{\cref{ssec:fl.notation}, p.~\pageref{gl:visit}}
\glitem{\emph{$Y$-length}}{\cref{ssec:chart:conv}, p.~\pageref{gl:Y-length}}

\glhead{Constants}
\glitem{$C_0$}{\cref{st:ch.strip}, p.~\pageref{st:ch.strip}}
\glitem{$C_1$}{\cref{ssec:chart:strip}, p.~\pageref{gl:C1}}
\glitem{$C_2$}{\cref{st:ac.five}, p.~\pageref{st:ac.five}}
\glitem{$C_6$}{\cref{st:sp.replace}, p.~\pageref{st:sp.replace}}
\glitem{$C_8$}{\cref{st:ct.entry}, p.~\pageref{st:ct.entry}}
\glitem{$\varkappa$}{\cref{st:2.2}, p.~\pageref{st:2.2}}
\glitem{$r_1$}{\cref{ssec:chart:strip}, p.~\pageref{gl:r1}}
\glitem{$R_T$}{\cref{st:ch.strip}, p.~\pageref{st:ch.strip}}
\glitem{$N_{\min}$}{\cref{st:ch.child}, p.~\pageref{st:ch.child}}
\glitem{$r_0$}{\cref{st:ch.copy}, p.~\pageref{st:ch.copy}}
\glitem{$\varepsilon_F$}{\cref{st:fin.orbit}, p.~\pageref{st:fin.orbit}}
\glitem{$c_*$}{\cref{st:fin.near}, p.~\pageref{st:fin.near}}
\glitem{$c_V$}{\cref{st:vx.parent}, p.~\pageref{st:vx.parent}}
\glitem{$a_1$}{\cref{st:ac.embed}, p.~\pageref{st:ac.embed}}
\glitem{$k_1$}{\cref{st:ac.embed}, p.~\pageref{st:ac.embed}}
\glitem{$c_4$}{\cref{ssec:mv.param}, p.~\pageref{gl:c9}}
\glitem{$c_5$}{\cref{ssec:mv.param}, p.~\pageref{gl:c8}}
\glitem{$r_*$}{\cref{ssec:mv.steps}, p.~\pageref{gl:r-star}}
\glitem{$C_E$}{\cref{st:mv.disks}, p.~\pageref{st:mv.disks}}
\glitem{$D_\star$}{\cref{st:cc.common}, p.~\pageref{st:cc.common}}
\glitem{$p_\star$}{\cref{st:cc.common}, p.~\pageref{st:cc.common}}
\glitem{$\varepsilon_\Delta$}{\cref{ssec:ct.loop}, p.~\pageref{gl:eps-Delta}}
\glitem{$C_\star$}{\cref{st:tp.main}, p.~\pageref{st:tp.main}}
\glitem{$\theta$ (\cref{thm:disk})}{\cref{ssec:rec.constants}, p.~\pageref{gl:theta1}}
\glitem{$b$ (\cref{thm:disk})}{\cref{ssec:rec.constants}, p.~\pageref{gl:theta1}}
\glitem{$p_0$ (\cref{thm:disk})}{\cref{ssec:rec.constants}, p.~\pageref{gl:p0}}
\glitem{$\theta$ (\cref{thm:multiplier})}{\cref{ssec:st.setting}, p.~\pageref{gl:theta2}}
\glitem{$p_0$ (\cref{thm:multiplier})}{\cref{ssec:st.setting}, p.~\pageref{gl:large-p}}
\glitem{$U$}{\cref{ssec:st.setting}, p.~\pageref{gl:U}}
\glitem{$\varepsilon_W$}{\cref{ssec:cy.setting}, p.~\pageref{gl:eps-W}}
\glitem{$c_W$}{\cref{ssec:cy.neighbour}, p.~\pageref{gl:cW}}
\glitem{$c_\omega$}{\cref{st:fl.coordinates}, p.~\pageref{st:fl.coordinates}}
\glitem{$c'_\omega$}{\cref{st:fl.coordinates}, p.~\pageref{st:fl.coordinates}}
\glitem{$c_7$}{\cref{st:fl.passage}, p.~\pageref{st:fl.passage}}
\glitem{$l_0$}{\cref{st:fl.passage}, p.~\pageref{st:fl.passage}}
\glitem{$C_\pm$}{\cref{st:ra.matching}(b), p.~\pageref{st:ra.matching}}
\glitem{$k_\pm$}{\cref{st:ra.matching}(b), p.~\pageref{st:ra.matching}}
\glitem{$c_\Omega$}{\cref{st:ro.omega}, p.~\pageref{st:ro.omega}}
\glitem{$a_\Omega$}{\cref{st:ro.omega}, p.~\pageref{st:ro.omega}}
\glitem{$c_7'$}{\cref{st:ro.outgoing}, p.~\pageref{st:ro.outgoing}}
\glitem{$Y$}{\cref{st:ro.ends}, p.~\pageref{st:ro.ends}}
\glitem{$C_\Omega$}{\cref{st:ro.diameter}, p.~\pageref{st:ro.diameter}}
\glitem{$l_*$, $l_1$, $l$, $J$ (the table of scales)}{\cref{ssec:an.start}, p.~\pageref{gl:scales}}
\glitem{$c_8$}{\cref{st:pa.motion}, p.~\pageref{st:pa.motion}}
\glitem{$B$}{\cref{st:pa.branch}, p.~\pageref{st:pa.branch}}
\glitem{$\eta$}{\cref{st:pa.avoid}, p.~\pageref{st:pa.avoid}}
\glitem{$C_\beta$}{\cref{st:pa.last}, p.~\pageref{st:pa.last}}
\glitem{$\varepsilon_A$}{\cite[Lemma~10.6]{JasB}}
\glitem{$C_A$}{\cite[Lemma~10.6]{JasB}}
\glitem{$a$}{\cite[Corollary~10.7]{JasB}}
\end{multicols}

\makeatletter\def\toclevel@section{0}\makeatother
\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
The AI models Claude Fable~5.2 (Anthropic) and GPT-6.3 Astra (OpenAI) were used throughout the research, checking and writing of this work. The author takes full responsibility for its content.

\subsection*{Versions}
First versions of this series of papers were posted on December 18 and 19, 2026.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\bibliographystyle{amsalpha}
\bibliography{refs}

\end{document}